\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amssymb,mathtools,needspace}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[lemma]{Remark}\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\eqnumber}[1]{\stepcounter{equation}\tag{\theequation}\label{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\A}{\mathcal A^1(\R^d)}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\av}[2]{\left(#1\right)_{#2}}
\newcommand{\nrm}[2]{\|#1\|_{\underline L^2(#2)}}

\usepackage{longtable,booktabs,fancyvrb}
\title[Energy growth and gradient limits]{Energy growth and gradient limits in critically correlated incompressible random drifts}
\author[Yuanyang Hu]{Yuanyang Hu\\[4pt]
\normalfont\small School of Mathematics and Statistics, Henan University\\
\normalfont\small 475004 Kaifeng, China}
\date{15 December 2026}
\begin{document}
\begin{abstract}
We study the energy growth and gradient limits of entire harmonic
functions of almost linear growth in a critically correlated
incompressible random drift. We disprove Conjectures E and F of
S.~Armstrong, A.~Bou-Rabee and T.~Kuusi
(\emph{Invent. Math.}, 2026)~\cite[Section~1.3]{ABK}.
Our classification of energy growth rates determines all subsequential
logarithmic growth exponents of the energy and affine slopes.
Sharp dimensional bounds hold for every nonconstant solution
through all large real radii, on one event of probability one.
For every deterministic shell covariance sequence allowed by the model,
a diffusion on the complete flag manifold gives these exponents and all
subsequential laws of the centered energy fluctuations. An entropy identity shows that
isotropic covariance maximizes each exterior growth rate.
Comparison with the rescaled stream gives a
necessary and sufficient condition for convergence of the critical
gradient fluctuations and identifies all subsequential limit laws.
For a mollified planar Gaussian free field as stream function, the
unique limit is determined by the unmollified field. For identically
distributed rescaled shells, the set of limit laws is either a singleton
or homeomorphic to a circle.

\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}

How does the energy of an entire harmonic function grow in a critically
correlated incompressible drift, and which random fields arise as limits
of its normalized gradient? Conjectures E and F of Armstrong, Bou-Rabee
and Kuusi \cite[Section~1.3]{ABK} raise these questions for the same
finite-dimensional space of entire solutions. The covariance of the
drift may change from one length scale to the next. A solution may also
be chosen using the complete coefficient realization. The energy laws
must therefore hold on an event common to every solution and through
all sufficiently large real radii.

We prove sharp dimensional bounds for every nonconstant solution and
identify all energy exponents and centered fluctuation laws for the
deterministic shell covariance sequences allowed by the model. The change of affine slope reduces
the problem to a product of matrices with decreasing increments.
A diffusion on the complete flag manifold determines the accumulated
growth and covariance. Conditional entropy separates adjacent growth
coordinates, and an exact Grassmann entropy identity bounds all exterior
growth rates by their isotropic values.

The gradient problem has an explicit description in terms of the
rescaled stream. The critical comparison identifies the gradient limits with the limits
of the projected stream after subtraction of its affine moment.
The laws of bilateral shell limits and the dilation parameter determine
every subsequential law. For identically distributed rescaled shells,
the resulting family is either a singleton or homeomorphic to a circle.
For the mollified whole-plane Gaussian free field as stream function,
the unique limit is determined by the unmollified stream. Explicit shell
constructions also yield multiple limits.

For a fixed covariance shape, one Brownian vector approximates the
logarithmic energies of all solutions with logarithmic error. Under
isotropic covariance, we give quantitative laws under normalization at
a prescribed radius. We also obtain explicit planar formulas for
changing covariances. In the plane, each nonconstant solution and its
stream function form a global homeomorphism. Its
distortion estimate supplies the local energy moments needed for the
sharper fixed-radius normal approximation.

The elliptic setting is that of \cite{ABK}. We retain its independent-shell
assumptions and state the quantitative elliptic inputs used below.
Section~\ref{r7red-reduction} proves the comparison with the actual affine
slopes, including the second-order term. The subsequent matrix arguments
and the critical gradient comparison apply to these same entire
solutions.

\subsection{The equation and the shell assumptions}

\label{r7red-model}

Fix an integer $d\ge2$, $0<\nu\le1$ and $c_*>0$, and write $\mathbf a=\nu \mathrm I_d+\mathbf k$. Here $\mathrm I_d$ is the identity matrix and $\mathbf k$ is skew-symmetric and defined up to a constant skew-symmetric matrix. The drift $\mathbf f=\divg \mathbf k$ has components $\mathbf f_j=\sum_{i=1}^d\partial_i \mathbf k_{ij}$. Thus $\divg(\mathbf a\nabla u)=\nu\Delta u+\mathbf f\cdot\nabla u$. 

Let $(\Omega,\mathcal F,\Prob)$ carry the coefficient fields, and let $\E$ denote expectation. A random field is stationary if its finite-dimensional distributions are invariant under simultaneous translation of all spatial arguments. We use the Euclidean norm for vectors, the Frobenius norm for matrices, and the corresponding operator norm $\|\cdot\|_{\rm op}$ for linear maps. For vectors $v,w\in\R^d$, the matrix $v\otimes w$ has entries $(v\otimes w)_{ij}=v_iw_j$. For matrices $A,B\in\R^{d\times d}$, write $A:B=\sum_{i,j=1}^d A_{ij}B_{ij}$. For a vector field $\varphi$, use $(\nabla\varphi)_{ij}=\partial_i\varphi_j$. For a random variable $X$ and $1\le p<\infty$, write $\|X\|_p=(\E|X|^p)^{1/p}$. Write $\square_n=3^n(-1/2,1/2)^d$ for integers $n\ge0$. There are stationary skew-matrix fields $\mathbf j_n$, $n\ge0$, such that
\[
 \mathbf k(x)-\mathbf k(0)=\sum_{n=0}^\infty(\mathbf j_n(x)-\mathbf j_n(0))\quad\text{for }x\in\R^d .
\]
We use the labels of \cite[Assumption~1.1]{ABK}. By (J1), restrictions of $\mathbf j_n$ to sets at distance greater than $3^n\sqrt d$ are independent. By (J2), the fields $\mathbf j_n$ are mutually independent. Under (J3) their entries belong almost surely to $C^{1,1}_{\rm loc}$. With the supremum norms below taken on $\square_n$, the regularity assumption is
\[
 \Prob\big[\|\mathbf j_n\|_\infty+\sqrt d\,3^n\|\nabla \mathbf j_n\|_\infty
       +d\,3^{2n}\|\nabla^2\mathbf j_n\|_\infty>t\big]\le e^{-t^2}
       \quad\text{for }t\ge1,\ n\ge0.
\]
The Borel--Cantelli lemma and the factors $3^{-n}$ and $3^{-2n}$ in (J3) give local uniform convergence of the series of increments and first derivatives. They also give a locally finite Lipschitz bound for $\mathbf f$. Condition (J4) states that, for every signed permutation matrix $R$, the sequences $(\mathbf j_n)$, $(-\mathbf j_n)$ and $(R^{\mathsf T}\mathbf j_n(R\,\cdot)R)$ have the same law. In particular, (J3) and the symmetry under negation give $\E \mathbf j_n(x)=0$ for every integer $n\ge0$ and every $x\in\R^d$. Finally let $\mathcal P=\nabla\Delta^{-1}\divg$ denote the orthogonal projection with Fourier multiplier $\xi\otimes\xi/|\xi|^2$ at $\xi\ne0$ and value zero at zero. The same multiplier acts on stationary square-integrable vector fields by the spectral theorem for translations. Condition (J5) requires a deterministic $\breve A<\infty$ such that
\[
 \left|\E\left|\mathcal P\left(\sum_{l=n+1}^m \mathbf j_l e\right)(0)\right|^2
       -c_*(m-n)\log3\right|\le \breve A
       \quad\text{for integers }m>n\ge0,\ |e|=1 .
\]
Fix a growth exponent $0<\gamma<1$. The symbols $C_1,C_2,\ldots$ denote positive estimate constants.
A constant whose value is not fixed may be enlarged with the same
permitted parameter dependence. Unless stated otherwise, these constants are deterministic and may depend on $d,\nu,c_*,\gamma$, the constant $\breve A$ in (J5), and the parameters fixed in the statement. They are independent of the radius, the centre and the solution. We indicate any dependence on the realization explicitly. For positive quantities $A$ and $B$, the notation $A\asymp B$ means that $C_{2}^{-1}B\le A\le C_{2}B$ for a positive deterministic constant with the permitted parameter dependence.

For a bounded measurable set $D$ of positive volume put $\av{v}{D}=|D|^{-1}\int_D v$ and $\nrm{v}{D}=\av{|v|^2}{D}^{1/2}$. Write $B_r=\{x\in\R^d:|x|<r\}$ for $r>0$ and $\boldsymbol\ell_e(x)=e\cdot x$ for $e\in\R^d$. Define
\[
 \A=\{u\in H^1_{\rm loc}(\R^d):\ \divg(\mathbf a\nabla u)=0,\ \
 \limsup_{r\to\infty} r^{-1-\gamma}\nrm{u}{B_r}<\infty\}.
\]
We identify $\R$ with the constant functions in $\A$ and write $\mathcal A^1(\R^d;\mathbf f)$ when the dependence on the drift matters. By \cite[Theorem~D]{ABK}, $\A$ is almost surely the same space for every $0<\gamma<1$. The equation is understood in distributions. For $r>0$, let $e_r[u]$ be the slope of the affine function closest to $u$ in $L^2(B_r)$. Orthogonality on the ball gives
\[\eqnumber{r7red-p}
 e_r[u]=(d+2)r^{-2}\av{xu}{B_r},\qquad
 \|\boldsymbol\ell_e\|_{\underline L^2(B_r)}=r|e|/\sqrt{d+2}
 \quad\text{for }r>0,\ e\in\R^d .
\]
For $z\in\R^d$ and $r>0$, let $B_r(z)=z+B_r$ and define
$e_{z,r}[u]=(d+2)r^{-2}\av{(x-z)u}{B_r(z)}$; thus $e_{0,r}=e_r$.
Put $b_r=(2c_*\log r)^{1/2}$ for $r>1$. For a bounded open set
$D\subset\mathbb R^d$ and $s>0$, let $H^{-s}(D)$ denote the dual of
$H_0^s(D)$, with its inhomogeneous norm.
In the almost-sure estimates below, a lower radius may depend on
the realization, the chosen exponents, and the observation domain.
The estimates are uniform over the solutions and their slopes.
Whenever centres $|z|\le Kr$ occur, their estimates hold on the
same event for each fixed integer $K\ge1$.

For $z\in\R^d$ and $r>0$, consider the linear map
$u\mapsto(\av{u}{B_r(z)},e_{z,r}[u])$ from $\A$ to
$\R\times\R^d$. We call it the moment map on $B_r(z)$.
When it is bijective, let $\phi^z_{e,r}$ be the solution with
mean zero and slope $e$, and write $\phi_{e,r}=\phi^0_{e,r}$.
On the event where this map is singular, set $\phi^z_{e,r}=0$
for every $e\in\R^d$. Define
\[
 v_{e,r}(y)=r^{-1}\phi_{e,r}(ry)
 \quad\text{for }e,y\in\R^d,\ r>0.
\]

All coefficient sigma-fields are completed under the given probability
law. A solution selected measurably from $\A$ may depend on
the entire coefficient realization; once selected, it is held fixed
as the observation radius varies.
Write $\mathcal S_j=\sigma(\mathbf j_j(x):x\in\R^d)$ and
$\mathcal F_j=\sigma(\mathcal S_0,\ldots,\mathcal S_j)$.
The fields' continuous versions allow rational spatial points in
these definitions. Assumption (J2) makes the sigma-fields
$(\mathcal S_j)_{j\geq0}$ independent.

For the coordinate vectors $e_1,\ldots,e_d$, let $U_r(y)$ be the matrix whose $j$th column is $\nabla\phi_{e_j,r}(ry)$. Take $U_r=\mathrm I_d$ on the event that the moment map on $B_r$ is singular. Convergence of matrix-valued measures below means entrywise convergence against continuous compactly supported functions.

For $R>0$ and $u\in\A$, define the mean energy by
\[\eqnumber{r7red-energy-definition}
 H_R(u)=\nu\av{|\nabla u|^2}{B_R}
 \quad\text{for }R>0,\ u\in\A.
\]
The normalised coordinates are
\[
 V_R=b_R^{-1/2}\big(\phi_{e_i,R}-\av{\phi_{e_i,R}}{B_1}\big)_{1\le i\le d}
 \quad\text{for }R>1,
\]
where the columns of $\nabla V_R$ are the gradients of the
components of $V_R$. The locally Lipschitz drift and interior
regularity for $\nu\Delta u=-\mathbf f\cdot\nabla u$ give continuous
representatives of these gradients. 

We shall use the critical gradient field
\[
 \mathcal G_R=b_R(U_R-\mathrm I_d)
 \quad\text{for }R>1.
\]
The energy $R\mapsto H_R(u)$ is continuous for every fixed entire
solution, since $|\nabla u|^2$ is locally integrable. The moment maps
are continuous in their centres and positive radii.

\paragraph{The original energy and gradient proposals.}
Armstrong, Bou-Rabee and Kuusi \cite[Section~1.3]{ABK} formulate
Conjectures E and F in the following terms.

\noindent\textbf{Conjecture E.} For each $\phi\in\mathcal A^1(\R^d)$, the field $\nu|\nabla\phi|^2$
is stationary and
\[
 \lim_{r\to\infty}
 \frac{|e_r[\phi]|}{(2c_*\log r)^{-1/4}}
       =\mathbb E[\nu|\nabla\phi|^2]^{1/2}.
 \eqnumber{intro-original-E}
\]
\medskip
\noindent\textbf{Conjecture F.} Fix $|e|=1$ and, for $r\ge\mathcal X$, let
 $\phi_{e,r}$ be the unique element of $\mathcal A^1(\R^d)$ with
$e_r[\phi_{e,r}]=e$ and $(\phi_{e,r})_{B_r}=0$.
Here $\mathcal X$ is the random scale in \cite[Theorem~D]{ABK}.
Its proposed limit is
\[
 \begin{gathered}
 (2c_*\log r)^{1/2}(\nabla\phi_{e,r}-e)(r\,\cdot)
       \ \Longrightarrow\ \nabla\Phi_e,\qquad r\to\infty,\\
 \Phi_e=\Delta^{-1}(\nabla\cdot\mathbf k e),
       \qquad (\Phi_e)_{B_1}=0.
 \end{gathered}
 \eqnumber{intro-original-F}
\]
The convergence is in distribution topology, jointly in $e$.
The symbol $\mathbf k$ here denotes the stream of the original operator.

Theorem~\ref{r7red-main} proves
$H_r(\phi)=b_r|e_r[\phi]|^2(1+o(1))$, uniformly over nonconstant
$\phi\in\mathcal A^1(\R^d)$. Theorem~\ref{ev-history-sharp-energy}
places every subsequential energy exponent in
$[1/(d+2),(d+1)/(d+2)]$; in particular $H_r(\phi)\to\infty$.
For an integrable vector field $W$ on $B_1$, define
\[
 QW=\int_{B_1}\frac{d+2}{2|B_1|}(1-|x|^2)W(x)\,dx
 \quad\text{for }W\in L^1(B_1;\mathbb R^d).
\]
The field used in the gradient comparison is
\[
 Z_{e,r}
 =\sum_{n=0}^\infty
 \left((\mathcal P(\mathbf j_ne))(r\,\cdot)
       -Q\big((\mathcal P(\mathbf j_ne))(r\,\cdot)\big)\right)
 \quad\text{for }e\in\mathbb R^d,\ r>0.
\]
The series converges in $L^2(\Omega;L^2(B_L))$ for every $L>0$,
as proved in Lemma~\ref{r7red-pinbounds}. It defines
$(I-Q)\mathcal P[\mathbf k(r\,\cdot)e]$ and is invariant under
addition of a constant skew-symmetric matrix to $\mathbf k$. Theorem~\ref{r7red-universal} gives,
on one event, for every $e\in\R^d$ and $s>0$,
\[
 b_r(\nabla\phi_{e,r}-e)(r\,\cdot)+Z_{e,r}\to0
 \quad\text{in }H^{-s}_{\rm loc}(\R^d),\qquad r\to\infty.
 \eqnumber{intro-proved-critical-comparison}
\]
The pinning fixes the affine moment: $Q\nabla u=e_1[u]$.
By (J4), $(Z_{e,r})_e$ and $(-Z_{e,r})_e$ have the same joint law.
Thus the laws of the pinned, rescaled stream determine every
subsequential critical-gradient law.
Corollary~\ref{driftcrit} gives the corresponding necessary and sufficient
criterion in terms of the rescaled drift. Theorem~\ref{generalprofiles}
describes every subsequential law under the standing shell assumptions,
and Theorem~\ref{allphaselimits} gives the full phase family when the
rescaled shell laws coincide. The Gaussian limit is identified in
Theorem~\ref{critical}. Proposition~\ref{planarobstructions} checks the
original conjectural normalizations directly in the planar Gaussian
model.

\subsection{Covariance and the dimensional energy bounds}

For each integer $j\ge0$, define the projected shell and its variance by
\[\eqnumber{intro-projected-shell}
 T_j=(\mathcal P\mathbf j_j)(0),\qquad
 a_j=d^{-1}\mathbb E|T_j|^2,\qquad \mu=c_*\log3
 \quad\text{for }j\ge0.
\]
For a real matrix $B$, write $B_{\mathrm D}$ for its traceless
diagonal part, $B_{\mathrm S}$ for its symmetric off-diagonal part,
and $B_{\mathrm K}$ for its skew-symmetric part. Let
\[\eqnumber{intro-Q}
 Q_\theta(B,C)=
 \frac{d\theta\langle B_{\mathrm D},C_{\mathrm D}\rangle
 +(1-2\theta)\langle B_{\mathrm S},C_{\mathrm S}\rangle
 +\langle B_{\mathrm K},C_{\mathrm K}\rangle}{2(d-1)}
 \quad\text{for }0\le\theta\le\tfrac12.
\]
Here $\langle B,C\rangle=\operatorname{tr}(B^{\mathsf T}C)$.
Lemma~\ref{r7red-r4-covariance-classification} gives a unique
$\theta_j\in(0,1/2)$ at each index with $a_j>0$ such that
\[\eqnumber{intro-covariance}
 \mathbb E\langle B,T_j\rangle\langle C,T_j\rangle
       =2a_jQ_{\theta_j}(B,C)
 \quad\text{for }B,C\in\mathbb R^{d\times d}.
\]
At indices with $a_j=0$ set $\theta_j=1/(d+2)$.
The covariance sequence is deterministic because it is defined from
the laws of the shells. Its variation is arbitrary subject to the
standing assumptions. The symmetry and variance condition give
bounded partial sums of $a_j-\mu$.

The following theorem gives the range of all energy growth rates.
Its uniform comparison also controls the normalized coordinates
$V_R$ on each fixed ball.

\begin{theorem}\label{ev-history-sharp-energy}
Fix a coefficient model satisfying (J1)--(J5), and let
$(\theta_j)_{j\ge0}$ be its covariance sequence defined by
\eqref{intro-covariance}. On one event of probability one,
the following bounds hold:
\[\eqnumber{ev-universal-energy-bounds}
 \frac1{d+2}\le
 \liminf_{R\to\infty}\frac{\log H_R(u)}{\log\log R}
 \le\limsup_{R\to\infty}\frac{\log H_R(u)}{\log\log R}
 \le\frac{d+1}{d+2}
 \quad\text{for }u\in\mathcal A^1(\mathbb R^d)\setminus\mathbb R.
\]
On the same event, for every $L\ge1$ and $\varepsilon>0$ there
are finite positive constants $C_2(\omega,L,\varepsilon)$,
$C_3(\omega,L,\varepsilon)$ and $R_1(\omega,L,\varepsilon)>1$
such that
\[\eqnumber{ev-universal-local-energy}
 \sup_{u\in\mathcal A^1(\mathbb R^d)\setminus\mathbb R}
       \frac{H_L(u)}{H_R(u)}
 \le C_2(\omega,L,\varepsilon)
           (\log R)^{-1/(d+2)+\varepsilon}
 \quad\text{for }R\ge R_1(\omega,L,\varepsilon),
\]
and
\[\eqnumber{ev-universal-coordinate-decay}
 \|V_R\|_{H^1(B_L)}
 \le C_3(\omega,L,\varepsilon)
          (\log R)^{-1/[2(d+2)]+\varepsilon}
 \quad\text{for }R\ge R_1(\omega,L,\varepsilon).
\]
Both endpoints in \eqref{ev-universal-energy-bounds} occur under
isotropic covariance.
\end{theorem}

The proof follows Lemma~\ref{ev-history-duality}.
Theorem~\ref{full-scale-individual-exponents} identifies
$1/(d+2)$ and $(d+1)/(d+2)$ as the smallest and largest energy
exponents at isotropic covariance. Thus both bounds in
\eqref{ev-universal-energy-bounds} are attained.

\subsection{Deterministic accumulated growth and all fluctuation limits}

We describe the deterministic functions appearing in the energy law.
Choose orthonormal bases of the traceless diagonal, symmetric
off-diagonal, and skew-symmetric matrices, and multiply them by the
square roots of $d\theta/[2(d-1)]$, $(1-2\theta)/[2(d-1)]$, and
$1/[2(d-1)]$, respectively. Denote the resulting matrices by
$A_r(\theta)$. They factor the covariance $Q_\theta$ in
\eqref{intro-Q}.

Let $\mathfrak F$ be the compact manifold of complete unoriented flags
in $\mathbb R^d$, represented by
$\Phi=(\Pi_1,\ldots,\Pi_{d-1})$, where each $\Pi_k$ is the orthogonal
projection onto a $k$-dimensional subspace and
$\operatorname{Ran}\Pi_k\subset\operatorname{Ran}\Pi_{k+1}$.
Set $\Pi_0=0$, $\Pi_d=\mathrm I_d$
and $P_i=\Pi_i-\Pi_{i-1}$. Let $m_{\mathrm{fl}}$ be the orthogonally
invariant probability measure on $\mathfrak F$. The matrix action on
subspaces defines
\[\eqnumber{intro-flag-generator}
 X_AF(\Phi)=\left.\frac{d}{ds}F(e^{sA}\Phi)\right|_{s=0},\qquad
 L_\theta=\frac12\sum_rX_{A_r(\theta)}^2
 \quad\text{for }F\in C^\infty(\mathfrak F).
\]
Put $S_r(\theta)=(A_r(\theta)+A_r(\theta)^{\mathsf T})/2$ and
\[
 g_k^\theta(\Phi)=\frac{k}{4}
      -\sum_r\operatorname{tr}((\Pi_k S_r(\theta)\Pi_k)^2),\qquad
 g_0^\theta=g_d^\theta=0
 \quad\text{for }1\le k<d,\ \Phi\in\mathfrak F.
\]
Fix $J\ge2$, define
\[
 \tau_m=\sum_{J\le j<m}\frac{a_j}{\mu j},\qquad
 \vartheta(t)=\theta_j\ \text{for }\tau_j\le t<\tau_{j+1},
 \quad\text{for integers }m\ge J,
\]
and omit the intervals of zero length. Write $P_{s,t}$ for the
evolution generated by $L_{\vartheta(t)}$ and
$\pi_t=m_{\mathrm{fl}}P_{0,t}$. The deterministic accumulated
volume growth is
\[\eqnumber{intro-D}
 D_k(t)=\int_0^t\pi_s(g_k^{\vartheta(s)})\,ds,\qquad
 d_i(t)=D_i(t)-D_{i-1}(t)
 \quad\text{for }t\ge0,\ 1\le i\le d,
\]
with $D_0=D_d=0$.

By Theorem~\ref{r7hist-gap-theorem}, there are dimensional positive
constants $C_1,C_2$ such that
\[
 [d_i(t)-d_{i+1}(t)]-[d_i(s)-d_{i+1}(s)]
       \ge C_1(t-s)-C_2
 \quad\text{for }0\le s\le t,\ 1\le i<d.
\]
This separation produces a measurable increasing flag
$\mathbb R=\mathcal V_0\subset\cdots\subset\mathcal V_d=\A$,
with $\dim(\mathcal V_k/\mathbb R)=k$.
Theorem~\ref{r7hist-PDE-theorem} constructs one vector martingale
$M=(M_1,\ldots,M_d)$ for which
\[\eqnumber{intro-energy-expansion}
 \log(1+H_R(u))
   =\frac12t_R+2d_{d-k+1}(\log m_R)+2M_{d-k+1}(m_R)
       +O_{\omega,u}(\log(2+t_R))
 \quad\text{for }u\in\mathcal V_k\setminus\mathcal V_{k-1},
\]
where $t_R=\log\log R$ and $m_R=\lfloor\log_3R\rfloor$ for
$R\ge3$. The formula holds for every stratum and all sufficiently
large real radii on one event of probability one. In particular,
the accumulation values of
$\tfrac12+2d_{d-k+1}(t)/t$ are exactly the subsequential energy
exponents in the $k$th stratum.

The covariance has an equally explicit deterministic definition.
For $0\le k\le d$ put
\[
 h_k(t,\Phi)=-\int_t^\infty
  P_{t,s}\big(g_k^{\vartheta(s)}-\pi_s(g_k^{\vartheta(s)})\big)(\Phi)
                 \,ds,
 \quad\text{for }t\ge0,\ \Phi\in\mathfrak F,
\]
where $h_0=h_d=0$. Lemma~\ref{r7hist-corrector} proves convergence
and the required derivative bounds. Set $f_i=h_i-h_{i-1}$ and
\[\eqnumber{intro-W}
 \begin{gathered}
 \beta_i(t,\Phi;A)=\operatorname{tr}(P_iA)-X_Af_i(t,\Phi),\\
 W_{il}(t)=\int_0^t\int_{\mathfrak F}\sum_r
 \beta_i(s,\Phi;A_r(\vartheta(s)))
 \beta_l(s,\Phi;A_r(\vartheta(s)))\,d\pi_s(\Phi)\,ds
 \quad\text{for }t\ge0,\ 1\le i,l\le d.
 \end{gathered}
\]
Choose one measurable solution
$u_i\in\mathcal V_{d-i+1}\setminus\mathcal V_{d-i}$ for each
$1\le i\le d$, and hold this family fixed as $T$ varies. For $T>0$ set
\[
 \begin{gathered}
 R_T(s)=3^{\exp(Ts)},\qquad W_T(s)=T^{-1}W(Ts),\\
 \mathcal E^T_i(s)=
 \frac{\log(1+H_{R_T(s)}(u_i))-\tfrac12\log\log R_T(s)-2d_i(Ts)}
      {\sqrt T}
 \quad\text{for }0\le s\le1,\ 1\le i\le d.
 \end{gathered}
\]
Theorems~\ref{r7hist-path-theorem} and \ref{r7hist-PDE-theorem}
state that the laws of this complete centered energy path converge
along a deterministic sequence of $T$ precisely when $W_T$
converges uniformly. If its limit is
$W_*$, the limit is a centered continuous Gaussian process with
covariance $4W_*(\min\{s,t\})$. This criterion includes every
subsequential path law. Corollary~\ref{r7hist-terminal-gradient}
identifies its joint law with the critical gradient at the terminal
radius.

\subsection{Relation with the literature and proof structure}

The large-scale analysis of critically correlated incompressible drifts
includes the superdiffusive bounds of T\'oth and Valk\'o \cite{TV}.
Cannizzaro, Haunschmid-Sibitz and Toninelli \cite[Theorem~2.2 and
Remark~2.3]{CHT} obtained the square-root logarithmic scale with
log-log corrections. Chatzigeorgiou, Morfe, Otto and Wang
\cite{CMOW} removed these corrections in the
annealed second-moment bounds and established the corresponding
infrared-cutoff effective-diffusivity estimates. Armstrong, Bou-Rabee
and Kuusi \cite{ABK} proved the quenched scaling limit and the elliptic
estimates used here. Their high-contrast argument uses the
homogenization theory of Armstrong and Kuusi \cite{AK}.
The energy comparison in Section~\ref{r7red-reduction} is a uniform
quantitative form of the relation in \cite[(1.34)]{ABK}, simultaneous
over translated balls, large real radii, and all entire solutions.

Morfe, Otto and Wagner \cite[Theorem~2, (17)--(20)]{MOW} compare the
spatial increments of the parabolic expected-position function with
a geometric Brownian flow on $\mathrm{SL}(d)$. Their estimates are
environmental mean-square estimates averaged over time and give a
limit at small P\'eclet number. Kuzgun, Otto and Wagner \cite{KOW}
determine moment growth and intermittency properties of the isotropic
matrix diffusion. The Lyapunov spectrum of the isotropic reference
diffusion is classical; see Le Jan \cite[Section~1]{LeJan1985}.
The second-order affine-moment identity proved here
identifies the corresponding product for entire elliptic solutions
at fixed coefficients. Its uniform estimates apply to every solution
and all large real radii, including solutions selected from the full
coefficient realization.

Entropy methods for growth of random matrix products go back to
Furstenberg \cite{Furstenberg1963}. Baxendale \cite{Baxendale1989}
relates relative entropy and Lyapunov exponents for stochastic flows.
Bedrossian, Blumenthal and Punshon-Smith
\cite[Proposition 3.2 and Section 3.2]{BBPS2022} express this relation
through Fisher information of stationary projective densities.
Gorodetski and Kleptsyn \cite{GK2023} develop a nonstationary version
of Furstenberg's theorem. Atnip, Froyland, Gonz\'alez-Tokman and Quas
\cite[Theorem E]{AFGQ2026} obtain uniform adjacent gaps for bounded
nonstationary matrix sequences with a fixed amplitude of independent
uniform entrywise noise. Bednarski, DeWitt
and Quas \cite{BDQ2026}
use conditional entropy on flag bundles to estimate adjacent singular
value gaps for nonstationary products with additive noise. The
calculation in Lemma~\ref{r7hist-entropy-gap} is the corresponding
differential identity for the present compact diffusion. Uniform angular
ellipticity supplies spatial regularity and compactness of the evolving
densities. The symmetric directions and the orthogonal rotations generate
the special linear Lie algebra, which excludes zero conditional
dissipation. Space-time correctors then
identify both deterministic centering and covariance for the prescribed
history.

The proofs separate the elliptic comparison from the probabilistic
arguments. Section~\ref{r7red-reduction} establishes the former with all
quantifiers uniform over the solution space. Section~\ref{r7hist-section}
proves the nonstationary matrix laws and their energy consequences.
Section~\ref{merge-gradient-section} classifies the gradient laws and
proves the energy concentration statements. Section~\ref{merge-energy-examples-section}
gives the explicit covariance families and their scalar clock formulas.

Section~\ref{sec:covariance-evaluation}
proves the entropy comparison, the sharp dimensional bounds, and the
explicit expansions. In each argument, the supporting estimates precede
the proof of the stated result.

\section{From the elliptic equation to the slope product}
\label{r7red-reduction}

The estimates in this section identify the matrices governing the
affine moments of solutions in $\A$. The only large-scale
elliptic inputs are the published estimates of Armstrong,
Bou-Rabee and Kuusi stated below. The projection, local quadratic
term, centering, coordinate correction, and comparisons through all
real radii are proved here.

\subsection*{Large-scale estimates used in the proof}
Fix $0<\alpha<1/2$. The three estimates below hold above an almost surely finite radius or index, uniformly over the solutions on the displayed balls and cubes centred at the origin. Their constants are deterministic and may depend on $\alpha,\gamma,d$ and the parameters of the law; the threshold may also depend on the environment.
\begin{itemize}
\item By \cite[Theorem~D]{ABK}, $\dim\A=d+1$, and
\[\eqnumber{r7red-flat}
 \nrm{u-\av{u}{B_R}-\boldsymbol\ell_{e_R[u]}}{B_R}
 \le C_{13}(\log R)^{-\alpha}\nrm{u-\av{u}{B_R}}{B_R}
 \quad\text{for }u\in\A,\ R\text{ large}.
\]
Apply the theorem to $u-\av{u}{B_R}$ and choose its tail exponent strictly below $1-2\alpha$.
\item Let $\overline{\mathbf s}_m$ be the deterministic diffusivity at index $m$ in \cite[Theorem~5.1]{ABK}. The diffusivity estimate there and the Caccioppoli inequality \cite[(6.17)]{ABK} give
\[\eqnumber{r7red-sm}
 |\overline{\mathbf s}_m-b_{3^m}|\le C_{14}(1+\log^2m) \quad\text{for large }m,
\]
\[\eqnumber{r7red-cacc}
 (\nu/\overline{\mathbf s}_j)^{1/2}\nrm{\nabla u}{\square_{j-1}}
 \le C_{15}\,3^{-j}\nrm{u-\av{u}{\square_j}}{\square_j}
 \quad\text{for }u\text{ harmonic for }\mathbf a\text{ on }\square_j,\ j\text{ large}.
\]
\item For $u\in\A$, set
\[
 D_m[u](y)=
 \big[\overline{\mathbf s}_m^{-1}\big(\mathbf a(3^my)-\av{\mathbf k}{\square_m}\big)-\mathrm I_d\big](\nabla u)(3^my)
 \quad\text{for }y\in \square_0 .
\]
In unit-cube variables, \cite[Lemma~6.1, (6.7)]{ABK} gives
\[\eqnumber{r7red-flux}
 \|D_m[u]\|_{H^{-1/4}(\square_0)}
 \le C_{16} m^{-\alpha}(\nu/\overline{\mathbf s}_m)^{1/2}\nrm{\nabla u}{\square_m}
 \quad\text{for }u\in\A,\ m\text{ large}.
\]
Indeed, use the centred cube with both indices equal to $m$ in (6.7) and divide the flux by $\overline{\mathbf s}_m$. Testing on the unit cube changes the volume-normalised negative norm by the factor $3^{-m/4}$ in that estimate. The error factor $m^{-(1-\rho)/2}\log m$ in \cite[(6.7)]{ABK} is bounded by a constant times $m^{-\alpha}$ when $0<\rho<1-2\alpha$.
\end{itemize}
Intersect the events for \eqref{r7red-flat}--\eqref{r7red-flux} along a countable sequence $\alpha\uparrow1/2$. On the resulting event the bounds hold for every $0<\alpha<1/2$, with thresholds depending on $\alpha$ and the environment.

We also use two local consequences in their published form.
For each $0<\alpha<1/2$ and $0<\gamma_0<1$, there is a stationary
family of thresholds $\mathcal X(z)\ge2$ such that
\[
 \Prob[\mathcal X(z)>R]\leq {C_1}\exp(-C_3(\log R)^\sigma)
 \quad(R\geq2),
\]
for some $\sigma>0$, uniformly in $z$. For $R\ge\mathcal X(z)$, let
$v-\boldsymbol\ell_e(\cdot-z)\in H^1_0(B_R(z))$ solve
$\divg(\mathbf a\nabla v)=0$ in $B_R(z)$. Then
\[
 \|v-\boldsymbol\ell_e(\cdot-z)\|_{L^\infty(B_R(z))}
       \leq {C_1}R(\log R)^{-\alpha}|e|.
\]
This is \cite[Theorem B, (1.22)--(1.24)]{ABK}, with zero source and
affine boundary data after dilation to the unit ball. For
$R>\mathcal X(z)$ and every $\mathbf a$-harmonic solution $v$ in
$B_R(z)$, there is $\psi\in\A$ such that
\[
 \|\nabla(v-\psi)\|_{\underline L^2(B_s(z))}
 \leq {C_1}(s/R)^{\gamma_0}
             \|\nabla v\|_{\underline L^2(B_R(z))},
 \qquad \mathcal X(z)\leq s<R.
\]
This is \cite[Theorem D, (1.31), (1.33)]{ABK}.
The weak-flux estimate used above also applies to solutions harmonic
only on the tested cube: this is the local quantifier in
\cite[Lemma 6.1, (6.7)]{ABK}. We use it at equal shell indices,
after translation, and apply Caccioppoli on the parent cube.
The tail estimates in \cite[(6.3), (6.15)]{ABK} permit all these
events to be imposed simultaneously on a polynomial number of cells
whose logarithmic scales are comparable. The resulting exceptional
probability is smaller than every inverse power of that scale.

\subsection{Moment isomorphisms and measurability}

The following consequence of \cite[Theorem~D]{ABK} records the
moment normalization used in Conjecture~F.

\begin{lemma}\label{r7red-coords}
Almost surely, for all sufficiently large $r$ and every $e\in\R^d$, there is a unique $\phi_{e,r}\in\A$ with $\av{\phi_{e,r}}{B_r}=0$ and $e_r[\phi_{e,r}]=e$. For every $K\ge1$ and $0<\alpha<1/2$,
\[\eqnumber{r7red-approx}
 \|v_{e,r}-\boldsymbol\ell_e\|_{L^2(B_K)}
 \le C_{3} |e|(\log r)^{-\alpha}
 \quad\text{for }e\in\R^d,\ r\text{ sufficiently large}.
\]
Here $C_{3}$ may also depend on $K$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{r7red-coords}]
Apply \eqref{r7red-flat} on $B_{2t}$ above its random threshold, and increase the deterministic lower bound on $t$ so that the error coefficient is at most $1/2$. Absorbing that error bounds the oscillation on $B_{2t}$ by the norm of its affine part. Restrict the error to $B_t$ and apply the projection formula \eqref{r7red-p}. The restriction changes the normalized $L^2$ norm by at most $(|B_{2t}|/|B_t|)^{1/2}=2^{d/2}$, and hence
\[\eqnumber{r7red-slopedoubling}
 |e_{2t}[u]-e_t[u]|\le C_{17}(\log t)^{-\alpha}|e_{2t}[u]|
 \quad\text{for }u\in\A,\ t\text{ sufficiently large}.
\]
Choose $r$ so large that $C_{17}(\log t)^{-\alpha}<1$ for all $t\ge r$. The preceding inequality then gives $e_{2t}[u]=0$ whenever $e_t[u]=0$. Iterating from $t=r$, we see that $e_r[u]=0$ implies $e_{2^jr}[u]=0$ for every integer $j\ge0$. Applying \eqref{r7red-flat} on each of these balls forces the oscillation to vanish there. Hence a solution with zero mean and slope on $B_r$ is zero everywhere. Thus $u\mapsto(\av{u}{B_r},e_r[u])$ is injective. Since $\dim\A=d+1$, it is an isomorphism onto $\R\times\R^d$, and the moments $(0,e)$ determine a unique solution.

Let $\boldsymbol\ell_p+c$ be the best affine approximation to $v=v_{e,r}$ on $B_K$, and put $h=v-\boldsymbol\ell_p-c$. Applying \eqref{r7red-flat} at physical radius $Kr$ gives $\nrm{h}{B_K}\le C_{13}(\log(Kr))^{-\alpha}\nrm{v-c}{B_K}$. Since $v-c=h+\boldsymbol\ell_p$, take $r$ large enough that $C_{13}(\log(Kr))^{-\alpha}\le1/2$. Moving the term in $\nrm{h}{B_K}$ to the left and using $\nrm{\boldsymbol\ell_p}{B_K}=K|p|/\sqrt{d+2}$ from \eqref{r7red-p} gives $\nrm{h}{B_K}\le C_{18}K|p|(\log r)^{-\alpha}$. On $B_1$ the best affine approximation to $v$ is $\boldsymbol\ell_e$. Contractivity of the orthogonal projection on $B_1$ bounds $\nrm{\boldsymbol\ell_{p-e}+c}{B_1}$ by $\nrm{h}{B_1}\le K^{d/2}\nrm{h}{B_K}$. By \eqref{r7red-p}, $|p-e|+|c|\le C_{19}|p|(\log r)^{-\alpha}$, with $C_{19}$ depending on $K$. For all sufficiently large $r$ this gives $|p|\le2|e|$. Adding the bounds for $h$, $\boldsymbol\ell_{p-e}$ and $c$ proves \eqref{r7red-approx}.
\end{proof}

Write $T_z\mathbf f=\mathbf f(z+\cdot)$ and $T_zv=v(z+\cdot)-\av{v(z+\cdot)}{B_1}$. We choose one jointly measurable version of the normalised coordinates for all centres and radii. For each positive integer $n$, the weak equation and growth bound define a Borel relation for pairs $(\mathbf f,u)$ in $C_{\rm loc}(\R^d;\R^d)\times H^1_{\rm loc}(\R^d)$, using countably many tests and dyadic radii. The mean and slope on $B_n$ are continuous in $u$. Existence of a coordinate with given moments, and existence of a nonzero solution whose moments vanish, are projections of Borel relations. The measurable selection theorem \cite[Theorem~18.1]{Kechris} therefore gives completed-measurable coordinates on the event where the moment map on $B_n$ is bijective.

Let $N(\mathbf f)$ be the first positive integer with bijective moment map, and set $w_i=\phi_{e_i,N(\mathbf f)}$ for $1\le i\le d$. Lemma~\ref{r7red-coords} gives $N(\mathbf f)<\infty$ almost surely, and the classes of $w_1,\ldots,w_d$ form a measurable basis of $\mathcal A^1(\R^d;\mathbf f)/\R$. After changing this finite family on a null set of drift realizations, take Borel measurable versions. For every $z\in\R^d$ and $R>0$, let $M_{z,R}$ be the matrix whose $i$th column is $e_{z,R}[w_i]$. If $M_{z,R}$ is invertible, put $c=M_{z,R}^{-1}e$ and define
\[
 \phi^z_{e,R}(x)=\sum_{i=1}^d c_i
       \left(w_i(x)-\av{w_i}{B_R(z)}\right)
 \quad\text{for }e\in\R^d .
\]
If $M_{z,R}$ is singular, use the zero convention. The ball moments depend continuously on $(z,R)$, so this formula is jointly measurable in the drift, centre and radius, and is continuous in $(z,R)$ wherever the moment map is invertible. The continuous gradient representatives are jointly measurable as limits of mollified gradients.

Fix a translation $z$. Translating the equation and the prescribed moments gives coordinates centred at the translated point in the translated environment. The inclusion $z+B_r\subset B_{r+|z|}$ preserves the growth class, so uniqueness identifies these coordinates almost surely. This statement holds for each fixed $z$; the joint measurability established above permits its use in the stationarity and spatial integration arguments below.

\subsection{The uniform energy--slope comparison}

The theorem below proves the uniform form of the
energy--slope relation in \cite[(1.34)]{ABK}. Its proof combines the
estimates just cited with a localized energy identity and boundary
estimates for balls. The sharp finite-cube energy comparison used
in the published argument appears immediately before
\cite[(6.21)]{ABK}.

\begin{theorem}\label{r7red-main}
On one event of probability one the following conclusions hold.
\begin{enumerate}
\item For every $K\ge1$ and $0<\beta<1/2$ there is a deterministic constant $C_{4}=C_{4}(K,\beta)$ such that, for all sufficiently large $r$, the moment maps on $B_r(z)$ are bijective for every $|z|\le Kr$, and
\[\eqnumber{r7red-ratio}
 \sup_{\substack{|z|\le Kr\\ u\in\A\setminus\R}}
 \left|\frac{\nu\av{|\nabla u|^2}{B_r(z)}}{b_r|e_{z,r}[u]|^2}-1\right|
 \le C_{4}(\log r)^{-\beta}
 \quad\text{for all sufficiently large }r .
\]
\item The rescaled matrix measures satisfy
\[\eqnumber{r7red-quadratic}
 \frac{\nu}{b_r}U_r^{\mathsf T}U_r\,dy
 \ \rightharpoonup\ \mathrm I_d\,dy
 \quad\text{locally on }\R^d\text{ as }r\to\infty .
\]
\item For every $K\ge1$, $s>0$ and $0\le t<1/2$,
\[\eqnumber{r7red-subcrit}
 (\log r)^t\|U_r-\mathrm I_d\|_{H^{-s}(B_K)}\to0
 \quad\text{as }r\to\infty .
\]
\end{enumerate}
\end{theorem}

\begin{lemma}\label{r7red-energy}
Fix $K\ge2$ and $0<\alpha<1/2$. There is a deterministic $C_{20}$ such that
\[\eqnumber{r7red-test}
 \left|\int_{B_K}\theta(y)
 \left(\frac{\nu}{b_r}|\nabla v_{e,r}(y)|^2-|e|^2\right)dy\right|
 \le C_{20}|e|^2\|\theta\|_{C^2}(\log r)^{-\alpha}
 \quad\text{for }e\in\R^d,\ \theta\in C_c^\infty(B_K),
\]
with $r$ sufficiently large.
\end{lemma}
\begin{proof}
By linearity it suffices to take $|e|=1$. Choose the least integer $m$ with $3^m\ge4(K+2)r$. Then $4(K+2)\le 3^m/r<12(K+2)$, $B_{K+1}\subset r^{-1}\square_m$, and $r^{-1}\square_{m+1}$ lies in a fixed ball. Write $\phi=\phi_{e,r}$ and $v=v_{e,r}$. By \eqref{r7red-approx} on a fixed ball containing $r^{-1}\square_{m+1}$, $\nrm{\phi}{\square_{m+1}}\le C_{21} r$. Inequality \eqref{r7red-cacc} with $j=m+1$, followed by \eqref{r7red-sm}, gives
\[\eqnumber{r7red-interior}
 (\nu/\overline{\mathbf s}_m)^{1/2}\nrm{\nabla\phi}{\square_m}\le C_{22},
 \qquad \|\nabla v\|_{L^2(B_{K+1})}\le C_{23}(\log r)^{1/4}
 \quad\text{for large }r .
\]
Define the vector field
\[
 F(y)=\overline{\mathbf s}_m^{-1}\big(\mathbf a(ry)-\av{\mathbf k}{\square_m}\big)\nabla v(y)
 \quad\text{for }y\in r^{-1}\square_m.
\]
By \eqref{r7red-flux} and \eqref{r7red-interior}, changing variables from $\square_0$ to $r^{-1}\square_m$ gives
\[\eqnumber{r7red-defect}
 |\langle F-\nabla v,g\rangle|
 \le C_{24}(\log r)^{-\alpha}\|g\|_{H^{1/4}(\R^d)}
 \quad\text{for }g\in C_c^\infty(B_{K+1};\R^d).
\]
Since $m\log 3=\log r+\log(3^m/r)$, the bounds on $3^m/r$ give $m^{-\alpha}\le C_{24}(\log r)^{-\alpha}$ for large $r$. For fixed $K$, dilation of the test function by $3^m/r$ has uniformly bounded norm on $H^{1/4}$, so $C_{24}$ in \eqref{r7red-defect} can be chosen independently of $r$.

Put $w=v-\boldsymbol\ell_e$, $E=F-\nabla v$, and choose $\zeta\in C_c^\infty(B_{K+1})$ equal to one on a neighbourhood of $\overline B_K$. The constant skew matrix $\av{\mathbf k}{\square_m}$ has zero contraction with $D^2v$ in distributions. Hence $\divg F=0$ and $\Delta w=-\divg E$. Applying the product rule to $\zeta w$ and extending the compactly supported terms by zero gives on $\R^d$
\[
 (1-\Delta)(\zeta w)=\zeta w+\divg(\zeta E)-\nabla\zeta\cdot E
                  -2\divg(w\nabla\zeta)+w\Delta\zeta .
\]
By \eqref{r7red-defect}, the $H^{-1/4}$ norms of $\zeta E$ and $\nabla\zeta\cdot E$ are bounded by $C_{25}(\log r)^{-\alpha}$. By \eqref{r7red-approx}, the $L^2$ norms of $\zeta w$, $w\nabla\zeta$ and $w\Delta\zeta$ satisfy the same upper bound. Thus the right side is bounded in $H^{-5/4}$ by $C_{26}(\log r)^{-\alpha}$. Inverting $1-\Delta$ by the Fourier transform yields
\[\eqnumber{r7red-poisson}
 \|\zeta w\|_{H^{3/4}(\R^d)}\le C_{27}(\log r)^{-\alpha}
 \quad\text{for all sufficiently large }r .
\]
Since $v=w+\boldsymbol\ell_e$, \eqref{r7red-poisson} bounds $\|\zeta v\|_{H^{1/4}}$ independently of $r$. Interpolation between the $L^2$ and $H^1$ multiplication estimates gives operator norm at most $C_{28}\|\theta\|_{C^2}$ for multiplication by $\nabla\theta$ on $H^{1/4}$. On the support of $\nabla\theta$ we have $v\nabla\theta=(\zeta v)\nabla\theta$. Approximation in $H^{1/4}$ by smooth compactly supported functions therefore permits this test in \eqref{r7red-defect} with the stated bound.

Skew-symmetry gives $F\cdot\nabla v=(\nu/\overline{\mathbf s}_m)|\nabla v|^2$. Since the coefficients are locally bounded and $\theta v\in H^1_0(B_K)$, we may test $\divg F=0$ against $\theta v$. Integrating $v\nabla v\cdot\nabla\theta$ by parts yields
\[\eqnumber{r7red-identity}
 \frac{\nu}{\overline{\mathbf s}_m}\int_{B_K}\theta|\nabla v|^2
 =\frac12\int_{B_K}v^2\Delta\theta
 -\langle F-\nabla v,v\nabla\theta\rangle
 \quad\text{for }\theta\in C_c^\infty(B_K).
\]
By \eqref{r7red-approx} and Cauchy--Schwarz, $\|v^2-\boldsymbol\ell_e^2\|_{L^1(B_K)}\le C_{29}(\log r)^{-\alpha}$. Moreover $\Delta(\boldsymbol\ell_e^2)/2=|e|^2$. Integrating $\boldsymbol\ell_e^2\Delta\theta$ by parts and using the $L^1$ estimate for $v^2-\boldsymbol\ell_e^2$ together with \eqref{r7red-defect} in \eqref{r7red-identity} proves \eqref{r7red-test} with $\overline{\mathbf s}_m$ in the denominator. Finally, \eqref{r7red-sm} and $3^m/r\in[4(K+2),12(K+2))$ give
\[
 |\overline{\mathbf s}_m/b_r-1|\le C_{30}(1+\log^2\log r)(\log r)^{-1/2}
 \quad\text{for large }r.
\]
Since $\alpha<1/2$, we have $(1+\log^2\log r)(\log r)^{\alpha-1/2}\to0$. Increasing the deterministic lower bound on $r$, while retaining the random threshold already imposed, therefore gives $|\overline{\mathbf s}_m/b_r-1|\le C_{31}(\log r)^{-\alpha}$. Multiplication by $\overline{\mathbf s}_m/b_r$ changes the reference term by at most $|\overline{\mathbf s}_m/b_r-1|\,|e|^2|B_K|\|\theta\|_\infty$. Combining this bound with the preceding estimate proves \eqref{r7red-test}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r7red-main}]
Fix $0<\beta<1/2$, set $\varepsilon=(\log r)^{-\beta}$ and apply \eqref{r7red-approx}, \eqref{r7red-defect} and \eqref{r7red-poisson} with $\alpha=\beta$, observation radius $K+3$ and $|e|=1$. Keep the notation $E=F-\nabla v$ and $w=v-\boldsymbol\ell_e$. Expanding \eqref{r7red-identity} and using $\Delta w=-\divg E$ removes the term containing $\boldsymbol\ell_e\nabla\theta$. More precisely,
\[
 \int\boldsymbol\ell_e w\Delta\theta
 =\langle\Delta w,\boldsymbol\ell_e\theta\rangle-2\int w\, e\cdot\nabla\theta
 =\langle E,\boldsymbol\ell_e\nabla\theta+\theta e\rangle-2\int w\, e\cdot\nabla\theta .
\]
All integrals in this calculation and the next are over $B_{K+3}$. Hence
\[\eqnumber{r7red-cancel}
 \frac{\nu}{\overline{\mathbf s}_m}\int\theta|\nabla v|^2-\int\theta
 =\langle E,\theta e\rangle-2\int w\,e\cdot\nabla\theta
   +\frac12\int w^2\Delta\theta-\langle E,w\nabla\theta\rangle
 \quad\text{for }\theta\in C_c^\infty(B_{K+3}).
\]

Fix $y_0$ with $|y_0|\le K$. For $0<h<1/8$, convolve the indicators of $B_{1-h}(y_0)$ and $B_{1+h}(y_0)$ with a smooth probability density supported in $B_{h/2}$ obtained by dilation of a fixed density. The resulting functions $\theta_h^-,\theta_h^+$ bracket $\mathbf1_{B_1(y_0)}$. Their integrals differ by at most $C_{32}h$. For either cutoff $\theta$, its derivatives of order $j=1,2$ are supported in $D_h=\{y:\big||y-y_0|-1\big|<2h\}$ and bounded by $C_{33}h^{-j}$. Also $\|\theta\|_{H^{1/4}(\R^d)}\le C_{34}$. Indeed, for $1/2\le t\le3/2$ the squared $L^2$ norm of $\mathbf1_{B_t}(\cdot+z)-\mathbf1_{B_t}$ is at most $C_{35}\min\{|z|,1\}$. Integrating this bound against $|z|^{-d-1/2}$ gives the uniform fractional seminorm, and convolution preserves the bound.

By \eqref{r7red-poisson} and the $H^{3/4}$ trace theorem on spheres \cite[Theorem~3.38]{McLean}, $\|w\|_{L^2(\partial B_t(y_0))}\le C_{36}\varepsilon$ for almost every $1/2<t<3/2$. All the spheres $\partial B_t(y_0)$ lie where the cutoff used in \eqref{r7red-poisson} equals one. Since $|y_0|\le K$ and $1/2<t<3/2$, translation and dilation to the unit sphere give a trace constant independent of $t$ and $y_0$. Integration in $t$ gives $\|w\|_{L^2(D_h)}\le C_{37}\varepsilon h^{1/2}$. Together with \eqref{r7red-defect}, these estimates bound the first three terms on the right of \eqref{r7red-cancel} in absolute value by $C_{38}\varepsilon$, $C_{39}\varepsilon$ and $C_{40}\varepsilon^2 h^{-1}$, respectively.

To estimate $\langle E,w\nabla\theta\rangle$ in \eqref{r7red-cancel}, use the $L^2(D_h)$ bound for $w$ and $|\nabla\theta|\le C_{33}h^{-1}$ to obtain $\|w\nabla\theta\|_2\le C_{41}\varepsilon h^{-1/2}$. Multiplication by $\nabla\theta$ has norm at most $C_{42}h^{-1}$ on $L^2$ and $C_{43}h^{-2}$ on $H^1$. Interpolating these two operator bounds and using \eqref{r7red-poisson} gives $\|w\nabla\theta\|_{H^{3/4}}\le C_{44}\varepsilon h^{-7/4}$. Interpolation for the product itself gives
\[
 \|w\nabla\theta\|_{H^{1/4}}
 \le \|w\nabla\theta\|_2^{2/3}\|w\nabla\theta\|_{H^{3/4}}^{1/3}
 \le C_{45}\varepsilon h^{-11/12}
 \quad\text{for }0<h<1/8 .
\]
By \eqref{r7red-defect}, the last pairing in \eqref{r7red-cancel} is at most $C_{46}\varepsilon^2 h^{-11/12}$ in absolute value. Take $h=\varepsilon$ for large $r$. For each $\theta=\theta_h^\pm$, the right-hand side of \eqref{r7red-cancel} is then bounded in absolute value by $C_{47}\varepsilon$. Since $\theta_h^-\le\mathbf1_{B_1(y_0)}\le\theta_h^+$ and $\int(\theta_h^+-\theta_h^-)\le C_{32}h$, positivity gives $|(\nu/\overline{\mathbf s}_m)\int_{B_1(y_0)}|\nabla v|^2-|B_1||\le (C_{47}+C_{32})\varepsilon$ for every $|y_0|\le K$. By \eqref{r7red-sm} and the logarithmic absorption in the proof of Lemma~\ref{r7red-energy}, $|\overline{\mathbf s}_m/b_r-1|=O((\log r)^{-\beta})$. Replacing $\overline{\mathbf s}_m$ by $b_r$ therefore changes the energy comparison by at most $O(\varepsilon)$.

To compare with the slope at the same centre, put $z=ry_0$. Applying the moment formula for $e_{z,r}$ to $\phi_{e,r}-\boldsymbol\ell_e$ and using \eqref{r7red-approx} on $B_{K+2}$ gives
\[
 |e_{z,r}[\phi_{e,r}]-e|
 \le C_{48}|e|(\log r)^{-\beta}
 \quad\text{for }|z|\le Kr,\ e\in\R^d,\ r\text{ large}.
\]
The factor $|e|$ follows by linearity. The slope map is invertible modulo constants since its matrix in the basis at the origin is uniformly close to $\mathrm I_d$. By Lemma~\ref{r7red-coords}, each nonconstant $u$ equals $\phi_{e,r}$ modulo constants for some $e\ne0$. Rescaling the unit-ball estimate to $B_r(z)$ and restoring $|e|^2$ gives a $\nu$-weighted energy average of $b_r|e|^2(1+O(\varepsilon))$, and the last display gives $|e_{z,r}[u]|^2=|e|^2(1+O(\varepsilon))$ uniformly for $|z|\le Kr$ and $e\ne0$. For large $r$ the slope bound gives $|e_{z,r}[u]|\ge (1-C_{48}\varepsilon)|e|>0$. Dividing the energy average by $b_r|e_{z,r}[u]|^2$ proves \eqref{r7red-ratio}.

Apply Lemma~\ref{r7red-energy} to the finitely many coordinate vectors and their pairwise sums. Polarization gives \eqref{r7red-quadratic} against smooth compactly supported tests on the same event. For a fixed compact set, choose a smooth cutoff equal to one there. The diagonal estimates bound the masses on this set, and Cauchy--Schwarz bounds the total variation of each off-diagonal entry. These bounds control the error when a continuous compactly supported test is approximated uniformly by smooth tests, proving \eqref{r7red-quadratic} in the stated measure topology.

To prove \eqref{r7red-subcrit}, fix $s>0$, $0\le t<1/2$ and a positive integer $K$. Choose $t<\alpha<1/2$ and $0<\sigma<\min(s,1/2)$, and choose a positive integer $P$ with $P\sigma>t+1/4$. For integers $j\ge2$, set $h_j=3^j j^{-P}$. Use the points of $h_j\mathbb Z^d$ within distance $(3K+10+\sqrt d)3^j$ of the origin. There are at most $C_{49}j^{Pd}$ such points. By stationarity and \cite[Theorem~D, (1.31)]{ABK}, at each fixed point the probability that the threshold for the translated estimate \eqref{r7red-flat} exceeds $h_j$ is at most $C_{50}\exp(-j^{\tau}/C_{50})$ for some $\tau>0$. The union bound and the Borel--Cantelli lemma give \eqref{r7red-flat} at every point of this grid, for every radius at least $h_j$ and all sufficiently large $j$. This event applies simultaneously to all entire solutions. We may intersect these events over integer $K,P$ and a countable sequence of $\alpha$ increasing to $1/2$.

Fix $3^j\le r\le3^{j+1}$ and $|e|=1$, and write $u=\phi_{e,r}$. For each grid point $z$ within $(K+2)r+\sqrt d\,h_j$ of the origin, \eqref{r7red-approx} on a fixed larger ball and the translated moment formula \eqref{r7red-p} give $|e_{z,r}[u]-e|\le C_{51}j^{-\alpha}$. If $h_j\le R/2\le R'\le R\le r$, restrict the affine approximation on $B_R(z)$ to $B_{R'}(z)$. Orthogonal projection and absorption in \eqref{r7red-flat}, exactly as in Lemma~\ref{r7red-coords}, give
\[
 |e_{z,R'}[u]-e_{z,R}[u]|\le C_{52} j^{-\alpha}|e_{z,R}[u]|.
\]
Starting at $r$, halve the radius until $R$ lies between $(2+\sqrt d)h_j$ and $2(2+\sqrt d)h_j$. There are at most $C_{53}(1+\log j)$ steps. Since $j^{-\alpha}\log j\to0$, the product of the factors $1+C_{52}j^{-\alpha}$ is bounded, and summation gives
\[
 |e_{z,R}[u]-e|\le C_{54}j^{-\alpha}(1+\log j).
\]
On $B_R(z)$ the root mean square error of the affine approximation is at most $C_{55}h_jj^{-\alpha}$ by \eqref{r7red-flat} and the bound for $e_{z,R}[u]$.

Let $\rho$ be a smooth nonnegative function of integral one supported in $B_1$, and put $\rho_h(x)=h^{-d}\rho(x/h)$. For $x\in B_{(K+2)r}$ choose a nearest grid point $z$. Then $B_{h_j}(x)\subset B_R(z)$. Integrating by parts against $\rho_{h_j}(x-\cdot)$ bounds the difference between $(\rho_{h_j}*\nabla u)(x)$ and $e_{z,R}[u]$ by $C_{56}h_j^{-1}$ times the root mean square error on $B_R(z)$. Put $\eta=h_j/r$ and $G=U_r-\mathrm I_d$ in the rescaled variables. Applying this estimate to the coordinate directions gives
\[
 \|\rho_\eta*G\|_{L^\infty(B_{K+2})}
 \le C_{57}j^{-\alpha}(1+\log j)
 \quad\text{for }3^j\le r\le3^{j+1},\ j\text{ sufficiently large}.
\]
For a smooth cutoff $\chi$ supported in $B_{K+1}$ and equal to one on $B_K$, the mean value theorem gives
$\|\rho_\eta*(\chi G)-\chi(\rho_\eta*G)\|_2\le C_{58}\eta\|G\|_{L^2(B_{K+2})}$. By \eqref{r7red-interior}, the last norm is at most $C_{59}j^{1/4}$. The Fourier bound $|1-\widehat\rho(\eta\xi)|\le C_{60}\min(1,\eta|\xi|)$ yields
\[
 \|\chi G-\rho_\eta*(\chi G)\|_{H^{-\sigma}(\R^d)}
 \le C_{61}\eta^\sigma\|\chi G\|_2 .
\]
It follows that $\|\chi G\|_{H^{-\sigma}(\R^d)}\le C_{62}(j^{-\alpha}(1+\log j)+j^{1/4-P\sigma})$. Since $\sigma<1/2$, zero extension from $H^\sigma(B_K)$ to $H^\sigma(\R^d)$ is bounded on the ball. By duality and $s>\sigma$, the preceding bound also controls $\|G\|_{H^{-s}(B_K)}$ up to a constant independent of $j$ and $r$. For $3^j\le r\le3^{j+1}$, multiplication by $(\log r)^t$ gives an upper bound proportional to $j^{t-\alpha}(1+\log j)+j^{t+1/4-P\sigma}$. Both terms tend to zero since $t<\alpha$ and $P\sigma>t+1/4$, proving \eqref{r7red-subcrit}.
\end{proof}

\begin{lemma}\label{r7red-energy-scale-comparison}
Fix $0<\alpha<1/2$. On the common event of \eqref{r7red-flat} and Theorem~\ref{r7red-main}, there are a deterministic constant $C_{147}>0$ and an almost surely finite radius $R_\alpha$ such that
\[\eqnumber{r7red-energy-scale-comparison-eq}
 \left|\log\frac{H_S(u)}{H_R(u)}\right|
 \le C_{147}\frac{1+\log(S/R)}{(\log R)^\alpha}
 \quad\text{for }S\ge R\ge R_\alpha,\quad u\in\A\setminus\R.
\]
\end{lemma}
\begin{proof}
Let $R\le S\le2R$ and let $h_S=u-\av{u}{B_S}-\boldsymbol\ell_{e_S[u]}$. By \eqref{r7red-flat}, orthogonality of the affine projection and absorption of the term involving $h_S$,
\[
 \nrm{h_S}{B_S}\le C_{148}S(\log S)^{-\alpha}|e_S[u]|
 \quad\text{for }u\in\A,\quad S\text{ sufficiently large}.
\]
Applying the affine projection on $B_R$ to $h_S$ and using $S/R\le2$, we obtain from \eqref{r7red-p}
\[
 |e_R[u]-e_S[u]|
 \le C_{149}(\log R)^{-\alpha}|e_S[u]|
 \quad\text{for }R\le S\le2R,\quad u\in\A.
\]
Increase the lower radius until $C_{149}(\log R)^{-\alpha}\le1/2$. The preceding estimate then implies
\[
 \big|\log|e_R[u]|-\log|e_S[u]|\big|
 \le 2C_{149}(\log R)^{-\alpha}
 \quad\text{for }R\le S\le2R,\quad u\in\A\setminus\R.
\]
The logarithms are defined because the moment maps are bijective at these radii. For arbitrary $S\ge R$, insert consecutive doubling radii between $R$ and $S$, ending with $S$. There are at most $1+\log(S/R)/\log2$ comparisons, and each error is bounded by $2C_{149}(\log R)^{-\alpha}$. Hence
\[
 \big|\log|e_R[u]|-\log|e_S[u]|\big|
 \le C_{147}\frac{1+\log(S/R)}{(\log R)^\alpha}
 \quad\text{for }S\ge R\ge R_\alpha,\quad u\in\A\setminus\R,
\]
after increasing $C_{147}$. By \eqref{r7red-ratio}, the logarithms of $H_t(u)/(b_t|e_t[u]|^2)$ at $t=R,S$ are bounded by a constant times $(\log R)^{-\alpha}$, uniformly in $u$. Finally,
\[
 0\le\log\frac{b_S}{b_R}
 =\frac12\log\frac{\log S}{\log R}
 \le\frac{\log(S/R)}{2\log R}
 \quad\text{for }S\ge R>1.
\]
Adding these bounds gives \eqref{r7red-energy-scale-comparison-eq}.
\end{proof}

\subsection{The pinned projection and the critical comparison}

Define
\[
 \varpi(x)=\frac{d+2}{2|B_1|}\max\{1-|x|^2,0\}
 \quad\text{for }x\in\R^d.
\]
For an integrable vector or matrix field $W$ on $B_1$, put $QW=\int_{B_1}\varpi(x)W(x)\,dx$, with the integral taken entrywise. The weight has integral one. By \eqref{r7red-p} and integration by parts, $Q\nabla u=e_1[u]$ for $u\in H^1(B_1)$.

For $0<a<1/2$, define
\[
 (L_\rho W)(y)=W(\rho y)-Q\big(W(\rho\,\cdot)\big)
 \quad\text{for }\rho>0,\ W\in H^{-a}_{\rm loc}(\R^d;\R^{d\times d}).
\]
The pairing with $\varpi$ is well defined because $\varpi\in H^1(\R^d)$.

Unless another domain is indicated, spatial integrals below are over $\R^d$. For $g\in C_c^\infty(\R^d;\R^d)$, set $\pi g=g-\varpi\int_{\R^d}g$. We write $\langle F,g\rangle$ for the distributional pairing, which equals $\int_{\R^d}F\cdot g$ when $F$ is locally integrable. For each integer $n\ge0$ and $e\in\R^d$, let $Y_{n,e}=\mathcal P(\mathbf j_ne)$ be the stationary $L^2$ projection. Define
\[
 Z_{e,r}(x)=\sum_{n=0}^\infty
 \left(Y_{n,e}(rx)-\int_{B_1}\varpi(y)Y_{n,e}(ry)\,dy\right)
 \quad\text{for }r>0,\ x\in\R^d .
\]
Lemma~\ref{r7red-pinbounds} proves convergence in $L^2(\Omega;L^2_{\rm loc}(\R^d))$ for each $r$ and constructs one version at all positive radii. This construction defines the projection of $\mathbf k(r\,\cdot)e$
with normalization $QZ_{e,r}=0$. Let $Z_r$ be the matrix whose
$i$th column is $Z_{e_i,r}$, for $1\le i\le d$.

Since $Z_{e,r}$ is curl-free and locally square integrable, it has a unique potential $w_{e,r}\in H^1_{\rm loc}(\R^d)$ satisfying $\nabla w_{e,r}=Z_{e,r}$ and $\av{w_{e,r}}{B_1}=0$. In particular, $e_1[w_{e,r}]=Q\nabla w_{e,r}=QZ_{e,r}=0$.

\begin{theorem}\label{r7red-universal}
Under the standing assumptions on the shells, almost surely for every $s>0$,
\[\eqnumber{r7red-criticaleq}
 b_r(U_r-\mathrm I_d)+Z_r\to0
 \quad\text{in }H^{-s}_{\rm loc}(\R^d;\R^{d\times d})\text{ as }r\to\infty .
\]
With the same normalisation, almost surely for every $e\in\R^d$ and $s>0$,
\[\eqnumber{r7red-potentialeq}
 b_r(v_{e,r}-\boldsymbol\ell_e)+w_{e,r}\to0
 \quad\text{in }H^{1-s}_{\rm loc}(\R^d)\text{ as }r\to\infty .
\]
\end{theorem}

For later use, extend the notation for the averaging kernel to
every scale by
\[
 \varpi_s(x)=s^{-d}\varpi(x/s),\qquad
 Q_sF=\int_{\R^d}\varpi_s(x)F(x)\,dx,\qquad s>0.
\]
Thus $Q=Q_1$ and $Q_s\nabla u=e_s[u]$.
For two integral-one compactly supported kernels $Q_a,Q_b$,
the notation $(Q_a-Q_b)\mathcal P\mathbf k$ means the convergent
series $\sum_{h\geq0}(Q_a-Q_b)\mathcal P\mathbf j_h$.
The projection estimates below justify this convention in every
finite $L^p$ norm for the kernels used here.

\begin{lemma}\label{r7red-pinbounds}
For each $r>0$ and $e\in\R^d$, the shell series defining $Z_{e,r}$ converges in $L^2(\Omega;L^2(B_K))$ for every finite $K>0$. For $p\ge2$, $s>0$ and $\zeta\in C_c^\infty(\R^d)$ there is a deterministic $C_{63}$ such that
\[
 \big(\E\|\zeta Z_{e,r}\|_{H^{-s}(\R^d)}^p\big)^{1/p}
 \le C_{63}|e|\quad\text{for }r>0,\ e\in\R^d .
\]
\end{lemma}
\begin{proof}
Fix $r>0$ and $2\le p<\infty$. By linearity it suffices to consider $|e|\le1$. For a random variable $X$, its sub-Gaussian norm is $\inf\{c>0:\E\exp(|X|^2/c^2)\le2\}$. Let $A$ be a smooth Fourier multiplier supported in a fixed annulus, and let $K$ be its inverse Fourier transform. For integers $k\in\mathbb Z$ and $n\ge0$, put $a=2^{-k}$ and $\ell=3^n/r$. The kernel at scale $a$ is $K_a(x)=a^{-d}K(x/a)$; the function $K$ is Schwartz and has integral zero. Uniformly in $x$,
\[
 \|K_a*[\mathbf j_n(r\,\cdot)e](x)\|_{L^p(\Omega)}
 \le C_{64}(p,K)\min\{(\ell/a)^{d/2},a/\ell\}
 \quad\text{for }x\in\R^d,\ k\in\mathbb Z,\ n\ge0 .
\]
For the first bound divide space into cubes $D$ of side $\ell$. The centred integral over $D$ has sub-Gaussian norm bounded by $C_{65}\int_D|K_a(x-y)|dy$ by the shell moment bound and Minkowski's inequality. A fixed number of colours suffices for joint independence within each colour, by the finite range assumption applied also to unions of cubes. The independent sub-Gaussian sum estimate applies since the sum of the squared bounds is at most $C_{65}\ell^d\|K_a\|_2^2$. For the bound $a/\ell$, use $\int K_a=0$ to subtract $\mathbf j_n(rx)e$ in the convolution. Integrating the first derivative along the segment from $rx$ to $ry$ bounds the $L^p(\Omega)$ norm of the difference by $C_{65}(p)|x-y|/\ell$. Integration against $|K_a(x-y)|$ gives the claim. These two bounds are geometrically summable over $n$ on either side of $\ell=a$.

Choose a real even smooth dyadic partition on $\mathbb R^d\setminus\{0\}$ with symbol $\beta(2^{-k}\xi)$. Write $F_k$ for the sum over shells with multiplier $A(2^{-k}\xi)$, where $A(\xi)=\beta(\xi)\xi\otimes\xi/|\xi|^2$. The estimate just proved gives $\sup_x\|F_k(x)\|_p\le C_{66}(p)$. It gives the same bound for $2^{-k}\nabla F_k$ and for the tensor $V_k$ such that $F_k=2^{-k}\operatorname{div}V_k$: use respectively the additional multipliers $\mathrm i2^{-k}\xi$ and $-\mathrm i2^k\xi/|\xi|^2$ on this annulus. Thus for $k<0$,
\[
 \|F_k(x)-QF_k\|_p\le C_{66}(p)2^k(1+|x|)
 \quad\text{for }x\in\R^d,\ k<0 .
\]
For $k\ge0$, integration by parts against $\varpi\in W^{1,1}$ gives $\|QF_k\|_p\le C_{66}(p)2^{-k}$. On multiplying by any $\zeta\in C_c^\infty$, Minkowski's inequality gives $\|\,\|\zeta F_k\|_{L^2}\,\|_p\le C_{67}(p,\zeta)$. Writing $\zeta\operatorname{div}V_k=\operatorname{div}(\zeta V_k)-\nabla\zeta\cdot V_k$ gives $\|\,\|\zeta F_k\|_{H^{-1}}\,\|_p\le C_{67}(p,\zeta)2^{-k}$. Sobolev interpolation and H\"older's inequality bound the corresponding $H^{-s}$ norm by $C_{68}(p,\zeta,s)2^{-k\min(s,1)}$ for $s>0$. Summing both frequency ranges yields
\[
 \sup_{r>0}\big\|\,\|\zeta Z_{e,r}\|_{H^{-s}}\,\big\|_{L^p(\Omega)}\le C_{68}(p,\zeta,s),
 \qquad Z_{e,r}=\sum_{k\in\mathbb Z}(F_k-QF_k).
\]
To identify the sum, truncate first to finitely many shells. Their dyadic truncations converge to the stationary projections in pointwise mean square by the stationary spectral theorem (the projection has value zero at frequency zero), and hence after pinning in local mean square. The dyadic tail bounds are uniform in the number of shells, and at each fixed $k$ the shell bounds form a summable geometric series. Thus, after multiplication by any compactly supported smooth cutoff, the dyadic series agrees with the limit of the finite pinned projections in $L^2(\Omega;H^{-s})$ for every $s>0$. At each fixed $r$, the shell series also converges in $L^2(\Omega;L^2_{\rm loc})$: there are only finitely many shells with $\ell\le1$, each of bounded pointwise second moment after stationary projection. For $\ell>1$ the stationary derivative of the projected shell has pointwise second moment bounded by $C_{65}\ell^{-2}$ by spectral contraction, so the pinned shell has pointwise $L^2(\Omega)$ norm at most $C_{65}(1+|x|)/\ell$. This bound is summable. In particular one may realise $Z_{e,r}$ by dilating and repinning $Z_{e,1}\in L^2_{\rm loc}$, simultaneously at all radii.
\end{proof}

For each compactly supported smooth vector test $g$, let $h=\mathcal P\pi g$. We use the same notation for the Lipschitz tests $\varpi_c e_i$, where $\varpi_c(x)=c^{-d}\varpi(x/c)$ and $c>0$ is fixed.

\begin{lemma}\label{r7red-helm}
For every such $g$, the continuous representative of $h$ is Lipschitz and has integral zero. For a deterministic $D_g$ it satisfies
\[
 |h(y)|+|\nabla h(y)|\le D_g(1+|y|)^{-d-1}\quad\text{for almost every }y\in\R^d.
\]
If $v(y)=r^{-1}\phi_{e,r}(ry)$, $\mathbf a_r=\mathbf a(r\,\cdot)$ and $\mathbf k_r=\mathbf k(r\,\cdot)$, then almost surely for all sufficiently large $r$,
\[\eqnumber{r7red-wholeid}
 \langle[b_r(U_r-\mathrm I_d)+Z_r]e,g\rangle
 =-\int_{\R^d}[(\mathbf a_r-b_r\mathrm I_d)\nabla v-\mathbf k_r e]\cdot h .
\]
\end{lemma}
\begin{proof}
Fix $g\in C_c^\infty(\mathbb R^d;\mathbb R^d)$ and put $g_0=g-\varpi\int g$, $p=\Delta^{-1}\operatorname{div}g_0$ and $h=\nabla p$. Thus $\operatorname{div}(g_0-h)=0$. The Newton kernel, including the logarithmic one for $d=2$, and $\int g_0=0$ give by Taylor subtraction, outside a ball containing twice the support of $g_0$,
\[
 |p(y)|\le C_{69}(g)|y|^{-d},\quad |h(y)|\le C_{69}(g)|y|^{-d-1},\quad |\nabla h(y)|\le C_{69}(g)|y|^{-d-2}.
\]
To bound $h$ and its first derivatives globally, consider the two terms in $g_0$ separately. For smooth compactly supported $g$, the Fourier multiplier formula and the rapid decay of $\widehat g$ bound $\mathcal P g$ and its first derivatives. For the radial term, write $\varpi_0(t)=\varpi(te_1)$ and $a_{\varpi}(t)=t^{-d}\int_0^t z^{d-1}\varpi_0(z)\,dz$ for $t>0$. Then
\[
 D^2\Delta^{-1}\varpi(y)
 =a_{\varpi}(t)\mathrm I_d+\big(\varpi_0(t)-d a_{\varpi}(t)\big)\frac{y\otimes y}{t^2}
 \quad\text{for }t=|y|>0 .
\] These coefficients are Lipschitz, and $\varpi_0(t)-d a_{\varpi}(t)=O(t^2)$ as $t\downarrow0$. Since $h=\nabla p$, integration by parts gives $\int_{B_R}h=\int_{\partial B_R}p\,\mathbf n\,dS$, where $\mathbf n$ is the outward unit normal. The bound $|p(y)|\le C_{69}(g)|y|^{-d}$ makes this boundary integral $O(R^{-1})$, so $\int_{\R^d}h=0$.

Choose the stream representative $\mathbf k(0)=0$. The local tail bound for the shells gives, on one event of probability one, $\sup_{|x|\le H}|\mathbf k(x)|\le C_{70}(\omega)(1+\log(2+H))^{3/2}$ for every $H\ge1$. The same bound holds for every partial sum whose shells are pinned at the origin, with the same random constant $C_{70}$, which has every finite moment. Indeed cover each $B_{2^j}$ by $C_{71}(1+2^j/3^n)^d$ translates of the $n$th shell cube. The sub-Gaussian bounds for the shell and its scaled first derivatives, a union bound and Borel--Cantelli bound their suprema by $C_{70}(\omega)\sqrt{1+j+n}$ simultaneously for all $j,n$. More precisely, the probability that the supremum of the ratios to $\sqrt{1+j+n}$ exceeds $t$ is at most $C_{71}\exp(-t^2/C_{71})$ for large $t$, by the same union bound. For $3^n\le H$ sum the pinned field bounds and for $3^n>H$ use the derivative bounds times $H3^{-n}$.

Write $v=r^{-1}\phi_{e,r}(r\,\cdot)$, $\mathbf k_r=\mathbf k(r\,\cdot)$, $\mathbf a_r=\nu \mathrm I_d+\mathbf k_r$, $m=\log r$. For all large $r$, \eqref{r7red-flat} and the slope comparison \eqref{r7red-slopedoubling} give, after increasing the lower radius so the slope ratio per doubling is at most $2^{1/8}$,
\[
 \|v-\av{v}{B_D}\|_{\underline L^2(B_D)}\le C_{71}|e|D^{1+1/8},\quad
 \|\nabla v\|_{\underline L^2(B_D)}\le C_{71}|e|D^{1/8}(1+m+\log D)^{1/4},\quad\text{for }D\ge2 .
\]
For the first estimate, iterate the slope bound at dyadic radii and restrict from the next larger dyadic ball. For the gradient estimate, apply the large-scale Caccioppoli inequality on a cube whose child contains $B_D$, and bound the oscillation on the parent by the first estimate on a ball of comparable radius. Telescoping the means on concentric dyadic balls from $\av{v}{B_1}=0$ gives $|\av{v}{B_D}|\le C_{71}|e|D^{9/8}$, after increasing $C_{71}$. Adding the oscillation bound yields $\nrm{v}{B_D}\le C_{71}|e|D^{9/8}$ for $D\ge2$, with a further increase of $C_{71}$ if needed. It follows by dyadic summation, for $T\ge2$ beyond twice the support radius, that
\[
 \int_{|y|>T} (|\mathbf a_r|+b_r)(|\nabla v|+|e|)|h|\,dy
 \le C_{69}(g)C_{70}(\omega)|e|\,T^{-7/8}(1+m+\log T)^{7/4}.
\]
For $T=m^B$, the right side is bounded by a constant times $m^{-7B/8+7/4}$. Given $N>0$, choose $B$ so that $7B/8-7/4>N$; the tail is then bounded by a constant times $m^{-N}$. 

For the pinned linear projection one has $\langle Z_{e,r},g\rangle=\int \mathbf k_r e\cdot h$. Let $\Sigma_n$ be the positive matrix spectral measure of the entries of the centred stationary shell $\mathbf j_n$ (entries within a shell may be correlated). Orthogonality between shells gives $\Sigma=\sum_n\Sigma_n$. The mean-square derivative estimates imply $\int |\xi|^2\operatorname{tr}\Sigma(d\xi)<\infty$, by $\sum_n\E|\nabla \mathbf j_n(0)|^2<\infty$. For a shell tested in the variable $y$ against $h(y)$, the physical frequency $\xi$ enters through $\widehat h(r\xi)$, where $\widehat h(\eta)=(\eta\otimes\eta/|\eta|^2)(\widehat g(\eta)-\widehat{\varpi}(\eta)\widehat g(0))$ for $\eta\ne0$ and $\widehat h(0)=0$. Thus Fubini and the stationary spectral isometry identify the pairing with that of the pinned projected shell against $g$. For fixed $r$, $|\widehat h(r\xi)|\le C_{69}(g)\min(r|\xi|,1)$ makes its squared norm integrable against $\operatorname{tr}\Sigma$ and gives mean-square convergence of the shell sum. Spatially the same pinned partial sums converge under the integral by the preceding uniform pathwise growth bound. The physical integral therefore agrees with the mean-square limit of the shell sums. On every compact interval of positive radii, the stream growth bound supplies a common integrable majorant, so dominated convergence gives continuity of the physical integral in $r$. The dilations of the pinned field are continuous in local $L^2$. Intersecting the equality events at positive rational radii and then using these two continuity statements gives the identity for every positive radius on one event.

Test the harmonic equation with $p$ times a cutoff equal to one on $B_D$ and supported on $B_{2D}$, then let $D\to\infty$. This gives $\int \mathbf a_r\nabla v\cdot h=0$. The cutoff error is bounded by $C_{69}(g)C_{70}(\omega)|e|D^{-7/8}(1+m+\log D)^{7/4}$ using $|p|\le C_{69}(g)D^{-d}$ in the annulus. Likewise $\int\nabla v\cdot(g_0-h)=0$: integration by parts in the divergence-free field with the same cutoff costs $O_g(|e|D^{-7/8})$ using the bound on $v$. Finally $Q\nabla v=e$ implies $\langle\nabla v-e,g\rangle=\int\nabla v\cdot g_0$. Hence the exact formula
\[
 b_r\langle (U_r-\mathrm I_d)e,g\rangle+\langle Z_{e,r},g\rangle
 =-\int_{\mathbb R^d}\big[(\mathbf a_r-b_r \mathrm I_d)\nabla v-\mathbf k_r e\big]\cdot h.
\]
Replacing $\mathbf k_r$ by $\mathbf k_r+J$ for a constant skew matrix $J$ adds zero, since $\operatorname{div}(J\nabla v)=0$ gives $\int J\nabla v\cdot h=0$ by the same cutoff argument, and $\int h=0$. For the tail integral we take $\mathbf k(0)=0$, so the growth estimate for $\sup_{B_H}|\mathbf k|$ applies.

For a support ball $B_T$ and any integer $J>d/2+1$, the contribution of a smooth $g$ to $D_g$ is bounded by $C_{72}(T)\|g\|_{H^J}$. Indeed the projection is bounded on $H^J$ by its Fourier multiplier, and $H^J$ embeds in $W^{1,\infty}$. Outside the enlarged support use the kernel estimates just proved. The same bound controls the norms of $\pi g$ and its first derivatives in $L^2$. For $\varpi_c e_i$ the radial calculation applies at both radii.
\end{proof}

\begin{lemma}\label{r7red-cellerr}
Fix a support ball and $0<\tau<1/2$. For every $N>0$ there are events $\mathcal G_r$ with $\Prob(\mathcal G_r^c)\le C_{73}(N)(\log r)^{-N}$ for sufficiently large $r$. For every fixed $p\ge2$ one has
\[\eqnumber{r7red-modebd}
 \|\mathbf1_{\mathcal G_r}\langle[b_r(U_r-\mathrm I_d)+Z_r]e,g\rangle\|_{L^p(\Prob)}
 \le C_{74}(p)D_g|e|(\log r)^{-\tau}
 \quad\text{for }e\in\R^d,\ r\text{ sufficiently large}.
\]
For the fixed support ball, $\tau$ and $N$, the events $\mathcal G_r$ are the same for every choice of test $g$ in Lemma~\ref{r7red-helm} and every $e\in\R^d$. The deterministic constant $C_{74}(p)$ may also depend on these fixed parameters. Take $D_g$ large enough to bound $\|\pi g\|_{H^1}$.
\end{lemma}
\begin{proof}
Take $r$ sufficiently large and put $m=\log r$. Fix $B=10$, $A=12$ and $P=32$, set $T=m^B$, and choose the integer $j\ge0$ so that $3^j\le r m^{-P}<3^{j+1}$. Put $\ell=3^j$ and $L=\ell/r$. The exponents $B$, $A$ and $P$ determine, respectively, the spatial cutoff, the cutoff in the shell index and the cell size. These choices give $3-B<-1$, $3-A<-1$ and $3+(A-P)d/2<-1$. Choose $\zeta\in C_c^\infty((-1,1)^d)$ nonnegative whose integer translates sum to one, and write $\zeta_z(x)=\zeta((x-z)/\ell)$ for $z\in\ell\mathbb Z^d$. Thus $\int\zeta=1$. Use the physical cubes $\square_z=z+\square_{j+2}$ and balls $D_z=B_{20\sqrt d\ell}(z)$, so that the concentric triadic parent of $\square_z$ lies in $D_z$. Write $\mathbf k_z=\av{\mathbf k}{\square_z}$, $\mathbf k_*=\av{\mathbf k}{(-r/2,r/2)^d}$ and $s=\overline{\mathbf s}_{j+2}$. Let $u=\phi_{e,r}$ for $|e|=1$. For a test $h$ of integral zero with $|h|+|\nabla h|\le D(1+|y|)^{-d-1}$ put $H(y)=\chi(y/T)h(y)$ with $0\le\chi\le1$ smooth, equal to one on $B_1$ and supported in $B_2$. Put
\[
 F_z=\mathbf a-\mathbf k_z-s\mathrm I_d,\qquad
 J_r=r^{-d}\int H(x/r)\cdot\big[(\mathbf a-\mathbf k_*-s\mathrm I_d)\nabla u-(\mathbf k-\mathbf k_*)e\big]dx .
\]
Replacing $\mathbf k$ by $\mathbf k+J$ for a constant skew matrix $J$ adds $J$ to $\mathbf a=\nu \mathrm I_d+\mathbf k$, $\mathbf k_z$ and $\mathbf k_*$. Hence $\mathbf k_z-\mathbf k_*$, $F_z$ and the integrand defining $J_r$ are unchanged.

Choose $1/4+\tau/2<\alpha<1/2$ and set $\delta=m^{-\alpha}$. We impose the following estimates simultaneously for every $z\in\ell\mathbb Z^d$ with $|z|\le3rT$: the translated estimate \eqref{r7red-flat} at every radius at least $\ell$, the flux estimate \cite[(6.7)]{ABK} on $\square_z$, the Caccioppoli estimate \cite[(6.17)]{ABK} on its parent, and the approximation of the affine Dirichlet solution in \cite[Theorem~B]{ABK} on $D_z$. At the origin we impose \eqref{r7red-flat} and \eqref{r7red-cacc} at every length scale at least $r$. Let $\mathcal G_r$ be the intersection of these events with the bounds imposed below on $|\mathbf k_z-\mathbf k_*|$ and $\|F_z\|_{L^\infty(D_z)}$ for the same centres $z$. By \cite[(1.22), (1.31), (6.3), (6.15)]{ABK} and a union bound over $O(m^{d(P+B)})$ centres, the exceptional probability is bounded by a polynomial in $m$ times $\exp(-m^{C_{75}}/C_{76})$, for a deterministic $C_{75}>0$. Starting from slope $e$ at radius $r$, double at the origin up to $16rT$, restrict the affine approximation to $B_{8rT}(z)$, then halve about $z$ down to $D_z$. At each comparable pair of balls the difference of slopes is bounded by $C_{77}\delta$ times the larger-ball slope by affine projection and absorption. The $O(1+\log m)$ steps thus give
\[
 \nrm{u-\av{u}{D_z}-e\cdot(\cdot-z)}{D_z}
 \le C_{78}\ell\delta(1+\log m).
\]
In particular $|\ell^{-d}\int\zeta_z(\nabla u-e)|\le C_{79}\delta(1+\log m)$ by integration by parts. Let $v_z-e\cdot(\cdot-z)\in H^1_0(D_z)$ solve $\divg((\nu \mathrm I_d+\mathbf k)\nabla v_z)=0$ weakly in $D_z$. By \cite[Theorem~B]{ABK}, $\|v_z-e\cdot(\cdot-z)\|_{L^\infty(D_z)}\le C_{80}\ell\delta$. Apply \cite[(6.17)]{ABK} on $z+\square_{j+3}$ to $u-v_z-\av{u}{D_z}$. Its gradient is $\nabla(u-v_z)$ and its normalised $L^2$ norm on that cube is bounded by the two approximation errors on $D_z$, up to the fixed volume ratio. This gives $(\nu/s)^{1/2}\nrm{\nabla(u-v_z)}{\square_z}\le C_{81}\delta(1+\log m)$, using $\overline{\mathbf s}_{j+3}\asymp s$. Since $u-v_z$ is $\mathbf a$-harmonic on $D_z$, testing (6.7) at equal indices $j+2$ against $\zeta_z$ gives
\[
 \left|\ell^{-d}\int \zeta_z F_z\nabla(u-v_z)\right|
 \le C_{82} s\delta^2(1+\log m).
\]
Here (6.7) and (6.17) refer to \cite{ABK}. The rescaled test on the unit cube has fixed $H^{1/4}$ norm. Also $(\nu/s)^{1/2}\nrm{\nabla u}{\square_z}\le C_{83}$ by (6.17) and the same affine approximation.

We also control the cell averages and the supremum of the coefficient. For the averages, outside an event of probability $O_N(m^{-N})$,
\[
 |\mathbf k_z-\mathbf k_*|\le C_{84}(N)(1+\log m)
 \quad\text{for }z\in\ell\mathbb Z^d,\ |z|\le3rT .
\]
For a cube of side $a$, the shell average has sub-Gaussian norm at most $C_{85}\min\{1,(3^h/a)^{d/2}\}$ for the shell of index $h$. To prove this, intersect the cube with grid cubes of side $3^h$ and colour the latter by coordinate residues modulo a fixed integer greater than $2+\sqrt d$. Each colour gives independent centred integrals, whose sub-Gaussian norms are bounded by their volumes times a constant by (J3). Sum their squared normalised volumes, then sum over the finitely many colours. For $3^h>rT$ the difference of the two averages has sub-Gaussian norm at most $C_{86}rT3^{-h}$ by (J3) along segments. The squared bounds sum geometrically for $3^h\le\ell$ and for $3^h>rT$. There are $O(1+\log(rT/\ell))=O(1+\log m)$ intermediate shells. By independence, the squared sub-Gaussian norm of $\mathbf k_z-\mathbf k_*$ is at most $C_{87}(1+\log m)$. Its tail at $C_{84}(N)(1+\log m)$ absorbs the polynomial number of centres in the union bound. For the coefficient, $\max_{z\in\ell\mathbb Z^d,\ |z|\le3rT}\|F_z\|_{L^\infty(D_z)}\le C_{88}m^2$ outside an exponentially small exceptional event. For $h\le j$ cover $D_z$ by at most $C_{89}\exp(C_{89}m)$ shell-size cubes. By (J3), the maximum of $|\mathbf j_h|$ there has $L^p$ norm bounded by $C_{90}(\sqrt m+\sqrt p)$. For $h>j$ use the oscillation bound $C_{91}\sqrt p\,\ell3^{-h}$. Sum in $h$ and take $p=\lceil m\rceil$.

For $z\in\ell\mathbb Z^d$, put $w_z=L^dH(z/r)$ and define the vector
\[
 X_z=\ell^{-d}\int\zeta_z\big[F_z\nabla v_z-(\mathbf k-\mathbf k_z)e\big] .
\]
Insert the partition in $J_r$ and replace $H(x/r)$ on each cell by $H(z/r)$. The gradient bound for $H$, the coefficient bound on $\mathcal G_r$ and the energy estimate bound the resulting error by $C_{92}D Lm^2\sqrt{s/\nu}$ on $\mathcal G_r$. Here the sum of the spatial weights is controlled by $\sum_zL^d(1+|z/r|)^{-d-1}\le C_{93}$. For the term $(\mathbf k_z-\mathbf k_*)(\nabla u-e)$, combine $|\mathbf k_z-\mathbf k_*|\le C_{84}(N)(1+\log m)$ with $|\ell^{-d}\int\zeta_z(\nabla u-e)|\le C_{79}\delta(1+\log m)$. Summing with the spatial weights gives the bound $C_{94}D\delta(1+\log m)^2$. Combining the estimate for $\ell^{-d}\int\zeta_z F_z\nabla(u-v_z)$ with the bounds for freezing $H$ and for the term containing $\mathbf k_z-\mathbf k_*$ gives
\[\eqnumber{r7red-cellcomparison}
 \left|J_r-\sum_{z\in\ell\mathbb Z^d} w_z\cdot X_z\right|
 \le C_{95}D\big[Lm^2\sqrt{s/\nu}
       +\delta(1+\log m)^2+s\delta^2(1+\log m)\big]
 \quad\text{on }\mathcal G_r .
\]

Choose the integer $h_0\ge0$ with $\ell m^A\le3^{h_0}<3\ell m^A$, and form $X_z^0$ using $\mathbf k^0=\sum_{h=0}^{h_0}\mathbf j_h$ in both the Dirichlet solution and the integral. After subtraction of its average on $\square_z$, the omitted sum over $h>h_0$ has $L^p(\Omega;L^\infty(D_z))$ norm at most $C_{96}(p)m^{-A}$ for each fixed $p\ge2$, by the gradient bound and geometric summation. Write $v_z^0$ for the truncated Dirichlet solution and $\mathbf k_z^0$ for the average of $\mathbf k^0$ on $\square_z$. The shell maximum estimates above bound the $L^p(\Omega;L^\infty(D_z))$ norms of both $\nu\mathrm I_d+\mathbf k-\mathbf k_z$ and $\nu\mathrm I_d+\mathbf k^0-\mathbf k_z^0$ by $C_{97}(p)m^{3/2}$. In each equation subtract the constant skew matrix $\mathbf k_z$ or $\mathbf k_z^0$ from the coefficient. Testing against the solution minus the affine datum bounds both normalised gradient norms in $L^p(\Omega)$ by $C_{98}(p)m^{3/2}$. The difference $v_z-v_z^0$ has zero trace, so testing the difference equation against it gives
\[
 \nu\nrm{\nabla(v_z-v_z^0)}{D_z}
 \le \|(\mathbf k-\mathbf k_z)-(\mathbf k^0-\mathbf k_z^0)\|_{L^\infty(D_z)}
       \nrm{\nabla v_z^0}{D_z}.
\]
In $X_z-X_z^0$ the gradient difference is multiplied by a coefficient of order $m^{3/2}$ in every fixed $L^p$. H\"older's inequality and the $m^{-A}$ bound for the omitted oscillation yield
\[\eqnumber{r7red-celltruncation}
 \|X_z-X_z^0\|_{p}\le C_{99}(p)m^{3-A},\qquad
 \|X_z^0\|_{p}\le C_{100}(p)m^3
 \quad\text{for }z\in\ell\mathbb Z^d,\quad p\ge2 .
\]
For fixed $r$ and $e$, put $\mu_{r,e}=\E X_0^0$. Stationarity of the truncated shells gives $\E X_z^0=\mu_{r,e}$ for every $z\in\ell\mathbb Z^d$, and \eqref{r7red-celltruncation} gives $|\mu_{r,e}|\le C_{100}(2)m^3$. We estimate the centered variables $X_z^0-\mu_{r,e}$ under the original probability law. The event $\mathcal G_r$ enters only when these estimates are combined with the preceding deterministic bounds for $J_r$. Colour the grid by its coordinate residues modulo $\lceil C_{101}m^A\rceil$. Within each colour, distinct balls $D_z$ are separated by more than $3^{h_0}\sqrt d$ when $C_{101}$ is sufficiently large. Since $X_z^0$ depends only on the shells of index $h\le h_0$ restricted to $D_z$, (J1)--(J2) give joint independence within that colour. Symmetrization and the Khintchine inequality within each colour, then Cauchy--Schwarz over the colours, bound the centred weighted sum in $L^p$ by $C_{102}(p) Dm^{3+(A-P)d/2}$, since $\sum_z|w_z|^2\le C_{103}D^2 L^d$. Since $\int h=0$, one has $|\int H|\le\int_{|y|>T}|h(y)|\le C_{104}D/T$. On each mesh cube of side $L$, the gradient bound for $H$ controls the error from its value at the centre. Summing the integrable weights gives $|\sum_z w_z-\int H|\le C_{104}D L$, hence $|\sum_z w_z|\le C_{104}D(T^{-1}+L)$. Decomposing $\sum_z w_z\cdot X_z^0$ into its centred sum and $\mu_{r,e}\cdot\sum_z w_z$, and using \eqref{r7red-cellcomparison} and \eqref{r7red-celltruncation}, we bound $|J_r|$ on $\mathcal G_r$ up to the additional deterministic error $C_{105}D m^3(T^{-1}+L)$ and a random error with $L^p$ norm at most $C_{106}(p)D(m^{3-A}+m^{3+(A-P)d/2})$. Our choice $1/4+\tau/2<\alpha<1/2$ gives $1/2-2\alpha<-\tau$. By \eqref{r7red-sm}, $s=O(m^{1/2})$, so the term $s\delta^2(1+\log m)$ in \eqref{r7red-cellcomparison} is $O(m^{1/2-2\alpha}(1+\log m))=o(m^{-\tau})$ as $m\to\infty$. Also $\alpha>\tau$ and $L=O(m^{-P})$. The preceding bounds give $\|\mathbf1_{\mathcal G_r}J_r\|_p\le C_{107}(p)D m^{-\tau}$ uniformly for all large real $r$, while $\Prob[\mathcal G_r^c]=O_N(m^{-N})$.

Set $h=\mathcal P\pi g$, $v(y)=r^{-1}u(ry)$, and
\[
 G_s(y)=(\mathbf a(ry)-\mathbf k_*-s\mathrm I_d)\nabla v(y)-(\mathbf k(ry)-\mathbf k_*)e
 \quad\text{for }y\in\R^d .
\]
Changing variables gives $J_r=\int H\cdot G_s$. By \eqref{r7red-wholeid} in the representative $\mathbf k-\mathbf k_*$,
\[
 \langle[b_r(U_r-\mathrm I_d)+Z_r]e,g\rangle
 =-J_r-\int_{\R^d}(h-H)\cdot G_s
       +(b_r-s)\int_{\R^d}h\cdot\nabla v .
\] The tail outside $B_T$ with $b_r$ replaced by $s$ in the integrand is bounded on the origin flatness and Caccioppoli events by $C_{108}(\omega) D_g T^{-7/8}(1+m+\log T)^{7/4}$, by the proof of Lemma~\ref{r7red-helm}. The bound for the pinned stream also bounds $|\mathbf k_*|$ by $C_{108}(\omega)(1+m)^{3/2}$, so the same estimate holds for the representative $\mathbf k-\mathbf k_*$. The random factor has finite $p$th moment for every $p$. On the whole space $\int\nabla v\cdot h=\langle\nabla v-e,\pi g\rangle$. Since $\pi g$ is compactly supported, integration by parts gives $\langle\nabla v-e,\pi g\rangle=-\int(v-\boldsymbol\ell_e)\divg(\pi g)$. On a fixed ball containing its support, \eqref{r7red-approx} therefore bounds the absolute value by $C_{109} D_g m^{-\alpha}$. Also $|s-b_r|\le C_{109}(1+\log^2m)$ by \eqref{r7red-sm} and $|\log\ell-\log r|=O(\log m)$. The cutoff error is $O_{L^p}(D_g T^{-7/8}(1+m+\log T)^{7/4})$ on $\mathcal G_r$, and the term proportional to $b_r-s$ is $O(D_g(1+\log^2m)m^{-\alpha})$ there. With $T=m^{10}$ and $\alpha>1/4+\tau/2>\tau$, both bounds are $o(D_g m^{-\tau})$. Combining them with the bound for $\mathbf1_{\mathcal G_r}J_r$ proves \eqref{r7red-modebd}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r7red-universal}]
Put $Y_r=b_r(U_r-\mathrm I_d)+Z_r$ and $R_j=3^j$. Fix a smooth cutoff $\zeta$ supported in the interior of a cube, and after multiplication by $\zeta$ use periodic Sobolev norms on that cube. Fix an integer $J>d/2+1$. For a dual lattice frequency $k$, the real and imaginary parts of $\zeta e^{\mathrm i k\cdot x}e_i$ satisfy $D_g\le C_{110}(1+|k|)^J$ by Lemma~\ref{r7red-helm}. Take $S>J+d/2$ and $0<\tau_1<1/2$. Apply Lemma~\ref{r7red-cellerr} to these real tests. Their supports lie in one fixed ball, so the same event $\mathcal G_{R_j}$ applies to every frequency $k$ and coordinate $i$. Summing the squared Fourier coefficient estimates and using Minkowski's inequality in $L^{p/2}(\Prob)$ yields
\[
 \|\mathbf1_{\mathcal G_{R_j}}\|\zeta Y_{R_j}\|_{H^{-S}}\|_p\le C_{111}(p,\zeta)j^{-\tau_1}.
\]
The exceptional-event probabilities are summable in $j$. For any $0<\eta'<\tau_1$, choose $p$ with $p(\tau_1-\eta')>1$. Markov's inequality and Borel--Cantelli give $\|\zeta Y_{R_j}\|_{H^{-S}}=O(j^{-\eta'})$ almost surely. Also, for every $a>0$, Lemma~\ref{r7red-pinbounds} yields $\sup_j\|\,\|\zeta Z_{R_j}\|_{H^{-a}}\,\|_p<\infty$ for every finite $p$. For each $\varepsilon>0$ take $p\ge2$ with $p\varepsilon>1$. Markov's inequality gives $\sum_j\Prob(\|\zeta Z_{R_j}\|_{H^{-a}}>j^\varepsilon)<\infty$, so $\|\zeta Z_{R_j}\|_{H^{-a}}=O(j^\varepsilon)$ almost surely by Borel--Cantelli. By \eqref{r7red-subcrit}, $(\log R_j)^t\|\zeta(U_{R_j}-\mathrm I_d)\|_{H^{-a}}\to0$ for every $t<1/2$ with $t\ge0$. Taking $1/2-t<\varepsilon$ and using $b_{R_j}=O(\sqrt j)$ gives $\|\zeta Y_{R_j}\|_{H^{-a}}=O(j^\varepsilon)$ almost surely. Given $0<a_0<\min(s,1/2)$, interpolate these estimates with $a=a_0/2$ and $S>a_0$. Writing $\theta=(a_0-a)/(S-a)$ and choosing $\varepsilon$ so that $(1-\theta)\varepsilon<\theta\eta'$ yields $\zeta Y_{R_j}\to0$ almost surely in $H^{-a_0}$. Intersect the events for a countable family of cutoffs equal to one on an increasing sequence of balls and for a sequence $a_0\downarrow0$. Restriction to smaller balls and Sobolev embedding then give every asserted positive exponent on this single event.

At $r=1$, the shell series of Lemma~\ref{r7red-pinbounds}, with the $\varpi$-average subtracted from each projected shell, defines $Z_1\in L^2_{\rm loc}$ almost surely. Using the operators $L_r$ defined above, set
\[
 Z_r=L_r Z_1\quad\text{for }r>0.
\]
For each fixed $r>0$, dilation of the stationary projection of each shell and convergence of the pinned shell series in mean square on each bounded ball identify $L_r Z_1$ almost surely with the prescribed projection $Z_r$. This choice is continuous in $r$ in local $L^2$ and satisfies $Z_{\lambda r}=L_\lambda Z_r$ simultaneously for all positive radii. Fix $0<\alpha<1/2$. The moment formula \eqref{r7red-p} and uniqueness in Lemma~\ref{r7red-coords} give, on the same event, for all sufficiently large $r=R_j$ and every $1\le\lambda\le3$,
\[
 \begin{aligned}
 U_{\lambda r}(y)&=U_r(\lambda y)P^{-1},\qquad
 P=Q(U_r(\lambda\,\cdot)),\\
 \|P-\mathrm I_d\|&\le C_{110}j^{-\alpha}
 \quad\text{for }y\in\R^d,\ 1\le\lambda\le3,\ r=R_j\text{ sufficiently large}.
 \end{aligned}
\]
The last estimate follows uniformly from \eqref{r7red-approx} on $B_3$, by the moment formula on $B_\lambda$ (the factors from $1\le\lambda\le3$ are bounded). With $c=b_{\lambda r}/b_r=1+O(j^{-1})$, the exact identity is
\[\eqnumber{r7red-dilationidentity}
 Y_{\lambda r}=c(L_\lambda Y_r)P^{-1}
                  +(L_\lambda Z_r)(\mathrm I_d-cP^{-1})
 \quad\text{for }1\le\lambda\le3,\quad r=R_j\text{ sufficiently large}.
\]
For $0<a_0<1/2$, on any fixed ball $B_T$, the operators $L_\lambda$, $1\le\lambda\le3$, are uniformly bounded from the $H^{-a_0}$ norm with a smooth cutoff equal to one near $\overline B_{3(T+1)}$ to $H^{-a_0}(B_T)$. This follows by dilation of test functions, duality and $\varpi\in H^1(\mathbb R^d)$, with the projection pairing using $\lambda^{-d}\varpi(\cdot/\lambda)$. Thus $c(L_\lambda Y_r)P^{-1}\to0$ in $H^{-a_0}(B_T)$ uniformly for $1\le\lambda\le3$. In the same norm $L_\lambda Z_r$ is $O(j^\varepsilon)$ almost surely for every $\varepsilon>0$, while $\|\mathrm I_d-cP^{-1}\|=O(j^{-\alpha})$ uniformly in $\lambda$. Choosing $0<\varepsilon<\alpha$ makes their product tend to zero almost surely. This proves convergence for all real $r\to\infty$ in $H^{-s}_{\rm loc}$ for every $s>0$, on a single event for the stated jointly realised processes.

To obtain \eqref{r7red-potentialeq}, fix $0<a<1/2$ and $T\ge2$. Suppose $\nabla w=F$ on $B_{T+3}$, with $w\in H^1_{\rm loc}$ and $\av{w}{B_1}=0$. Choose a smooth cutoff $\xi$ supported there and equal to one on $B_{T+2}$. On all of $\R^d$ define $p=\Delta^{-1}\divg(\xi F)$ by the Fourier multiplier $-\mathrm i\zeta\cdot/|\zeta|^2$. For $|\zeta|\ge1$ its contribution to $\|p\|_{H^{1-a}}$ is bounded by $C_{112}(T,a)\|\xi F\|_{H^{-a}}$. At frequencies $|\zeta|<1$, testing $\xi F$ against the exponential times a fixed cutoff equal to one on its support gives $|\widehat{\xi F}(\zeta)|\le C_{112}(T,a)\|\xi F\|_{H^{-a}}$. Since $|\zeta|^{-1}$ is locally integrable in $d\ge2$, the low-frequency part and its derivatives have the same pointwise bound. Hence $\|p\|_{H^{1-a}(B_{T+1})}\le C_{112}(T,a)\|\xi F\|_{H^{-a}}$.

On $B_{T+2}$ the difference $w-p$ is harmonic. By averaging its gradient against translates of a fixed smooth radial probability density supported in $B_{1/2}$, the mean-value identity and Sobolev duality bound $\|\nabla(w-p)\|_{L^\infty(B_T)}$ by $C_{112}(T,a)\|\xi F\|_{H^{-a}}$. Since $w$ has mean zero on $B_1$, the mean of $w-p$ there is $-\av{p}{B_1}$, which satisfies the same bound. Consequently $\|w-p\|_{H^1(B_T)}\le C_{112}(T,a)\|\xi F\|_{H^{-a}}$. Adding the estimate for $p$ gives
\[\eqnumber{r7red-primitivebound}
 \|w\|_{H^{1-a}(B_T)}
 \le C_{112}(T,a)\|\xi F\|_{H^{-a}(\R^d)}
 \quad\text{for }0<a<1/2,\quad T\ge2 .
\]
Apply \eqref{r7red-primitivebound} to $w=b_r(v_{e,r}-\boldsymbol\ell_e)+w_{e,r}$ and use \eqref{r7red-criticaleq}. The ball means of both $v_{e,r}-\boldsymbol\ell_e$ and $w_{e,r}$ vanish. Mollify a curl-free $H^{-a}_{\rm loc}$ field and normalize each smooth primitive to have zero mean on $B_1$. Applied to differences, the preceding estimate makes these primitives Cauchy on every ball, and their limits have the prescribed gradient. On overlapping balls containing $B_1$, the two limits differ by a constant; their common zero mean on $B_1$ makes that constant zero. For arbitrary $s>0$, choose $0<a<\min(s,1/2)$ and use $H^{1-a}_{\rm loc}\subset H^{1-s}_{\rm loc}$.
\end{proof}

\subsection{The first-order slope increment and its endpoint terms}

For integers $m,n\geq0$ at which the moment maps are invertible, let
$r_j=3^j$ and define $P_{m,n}$ by
\[
 P_{m,n}e=e_{r_n}[\phi_{e,r_m}],\qquad e\in\R^d.
\]
Uniqueness gives $P_{m,n}=P_{l,n}P_{m,l}$ whenever the three
coordinate systems are defined. In particular, with
$L_j=P_{j,j+1}$, one has $P_{m,n}=L_{n-1}\cdots L_m$ for $n>m$.
Put $Y_h=\mathcal P\mathbf j_h$ and $T_h=Y_h(0)$ for $h\geq0$.

\begin{lemma}\label{r7red-first-order}
Let $D_j=(Q_{3r_j}-Q_{r_j})\mathcal P\mathbf k$. For every
$\tau<1/2$, almost surely for all sufficiently large integers $j$,
\[
 b_{r_j}(L_j-\mathrm I_d)=-D_j+O_\omega(j^{-\tau}).
\]
There are centered matrices $E_s$, $s\geq0$, with
$\sup_s\|E_s\|_p<\infty$ for every finite $p\geq2$, for which
\[
 -D_j=T_j+E_j-E_{j+1}.
\]
Both statements hold on one event. The shell tails in $E_s$ satisfy
geometric $L^p$ bounds in the distance from $s$.
\end{lemma}
\begin{proof}
Write $\varpi_R(y)=R^{-d}\varpi(y/R)$, $\beta_j=b_{r_j}$ and $D_j=\int \varpi_3 Z_{r_j}$. Once the coordinates at $r_j$ exist, integration by parts in \eqref{r7red-p} and the change of variables $x=r_j y$ give $\int \varpi_3(y)U_{r_j}(y)e\,dy=e_{3r_j}[\phi_{e,r_j}]=P_{j,j+1}e$. Thus pairing $[\beta_j(U_{r_j}-\mathrm I_d)+Z_{r_j}]e$ against $\varpi_3e_i$ gives the $i$th component of $[\beta_j(P_{j,j+1}-\mathrm I_d)+D_j]e$. Lemma~\ref{r7red-helm} includes these fixed tests. For every $\tau<1/2$ we obtain
\[\eqnumber{r7red-brownstep}
 \beta_j(P_{j,j+1}-\mathrm I_d)=-D_j+O(j^{-\tau})
\]
almost surely for all sufficiently large $j$. Choose $\max(0,\tau)<\tau' <1/2$ and $p\ge2$ with $p(\tau'-\tau)>1$. Markov's inequality applied to \eqref{r7red-modebd} at $r=3^j$ gives a summable bound at threshold $j^{-\tau}$ on the good events. Their complements are summable by Lemma~\ref{r7red-cellerr} with $N>1$, so Borel--Cantelli gives \eqref{r7red-brownstep}. The implicit constant can depend on the realization.

We next express the sum of the $D_j$ as a sum of independent matrices and two endpoint terms. Write $Y_h=\mathcal P\mathbf j_h$. For every finite $p\ge2$,
\[
 \sup_x\big(\|Y_h(x)\|_{L^p(\Prob)}
       +3^h\|\nabla Y_h(x)\|_{L^p(\Prob)}\big)\le C_{133}(p).
\]
Indeed, apply the smooth dyadic annular decomposition of $\mathcal P$ to the rescaled profile $\mathbf j_h(3^h\cdot)$ and to its first derivatives. At spatial kernel scale $L$, each piece has pointwise $L^p$ norm at most $C_{133}(p)\min(L^{-d/2},L)$. To obtain the factor $L^{-d/2}$, colour the unit cubes so that restrictions to cubes of each colour are independent. The centred integrals in one class have sub-Gaussian norms bounded by $C_{134}\int_Q|K_L|$, whose squares sum to at most $C_{134}\|K_L\|_2^2$. For the factor $L$, use the zero integral of the annular kernel to subtract the profile at the observation point, then bound the difference by the moments of the next derivative. The local Hessian bound suffices for the differentiated profile. Summation over dyadic scales converges in $L^p$ and agrees in mean square with the stationary spectral projection. In particular the $T_h$ are centred independent matrices with uniformly bounded moments.

For integers $s\ge0$ put
\[
 E_s=\sum_{h\ge0}\left((\varpi_{r_s}*Y_h)(0)-\mathbf1_{\{h\ge s\}}T_h\right).
\]
For $h\ge s$ the summand has $L^p$ norm at most $C_{133}(p)3^{s-h}$ by the derivative bound. For $h<s$, transfer the projection to $\varpi_{r_s}$ times a coordinate vector. Colouring cubes of side $3^h$ as above bounds the $L^p$ norm of integration of $\mathbf j_h$ against any deterministic $L^2$ kernel $H$ by $C_{133}(p)3^{hd/2}\|H\|_2$. The assertion first holds for compactly supported kernels and extends in $L^p$ by density. The centred finite-range shell has bounded spectral density. The stationary isometry and self-adjointness of the Fourier multiplier of $\mathcal P$ therefore identify this integral with the projected convolution. Since $\|\mathcal P(\varpi_{r_s}e_i)\|_2\le\|\varpi_{r_s}\|_2$, the fine-shell bound is $C_{133}(p)3^{(h-s)d/2}$. Summing $3^{s-h}$ over $h\ge s$ and $3^{(h-s)d/2}$ over $0\le h<s$ gives $\sup_{s\ge0}\|E_s\|_p\le C_{133}(p)$. By the pinning at $r_j$ and $\int \varpi_3=1$, $D_j$ is the sum over $h$ of $[(\varpi_{r_{j+1}}-\varpi_{r_j})*Y_h](0)$. Subtract the defining series for $E_{m+k}$ from that for $E_m$. The differences of averages telescope, while the two indicator functions differ exactly for $m\le h<m+k$. Hence
\[\eqnumber{r7red-browntelescope}
 -\sum_{j=m}^{m+k-1}D_j=E_m-E_{m+k}+\sum_{h=m}^{m+k-1}T_h .
\]
In particular $\sup_j\|D_j\|_p<\infty$. Intersecting the events for a countable sequence $\tau\uparrow1/2$ makes \eqref{r7red-brownstep} simultaneous for every $\tau<1/2$. The series identities hold on the same event after intersection over the integer indices.
\end{proof}

\subsection{Projected-shell moments and covariance classification}

\begin{lemma}\label{r7red-r2-projected-products}
Let $J$ be a stationary square-integrable skew-matrix field, and let
$Y=\mathcal PJ$. If $\alpha$ and $\beta$ are finite real signed
measures for which the indicated averages exist in mean square, then
\[
 \E\left[\left(\int Y(x)\,d\alpha(x)\right)
          \left(\int Y(x)\,d\beta(x)\right)\right]=0.
\]
The assertion also holds for two centred linear averages formed from
the same independent family of stationary skew fields, whenever their
series converge in mean square.
\end{lemma}
\begin{proof}
Choose a real basis $(J_a)$ of the skew matrices and write the matrix
spectral measure of the scalar coefficient fields as $(\Sigma_{ab})$.
Put $\Pi_\xi=\xi\otimes\xi/|\xi|^2$ for $\xi\ne0$.
First restrict all frequencies to a compact annulus. The expectation
of the displayed product is a sum of integrals whose matrix factors are
$\Pi_\xi J_a\Pi_{-\xi}J_b$, multiplied by the scalar transforms
of $\alpha,\beta$ and the measures $\Sigma_{ab}$. Since
$\Pi_{-\xi}=\Pi_\xi$ and $\Pi_\xi J_a\Pi_\xi=0$, every
integrand vanishes. The zero-frequency part is zero by the definition
of $\mathcal P$. Exhaustion of the nonzero frequencies in mean square
and Cauchy--Schwarz pass the identity to the original averages.
For independent fields, mixed expectations vanish by centring.
Summing finite families and then passing in mean square proves the
last assertion.
\end{proof}

For integers $j\ge1$, set $T_j=(\mathcal P\mathbf j_j)(0)$ and
$a_j=d^{-1}\E|T_j|^2$. The projection acts on each column, and
$|\cdot|$ is the Frobenius norm. For a real random variable or a
random matrix $X$, define
\[
 \|X\|_{\psi_2}
 =\inf\{s>0:\E\exp(|X|^2/s^2)\le2\}.
\]
For $e\in\R^d$, put $v_j(e)=\E(e\cdot T_je)^2$.

\begin{lemma}\label{r7red-r2-shell-moments}
Under (J1)--(J5), the matrices $T_j$ are independent, centred and
have laws invariant under negation. There is a deterministic
constant $C_{150}<\infty$ such that
\[
 \sup_{j\ge1}\|T_j\|_{\psi_2}\le C_{150}.
\]
Their second moments satisfy
\[\eqnumber{r7red-r2-shell-contractions}
 \E T_j^2=0,\qquad
 \E(T_jT_j^{\mathsf T})=\E(T_j^{\mathsf T}T_j)=a_j\mathrm I_d
 \quad\text{for integers }j\ge1,
\]
and
\[\eqnumber{r7red-r2-shell-variance-discrepancy}
 \left|\sum_{j=h}^{h+N-1}a_j-c_*N\log3\right|\le \breve A
 \quad\text{for integers }h,N\ge1.
\]
There are deterministic constants $C_{151}>0$ and an integer
$N_0\ge1$ such that
\[\eqnumber{r7red-r2-radial-covariance}
 \sum_{j=h}^{h+N-1}v_j(e)\ge C_{151}N
 \quad\text{for }|e|=1,\ h\ge1,\ N\ge N_0.
\]
Here $h$ and $N$ are integers. The constant $C_{151}$ can be chosen
so that $C_{151}\le c_*\log(3)/4$.
\end{lemma}

\begin{proof}
Write $J_j(x)=\mathbf j_j(3^jx)$. By stationarity and (J3), the pointwise
$\psi_2$ norms of $J_j$ and its first derivatives are uniformly
bounded. Choose a smooth dyadic annular decomposition of the
multiplier of $\mathcal P$. Its kernel at spatial scale $L=2^l$
has the form $K_L(x)=L^{-d}K(x/L)$, where $K$ is a fixed matrix of
Schwartz functions with integral zero. For $L\le1$, subtract
$J_j(0)$ under the integral. The fundamental theorem of calculus
and the triangle inequality for the $\psi_2$ norm give
\[
 \left\|\int_{\R^d}K_L(x)J_j(-x)\,dx\right\|_{\psi_2}
 \le C_{152}\int_{\R^d}|K_L(x)|\,|x|\,dx
 \le C_{153}L
 \quad\text{for }0<L\le1.
\]

For $L\ge1$, partition $\R^d$ into unit cubes and colour the cubes
by their coordinate residues modulo a fixed integer larger than
$2\sqrt d+2$. Distinct cubes of one colour are separated by more
than $\sqrt d$. By (J1), their restrictions of $J_j$ are jointly
independent. The integral over a cube $Q$ is centred and has
$\psi_2$ norm at most $C_{154}\int_Q|K_L|$. For independent centred
random variables $X_l$, the elementary subGaussian sum inequality
gives
\[
 \left\|\sum_lX_l\right\|_{\psi_2}
 \le C_{155}\left(\sum_l\|X_l\|_{\psi_2}^2\right)^{1/2}.
\]
For centred scalar variables, the equivalent bounds on $\E e^{tX_l}$ multiply under independence and give this estimate. Applying the scalar estimate entrywise gives the matrix bound. Applying this
inequality within each colour and then summing the finitely many
colours, we obtain
\[
 \left\|\int_{\R^d}K_L(x)J_j(-x)\,dx\right\|_{\psi_2}
 \le C_{156}\left(\sum_Q\left(\int_Q|K_L|\right)^2\right)^{1/2}
 \le C_{156}\|K_L\|_{L^2}
 \le C_{157}L^{-d/2}
 \quad\text{for }L\ge1.
\]
The bounds first hold for finite unions of cubes; convergence in
$L^2$ and Fatou's lemma give the full integral. Summing the
geometric bounds over dyadic $L$ proves the uniform $\psi_2$ bound.
The sum agrees in mean square with the stationary spectral
projection. Indeed, finite range gives an absolutely continuous
spectral measure, so there is no atom at frequency zero.
Independence follows from (J2), and centring and invariance under
negation follow from (J4).

For the first identity in \eqref{r7red-r2-shell-contractions}, truncate
the projection to a compact annulus in frequency. At every
nonzero frequency $\xi$, its matrix is
$\Pi_\xi=\xi\otimes\xi/|\xi|^2$. Skew-symmetry gives
$\Pi_\xi J\Pi_\xi=0$ for every skew matrix $J$. In the stationary
spectral covariance of the matrix product, the two frequencies
are opposite and have the same matrix $\Pi_\xi$. The contraction
over the middle matrix index is therefore zero. Letting the
annuli exhaust the nonzero frequencies in $L^2$ gives
$\E T_j^2=0$. The law of $T_j$ is invariant under conjugation by
every signed permutation matrix. Consequently both matrices
$\E(T_jT_j^{\mathsf T})$ and $\E(T_j^{\mathsf T}T_j)$ are scalar
multiples of $\mathrm I_d$. Their traces are equal to $\E|T_j|^2$, which
proves the remaining identities. Independence and (J5), applied
with lower index $h-1$, now give
\eqref{r7red-r2-shell-variance-discrepancy}.

To prove \eqref{r7red-r2-radial-covariance}, let $D_j(\xi)$ be the trace
of the matrix-valued spectral density of $J_j$, with the Fourier
normalization included in the density. By (J1), its covariance
vanishes outside $B_{\sqrt d}$; by (J3), that covariance is
uniformly bounded. Hence
\[
 0\le D_j(\xi)\le C_{158},\qquad
 \int_{\R^d}|\xi|^2D_j(\xi)\,d\xi\le C_{159}
 \quad\text{for integers }j\ge1.
\]
For a unit vector $e$, contraction of the spectral density against
$\xi/|\xi|\otimes e$ gives a positive measure $\mu_{j,e}$ with
density at most $D_j$. The projection multiplier gives
\[
 a_j=\int_{\R^d}d\mu_{j,e},\qquad
 v_j(e)=\int_{\R^d}
       \left|e\cdot\frac\xi{|\xi|}\right|^2d\mu_{j,e}(\xi)
 \quad\text{for }|e|=1.
\]
For $M>1$ and $0<\delta<1$, the mass outside $B_M$ is at most
$C_{159}M^{-2}$. Inside $B_M$, the set
$\{|e\cdot\xi|<\delta|\xi|\}$ is contained in a slab of thickness
$2M\delta$, and therefore has mass at most $C_{160}M^d\delta$.
Choose $M$ and then $\delta$ so that their sum is at most
$c_*\log(3)/4$. It follows that
\[
 v_j(e)\ge\delta^2\big(a_j-c_*\log(3)/4\big)
 \quad\text{for }|e|=1,\ j\ge1.
\]
Summing this inequality and using
\eqref{r7red-r2-shell-variance-discrepancy} proves
\eqref{r7red-r2-radial-covariance} for all sufficiently large $N$.
Decreasing the resulting positive constant gives the stated
upper bound on $C_{151}$.
\end{proof}

Let $\langle B,C\rangle=\operatorname{tr}(B^{\mathsf T}C)$ be the
Euclidean inner product on real matrices, and let
$\mathfrak{sl}_d=\{B\in\R^{d\times d}:\operatorname{tr}B=0\}$.
Write $T_j=(\mathcal P\mathbf j_j)(0)$, let $a_j$ be the scalar in
$\mathbb E(T_j^{\mathsf T}T_j)=a_j\mathrm I_d$, and put $\mu=c_*\log3$.
Lemma~\ref{r7red-r2-shell-moments} proves this covariance identity.  For a real matrix $B$, define its three traceless components by
\[
 \begin{gathered}
 B_{\rm D}=\operatorname{diag}(B_{11},\ldots,B_{dd})
                    -\frac{\operatorname{tr}B}{d}\mathrm I_d,\\
 B_{\rm S}=\frac{B+B^{\mathsf T}}2
                    -\operatorname{diag}(B_{11},\ldots,B_{dd}),
 \qquad
 B_{\rm K}=\frac{B-B^{\mathsf T}}2
 \quad\text{for }B\in\R^{d\times d}.
 \end{gathered}
\]
These components are orthogonal for the Frobenius inner product.
The corresponding spaces consist of traceless diagonal matrices,
symmetric matrices with zero diagonal, and skew-symmetric matrices.

\begin{lemma}\label{r7red-r4-covariance-classification}
Fix a shell index $j$ for which $a_j>0$, with the notation of
Lemma~\ref{r7red-r2-shell-moments}. There is a deterministic number
$\theta_j\in(0,1/2)$ such that
\[\eqnumber{r7red-r4-covariance-three-components}
 \begin{aligned}
 \mathbb E[\langle B,T_j\rangle^2]
 =\frac{a_j}{d-1}\bigl(
     d\theta_j|B_{\rm D}|^2
    +(1-2\theta_j)|B_{\rm S}|^2
    +|B_{\rm K}|^2\bigr)
 \end{aligned}
 \quad\text{for }B\in\R^{d\times d}.
\]
In particular, the covariance is positive definite on
$\mathfrak{sl}_d$. Its normalized shape is determined by the single
number
\[
 \theta_j=\frac{\mathbb E[(T_j)_{11}^2]}{a_j}
 \quad\text{for each }j\text{ with }a_j>0.
\]
The orthogonally invariant covariance corresponds to
$\theta_j=1/(d+2)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{r7red-r4-covariance-classification}]
Fix $j$ and abbreviate $T=T_j$ and $a=a_j$. The projection
$\mathcal P$ commutes with orthogonal changes of coordinates.
By (J4), the law of $T$ is invariant under $T\mapsto R^{\mathsf T}TR$
for every signed permutation matrix $R$. Coordinate sign changes
make the covariance of a diagonal entry and an off-diagonal entry
zero. They also make two off-diagonal entries uncorrelated unless
their unordered index pairs agree. Coordinate permutations therefore
give four scalar covariances
\[
 \begin{gathered}
 p=\mathbb E[T_{11}^2],\qquad
 q=\mathbb E[T_{11}T_{22}],\qquad
 v=\mathbb E[T_{12}^2],\qquad
 w=\mathbb E[T_{12}T_{21}].
 \end{gathered}
\]
The identity $\operatorname{tr}(\Pi_{\xi}M)=0$ for skew matrices $M$
gives $\operatorname{tr}T=0$. By this identity, $\mathbb ET^2=0$, and
$\mathbb E(T^{\mathsf T}T)=a\mathrm I_d$ from
\eqref{r7red-r2-shell-contractions}, these numbers satisfy
\[
 p+(d-1)q=0,\qquad p+(d-1)w=0,\qquad
 p+(d-1)v=a.
\]
On the spaces of traceless diagonal matrices, symmetric matrices
with zero diagonal, and skew matrices, the covariance eigenvalues
are $p-q$, $v+w$, and $v-w$, respectively. Substituting the three
identities and writing $\theta=p/a$ proves
\eqref{r7red-r4-covariance-three-components}, initially with
$0\le\theta\le1/2$ by positivity of covariance.

We verify that both endpoints are excluded by finite range.
Let $S_j(\xi)$ be the matrix-valued spectral density of the
stationary skew-matrix field $\mathbf j_j$. Its existence follows directly
from (J1): the covariance function of $\mathbf j_j$ is bounded, continuous,
and supported in a bounded set, and hence belongs to $L^1$.
Fourier inversion for stationary covariance measures gives a
continuous nonnegative Hermitian density. The spectral density of
$\mathcal P\mathbf j_j$ is the image of $S_j(\xi)$ under the columnwise
multiplier $M\mapsto \Pi_{\xi}M$, where
\[
 \Pi_{\xi}=\frac{\xi\otimes\xi}{|\xi|^2}
 \quad\text{for }\xi\in\R^d\setminus\{0\}.
\]
Since $M^{\mathsf T}=-M$, every matrix in the range of this image
has the form $\xi\otimes z$ with $\xi\cdot z=0$, allowing complex
vectors $z$ when considering the Hermitian density. Thus the range
of the spectral density of $\mathcal P\mathbf j_j$ is contained in
\[
 \mathcal R_\xi
 =\{\xi\otimes z:z\in\mathbb C^d,\ \xi\cdot z=0\}
 \quad\text{for }\xi\ne0.
\]
For a nonnegative Hermitian matrix, a linear functional with zero
quadratic form vanishes on its range. Also, if the integral of that
nonnegative quadratic form is zero, it is zero almost everywhere.
These elementary facts convert a zero variance of any component
of $T$ into the corresponding constraint on this spectral range.

If $p=0$, all diagonal entries of $T$ have zero variance. A matrix
$\xi\otimes z$ in the spectral range therefore satisfies
$\xi_i z_i=0$ for every $1\le i\le d$. For every $\xi$ with all
coordinates nonzero, these equations give $z=0$. The excluded
coordinate hyperplanes have Lebesgue measure zero. Absolute
continuity of the spectral measure consequently gives
$\mathbb E|T|^2=0$, contradicting $\mathbb E|T|^2=da>0$.

If $p=a/2$, the symmetric off-diagonal entries have zero variance.
The same range argument gives
\[
 \xi_i z_l+\xi_l z_i=0
 \quad\text{for }1\le i<l\le d.
\]
Suppose first that $d\ge3$ and all coordinates of $\xi$ are nonzero.
Writing $b_i=z_i/\xi_i$, the equations become $b_i+b_l=0$.
Three distinct indices give $b_i=0$ for all $i$, hence $z=0$.
For $d=2$, they give $z_2=-\xi_2z_1/\xi_1$ when $\xi_1\ne0$.
The additional constraint $\xi\cdot z=0$ then gives
$(\xi_1^2-\xi_2^2)z_1=0$. Thus $z=0$ outside the union of
three lines. In both dimensions, the exceptional set has Lebesgue
measure zero. We again obtain $\mathbb E|T|^2=0$, a contradiction.
It follows that $0<p<a/2$, as required.

Finally, at $\theta=1/(d+2)$ the diagonal and symmetric
off-diagonal covariance eigenvalues coincide. The covariance is
therefore invariant under orthogonal conjugation, and polarization
identifies its complete tensor.
\end{proof}

\subsection*{A second-order expansion of the change of affine slope}

We use the standing assumptions (J1)--(J5), the notation of
Lemma~\ref{r7red-cellerr}, and the convention that matrix gradients have
columns equal to the gradients of the coordinate functions. Fix a
nonnegative function $\zeta\in C_c^\infty((-1,1)^d)$ such that
\[
 \sum_{z\in\mathbb Z^d}\zeta(x-z)=1,\qquad
 \zeta(Rx)=\zeta(x)
 \quad\text{for }x\in\R^d
\]
and every signed permutation matrix $R$. Such a function is obtained
as a product of equal even one-dimensional partitions of unity.
Its integral is one. For a length $\ell>0$ and $z\in\ell\mathbb Z^d$,
write
\[
 \zeta_z(x)=\zeta((x-z)/\ell),\qquad
 Q_zF=\ell^{-d}\int_{\R^d}\zeta_z(x)F(x)\,dx.
\]
In this subsection $Q_z$ always uses the length $\ell$ specified
below. For a radius $s>0$, write
\[
 Q_sF=\int_{\R^d}\varpi_s(x)F(x)\,dx,\qquad
 \varpi_s(x)=s^{-d}\varpi(x/s),
\]
where $\varpi$ is the nonnegative radial kernel in the affine projection
formula. In particular, $Q_s\nabla u=e_s[u]$.
For the compactly supported averaging kernels $Q_a,Q_b$ used below,
every expression
$(Q_a-Q_b)\mathcal P\mathbf k$ means the convergent series
$\sum_{h\ge0}(Q_a-Q_b)\mathcal P\mathbf j_h$. The same convention applies
to $(Q_a-Q_b)\mathbf k$.

Fix the following deterministic parameters:
\[
 K=80,\qquad M=100+K(1+d/2),\qquad A=80,\qquad
 P=M+A+100,\qquad B=40,
\]
and, for all sufficiently large integers $j$, put
\[
 \begin{aligned}
 r&=3^j,& b&=b_r,& T&=j^B,\\
 n&=j-\lceil P\log_3j\rceil,& \ell&=3^n,& D&=\ell j^K,\\
 h_0&=n+\lceil M\log_3j\rceil,&
 h_1&=j+\lceil140\log_3j\rceil,&
 \rho&=3^{h_0}j^A.
 \end{aligned}
\]
Thus $j/2\le n\le j$ eventually, and
\[
 \ell\asymp rj^{-P},\qquad
 3^{h_0}\asymp rj^{-180},\qquad
 \rho\asymp rj^{-100},\qquad
 3^{h_1}\asymp rj^{140}.
\]
Define the stationary fields
\[
 \mathbf k^F=\sum_{h=0}^{h_0}\mathbf j_h,\qquad
 \mathbf k^{\mathrm C}=\sum_{h=h_0+1}^{h_1}\mathbf j_h,\qquad
 Y^F=\mathcal P\mathbf k^F,\qquad Y^{\mathrm C}=\mathcal P\mathbf k^{\mathrm C}.
\]
Each sum in this display is finite. The superscripts specify the
two disjoint sets of shell indices.

\begin{lemma}\label{r7red-bridge-local-coordinates}
For $z\in\ell\mathbb Z^d$, let $w_{z,i}$ solve
\[
 \divg((\nu \mathrm I_d+\mathbf k^F)\nabla w_{z,i})=0
       \quad\text{in }B_D(z),\qquad
 w_{z,i}=x_i-z_i\quad\text{on }\partial B_D(z),
 \quad\text{for }1\le i\le d.
\]
Let $\mathsf W_z$ have columns $\nabla w_{z,i}$, put $M_z=Q_z\mathsf W_z$, and
let $\mathcal E_z=\{\|M_z-\mathrm I_d\|_{\rm op}\le1/2\}$. On
$\mathcal E_z$, set $U_z=\mathsf W_zM_z^{-1}$. Define
\[
 B_z=
 \begin{cases}
 Q_z[(\nu \mathrm I_d+\mathbf k^F)U_z-\mathbf k^F],&\text{on }\mathcal E_z,\\
 \nu \mathrm I_d,&\text{on }\mathcal E_z^c.
 \end{cases}
\]
Then $Q_zU_z=\mathrm I_d$ on $\mathcal E_z$. There is a deterministic real
number $\kappa_j$ such that $\E B_z=\kappa_j\mathrm I_d$ for every $z$.
For every finite $p\ge2$ and every $\varepsilon>0$,
\[\eqnumber{r7red-bridge-flux-moments}
 \|B_z-\overline{\mathbf s}_{n+2}\mathrm I_d\|_p\le C_{192}(p,\varepsilon)j^\varepsilon,
 \qquad |\kappa_j-b|\le C_{193}(\varepsilon)j^\varepsilon
 \quad\text{for all sufficiently large }j.
\]
Consequently $\kappa_j/b\to1$. The variables $B_z$ depend only on
the restrictions of the fields $\mathbf j_h$, $h\le h_0$, to $B_D(z)$.
For every finite collection of centres with pairwise distances greater
than $C_{194}3^{h_0}$, the corresponding matrices $B_z$ are jointly
independent.

On one probability-one event, for all sufficiently large $j$ and
all $z\in\ell\mathbb Z^d\cap B_{3rT}$, $\mathcal E_z$ holds and
\[
 \|\nabla u-U_zQ_z\nabla u\|_{\underline L^2(z+\square_{n+2})}
 \le C_{195}(\omega)j^{-60}|e_r[u]|
 \quad\text{for }u\in\A.
\]
\end{lemma}
\begin{proof}
We first give the estimates before the cutoff at $h_0$. Let $v_i$
be the affine Dirichlet solution on $B_D(z)$ for the full
coefficient, with boundary value $x_i-z_i$. The maximum principle
gives $|v_i|\le D$. Applying the large-scale Caccioppoli estimate
on a fixed cover of $B_{D/2}(z)$ gives
\[
 \|\nabla v_i\|_{\underline L^2(B_{D/2}(z))}
 \le C_{196}j^{1/4}.
\]
Here and below the ABK events are imposed at the centre $z$ and
at the finitely many translated centres in the Caccioppoli cover,
above the scale $\ell$. Their exceptional probabilities are bounded by
$C_{197}\exp(-j^\sigma/C_{197})$ for some $\sigma>0$. This follows from
\cite[(1.22), (1.31), (6.3), (6.15)]{ABK}, because
$\log\ell\asymp j$.

Apply \cite[Theorem~D, (1.33)]{ABK} on $B_{D/2}(z)$ with
$\gamma=7/8$. There is $\psi_i\in\A$ such that
\[\eqnumber{r7red-bridge-entire-approximation}
 \|\nabla(v_i-\psi_i)\|_{\underline L^2(B_s(z))}
 \le C_{198}(s/D)^{7/8}j^{1/4}
 \quad\text{for }\mathcal X(z)\le s<D/2.
\]
Theorem~B of \cite{ABK}, with $\alpha=7/16$, gives
$\|v_i-(x_i-z_i)\|_{L^\infty(B_D(z))}\le C_{199}Dj^{-7/16}$.
At $s_0=Dj^{-3/8}$, the affine projection formula and Poincar\'e's
inequality therefore yield
\[\eqnumber{r7red-bridge-intermediate-moment}
 |e_{z,s_0}[\psi_i]-e_i|
 \le C_{200}(j^{-1/16}+j^{-5/64}).
\]
Starting from \eqref{r7red-bridge-intermediate-moment}, compare slopes
from $s_0$ down to a fixed multiple of $\ell$. There are
$O(\log j)$ comparable-radius steps, each with relative error
$O(j^{-7/16})$, so their total error tends to zero. The slopes
at the final radius therefore converge to $e_i$. Integration by
parts against $\nabla\zeta_z$, followed by the flatness estimate
on that ball, gives the same limit for $Q_z\nabla\psi_i$. Hence the matrices $Q_z\nabla\psi$ and
$Q_z\nabla v$ converge to $\mathrm I_d$, and their inverses are bounded
by two for all sufficiently large $j$ on these events.
Here $\nabla v$ and $\nabla\psi$ denote the matrices with the
coordinate gradients as columns. Flatness and the comparable
slopes bound the oscillation of $\psi_i$ on a fixed multiple
of the cell by $C_{197}\ell$. The large-scale Caccioppoli estimate
then gives $\|\nabla\psi_i\|_{\underline L^2(z+\square_{n+3})}
\le C_{197}j^{1/4}$. Applying \eqref{r7red-bridge-entire-approximation} at a radius comparable to $\ell$ and restricting to $z+\square_{n+3}$ gives the same $C_{197}j^{1/4}$ bound for the local gradient norm of $v_i$.

Apply \eqref{r7red-bridge-entire-approximation} on a ball centred at $z$
that contains $z+\square_{n+3}$ and has radius comparable to $\ell$.
Since $D=\ell j^K$, restriction to this cube gives gradient error
$O(j^{1/4-7K/8})$. The inverse-matrix identity and the bounds by
two for both inverse moment matrices give the same order for
their difference. Multiplying that difference by the gradient
bound $C_{197}j^{1/4}$ yields
\[\eqnumber{r7red-bridge-normalized-comparison}
 \|\nabla v\,(Q_z\nabla v)^{-1}
       -\nabla\psi\,(Q_z\nabla\psi)^{-1}
       \|_{\underline L^2(z+\square_{n+3})}
 \le C_{201}j^{1/2-7K/8}=C_{201}j^{-139/2}.
\]
The functions $\psi_i$ form a basis of $\A/\R$. Moreover, flatness
and the affine projection formula give
$|Q_z\nabla u|\le2|e_r[u]|$ throughout $|z|\le3rT$: move from
$B_r$ to a ball containing $B_{3rT}$, change centre, and decrease
the radius to $\ell$. The number of comparable-ball comparisons
is $O(\log j)$, and their relative errors are $O(j^{-7/16})$.
The basis property gives the exact identity
$\nabla u=\nabla\psi\,(Q_z\nabla\psi)^{-1}Q_z\nabla u$ for
$u\in\A$. Multiplying \eqref{r7red-bridge-normalized-comparison} by
$Q_z\nabla u$ and using $|Q_z\nabla u|\le2|e_r[u]|$ therefore
approximates every such gradient by the locally normalized full
Dirichlet coordinates, with an error uniform in $u$.

We next remove the shells above $h_0$. Subtract their values at
$z$ from the coefficients. Constant skew matrices leave the weak
Dirichlet equation unchanged. The derivative bound in (J3) and
geometric summation give
\[
 \left\|\sup_{x\in B_D(z)}
 \left|\sum_{h>h_0}(\mathbf j_h(x)-\mathbf j_h(z))\right|\right\|_p
 \le C_{202}(p)j^{K-M}
 \quad\text{for }p\ge2.
\]
Apply the coefficient growth estimate in Lemma~\ref{r7red-helm} to $\mathbf k-\mathbf k(z)$ and its finite-shell proof to $\mathbf k^F-\mathbf k^F(z)$. Their $L^p(\Prob;L^\infty(B_D(z)))$ norms are at most $C_{203}(p)j^{3/2}$.
Testing the affine Dirichlet equation and the difference equation
therefore gives
\[
 \|\|\nabla v_i\|_{\underline L^2(B_D(z))}\|_p
 +\|\|\nabla w_{z,i}\|_{\underline L^2(B_D(z))}\|_p
 \le C_{204}(p)j^{3/2},
\]
\[\eqnumber{r7red-bridge-cutoff-comparison}
 \|\|\nabla(v_i-w_{z,i})\|
             _{\underline L^2(z+\square_{n+3})}\|_p
 \le C_{205}(p)j^{K(1+d/2)-M+3/2}
 =C_{205}(p)j^{-197/2}.
\]
By Cauchy--Schwarz, \eqref{r7red-bridge-cutoff-comparison} also controls the difference of their $Q_z$ moments.
Markov's inequality at arbitrarily large $p$ shows that
$\Prob(\mathcal E_z^c)\le C_{206}(N)j^{-N}$ for every $N$.
The inverse identity on the events where both moment matrices
are within $1/2$ of $\mathrm I_d$, combined with the gradient bounds just
proved, gives the asserted $j^{-60}$ comparison. A union bound
over the $O(j^{d(P+B)})$ cells and Borel--Cantelli make it valid
simultaneously on the indicated moving grids. All errors are
linear in $e_r[u]$, so this event is common to all $u\in\A$.

The definition bounds $M_z^{-1}$ by two whenever it is used.
Restricting the large-domain energy estimate to the cell costs
$j^{Kd/2}$. The energy test and the coefficient growth estimate
consequently give the unconditional polynomial bound
$\|B_z\|_p\le C_{207}(p)j^{3+Kd/2}$.
On the ABK events define
$U_z^{\rm full}=\nabla v\,(Q_z\nabla v)^{-1}$ and
$B_z^{\rm full}=Q_z[(\nu \mathrm I_d+\mathbf k)U_z^{\rm full}-\mathbf k]$.
For this full normalized Dirichlet solution, apply
\cite[Lemma~6.1, (6.7)]{ABK} on $z+\square_{n+2}$ and test against
$\zeta_z$. The normalized gradient bound is $C_{197}j^{1/4}$, as above.
Since $Q_z\nabla v\,(Q_z\nabla v)^{-1}=\mathrm I_d$, this gives
\[
 |B_z^{\rm full}-\overline{\mathbf s}_{n+2}\mathrm I_d|
 \le C_{208}(\alpha)j^{1/2-\alpha}
       +|Q_z\mathbf k-(\mathbf k)_{z+\square_{n+2}}|
 \quad\text{for }0<\alpha<1/2
\]
on the ABK events. Both averages in the last difference have
integral-one kernels on scale $\ell$. The finite-range bound for
shells below that scale and the derivative bound for shells above
it give uniformly bounded $L^p$ norms for this difference. The
cutoff comparison above transfers the estimate to $B_z$ with an
error smaller than $j^{-50}$ in every fixed $L^p$ on the common
good events. Indeed, use the inverse identity with the local
$j^{1/4}$ gradient bound just proved. After subtracting the
coefficient values at $z$, the difference of the two fluxes
is the sum of the coefficient times the difference of normalized
gradients and the omitted coefficient oscillation times the
full normalized gradient minus $\mathrm I_d$. The preceding cutoff
estimates bound both terms. On the complementary events, apply H\"older's inequality with
$\|B_z\|_{2p}\le C_{197}j^{3+Kd/2}$. The probability exponent can
be chosen larger than the polynomial loss in this moment bound.
Combining the contributions of these events with the preceding
estimate gives
\[
 \|B_z-\overline{\mathbf s}_{n+2}\mathrm I_d\|_p
 \le C_{209}(p,\alpha)j^{1/2-\alpha}.
\]
Taking $\alpha$ arbitrarily close to $1/2$ proves the first claimed
moment estimate.

Translation of the coefficient fields translates the entire
Dirichlet construction, including $\mathcal E_z$. Under a signed
permutation $R$, both the ball and $\zeta$ are invariant,
$M_z$ transforms by conjugation, and the cutoff condition is
unchanged. The same conjugation law therefore holds for $B_z$,
including its value $\nu \mathrm I_d$ on $\mathcal E_z^c$. By (J4),
$\E B_z$ commutes with every signed permutation matrix and is a
scalar matrix $\kappa_j\mathrm I_d$. This scalar is independent of $z$.
By \eqref{r7red-sm} and $|n-j|=O(\log j)$,
\[
 |\overline{\mathbf s}_{n+2}-b|\le C_{210}(1+\log^2j).
\]
Since $\E B_z=\kappa_j\mathrm I_d$, taking expectations in the preceding
moment estimate bounds $\kappa_j-\overline{\mathbf s}_{n+2}$. Adding the displayed
bound for $\overline{\mathbf s}_{n+2}-b$ proves the asserted estimate for $\kappa_j$. Finally, the stated dependence on the restrictions
of the fine fields follows from uniqueness of the Dirichlet
problem. Since $D/3^{h_0}\to0$, (J1)--(J2) give independence at
the claimed separation. Measurability follows from the continuity
of the Dirichlet solution in bounded coefficient perturbations,
the continuity of $Q_z$, and the Borel definition on
$\mathcal E_z^c$.
\end{proof}

\begin{lemma}\label{r7red-bridge-local-slopes}
For every $\varepsilon>0$, on one probability-one event,
\[\eqnumber{r7red-bridge-weighted-slope}
 Q_z\nabla u=e_r[u]
   -b^{-1}(Q_z-Q_r)\mathcal P\mathbf k\,e_r[u]
   +\mathcal R_{j,z}e_r[u],
 \qquad
 \sup_{z\in\ell\mathbb Z^d\cap B_{3rT}}|\mathcal R_{j,z}|
 \le C_{211}(\varepsilon,\omega)j^{-1+\varepsilon}
\]
for all sufficiently large $j$ and all $u\in\A$. The difference
of projected averages is defined by its convergent shell sum.
The event may be chosen simultaneously for every $\varepsilon>0$.
\end{lemma}
\begin{proof}
Connect the moment on $B_r$ to the moment on a concentric ball of
radius between $10rT$ and $20rT$ by successive doublings. Move its
centre to $z$, and then halve the radius until it is comparable
to $\ell$. Finally replace the ball moment by $Q_z$. This chain
has $O(\log j)$ members. Its adjacent domains have comparable
radii, lie in a fixed multiple of either domain, and their
normalization kernels belong, after rescaling, to a bounded
family of the smooth tests and translated radial Lipschitz tests
in Lemma~\ref{r7red-helm}. For the latter tests, the proof there applies
after translation; the kernel bounds are uniform for bounded
translations and ratios of radii.

For adjacent averaging kernels $Q_a,Q_b$ in a chain, put
$p_a=Q_a\nabla u$ and $p_b=Q_b\nabla u$.
By Lemma~\ref{r7red-cellerr}, these moments satisfy
\[
 p_b-p_a=-b_s^{-1}(Q_b-Q_a)\mathcal P\mathbf k\,p_a+R_{a,b}p_a,
\]
where $s$ is the radius of the ball corresponding to $Q_a$ and
$\|\mathbf1_{\mathcal G_s}R_{a,b}\|_p
\le C_{212}(p,\tau)j^{-1/2-\tau}$ for every $\tau<1/2$.
The projected difference has bounded $L^p$ norm, uniformly in
the pair, by the shell estimates in the proof of
Lemma~\ref{r7red-first-order}. The number of pairs, including every
cell, is polynomial in $j$ times $\log j$. A union bound, Markov's
inequality at arbitrarily large $p$, and the arbitrarily small
exceptional probabilities in Lemma~\ref{r7red-cellerr} consequently
give, for every fixed $\delta>0$,
\[
 \max_{a,b}|R_{a,b}|\le C_{212}(\delta,\omega)j^{-1+\delta},
 \qquad
 \max_{a,b}|(Q_b-Q_a)\mathcal P\mathbf k|
       \le C_{212}(\delta,\omega)j^\delta
\]
eventually. Applying \eqref{r7red-flat} along each chain, including the final comparison with $Q_z$, gives $|p_a|\le2|e_r[u]|$ for every averaging kernel in the chain. The displayed first-order formulas then give
$|p_a-e_r[u]|\le C_{212}j^{-1/2+2\delta}|e_r[u]|$.
Replace $p_a$ on the right of each formula by $e_r[u]$.
The resulting total error is bounded by
$C_{212}j^{-1+4\delta}|e_r[u]|$. Also
$|b_s^{-1}-b^{-1}|\le C_{212}j^{-3/2}\log j$, since
$|\log s-\log r|=O(\log j)$. After replacing every $b_s^{-1}$
by $b^{-1}$, the projected differences telescope exactly.
Taking $\delta<\varepsilon/5$ proves the claim. Intersecting the
events for positive rational $\varepsilon$ proves the final
assertion.
\end{proof}

\begin{lemma}\label{r7red-bridge-weighted-sums}
Let $H$ be a deterministic matrix field satisfying
\[
 \int_{\R^d}H=0,\qquad
 |H(y)|+|\nabla H(y)|\le C_{213}(1+|y|)^{-d-1}
 \quad\text{for almost every }y\in\R^d.
\]
Choose $\chi\in C_c^\infty(B_2)$ equal to one on $B_1$, put
$H_T(y)=\chi(y/T)H(y)$, and define
\[
 W_z=r^{-d}\int_{\R^d}\zeta_z(x)H_T(x/r)\,dx,
 \qquad \mathsf C_z=B_z-\kappa_j\mathrm I_d,
 \qquad Z_z=(Q_z-Q_r)\mathcal P\mathbf k.
\]
For every fixed $p\ge2$,
\[
 \left\|\sum_zW_z^{\mathsf T}\mathsf C_z\right\|_p
 +\left\|\sum_zW_z^{\mathsf T}\mathsf C_zZ_z\right\|_p
 \le C_{214}(p)j^{-20}.
\]
The sums are over the finitely many cells meeting $B_{2rT}$.
Moreover, with $\overline{\mathbf k}_z=(Q_z-Q_r)\mathbf k$,
\[
 \left\|\sum_zW_z^{\mathsf T}\overline{\mathbf k}_zZ_z
   -\int_{\R^d}H(y)^{\mathsf T}
      \big(\mathbf k^{\mathrm C}(ry)-Q_r\mathbf k^{\mathrm C}\big)
      \big(Y^{\mathrm C}(ry)-Q_rY^{\mathrm C}\big)\,dy\right\|_p
 \le C_{215}(p)j^{-20}.
\]
\end{lemma}
\begin{proof}
By the partition identity and Jensen's inequality, the weights satisfy
\[
 \sum_zW_z=\int H_T,\qquad
 \left|\sum_zW_z\right|\le C_{216}T^{-1},\qquad
 \sum_z|W_z|\le C_{216},\qquad
 \sum_z|W_z|^2\le C_{216}(\ell/r)^d.
\]
If centred variables $X_z$ depend on restrictions of the fine
fields to balls of radius at most $R_0\ge3^{h_0}$, a colouring
of the lattice into $C_{217}(R_0/\ell)^d$ classes gives independence
within each class. Symmetrization and the Khintchine inequality,
followed by Cauchy--Schwarz over the colours, give
\[\eqnumber{r7red-bridge-coloured-average}
 \left\|\sum_zW_z^{\mathsf T}X_z\right\|_p
 \le C_{218}(p)(R_0/\ell)^{d/2}
       \sup_z\|X_z\|_p\left(\sum_z|W_z|^2\right)^{1/2}.
\]
If an additional factor $A_z$ is measurable with respect to the
shells of indices larger than $h_0$, condition on those shells
first. The same argument gives
\[
 \left\|\sum_zW_z^{\mathsf T}X_zA_z\right\|_p
 \le C_{219}(p)(R_0/r)^{d/2}
       \sup_z\|X_z\|_{2p}\sup_z\|A_z\|_{2p}.
\]
The order of the two matrix factors can be reversed in this
inequality. These estimates use centring under the original
law; independence of the fine and coarse shell families retains
that centring after conditioning.

We record the required projected-field bounds. Finite-range
colouring against an $L^2$ averaging kernel gives
\[
 \|Q_r\mathbf k^F\|_p+\|Q_rY^F\|_p
 \le C_{220}(p)(3^{h_0}/r)^{d/2}
 \le C_{221}(p)j^{-90d}.
\]
At scale $\ell$, the contributions below $n$ are geometrically
summable. There are $O(\log j)$ remaining fine shells. Their
independence and uniformly bounded moments of every finite order therefore
give
\[
 \sup_z\big(\|Q_z\mathbf k^F\|_p+\|Q_zY^F\|_p\big)
 \le C_{222}(p)\sqrt{\log j}.
\]
The same shell argument, with subtraction of the average at
radius $r$ for shells above $j$, gives
\[
 \sup_{|z|\le3rT}
 \left(\|(Q_z-Q_r)\sum_{h>h_0}\mathbf j_h\|_p
       +\|(Q_z-Q_r)\sum_{h>h_0}\mathcal P\mathbf j_h\|_p\right)
 \le C_{223}(p)\sqrt{\log j}.
\]
For shells above $h_1$, the derivative bound and geometric
summation improve this to $C_{224}(p)j^{-100}$. All these
differences converge in $L^p$.

To localize $Q_zY^F$, transfer $\mathcal P$ to the smooth
averaging kernel $\ell^{-d}\zeta_z$. Its matrix kernel is smooth
and is bounded by $C_{217}|x-z|^{-d}$ for $|x-z|\ge C_{217}(d)\ell$.
Truncate this deterministic kernel outside $B_\rho(z)$.
The discarded kernel has $L^2$ norm at most $C_{217}\rho^{-d/2}$.
For each shell of index $h\le h_0$, finite-range colouring bounds its
contribution in $L^p$ by $C_{217}(p)(3^h/\rho)^{d/2}$. Sum this geometric
bound over $h\le h_0$ to obtain a variable $G_z$, measurable with
respect to the fine fields in $B_{2\rho}(z)$, such that
\[\eqnumber{r7red-bridge-projection-localization}
 \E G_z=0,\qquad
 \sup_z\|Q_zY^F-G_z\|_p
       \le C_{225}(p)j^{-40d},\qquad
 \sup_z\|G_z\|_p\le C_{226}(p)\sqrt{\log j}.
\]
The truncated deterministic kernel defines an ordinary local
integral and is covariant under translations. Pairings with the
full kernel are defined by convergence in $L^p$; the stationary
spectral isometry identifies them with $Q_zY^F$. The construction
therefore preserves the common translation law of the pairs
$(B_z,G_z)$ and $(Q_z\mathbf k^F,G_z)$.

Apply \eqref{r7red-bridge-coloured-average} to the centred matrices
$\mathsf C_z$ with $R_0=C_{217}3^{h_0}$. Lemma~\ref{r7red-bridge-local-coordinates}
supplies their dependence range and every fixed subpolynomial
moment bound. Since $(3^{h_0}/r)^{d/2}\le C_{217}j^{-90d}$,
the resulting bound for $\sum_zW_z^{\mathsf T}\mathsf C_z$ proves the
first estimate in the statement. For $\mathsf C_zZ_z$, write $Z_z$ as the sum of $G_z$, $-Q_rY^F$, $Q_zY^F-G_z$, and $(Q_z-Q_r)\sum_{h>h_0}\mathcal P\mathbf j_h$. The product $\mathsf C_zG_z$ has a common
mean matrix independent of $z$. Its centred part has dependence
range $C_{217}\rho$, so its weighted sum is bounded by
$C_{217}(p)j^{-50d+1}$, using a fixed moment bound $\|\mathsf C_z\|_{2p}\le C_{217}j$.
Its mean contributes at most $C_{217}(p)j\sqrt{\log j}\,T^{-1}$.
The tail and the constant are bounded by H\"older's inequality
and the displayed small estimates. For the coarse difference,
condition on the coarse shells and use $\E \mathsf C_z=0$ and the
conditional weighted estimate. Since $d\ge2$, every bound is
at most $C_{217}(p)j^{-20}$. This proves the second estimate.

It remains to expand $\overline{\mathbf k}_zZ_z$. Write
\[
 f_z=Q_z\mathbf k^F,\quad g_z=Q_zY^F,\quad
 f_0=Q_r\mathbf k^F,\quad g_0=Q_rY^F,
\]
and put $c_z=(Q_z-Q_r)\sum_{h>h_0}\mathbf j_h$ and
$p_z=(Q_z-Q_r)\sum_{h>h_0}\mathcal P\mathbf j_h$, with both sums understood in $L^p$. Then
\[\eqnumber{r7red-bridge-product-expansion}
 \overline{\mathbf k}_zZ_z=(f_z-f_0+c_z)(g_z-g_0+p_z).
\]
For each term containing $f_0$ or $g_0$, H\"older's inequality,
$\sum_z|W_z|\le C_{216}$ and the preceding bounds for these
constants give an $L^p$ norm smaller than $j^{-20}$ for its
weighted sum. For $f_zg_z$,
replace $g_z$ by $G_z$. The error is controlled by the projection
tail. The product $f_zG_z$ has a common spatially constant mean,
and its centred part has dependence range $C_{217}\rho$. By \eqref{r7red-bridge-coloured-average} and $\sum_zW_z=O(T^{-1})$, we control
both parts. For $f_zp_z$ and $c_zG_z$, condition on the coarse shells.
The fine factors $f_z$ and $G_z$ are centred under this conditioning,
so the conditional form of \eqref{r7red-bridge-coloured-average} applies.
The weighted expansion therefore differs from the weighted sum
of $c_zp_z$ by at most $C_{217}(p)j^{-20}$ in $L^p$.

Replace the coarse differences by those formed from $\mathbf k^{\mathrm C},Y^{\mathrm C}$.
The discarded upper tail costs $C_{217}(p)j^{-100}\sqrt{\log j}$.
The derivative estimates for the projected shells and for the
shells themselves give
\[
 \sup_z\sup_{x\in\operatorname{supp}\zeta_z}
 \big(\|Q_z\mathbf k^{\mathrm C}-\mathbf k^{\mathrm C}(x)\|_p
      +\|Q_zY^{\mathrm C}-Y^{\mathrm C}(x)\|_p\big)
 \le C_{227}(p)\ell3^{-h_0}\le C_{228}(p)j^{-M}.
\]
Use this estimate and the definition of $W_z$ to replace the
weighted sum by the integral against $H_T$. The exact partition
identity removes the cell sum. Finally
$\|H-H_T\|_{L^1}\le C_{217} T^{-1}$ and the two finite-shell factors
have $L^{2p}$ norms bounded by $C_{217}(p)\sqrt{\log j}$. Replacing
$H_T$ by $H$ thus costs $C_{217}(p)T^{-1}\log j$. This proves the last
assertion.
\end{proof}

For $1\le i\le d$, put
\[
 H_i=\mathcal P[(\varpi_3-\varpi)e_i],
\]
and let $H$ have columns $H_i$. By Lemma~\ref{r7red-helm}, $H$ has
integral zero and satisfies the bounds in
Lemma~\ref{r7red-bridge-weighted-sums}. In fact $H$ is supported in
$B_3$. Indeed, $\varpi_3-\varpi$ is radial and has integral zero, so the
radial derivative of its Newton potential vanishes outside
$B_3$. Hence its Hessian, which is $H$, vanishes there as well.
In particular $H_T=H$ and $\sum_zW_z=0$ in this application.
In unit-radius variables define
\[
 K_j(y)=\mathbf k^{\mathrm C}(ry),\qquad F_j(y)=(\mathcal P\mathbf k^{\mathrm C})(ry),\qquad
 D_j^{\mathrm C}=\int_{\R^d}(\varpi_3-\varpi)(y)F_j(y)\,dy,
\]
\[\eqnumber{r7red-bridge-quadratic-definition}
 N_j=\int_{\R^d}H(y)^{\mathsf T}
          K_j(y)\big(F_j(y)-Q_1F_j\big)\,dy.
\]
All the integrals converge in every finite $L^p(\Prob)$.

\begin{lemma}\label{r7red-bridge-quadratic-centering}
The matrices $N_j$ and $D_j^{\mathrm C}$ depend only on the shells with
$h_0<h\le h_1$. They satisfy
\[
 \E N_j=0,\qquad \E D_j^{\mathrm C}=0,\qquad
 \|D_j^{\mathrm C}\|_p\le C_{229}(p),\qquad
 \|N_j\|_p\le C_{230}(p)\log j
 \quad\text{for }p\ge2.
\]
Moreover,
\[
 \int_{\R^d}H(y)^{\mathsf T}(Q_1K_j)
                 \big(F_j(y)-Q_1F_j\big)\,dy=0
 \quad\text{almost surely}.
\]
\end{lemma}
\begin{proof}
The finite shell sum has $O(\log j)$ terms. Independence and
the uniform pointwise moments of a shell and its stationary
projection give $C_{231}(p)\sqrt{\log j}$ bounds for $K_j,F_j$ and
$Q_1F_j$. H\"older's inequality and $H\in L^1$ yield the bound
for $N_j$. For $D_j^{\mathrm C}$, the fine and coarse shell estimates in
the proof of \eqref{r7red-browntelescope} are geometrically summable,
which gives a bound independent of the length of the retained
interval.

By stationarity, $\E[K_j(y)F_j(y)]$ is a constant matrix. Its
integral against $H^{\mathsf T}$ is zero. Self-adjointness of
$\mathcal P$ gives
\[
 \int H(y)^{\mathsf T}K_j(y)\,dy=D_j^{\mathrm C}.
\]
The projected-skew product identity in
Lemma~\ref{r7red-r2-projected-products} gives
$\E[D_j^{\mathrm C}(Q_1F_j)]=0$. Thus $\E N_j=0$.
The linear centring of $D_j^{\mathrm C}$ follows directly from (J4).

Each column of $H$ and each column of $F_j$ is a gradient. For
a fixed constant skew matrix $J$, their pairing satisfies
$\int H^{\mathsf T}JF_j=0$. One way to verify this is to
truncate the stationary projection to frequency annuli and use
$\Pi_\xi J\Pi_\xi=0$; the test kernel is square integrable and
the spectral fields have finite second moments, so the
truncations pass in $L^2$. The resulting equality holds
simultaneously for a basis of constant skew matrices, hence for
the random skew matrix $Q_1K_j$ as well. The constant term
containing $Q_1F_j$ vanishes because $\int H=0$. This proves the
last assertion.
\end{proof}

\begin{proposition}\label{r7red-bridge-second-order}
Let $D_j=(Q_{3r}-Q_r)\mathcal P\mathbf k$ and let
$L_j=P_{j,j+1}$. On one probability-one event,
\[\eqnumber{r7red-bridge-slope-expansion}
 L_j=\mathrm I_d-\kappa_j^{-1}D_j
       +(\kappa_jb)^{-1}N_j+R_j,
 \qquad |R_j|\le C_{232}(\varepsilon,\omega)j^{-3/2+\varepsilon}
\]
for every $\varepsilon>0$ and all sufficiently large $j$.
In particular, there are centred matrices $K_j^{(2)}$, each
depending only on shells in an interval of $O(\log j)$ indices
around $j$, such that
\[
 L_j=\mathrm I_d-b^{-1}D_j+j^{-1}K_j^{(2)}+\widetilde R_j,
 \qquad
 \|K_j^{(2)}\|_p\le C_{233}(p,\varepsilon)j^\varepsilon,
 \qquad
 |\widetilde R_j|\le C_{234}(\varepsilon,\omega)
                         j^{-3/2+\varepsilon}.
\]
The bounds hold for every finite $p\ge2$ and every
$\varepsilon>0$.
\end{proposition}
\begin{proof}
Let $u=\phi_{e,r}$, so $Q_r\nabla u=e$, and write
$e_z=Q_z\nabla u$. Each column of $H$ is the gradient of a
compactly supported potential. The weak equation therefore
gives $\int H^{\mathsf T}\mathbf a(r\,\cdot)\nabla u(r\,\cdot)=0$.
Also $(\varpi_3-\varpi)\mathrm I_d-H$ is compactly supported and columnwise
divergence-free. Integration by parts and the affine projection
formula imply $\int H^{\mathsf T}\nabla u(r\,\cdot)=(L_j-\mathrm I_d)e$.
Finally self-adjointness of $\mathcal P$ gives
$\int H^{\mathsf T}\mathbf k(r\,\cdot)=D_j$: apply it first to a finite
shell sum, then pass to the convergent pinned sums. These three
identities give
\[\eqnumber{r7red-bridge-exact-identity}
 [\kappa_j(L_j-\mathrm I_d)+D_j]e
 =-\int_{\R^d}H(y)^{\mathsf T}
     [(\mathbf a(ry)-\kappa_j\mathrm I_d)\nabla u(ry)-\mathbf k(ry)e]\,dy.
\]
Choose the representative of $\mathbf k$ for which $Q_r\mathbf k=0$.
This means $\mathbf k=\sum_h(\mathbf j_h-Q_r\mathbf j_h)$ and uses convergent shell
differences. Constant skew matrices contribute zero to the
identity by Lemma~\ref{r7red-helm}. Since $H$ is supported in $B_3$,
the integral is already restricted to that fixed ball.

Insert the partition $\zeta_z$ and use the exact weights $W_z$
of Lemma~\ref{r7red-bridge-weighted-sums}. Replacing $H_T(x/r)$ on
a cell by its $\zeta_z$ average costs at most
$C_{235}(\omega)(\ell/r)j^3|e|$, by the coefficient growth bound and
the large-scale Caccioppoli estimate. This is smaller than
$j^{-30}|e|$. On every retained cell, replace $\nabla u$ by
$U_ze_z$ using Lemma~\ref{r7red-bridge-local-coordinates}. The error
is at most $C_{235}(\omega)j^{-50}|e|$ after multiplication by the
coefficient. The fields with indices larger than $h_0$ vary
by at most $O_{L^p}(j^{-M})$ across a cell. Since $Q_zU_z=\mathrm I_d$,
freezing them in their product with $U_z$ gives an additional
error smaller than $j^{-30}|e|$ almost surely, after a union
bound and Borel--Cantelli. To make the algebra explicit, put
$\widehat{\mathbf k}=\mathbf k-\mathbf k^F$ in the representative $Q_r\mathbf k=0$. Then
\[
 \begin{aligned}
 Q_z[(\mathbf a-\kappa_j\mathrm I_d)U_ze_z-\mathbf ke]
 ={}&\mathsf C_ze_z+(Q_z\mathbf k)(e_z-e)\\
 &+Q_z[(\widehat{\mathbf k}-Q_z\widehat{\mathbf k})U_z]e_z.
 \end{aligned}
\]
The final term contains only oscillations of shells above
$h_0$ and has the small bound just stated. The local
$j^{1/4}$ gradient estimate for $U_z$ follows from the full
coordinate estimate and the cutoff comparison in
Lemma~\ref{r7red-bridge-local-coordinates}. The integral on the right of \eqref{r7red-bridge-exact-identity}, before its minus sign, is therefore
\[\eqnumber{r7red-bridge-cell-flux}
 \sum_zW_z^{\mathsf T}
       [\mathsf C_ze_z+\overline{\mathbf k}_z(e_z-e)]
       +O_\omega(j^{-30})|e|.
\]
This formula retains both the fine and the coarse contributions
to $\overline{\mathbf k}_z=(Q_z-Q_r)\mathbf k$.

By Lemma~\ref{r7red-bridge-local-slopes},
$e_z=e-b^{-1}Z_ze+O_\omega(j^{-1+\delta})|e|$
uniformly over the cells, for every $\delta>0$.
The moment bounds in Lemma~\ref{r7red-bridge-local-coordinates} and
the shell-average bounds in Lemma~\ref{r7red-bridge-weighted-sums},
followed by a union bound at a sufficiently high moment, give
\[
 \sup_{z\in\ell\mathbb Z^d\cap B_{3rT}}
       (|\mathsf C_z|+|\overline{\mathbf k}_z|)
 \le C_{235}(\delta,\omega)j^\delta
\]
eventually. Substitute this expression for $e_z$ into
\eqref{r7red-bridge-cell-flux}. The bounds on $\mathsf C_z$ and $\overline{\mathbf k}_z$,
together with $\sum_z|W_z|\le C_{216}$, give the following
expression for that integral:
\[
 \left[\sum_zW_z^{\mathsf T}\mathsf C_z
       -b^{-1}\sum_zW_z^{\mathsf T}\mathsf C_zZ_z
       -b^{-1}\sum_zW_z^{\mathsf T}\overline{\mathbf k}_zZ_z\right]e
       +O_\omega(j^{-1+3\delta})|e|.
\]
Lemma~\ref{r7red-bridge-weighted-sums}, Markov's inequality at
arbitrarily high moments, and Borel--Cantelli identify the
bracket as
\[
 -b^{-1}\int H^{\mathsf T}
       (K_j-Q_1K_j)(F_j-Q_1F_j)
       +O_\omega(j^{-10}).
\]
By Lemma~\ref{r7red-bridge-quadratic-centering}, this equals
$-b^{-1}N_j+O_\omega(j^{-10})$. Substitution into \eqref{r7red-bridge-exact-identity} gives
\[
 \kappa_j(L_j-\mathrm I_d)+D_j
       =b^{-1}N_j+O_\omega(j^{-1+3\delta}).
\]
The first assertion follows after division by $\kappa_j\asymp
j^{1/2}$ and a decrease of $\delta$.

The shell estimates give
$\|D_j-D_j^{\mathrm C}\|_p\le C_{235}(p)j^{-80}$ for every fixed $p$.
Define explicitly
\[\eqnumber{r7red-bridge-centred-correction}
 K_j^{(2)}
   =j(b^{-1}-\kappa_j^{-1})D_j^{\mathrm C}
       +j(\kappa_jb)^{-1}N_j.
\]
Its mean is zero by Lemma~\ref{r7red-bridge-quadratic-centering}.
Its shell dependence is precisely $h_0<h\le h_1$, an interval
of $O(\log j)$ indices around $j$. By
Lemma~\ref{r7red-bridge-local-coordinates},
$j|b^{-1}-\kappa_j^{-1}|\le C_{235}(\varepsilon) j^\varepsilon$
and $j/(\kappa_jb)\le C_{235}$. The moment estimates in
Lemma~\ref{r7red-bridge-quadratic-centering} therefore give the
asserted bound on $K_j^{(2)}$. Replacing $D_j^{\mathrm C}$ by $D_j$ in
the corresponding linear correction costs $O_\omega(j^{-79})$, by its displayed $L^p$ bound and Borel--Cantelli.
This proves the final expansion on a common probability-one
event. Intersecting over a countable sequence
$\varepsilon\downarrow0$ completes the proof.
\end{proof}

\subsection{The slope coordinate correction}

\begin{lemma}\label{r7red-r2-coordinate-product}
Under (J1)--(J5), the actual slope matrices $L_j=P_{j,j+1}$ admit
matrices $G_j\to \mathrm I_d$ almost surely such that
\[\eqnumber{r7red-r2-actual-local-expansion}
 G_{j+1}L_jG_j^{-1}
 =\mathrm I_d+c_jT_j+j^{-1}\mathcal K_j+\mathcal R_j
 \quad\text{for all sufficiently large integers }j.
\]
Here $c_j=(2c_*j\log3)^{-1/2}$,
$\E\mathcal K_j=0$, and $\mathcal K_j$ is measurable with
respect to the shells with $|h-j|\le C_{236}\log(j+2)$.
For every $p\ge2$ and every $\varepsilon>0$,
\[
 \|\mathcal K_j\|_p\le C_{237}(p,\varepsilon)j^\varepsilon,
 \qquad
 |\mathcal R_j|\le C_{238}(\omega,\varepsilon)j^{-3/2+\varepsilon}
 \quad\text{for all sufficiently large integers }j.
\]
The event is common to all these parameters.
\end{lemma}
\begin{proof}
Retain $E_j$ from \eqref{r7red-browntelescope} and put
$A_j=T_j+E_j-E_{j+1}$ and $G_j=\mathrm I_d+c_jE_j$.
The uniform moments of $E_j$ imply $G_j\to \mathrm I_d$ almost surely,
by Markov's inequality with arbitrarily high moments. Thus $G_j$
is eventually invertible. Proposition~\ref{r7red-bridge-second-order}
and \eqref{r7red-browntelescope} give
\[
 L_j=\mathrm I_d+c_jA_j+j^{-1}K_j^{(2)}+R_j,
 \qquad R_j=O_\omega(j^{-3/2+\varepsilon})
 \quad\text{for every }\varepsilon>0.
\]
Expanding $G_{j+1}L_j$ and $(\mathrm I_d+c_jT_j)G_j$ and subtracting gives the exact relation
\[\eqnumber{r7red-r2-gauge-algebra}
 \begin{aligned}
 G_{j+1}L_j-(\mathrm I_d+c_jT_j)G_j
 ={}&(c_{j+1}-c_j)E_{j+1}
       +c_{j+1}c_jE_{j+1}A_j-c_j^2T_jE_j\\
    &+j^{-1}(\mathrm I_d+c_{j+1}E_{j+1})K_j^{(2)}
       +(\mathrm I_d+c_{j+1}E_{j+1})R_j.
 \end{aligned}
\]
All of $T_j,E_j,E_{j+1},K_j^{(2)}$ are
$O_\omega(j^\varepsilon)$ for every $\varepsilon>0$.
Since $c_{j+1}-c_j=O(j^{-3/2})$, multiplication by
$G_j^{-1}=\mathrm I_d+O_\omega(j^{-1/2+\varepsilon})$ in
\eqref{r7red-r2-gauge-algebra} yields
\[
 G_{j+1}L_jG_j^{-1}
 =\mathrm I_d+c_jT_j+j^{-1}K_j^{(2)}
  +c_j^2(E_{j+1}A_j-T_jE_j)
  +O_\omega(j^{-3/2+\varepsilon})
 \quad\text{for every }\varepsilon>0.
\]

In the series defining $E_j$, retain only indices satisfying
$|h-j|\le\lceil C_{239}\log(j+2)\rceil$, and denote the result
by $\widehat E_j$. The geometric estimates in the proof of
\eqref{r7red-browntelescope} allow a fixed $C_{239}$ for which
\[
 \|E_j-\widehat E_j\|_p\le C_{240}(p)j^{-100}
 \quad\text{for }p\ge2,\ j\ge1.
\]
Replacing $E_j,E_{j+1}$ by these finite sums in the quadratic
term therefore changes the remainder by
$O_\omega(j^{-3/2+\varepsilon})$. Define
\[
 \mathcal K_j=K_j^{(2)}
  +\frac{\widehat E_{j+1}
       (T_j+\widehat E_j-\widehat E_{j+1})-T_j\widehat E_j}
       {2c_*\log3}.
\]
The matrix $\mathcal K_j$ depends only on the stated logarithmic interval
of shell indices. H\"older's inequality, the uniform moments of $T_j,E_j$,
and the bounds for $K_j^{(2)}$ in Proposition~\ref{r7red-bridge-second-order}
give its moment bounds. Each factor in the displayed products is a centred
linear average of projected skew fields. By
Lemma~\ref{r7red-r2-projected-products}, each product has expectation zero.
Together with $\E K_j^{(2)}=0$, this proves
$\E\mathcal K_j=0$ and completes the proof.
\end{proof}

For every sufficiently large $m$, define
\[
 I_m:\A/\R\to\R^d,
 \qquad I_m[u]=G_m e_{3^m}[u].
\]
By the moment isomorphism and $G_m\to\mathrm I_d$, these are
isomorphisms. Lemma~\ref{r7red-r2-coordinate-product} gives
\[
 I_{m+1}=F_m I_m,\qquad
 F_m=\mathrm I_d+(2\mu m)^{-1/2}T_m+m^{-1}\mathcal K_m+\mathcal R_m,
 \qquad \mu=c_*\log3.
\]
Together with Lemmas~\ref{r7red-r2-shell-moments} and
\ref{r7red-r4-covariance-classification}, this verifies the exact shell
product assumptions used below. At indices with $a_j=0$, one has
$T_j=0$ almost surely, and the covariance parameter may be assigned
any value in $[0,1/2]$.
For the original equation the energy comparison is uniform over
nonconstant solutions, and Lemma~\ref{r7red-energy-scale-comparison}
fills every interval $[3^m,3^{m+1})$. All these assertions hold on
one probability-one event. This event is independent of any
subsequent measurable selection of solutions.

\subsection{Localization of the terminal critical gradient}

Recall that $\mathcal G_R=b_R(U_R-\mathrm I_d)$ for $R>1$.
For $s>0$, give $\mathsf X_s=H^{-s}_{\mathrm{loc}}
(\R^d;\R^{d\times d})$ the bounded metric
\[
 d_s(U,V)=\sum_{q\geq1}2^{-q}
       \min\{1,\|\chi_q(U-V)\|_{H^{-s}(\R^d)}\},
\]
where $\chi_q$ are smooth compact cutoffs equal to one on $B_q$.
For $R\geq3$, let $m(R)=\lfloor\log_3R\rfloor$, and denote by
$Z_R^{[L]}$ the pinned projected stream with only the shell indices
$|j-m(R)|\leq L$ retained.

\begin{lemma}\label{r7red-gradient-localization}
For every smooth compact cutoff $\chi$ and every $s>0$, there are
$C_3>0$ and ${C_1}<\infty$ such that
\[
 \E\|\chi(Z_R-Z_R^{[L]})\|_{H^{-s}}
       \leq {C_1}e^{-C_3L},\qquad R\geq3,\quad L\geq2.
\]
Consequently, with $L_m=\lceil\log(m+2)\rceil$,
\[
 \E d_s\big(\mathcal G_R,-Z_R^{[L_{m(R)}]}\big)\to0
 \quad\text{as }R\to\infty.
\]
The approximating variable depends only on the original shells in
the displayed window. The assertion holds along every deterministic
choice of the terminal radius, including a varying phase in $[1,3)$.
\end{lemma}
\begin{proof}
For a compact smooth vector test $g$, put $h=\mathcal P\pi g$.
The projected shell pairing equals
$\int\mathbf j_j(Ry)e\cdot h(y)\,dy$. If $l=3^j/R<1$,
finite-range coloring bounds its $L^2(\Prob)$ norm by
${C_1}l^{d/2}\|h\|_2$. If $l\geq1$, use $\int h=0$ and subtract
the field at the origin. The shell derivative bound and
$|h(y)|\leq D_g(1+|y|)^{-d-1}$ give
\[
 \left\|\int\mathbf j_j(Ry)e\cdot h(y)\,dy\right\|_2
 \leq {C_1}D_g\int\min\{1,|y|/l\}(1+|y|)^{-d-1}\,dy
 \leq {C_1}D_g(1+\log l)/l
\]
for $|e|\leq1$. Summing the two geometric tails outside
$|j-m(R)|\leq L$ gives an exponential bound for each test,
uniformly in $1\leq R/3^{m(R)}<3$.
For the Fourier tests $\chi(y)e^{\mathrm ik\cdot y}e_i$ on
a cube containing the support of $\chi$, Lemma~\ref{r7red-helm} gives
$D_g\leq {C_1}(1+|k|)^J$ for an integer $J>d/2+1$.
Choose $S>\max\{s,J+d/2\}$. Summing the squared Fourier bounds with this exponent gives the same exponential estimate in local $H^{-S}$ mean square.
Lemma~\ref{r7red-pinbounds} gives uniform local $H^{-a}$ second
moments, for every $a>0$, also for arbitrary shell subsums;
its proof sums positive bounds and so applies unchanged to a
subsum. Interpolate with $0<a<s<S$ to obtain the stated
$H^{-s}$ first-moment bound.

Apply the estimate to each $\chi_q$. Dominated convergence of
the summable metric series gives
$\E d_s(Z_R,Z_R^{[L_{m(R)}]})\to0$. Theorem~\ref{r7red-universal}
gives $\mathcal G_R+Z_R\to0$ almost surely through all real
radii. Since $d_s$ is bounded, this convergence also holds in
expected metric distance. The triangle inequality proves the
claim. Each stationary projection is a measurable function of
its own shell; spatial projection introduces no additional
shell indices.
\end{proof}

\section{Gradient limits and local energy}
\label{merge-gradient-section}

The critical comparison in Theorem~\ref{r7red-universal} reduces the
gradient laws to the projected stream. We first describe all such laws
and their dependence on the observation radius. The final subsections
record the associated slope windows and energy concentration.

\subsection{Limits of the rescaled gradient}

Equation~\eqref{r7red-criticaleq} compares two fields constructed from the same drift realization. Taking the columnwise divergence of the projected field relates its law to that of the rescaled drift.

Set $\mathbf f_r=r \mathbf f(r\,\cdot)$ for $r>0$.
\begin{corollary}\label{driftcrit}
Fix $s>0$ and a deterministic sequence $r_n\to\infty$. The laws of $b_{r_n}(U_{r_n}-\mathrm I_d)$ converge in $H^{-s}_{\rm loc}$ if and only if, for every integer $N\ge1$ and every $g_1,\ldots,g_N\in C_c^\infty(\R^d;\R^d)$, the joint laws of $(\langle \mathbf f_{r_n},g_j\rangle)_{j=1}^N$ converge. If the limiting law of the normalised gradients is that of $-Z$, the limiting drift law is that of the columnwise divergence of $Z$.

\end{corollary}

Put $X_s=H^{-s}_{\rm loc}(\R^d;\R^{d\times d})$ for $s>0$. For $T>0$, consider the two probability measures on $X_s$ given by
\[
 \mu_T=\frac1T\int_0^T\delta_{b_{e^t}(U_{e^t}-\mathrm I_d)}\,dt,
 \qquad \overline\mu_T=\frac1T\int_0^T\mathcal L(-Z_{e^t})\,dt
 \quad\text{for }T>0 .
\]
Here $\mathcal L$ denotes law and $\delta_w$ is the unit mass at $w$. Set both integrands equal to $\delta_0$ at $t=0$. The measure $\mu_T$ averages the observed fluctuations in one environment. To sample $\overline\mu_T$, take $V$ uniform on $[0,1]$ independently of the environment and evaluate $-Z_{e^{TV}}$.

\begin{corollary}\label{empirical}
For each $s>0$ and any bounded metric inducing the topology of $X_s$, the bounded-Lipschitz distance between $\mu_T$ and $\overline\mu_T$ tends to zero almost surely as $T\to\infty$. Along any sequence tending to infinity, the measures $\overline\mu_T$ converge weakly if and only if the joint laws of $\mathbf f_{e^{TV}}$ on each finite family of test functions converge. In particular, an ordinary limit law for the coordinate fluctuations is also their almost-sure logarithmic average in a single environment.
\end{corollary}

\subsection*{All limiting laws for general independent shells}

Let $\mathfrak{so}(d)=\{A\in\R^{d\times d}:A^{\mathsf T}=-A\}$ and
give $\mathcal C=C^1_{\rm loc}(\R^d;\mathfrak{so}(d))$ its usual
topology of local uniform convergence of the field and its first
derivatives. For each integer $n\ge0$, put
\[
 \mathsf P_n=\mathcal L(\mathbf j_n(3^n\,\cdot)),
\]
and extend this sequence by $\mathsf P_n=\mathsf P_0$ for $n<0$.
Let $\mathcal K$ be the closure of $\{\mathsf P_n:n\ge0\}$ in the
weak topology of probability measures on $\mathcal C$.
For integers $m\ge0$, define
\[
 \mathbf P^{(m)}=(\mathsf P_{m+h})_{h\in\mathbb Z},\qquad
 \mathcal H=\bigcap_{M\ge0}
 \overline{\{\mathbf P^{(m)}:m\ge M\}}\subset\mathcal K^{\mathbb Z},
\]
where $M$ is an integer and the closures use the product topology.
For $\mathbf P=(\mathsf P_h)_{h\in\mathbb Z}$, set
$(\mathsf S\mathbf P)_h=\mathsf P_{h+1}$.

For $\mathbf P\in\mathcal K^{\mathbb Z}$, take independent fields
$J_h$ with laws $\mathsf P_h$, and define
\[
 A_h^{\mathbf P}=
 \mathcal P(J_h(3^{-h}\,\cdot))-
 Q\mathcal P(J_h(3^{-h}\,\cdot))
 \quad\text{for }h\in\mathbb Z .
\]
The projection acts on each column. Lemma~\ref{profileprojection}
below defines
\[
 Z_{\mathbf P}=\sum_{h\in\mathbb Z}A_h^{\mathbf P},\qquad
 \mathfrak m_{\mathbf P,\rho}=\mathcal L(-L_\rho Z_{\mathbf P})
 \quad\text{for }\rho>0 .
\]
Here $L_\rho$ is the dilation followed by subtraction of the
$\varpi$-average, defined in Section~\ref{r7red-reduction}.
Let $\mathrm i$ denote the imaginary unit. For $\varphi\in C_c^\infty(\R^d;\R^d)$, define
\[\eqnumber{profilecharacteristic}
 \Xi_{\mathbf P,\rho}(\varphi)=
 \prod_{h\in\mathbb Z}\int_{\mathcal C}
 \exp\left(-\mathrm i\int_{\R^d}
 J(3^{-h}\rho x):\nabla\varphi(x)\,dx\right)\,d\mathsf P_h(J).
\]
The product is taken over increasing finite intervals of integers.
The summable second-moment bounds in
Lemma~\ref{profileprojection} imply its convergence.

\begin{theorem}\label{generalprofiles}
Under the standing assumptions, for every $s>0$ the set of all
subsequential limits of the laws of $b_r(U_r-\mathrm I_d)$ in
$H^{-s}_{\rm loc}$ is exactly
\[
 \{\mathfrak m_{\mathbf P,\rho}:
               \mathbf P\in\mathcal H,\ 1\le\rho\le3\}.
\]
This set is compact and connected. Whenever it contains two distinct laws, it contains uncountably many. If $m_k\to\infty$ are integers,
$1\le\rho_k\le3$, $\mathbf P^{(m_k)}\to\mathbf P$ and
$\rho_k\to\rho$, then
\[
 \mathcal L\big(b_{3^{m_k}\rho_k}(U_{3^{m_k}\rho_k}-\mathrm I_d)\big)
       \ \rightharpoonup\ \mathfrak m_{\mathbf P,\rho}
 \quad\text{as }k\to\infty .
\]
The laws converge through all real radii if and only if
$\Xi_{\mathbf P,\rho}(\varphi)$ is independent of
$(\mathbf P,\rho)\in\mathcal H\times[1,3]$ for every
$\varphi\in C_c^\infty(\R^d;\R^d)$.
\end{theorem}

\subsection*{Identically distributed rescaled shells}
In this subsection, assume that the rescaled shells $\mathbf j_n(3^n\,\cdot)$ have one common law
$\mathsf P_*$. Set $\mathbf P_*=(\mathsf P_*)_{h\in\mathbb Z}$ and
\[
 Z_*=Z_{\mathbf P_*},\qquad Z_\rho^*=L_\rho Z_*,\qquad
 \mathfrak m_\rho=\mathfrak m_{\mathbf P_*,\rho},\qquad
 \Xi_\rho(\varphi)=\Xi_{\mathbf P_*,\rho}(\varphi)
 \quad\text{for }\rho>0,\
 \varphi\in C_c^\infty(\R^d;\R^d).
\]
Here the bilateral field and the characteristic functional are defined
in Lemma~\ref{profileprojection} and \eqref{profilecharacteristic}.

\begin{theorem}\label{allphaselimits}
Assume the standing hypotheses and that $\mathbf j_n(3^n\,\cdot)$ have one
common law. For every $s>0$, the following conclusions hold in
$X_s=H^{-s}_{\rm loc}(\R^d;\R^{d\times d})$.
\begin{enumerate}
\item If $m_k\to\infty$ are integers and $\rho_k\to\rho$ with
      $1\le\rho_k\le3$, then
\[
 b_{3^{m_k}\rho_k}(U_{3^{m_k}\rho_k}-\mathrm I_d)
 \ \Longrightarrow\ -Z_\rho^*
 \quad\text{as }k\to\infty .
\]
\item The set of all weak subsequential limits of the fluctuation laws
      is exactly
\[
 \{\mathfrak m_\rho:1\le\rho\le3\}.
\]
The map $\rho\mapsto\mathfrak m_\rho$ is continuous and satisfies
$\mathfrak m_1=\mathfrak m_3$. Its image is either a singleton or
homeomorphic to a circle.
\item A limit through all real radii exists if and only if
      $\mathfrak m_\rho=\mathfrak m_1$ for every $1\le\rho\le3$.
      Equivalently,
\[
 \Xi_\rho(\varphi)=\Xi_1(\varphi)
 \quad\text{for }1\le\rho\le3,\
 \varphi\in C_c^\infty(\R^d;\R^d).
\]
If the family contains two distinct measures, there is a unique
positive integer $n_*$ such that
\[
 \mathfrak m_\rho=\mathfrak m_{\rho'}
 \quad\Longleftrightarrow\quad
 \log\rho-\log\rho'\in\frac{\log3}{n_*}\mathbb Z
 \quad\text{for }\rho,\rho'>0 .
\]
In this case, for any sequence $r_k\to\infty$, the fluctuation laws converge if
and only if the sequence
\[
 \exp\left(\frac{2\pi\mathrm i n_*\log r_k}{\log3}\right)
 \quad\text{for }k\ge1
\]
converges on the unit circle.
\item Almost surely, the logarithmic averages satisfy
\[
 \frac1T\int_0^T
 \delta_{b_{e^t}(U_{e^t}-\mathrm I_d)}\,dt
 \ \rightharpoonup\
 \frac1{\log3}\int_1^3\mathfrak m_\rho\,\frac{d\rho}{\rho}
 \quad\text{as }T\to\infty .
\]
\end{enumerate}
\end{theorem}

\subsection*{Gaussian limits and their spectral measures}
For $1\le i<j\le d$ put $J_{ij}=e_j\otimes e_i-e_i\otimes e_j$. Suppose that, modulo constant matrices,
\[\eqnumber{gaussianlaw}
 \mathbf k=\sum_{i<j}H_{ij}J_{ij},
\]
where the $H_{ij}$ are independent copies of a centred Gaussian field $H$ modulo constants. Use the Fourier convention $\widehat\varphi(\xi)=\int e^{-\mathrm i x\cdot\xi}\varphi(x)\,dx$. We assume that its covariance on real smooth compactly supported tests $\varphi,\psi$ of integral zero is
\[\eqnumber{Sass}
 \E[\langle H,\varphi\rangle\langle H,\psi\rangle]
 =\frac1{(2\pi)^d}\int_{\R^d} S(\xi)\widehat\varphi(\xi)
        \overline{\widehat\psi(\xi)}\,d\xi,\qquad
 0\le S(\xi)\le C_{8}|\xi|^{-d},\qquad
 \int_{|\xi|>1}S(\xi)\,d\xi<\infty .
\]
The density $S$ is even, and the bound in \eqref{Sass} holds for almost every $\xi\ne0$. In addition to the standing shell assumptions, we impose these spectral hypotheses throughout this subsection. Define
\[
 S_r(\xi)=r^{-d}S(\xi/r),\qquad
 M_r(\xi)=|\xi|^d S_r(\xi)\quad\text{for }r>1,\ \xi\ne0 .
\]
For $\xi\ne0$ and $e\in\R^d$, write $m_{ij,e}(\xi)=\xi(\xi\cdot J_{ij}e)/|\xi|^2$. Given a real vector test $g\in C_c^\infty(\R^d;\R^d)$, put $G_g(\xi)=\widehat g(\xi)-\widehat{\varpi}(\xi)\widehat g(0)$, the Fourier transform of $\pi g$. In the Hermitian spectral representation with spatial factor $e^{\mathrm i x\cdot\xi}$, the pairing $\langle Z_{e,r},g\rangle$ is the sum over $i<j$ of Gaussian integrals with integrands $m_{ij,e}\cdot\overline{G_g}$ and control measure $(2\pi)^{-d}S_r(\xi)\,d\xi$. To construct these integrals in mean square, first restrict the frequencies to a compact annulus and then let its inner and outer radii tend to zero and infinity, respectively. Since $G_g(\xi)=O(|\xi|)$ near zero and $G_g\in L^2$ by Plancherel, \eqref{Sass} bounds the variance in both frequency ranges.

For each nonnegative even $M\in L^\infty(\R^d)$, define the jointly Gaussian family $(Z_{e,M})_{e\in\R^d}$ by zero mean and the covariance
\[\eqnumber{cov}\begin{aligned}
 &\E[\langle Z_{e,M},g\rangle\langle Z_{e',M},h\rangle]\\
 &\quad=\frac1{(2\pi)^d}\sum_{i<j}\int_{\R^d}
 \frac{M(\xi)}{|\xi|^d}\,
 (m_{ij,e}(\xi)\cdot G_g(\xi))
 \overline{(m_{ij,e'}(\xi)\cdot G_h(\xi))}\,d\xi .
\end{aligned}\]
Here $g,h\in C_c^\infty(\R^d;\R^d)$ and $e,e'\in\R^d$. The bounds following \eqref{Sass} define this Gaussian field and,
by mean-square approximation, its pairing with $\varpi e_j$.
Let $Z_M$ be the matrix with columns $Z_{e_j,M}$,
for $1\le j\le d$.

\begin{theorem}\label{critical}
Assume the standing hypotheses on the shells and \eqref{gaussianlaw}--\eqref{Sass}. For each $s>0$ and along any sequence of radii tending to infinity, the laws of $b_r(U_r-\mathrm I_d)$ converge in $H^{-s}_{\rm loc}$ if and only if $M_r$ converges weak-* in $L^\infty(\R^d)$. If $M$ is its limit, the limiting law is that of $-Z_M$.
\end{theorem}

For Corollary~\ref{phasespectral}, assume also that the fields $\mathbf j_n(3^n\,\cdot)$ have one common law, and that the independent scalar entries above the diagonal of the reference shell are centred Gaussian fields with one common even spectral density $S_0$ in the Schwartz space $\mathcal S(\R^d)$.
For $\xi\ne0$ and $\rho>0$, define
\[
 S_*(\xi)=\sum_{h\in\mathbb Z}3^{dh}S_0(3^h\xi),\qquad
 S_{*,\rho}(\xi)=\rho^{-d}S_*(\xi/\rho)
 \quad\text{for }\xi\ne0,\ \rho>0 .
\]
The sum defining $S_*$ converges locally uniformly away from zero, and
$S_*(\xi)\le C_{9}|\xi|^{-d}$.

\begin{corollary}\label{phasespectral}
In this Gaussian model, $\mathfrak m_\rho$ is the centred Gaussian
law with covariance \eqref{cov}, with $M(\xi)=|\xi|^dS_{*,\rho}(\xi)$.
The full fluctuation law converges if and only if
\[
 S_*(\lambda\xi)=\lambda^{-d}S_*(\xi)
 \quad\text{for every }\lambda>0\text{ and almost every }\xi\ne0 .
\]
If $S_0(\xi)=s_0(|\xi|)$ is radial, this condition is equivalent to
\[
 \int_0^\infty r^{d-1-2\pi\mathrm i k/\log3}s_0(r)\,dr=0
 \quad\text{for every integer }k\ne0 .
\]
\end{corollary}

\begin{proposition}\label{continuumexample}
There is a planar Gaussian stream satisfying the standing assumptions
such that the fields $\mathbf j_n(3^n\,\cdot)$ have one common law and
\[
 \mathfrak m_\rho=\mathfrak m_{\rho'}
 \quad\Longleftrightarrow\quad
 \log\rho-\log\rho'\in(\log3)\mathbb Z
 \quad\text{for }\rho,\rho'>0 .
\]
The set of all fluctuation limit laws is homeomorphic to the circle
$\R/((\log3)\mathbb Z)$.
\end{proposition}

\begin{proposition}\label{homogeneousexample}
For every $d\ge2$ there are Gaussian shells satisfying the standing
assumptions such that $\mathbf j_n(3^n\,\cdot)$ have one common law and the
full fluctuation law converges to a centred Gaussian law with
$M(\xi)$ constant in \eqref{cov}.
\end{proposition}

For the log-correlated Gaussian example of \cite[(1.7), Appendix~A.2]{ABK}, take $H_{ij}$ to be independent copies of $\lambda H*\eta$, where $H$ is a centred Gaussian random distribution modulo constants with spectral density $|\xi|^{-d}$ in the convention of \eqref{Sass}. Here $\lambda>0$ and $\eta\in C_c^\infty(B_1)$ is a nonnegative radial function of integral one. Then
\[
 M_r(\xi)=\lambda^2|\widehat\eta(\xi/r)|^2,\qquad
 c_*=\frac{\lambda^2(d-1)|\mathbb S^{d-1}|}{d(2\pi)^d}
 \quad\text{for }r>1,\ \xi\ne0,
\]
where $|\mathbb S^{d-1}|$ is the surface area of the unit sphere. The deterministic normalisation in \cite[Appendix~A.2]{ABK} multiplies $\nu,\mathbf k$ and $b_r$ by one common factor. Undoing this rescaling preserves \eqref{r7red-ratio} and \eqref{r7red-criticaleq}, with both terms of \eqref{r7red-criticaleq} multiplied by the same factor. Since $|\widehat\eta|\le1$, the functions $M_r$ are bounded by $\lambda^2$ and converge to $\lambda^2$ almost everywhere. Dominated convergence against $L^1$ tests gives weak-* convergence in $L^\infty$, so Theorem~\ref{critical} yields the full limit driven by the unmollified Gaussian stream. The radial finite-range decomposition in \cite[Appendix~A.2]{ABK}, using independent copies for the entries above the diagonal, satisfies \eqref{r2-isotropic-covariance}. Theorems~\ref{full-scale-isotropic} and \ref{full-scale-individual-exponents} therefore apply to this model. In dimension two, every nonconstant solution in $\mathcal V_1$ has energy exponent $1/4$, while every solution outside $\mathcal V_1$ has exponent $3/4$. Equivalently,
\[
 \lim_{R\to\infty}
 \frac{\log\big((\log R)^{1/4}|e_R[u]|\big)}{\log\log R}
 =\begin{cases}
 1/8,&u\in\mathcal V_1\setminus\R,\\
 3/8,&u\in\A\setminus\mathcal V_1,
 \end{cases}
 \quad\text{for }d=2.
\]

The equation $\divg((\nu \mathrm I_d+\mathbf k)\nabla u)=0$ fixes the minus
sign in Theorem~\ref{r7red-universal}. Since the family in \eqref{cov}
is centered Gaussian, simultaneous negation of its columns
preserves its joint law.

More explicitly, take independent centered Gaussian random
distributions $H^{ij}$ modulo constants with spectral density
$|\xi|^{-d}$, and set
$\mathbf k_{\rm G}=\lambda\sum_{i<j}H^{ij}J_{ij}$.
Realize $Z_{e,M}$ using these fields in \eqref{cov}, with
$M\equiv\lambda^2$. Define $\Psi_e$ by
$\nabla\Psi_e=-Z_{e,M}$ and $\av{\Psi_e}{B_1}=0$.
Since $QZ_{e,M}=0$ and $\divg Z_{e,M}=\divg(\mathbf k_{\rm G}e)$, the affine projection formula and $\nabla\Psi_e=-Z_{e,M}$ give
\[
 \Delta\Psi_e=-\divg(\mathbf k_{\rm G}e)\ \text{ in }\R^d,\qquad
 e_1[\Psi_e]=0\quad\text{for }e\in\R^d .
\]
By \eqref{r7red-primitivebound}, the potential fluctuations satisfy
$b_r(v_{e,r}-\boldsymbol\ell_e)\Rightarrow\Psi_e$ in
$H^{1-s}_{\rm loc}$ for every $s>0$, jointly in the coordinate
directions.

In dimension two, for a unit $e$ and a nonzero real radial $\chi\in C_c^\infty(\R^2)$, this gives
\[\eqnumber{lower}
 b_r\langle U_r e-e,\nabla\chi\rangle\
 \Longrightarrow\ \mathcal N\big(0,\lambda^2\|\chi\|_{L^2(\R^2)}^2/2\big)
 \quad\text{as }r\to\infty .
\]
Indeed $\int\nabla\chi=0$, and the angular average of $|J_{12}e\cdot\xi|^2/|\xi|^2$ is $1/2$. Equation~\eqref{lower} follows from \eqref{cov} and Plancherel's identity. By the positive variance in \eqref{lower} and
$b_r=(2c_*\log r)^{1/2}$, the exponent $t=1/2$ is the scale
of a nondegenerate distributional limit for the logarithmic
normalization in \eqref{r7red-subcrit}.

The corresponding local $L^2$ scale follows from the energy estimate. Summing \eqref{r7red-ratio} over the unit coordinate slopes gives $\nu b_r^{-1}\int_{B_1}|U_r|^2\to d|B_1|$. By Cauchy--Schwarz the term $\int_{B_1}\operatorname{tr} U_r$ is $O(\sqrt{b_r})$. Consequently
\[
 \frac{\|b_r(U_r-\mathrm I_d)\|_{L^2(B_1)}^2}{b_r^3}
 \to\frac{d|B_1|}{\nu}\quad\text{almost surely as }r\to\infty .
\]

In the mollified log-correlated Gaussian model, fix a unit vector $e$ and a real $\chi\in C_c^\infty(\R^d)$. Write
\[
 F_r=b_r\langle(U_r-\mathrm I_d)e,\nabla\chi\rangle,\qquad
 \sigma^2=\frac{\lambda^2}{(2\pi)^d}\int_{\R^d}
 |\xi|^{-d}\sum_{i<j}|\xi\cdot J_{ij}e|^2\,|\widehat\chi(\xi)|^2\,d\xi .
\]
\begin{corollary}\label{logextrema}
With $\sigma$ the nonnegative square root of this variance, almost surely,
\[
 \limsup_{r\to\infty}\frac{F_r}{\sqrt{2\log\log r}}=\sigma,
 \qquad
 \liminf_{r\to\infty}\frac{F_r}{\sqrt{2\log\log r}}=-\sigma .
\]
\end{corollary}

\subsection*{Examples of limiting laws}
\begin{proposition}\label{alternating}
There is a centred planar Gaussian stream satisfying \cite[Assumption~1.1]{ABK} for which $b_r(U_r-\mathrm I_2)$ has two distinct subsequential limits in law.
\end{proposition}

For an explicit model, choose a real radial $\zeta\in C_c^\infty(B_{1/8})$ with $\int\zeta\ne0$. Define
\[
 \zeta_0=\frac{\zeta}{\|\zeta\|_{L^2(\R^2)}},\qquad
 \zeta_1=\frac{\partial_1\partial_2\zeta}{\|\partial_1\partial_2\zeta\|_{L^2(\R^2)}}.
\]
Partition the nonnegative integers into consecutive blocks of lengths $2^j$, $j\ge0$, and let $t_n\in\{0,1\}$ be the parity of the block containing $n$. For independent real Gaussian white noises $W_n$ of unit intensity on $\R^2$, set
\[
 \mathbf j_n(x)=\sigma(\zeta_{t_n}*W_n)(3^{-n}x)J_{12}
 \quad\text{for }x\in\R^2,\ n\ge0,
\]
where $\sigma>0$ is sufficiently small. The proof of Proposition~\ref{alternating} verifies the standing assumptions for these shells. For $i\in\{0,1\}$ write $S_i=|\widehat\zeta_i|^2$.
For $\lambda>0$ and $\xi\ne0$, define
\[
 S^{(i)}_{\lambda}(\xi)
   =\sigma^2\sum_{h\in\mathbb Z}(3^h/\lambda)^2
                          S_i(3^h\xi/\lambda),
\]
and
\[
 \widetilde S^{(i)}_{\lambda}(\xi)
   =\sigma^2\sum_{h<0}(3^h/\lambda)^2 S_i(3^h\xi/\lambda)
    +\sigma^2\sum_{h\ge0}(3^h/\lambda)^2
                              S_{1-i}(3^h\xi/\lambda).
\]
Let
$\mathfrak c_{i,\lambda}$ and $\mathfrak t_{i,\lambda}$ be the
centred Gaussian projected-field laws with covariance \eqref{cov}
and with $M(\xi)=|\xi|^2S^{(i)}_{\lambda}(\xi)$ and
$M(\xi)=|\xi|^2\widetilde S^{(i)}_{\lambda}(\xi)$, respectively.

\begin{proposition}\label{allalternating}
For the alternating blocks of lengths $2^j$, the set of all
subsequential fluctuation laws is exactly
\[
 \bigcup_{i=0}^1
 \left(\{\mathfrak c_{i,\rho}:1\le\rho\le3\}
       \ \cup\ \{\mathfrak t_{i,\lambda}:\lambda>0\}\right).
\]
For each $i\in\{0,1\}$, the map
$\lambda\mapsto\mathfrak t_{i,\lambda}$ is injective.
The sets $\{\mathfrak t_{0,\lambda}:\lambda>0\}$ and $\{\mathfrak t_{1,\lambda}:\lambda>0\}$ are disjoint from one another and from each set $\{\mathfrak c_{i,\rho}:1\le\rho\le3\}$ for $i\in\{0,1\}$.
\end{proposition}

For a non-Gaussian example in any dimension $d\ge2$, choose nonnegative radial $\eta,\psi\in C_c^\infty(B_{1/16})$ of integral one. For each integer $n\ge0$ and $1\le i<j\le d$, take an independent real Gaussian white noise $W_{n,ij}$ of unit intensity on $\R^d$. Thus $\E[\langle W_{n,ij},\varphi\rangle\langle W_{n,ij},\vartheta\rangle]=\int_{\R^d}\varphi\vartheta$ for real smooth compactly supported tests $\varphi,\vartheta$. Put
\[
 H_{n,ij}=\psi*\tanh(\eta*W_{n,ij}),\qquad
 \mathbf j_n(x)=\sigma\sum_{i<j}H_{n,ij}(3^{-n}x)J_{ij}
 \quad\text{for }x\in\R^d ,
\]
where $\sigma>0$ is sufficiently small. The rescaled shells $\mathbf j_n(3^n\,\cdot)$ are independent and have one common law. 

Construct $Z_r$ by projecting the stationary shells and subtracting their $\varpi$-averages as in Theorem~\ref{r7red-universal}. To describe the limit along triadic radii, take independent copies $H_{h,ij}$ of $H_{0,12}$ for $h\in\mathbb Z$ and $1\le i<j\le d$, and put
\[
 \mathbf k_\infty(y)=\sigma\sum_{h\in\mathbb Z}\sum_{i<j} H_{h,ij}(3^{-h}y)J_{ij}
 \quad\text{in distributions modulo constants on }\R^d .
\]
For a smooth compact test of integral zero the series converges in mean square. For $h\le0$ the variance of the term is bounded by $C_{10} 3^{dh}$ by finite range, and for $h\ge0$ by $C_{11} 3^{-2h}$ by the derivative bound and subtraction of its value at the origin. Define $Z_\infty$ by the same projection and normalisation as $Z_r$, with $\mathbf k_\infty$ in place of $\mathbf k(r\,\cdot)$.

\begin{proposition}\label{nong}
For every $s>0$ and $\rho>0$, along $r=3^m\rho$ the laws of $b_r(U_r-\mathrm I_d)$ converge in $H^{-s}_{\rm loc}$ to the law of $-L_\rho Z_\infty$. These are all subsequential limits, and each is non-Gaussian. The process $X_m$ of Theorem~\ref{slopebrown} converges to the matrix Brownian motion with covariance \eqref{browncov}.
\end{proposition}


\subsection{Convergence criteria}

\begin{proof}[Proof of Corollary~\ref{driftcrit}]
Choose $0<a<\min(1/2,s)$ and $\chi\in C_c^\infty$ equal to one on $B_{2+\sqrt d}$. Write $\chi_z=\chi(\cdot-z)$. The dyadic estimates for the projection give, for every finite $p\ge2$,
\[
 \big\|\,\|\chi_z Z_r\|_{H^{-a}}\,\big\|_p
 \le C_{113}(p,a,\chi)\big(1+\log(2+|z|)\big)
 \quad\text{for }z\in\R^d,\ r>0 .
\]
Indeed the high-frequency bounds are unchanged by translation of the cutoff, and each low band on its support costs $C_{114}(p)\min\{1,2^k(1+|z|)\}$ by the uniform bounds for the band and its gradient. The projection laws are tight in $H^{-a}_{\rm loc}$ by the local bounds at exponent $a/2$ and compact embedding. If $Z_{r_n}$ converges in law to $Z$ in $H^{-a}_{\rm loc}$, then for each $z\in\mathbb Z^d$ and $M>0$ the functional $v\mapsto\min\{M,\|\chi_z v\|_{H^{-a}}^p\}$ is bounded and continuous. Passing to the limit in its expectation and then letting $M\to\infty$ gives the displayed moment bound for $Z$. For $p>2d+2$, Markov's inequality bounds the probability that $\|\chi_z Z\|_{H^{-a}}>(1+|z|)^{1/2}$ by a constant times $(1+|z|)^{-p/2}(1+\log(2+|z|))^p$. This bound is summable over $z\in\mathbb Z^d$. Thus almost surely only finitely many lattice points exceed the threshold, and
\[
 \sup_{z\in\mathbb Z^d}(1+|z|)^{-1/2}\|\chi_z Z\|_{H^{-a}}<\infty.
\]
For every subsequential limit $Z$, the columns have zero distributional curl since differentiation is continuous on distributions. Also $QZ=0$ since the compactly supported weight $\varpi\in H^1$ pairs continuously with $H^{-a}_{\rm loc}$ for $0<a<1/2$. Further $\operatorname{div} Z_r=\mathbf f_r$, columnwise, by the projection identity.

The lattice growth bound is a countable union, over integer bounds, of countable intersections of closed norm constraints. It therefore defines a Borel set, as does its intersection with the closed conditions of zero columnwise curl and $QZ=0$. To prove that divergence is injective on this set, take two fields in it with the same divergence and denote their difference by $H$. Each column of $H$ has zero curl and zero divergence, so its Laplacian vanishes in distributions. By Weyl's lemma, $H$ is smooth and harmonic. The harmonic mean-value identity, using a fixed smooth radial mollifier supported in $B_1$, bounds its pointwise size at $x$ by a constant times the local $H^{-a}$ norm at the nearest lattice point. Its growth is therefore $O((1+|x|)^{1/2})$. For fixed $x$ and $R\ge1$, the interior gradient estimate bounds $|\nabla H(x)|$ by a dimensional constant times $R^{-1}\sup_{B_R(x)}|H|$. The growth bound makes this tend to zero as $R\to\infty$. Thus $H$ is constant, and $QH=0$ together with $\int \varpi=1$ gives $H=0$. By the Lusin--Souslin theorem \cite[Theorem~15.1]{Kechris} the inverse of divergence on this Borel set is measurable on its image in $H^{-a-1}_{\rm loc}$. Thus the limiting drift law determines the law of $Z$ through this inverse. A countable separating family of smooth test pairings suffices to determine the drift law. If the drift pairings converge, tightness gives subsequential limits of $Z_r$ and the measurable inverse gives them all the same law. Thus $Z_r$ converges, and \eqref{r7red-criticaleq} gives the coordinate limit with the opposite sign. Conversely, convergence of the coordinates identifies the law of $-Z_r$ in the limit by \eqref{r7red-criticaleq}. Since $\mathbf f_r=-\divg(-Z_r)$, testing the negative columnwise divergence gives convergence of the drift pairings. If the coordinates converge initially in the weaker $H^{-s}_{\rm loc}$ topology, tightness in $H^{-a}_{\rm loc}$ still gives subsequential limits there, each with the prescribed law in the weaker topology.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{empirical}]
For $t\ge0$ let $Z_{e^t}^{(L)}$ be the sum defining $Z_{e^t}$ restricted to $|n\log3-t|\le L$. If $|t-t'|>2L$, the index sets retained in $Z_{e^t}^{(L)}$ and $Z_{e^{t'}}^{(L)}$ are disjoint. By (J2) the truncated fields are independent. It remains to estimate the two tails. Fix a test $g$ as in Lemma~\ref{r7red-helm}, set $h=\mathcal P\pi g$, and write $l=3^ne^{-t}$ for the rescaled shell length. For $l<1$ and $|e|=1$, $\|\int \mathbf j_n(e^ty)e\cdot h(y)\,dy\|_{L^2(\Omega)}\le C_{115}l^{d/2}\|h\|_{L^2(\R^d)}$. This follows by partition into cubes of side $l$ and the finite-range argument in Lemma~\ref{r7red-pinbounds}. For $l\ge1$ and $|e|=1$, use $\int h=0$ and subtract the shell value at zero. Stationarity and the derivative bound give
\[
 \left\|\int \mathbf j_n(e^t y)e\cdot h(y)\,dy\right\|_2
 \le C_{115} D_g\int_{\R^d}\min(1,|y|/l)(1+|y|)^{-d-1}\,dy
 \le C_{115} D_g(1+\log l)l^{-1}.
\]
The omitted indices have either $l<e^{-L}$ or $l>e^L$. Summing $l^{d/2}$ over the first range and $(1+\log l)/l$ over the second gives bounds of order $e^{-dL/2}$ and $(1+L)e^{-L}$, respectively, uniformly in $t$. Fix an integer $J>d/2+1$. For a smooth cutoff $\zeta$ supported in a cube, Lemma~\ref{r7red-helm} gives $D_g\le C_{115}(\zeta,J)(1+|k|)^J$ for $g(y)=\zeta(y)e^{\mathrm i k\cdot y}e_i$ and each dual lattice frequency $k$. The squared errors are summable with weights $(1+|k|^2)^{-S}$ when $S>d/2+J$, giving exponential decay in the local $H^{-S}$ mean-square norm. For every $a>0$, the proof of Lemma~\ref{r7red-pinbounds} bounds the local $H^{-a}$ second moments uniformly over all radii and all subsums. Interpolation with $0<a<s<S$ therefore gives
\[
 \E\|\zeta(Z_{e^t}-Z_{e^t}^{(L)})\|_{H^{-s}}
 \le C_{116}(\zeta,s)e^{-C_{117}(s) L}\quad\text{for }L\ge1,\ t\ge0 .
\]

Let $\zeta_j$ be smooth cutoffs equal to one on $B_j$ and supported in $B_{j+1}$. Give $X_s$ the compatible bounded metric obtained by summing $1\wedge\|\zeta_j(v-w)\|_{H^{-s}}$ with weights $2^{-j}/(1+C_{116}(\zeta_j,s))$. For a bounded Lipschitz function $F$ on this space, the preceding estimate bounds the mean change in $F(-Z_{e^t})$ under truncation by $C_{118}(F) e^{-C_{117}(s)L}$. For $|t-t'|\ge3$ choose $L=|t-t'|/3$. Independence of the retained shells bounds the covariance of $F(-Z_{e^t})$ and $F(-Z_{e^{t'}})$ by $C_{118}(F) e^{-C_{117}(s)|t-t'|/3}$. The variance of $T^{-1}\int_0^T(F(-Z_{e^t})-\E F(-Z_{e^t}))\,dt$ is thus $O_F(T^{-1})$. Chebyshev's inequality and Borel--Cantelli give almost-sure convergence of this centred average to zero along $T=j^2$. For $j^2\le T<(j+1)^2$, the difference between the centred averages at $T$ and $j^2$ is bounded by $4\|F\|_\infty(2j+1)/j^2$. Thus the centred average tends to zero almost surely as real $T\to\infty$.

Intersect the full-probability events for a countable convergence-determining family of bounded Lipschitz functions. The deterministic measures $\overline\mu_T$ are tight by Lemma~\ref{r7red-pinbounds} and local compact Sobolev embedding. On this event, the strong law identifies the limit of each test integral along any sequence for which $\overline\mu_T$ converges. By \eqref{r7red-criticaleq}, replacing $-Z_{e^t}$ by $b_{e^t}(U_{e^t}-\mathrm I_d)$ changes its time average by $o(1)$. Thus $\mu_T$ converges to the same weak limit along this sequence. Suppose that the bounded-Lipschitz distance failed to tend to zero for a bounded compatible metric. There would then be averaging horizons $T_j\to\infty$ on which this distance stays bounded below by a positive constant. Tightness of $\overline\mu_{T_j}$ gives a subsequence converging weakly to a probability measure. The preceding test-function argument makes $\mu_{T_j}$ converge to the same measure along that subsequence, a contradiction because the bounded-Lipschitz distance metrizes weak convergence. Fix $0<a<\min(s,1/2)$. The local moment bounds at exponent $a/2$ hold uniformly in the radius, hence also after averaging over $V$. Compact embedding gives tightness of $Z_{e^{TV}}$ in $H^{-a}_{\rm loc}$. The translated moment bound in the proof of Corollary~\ref{driftcrit} likewise holds after averaging, so every limit is supported on the same Borel set of pinned curl-free fields with sublinear growth in translated $H^{-a}$ norms. The proof of Corollary~\ref{driftcrit} shows that the columnwise divergence has a measurable inverse on this set. The identity $\divg Z_{e^{TV}}=\mathbf f_{e^{TV}}$ therefore identifies every subsequential law of $Z_{e^{TV}}$ from the limiting drift pairings. Since $\overline\mu_T$ is the law of $-Z_{e^{TV}}$, testing the negative divergence recovers the drift pairings and proves the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{critical}]
Fix a cube and a smooth cutoff $\chi$ supported in its interior. For a dual lattice frequency $k$ and $1\le i\le d$, put $g_{k,i}(y)=\chi(y)e^{-\mathrm i k\cdot y}e_i$. The Fourier coefficients of the $j$th column of $\chi Z_r$ are $\langle Z_{e_j,r},g_{k,i}\rangle$. Extend the real-test covariance formula by linearity to the real and imaginary parts. By reflection we may use $-k$ in the spectral integral. We shall prove
\[
 \E|\langle Z_{e_j,r},g_{k,i}\rangle|^2\le C_{119}(1+|k|)^{-d}
 \quad\text{for }k\text{ in the dual lattice},\quad
 1\le i,j\le d,\quad r>1 .
\]
Indeed $|m_{ij,e}|\le1$. On $|\xi|\le1$ the subtraction at zero gives
$|\widehat\chi(\xi-k)-\widehat{\varpi}(\xi)\widehat\chi(-k)|\le C_{120}(N)|\xi|(1+|k|)^{-N}$ for every $N$, since $\widehat\chi$ and its derivatives decrease rapidly. On $|\xi|>1$ the term containing $\widehat{\varpi}$ contributes at most $C_{120}(N)(1+|k|)^{-N}$ by $\varpi\in L^2$. On $|\xi-k|\le|k|/2$ the weight $|\xi|^{-d}$ is at most $2^d|k|^{-d}$. On $\{|\xi|>1,\ |\xi-k|>|k|/2\}$ the factor $|\xi|^{-d}$ is at most one and the $L^2$ tail of $\widehat\chi(\xi-k)$ decreases faster than any power of $|k|$. For bounded $k$ the same variance integral is uniformly finite. For every $u>0$, summing the variance bound with weights $(1+|k|^2)^{-u}$ gives $\sup_{r>1}\E\|\chi Z_r\|_{H^{-u}}^2<\infty$, since the summand is $O((1+|k|)^{-d-2u})$. The same estimate holds for $Z_M$.

Since $L^1(\R^d)$ is separable, the bounded family $(M_r)$ lies in a metrizable weak-* compact ball of $L^\infty(\R^d)$. If $M_r\to M$ weak-*, Gaussian covariances converge by \eqref{cov}, because their test kernels divided by $|\xi|^d$ are integrable. Moreover, on each cutoff cube the uniform second-moment bound in $H^{-s/2}$ and compactness of its embedding in $H^{-s}$ give tightness for every $s>0$. Exhausting $\R^d$ by such cubes gives tightness in $H^{-s}_{\rm loc}$. The limiting Gaussian covariances identify every subsequential law with that of $Z_M$.

Conversely, the law of $Z_M$ determines $M$ up to a null set. Test every coordinate column against $\nabla\chi$ for real $\chi\in C_c^\infty$. Since $\int_{\R^d}\nabla\chi=0$, the corrected Fourier test $G_{\nabla\chi}$ in \eqref{cov} equals $\widehat{\nabla\chi}$. Since $\sum_{i<j}|J_{ij}^{\mathsf T}\xi|^2=(d-1)|\xi|^2$, the sum of the variances is
\[
 \frac{d-1}{(2\pi)^d}\int_{\R^d}M(\xi)|\xi|^{2-d}
                          |\widehat\chi(\xi)|^2\,d\xi .
\]
Suppose that $Z_M$ and $Z_{M'}$ have the same law. Then the displayed integrals with weights $M$ and $M'$ agree for every real $\chi\in C_c^\infty$. By evenness of both weights, the integral for a complex test is the sum of those for its real and imaginary parts. Density in the Schwartz topology extends the equality to every Schwartz test. The weight $|\xi|^{2-d}$ is locally integrable. On each annulus away from zero, take $\widehat\chi$ smooth and compactly supported. Polarization gives equality when $|\widehat\chi|^2$ is replaced by a product of two smooth functions supported in the annulus. Taking one factor equal to one on the support of the other identifies the two weighted measures there. Exhausting $\R^d\setminus\{0\}$ by annuli gives $M=M'$ almost everywhere. Therefore, if the fluctuation laws converge, every weak-* cluster point of $M_r$ must coincide. This proves the converse.
\end{proof}

\Needspace{4\baselineskip}
\subsection*{All subsequential laws of the projected stream}
\begin{lemma}\label{profilecompactness}
The set $\mathcal K$ is compact. Every law in $\mathcal K$ is
stationary, has dependence range at most $\sqrt d$, and satisfies
the symmetry assumptions and the uniform local moment bounds inherited
from (J3). The set $\mathcal H$ is nonempty and compact, and
$\mathsf S\mathcal H=\mathcal H$.
\end{lemma}
\begin{proof}
For each $K\ge1$, cover $B_K$ by finitely many translates of $\square_0$.
Stationarity and (J3), followed by a union bound, give uniform tails
for the $C^1$ norm and the Lipschitz seminorm of the first derivatives
on $B_K$. Choose deterministic bounds on these quantities for every
integer $K$ so that the sum of their exceptional probabilities is
less than a prescribed positive number. Arzel\`a--Ascoli on each
ball and a diagonal extraction make the resulting set relatively
compact in $\mathcal C$. Thus the family $(\mathsf P_n)$ is tight,
and Prokhorov's theorem \cite[Theorem~5.1]{Billingsley} gives compactness of its closure.

Translations, signed coordinate permutations and negation act
continuously on $\mathcal C$. Their invariance therefore passes to
weak limits. Independence of restrictions to sets at distance greater
than $\sqrt d$ passes first for bounded continuous functions of
finitely many point values. These cylinder functions determine the
laws of the restrictions, so finite range is preserved.
The norms of the field and first derivatives on a compact set are
continuous under local $C^1$ convergence. The Lipschitz seminorm of
the first derivatives is lower semicontinuous. Portmanteau's theorem
therefore preserves the corresponding tail bounds. In particular,
all local moments used in Lemma~\ref{r7red-pinbounds} remain uniformly
bounded over $\mathcal K$.

The countable product $\mathcal K^{\mathbb Z}$ is compact and
metrizable. Its nested nonempty closed sets defining $\mathcal H$
therefore have a nonempty compact intersection. The extension to
negative indices gives
$\mathsf S\mathbf P^{(m)}=\mathbf P^{(m+1)}$ exactly.
If $\mathbf P^{(m_k)}\to\mathbf P$ with $m_k\to\infty$, continuity
of $\mathsf S$ and $\mathsf S^{-1}$ gives both
$\mathsf S\mathbf P\in\mathcal H$ and
$\mathsf S^{-1}\mathbf P\in\mathcal H$.
This proves the last assertion.
\end{proof}

\begin{lemma}\label{profileprojection}
For $s>0$ and $\chi\in C_c^\infty(\R^d)$, the series $\sum_{h\in\mathbb Z}\chi A_h^{\mathbf P}$ converges in $L^2(\Omega;H^{-s}(\R^d))$. The convergence is uniform over $\mathbf P\in\mathcal K^{\mathbb Z}$. The laws of its sum depend continuously on $\mathbf P$. More precisely, the map
\[
 (\mathbf P,\rho)\mapsto\mathfrak m_{\mathbf P,\rho}
 \quad\text{for }(\mathbf P,\rho)\in
       \mathcal K^{\mathbb Z}\times(0,\infty)
\]
is continuous for the weak topology of probability measures on
$H^{-s}_{\rm loc}$. It satisfies
\[
 \mathfrak m_{\mathbf P,3\rho}
       =\mathfrak m_{\mathsf S\mathbf P,\rho}
 \quad\text{for }\mathbf P\in\mathcal K^{\mathbb Z},\ \rho>0 .
\]
\end{lemma}
\begin{proof}
All bounds in Lemma~\ref{profilecompactness} are uniform over
$\mathcal K$. For a finite set of integer shell indices, the dyadic
multiplier estimate in Lemma~\ref{r7red-pinbounds} consequently gives
\[\eqnumber{profileuniform}
 \sup_{\mathbf P\in\mathcal K^{\mathbb Z}}
 \sup_{F\subset\mathbb Z,\ F\ {\rm finite}}
 \E\left\|\chi\sum_{h\in F}A_h^{\mathbf P}\right\|_{H^{-u}}^p
 \le C_{121}(\chi,u,p)
 \quad\text{for }u>0,\ p\ge2 .
\]
Indeed its shell sum uses only
$\min\{(3^h/b)^{d/2},b3^{-h}\}$ at multiplier length $b$.
Both sides of this geometric sum are bounded for any finite set of
integer indices, independently of the individual shell laws.

For the negative indices, finite range gives
\[
 \E|\langle A_h^{\mathbf P}e,g\rangle|^2
 \le C_{122}3^{dh}\|\mathcal P\pi g\|_2^2
 \quad\text{for }h\le0,\ |e|=1,
 \quad\text{for }g\in C_c^\infty(\R^d;\R^d).
\]
The projected shell contributions remain independent. Taking
$g(x)=\chi(x)e^{-\mathrm i x\cdot\xi}e_i$ and integrating against
$(1+|\xi|^2)^{-S}$, with $S>d/2$, shows that the sum over $h<-N$
has mean squared $H^{-S}$ norm at most $C_{123}3^{-dN}$.
Interpolation with \eqref{profileuniform} proves convergence in
every $H^{-s}$. For $h>N$, stationary spectral contraction and the
first derivative bound give
\[
 \|A_h^{\mathbf P}(x)\|_{L^2(\Omega)}
 \le C_{124}(1+|x|)3^{-h}
 \quad\text{for }x\in\R^d,\ h\ge0 .
\]
Minkowski's inequality gives convergence of this tail in local mean
square. Thus, for every $s>0$ and cutoff $\chi$, there is
$C_{125}\ge1$ such that
\[\eqnumber{profiletails}
 \sup_{\mathbf P\in\mathcal K^{\mathbb Z}}
 \E\left\|\chi\sum_{|h|>N}A_h^{\mathbf P}\right\|_{H^{-s}}^2
 \le C_{125}3^{-N/C_{125}}
 \quad\text{for integers }N\ge1 .
\]
Each one-sided tail satisfies the same bound, since the two tails
are independent and centred in the indicated Hilbert space.

We next verify continuity for a finite set of shell indices; this
also addresses the dependence of the projection on the whole field.
Suppose $\mathsf P^{(k)}\to\mathsf P$ in $\mathcal K$. The
Skorokhod representation theorem \cite[Theorem~6.7]{Billingsley} gives fields $J^{(k)}$ and $J$
with these laws and with $J^{(k)}\to J$ almost surely in
$\mathcal C$. Fix $h\in\mathbb Z$, $|e|=1$ and a smooth compact
vector test $g$. Put $v=\mathcal P\pi g$. Lemma~\ref{r7red-helm} gives
$|v(x)|\le C_{126}(g)(1+|x|)^{-d-1}$. The uniform pointwise
second moments therefore imply
\[
 \left\|\int_{|x|>R}J^{(k)}(3^{-h}x)e\cdot v(x)\,dx
       \right\|_{L^2(\Omega)}
 \le C_{127}(g)R^{-1}
 \quad\text{for }R\ge1,\ k\ge1 .
\]
The same bound holds for $J$. On $B_R$, almost-sure local uniform
convergence and the uniform local moments of order greater than
two give convergence of the integrals in mean square. Letting first
$k\to\infty$ and then $R\to\infty$ proves convergence of every
projected, normalised pairing in mean square.

For finitely many indices, take the product of these couplings.
This retains independence between the shells at every $k$ and in
the limit. For a fixed cutoff $\chi$, stationary spectral contraction gives
uniform pointwise second moments of each projected shell. Subtracting
its $\varpi$ average preserves this bound. Hence, for
$g_{\xi,i}(x)=\chi(x)e^{-\mathrm i x\cdot\xi}e_i$,
\[
 \E|\langle A_h^{\mathbf P}e,g_{\xi,i}\rangle|^2
 \le C_{128}(\chi)
 \quad\text{for }\xi\in\R^d,\ h\in\mathbb Z,\ |e|=1,
 \quad\text{for }\mathbf P\in\mathcal K^{\mathbb Z} .
\]
For a fixed finite set of indices the same bound, with a larger
constant, applies to the difference of the coupled sums.
The weight $(1+|\xi|^2)^{-S}$ is integrable when $S>d/2$.
The convergence of each pairing and dominated convergence therefore
give convergence of the finite sum in $L^2(\Omega;H^{-S})$. The uniform bounds
\eqref{profileuniform} and interpolation improve this to every
$H^{-s}$. By \eqref{profiletails}, truncating the two tails gives
continuity for the infinite series.

For a compact interval of positive dilation parameters, the
operators $L_\rho$ are uniformly bounded on each local $H^{-a}$
space when $0<a<1/2$, with a larger observation ball on the right.
They are also jointly continuous in $\rho$ and the field, by
dilation of tests and $\varpi\in H^1$. Choose $a<\min(s,1/2)$.
The preceding convergence and these operator bounds prove the
claimed joint continuity in $\mathbf P$ and $\rho$.
Finally, dilation by three and the change of index $h\mapsto h-1$
replace the law at index $h$ by $\mathsf P_{h+1}$.
Passing this identity through the convergent bilateral sums gives
the displayed relation with $\mathsf S\mathbf P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{generalprofiles}]
For $r=3^m\rho$, the projected rescaled stream has the law of
\[
 L_\rho\sum_{h\ge-m}A_h^{\mathbf P^{(m)}}.
\]
This follows from independence and the identity
$\mathbf j_{m+h}(3^m y)=[\mathbf j_{m+h}(3^{m+h}\,\cdot)](3^{-h}y)$.
By \eqref{profiletails} and the uniform dilation bound, the omitted
indices $h<-m$ contribute a term tending to zero in probability,
uniformly for $1\le\rho\le3$. Thus Lemma~\ref{profileprojection}
identifies the projected-stream limit whenever $\mathbf P^{(m_k)}$ and $\rho_k$ converge. The comparison \eqref{r7red-criticaleq} gives the stated
coordinate limit.

Every sequence $r_k\to\infty$ can be written
$r_k=3^{m_k}\rho_k$ with integers $m_k\to\infty$ and
$1\le\rho_k<3$. Compactness gives a subsequence with
$\mathbf P^{(m_k)}\to\mathbf P\in\mathcal H$ and
$\rho_k\to\rho\in[1,3]$. The preceding argument identifies its
law. Conversely, every $\mathbf P\in\mathcal H$ is the limit of
such a subsequence of $\mathbf P^{(m)}$, and any fixed $\rho\in[1,3]$ can be
used along that subsequence. Thus the set of subsequential laws is exactly
$\{\mathfrak m_{\mathbf P,\rho}:\mathbf P\in\mathcal H,\ 1\le\rho\le3\}$.
It is compact because Lemma~\ref{profileprojection} makes it the
continuous image of the compact set $\mathcal H\times[1,3]$.

To see connectedness, use the simultaneous version
$Z_r=L_rZ_1$. Its paths are continuous in local $L^2$ for $r>0$,
so $r\mapsto\mathcal L(-Z_r)$ is weakly continuous.
Lemma~\ref{r7red-pinbounds} and local compact Sobolev embedding give
relative compactness of all these laws in $H^{-s}_{\rm loc}$.
For each $R>1$, the closure of
$\{\mathcal L(-Z_r):r\ge R\}$ is consequently compact and connected.
Their decreasing intersection as $R\to\infty$ is the complete set
of subsequential laws, and is connected. By \eqref{r7red-criticaleq},
the coordinate fluctuations have the same set of laws in the limit. If this set contains two distinct laws, the distance to one of them in a compatible metric maps the connected set onto an interval of positive length. The set is therefore uncountable.

The laws converge through all radii exactly when this compact set
has one element. The product in \eqref{profilecharacteristic} is
the characteristic functional of the columnwise divergence of
$L_\rho Z_{\mathbf P}$. Its convergence follows either by testing
the convergent projected series or directly from the summable
fine-scale finite-range bounds and coarse-scale derivative bounds.
It remains to verify that equality of these drift laws determines
the projected laws uniformly over $\mathbf P$.

Fix $0<a<\min(s,1/2)$ and a smooth cutoff $\chi$ equal to one on
$B_{2+\sqrt d}$. For $z\in\mathbb Z^d$ let
$\chi_z=\chi(\cdot-z)$. The dyadic argument in
Lemma~\ref{r7red-pinbounds} gives
\[\eqnumber{profiletranslated}
 \left(\E\|\chi_z L_\rho Z_{\mathbf P}\|_{H^{-a}}^p\right)^{1/p}
 \le C_{129}(p,a,\chi)\big(1+\log(2+|z|)\big)
 \quad\text{for }\mathbf P\in\mathcal K^{\mathbb Z},\
 1\le\rho\le3,\ p\ge2 .
\]
The proof of \eqref{profileuniform} applies to $\chi_z$ with the
same bound on every high frequency band. A low frequency band of index
$j<0$, after subtraction of its $\varpi$ average, costs at most
$C_{130}\min\{1,2^j(1+|z|)\}$ in $L^p$. Summing these bounds
over $j<0$ gives the logarithm in \eqref{profiletranslated}.
Passing from finite bilateral sums to the limit uses Fatou's lemma.

Choose $p>2d+2$. Markov's inequality, summation over
$z\in\mathbb Z^d$ and the Borel--Cantelli lemma yield
\[
 \sup_{z\in\mathbb Z^d}(1+|z|)^{-1/2}
       \|\chi_z L_\rho Z_{\mathbf P}\|_{H^{-a}}<\infty
 \quad\text{almost surely}
\]
for each $\mathbf P$ and $\rho$. These fields also have zero columnwise
curl and zero $\varpi$ average. On the Borel set defined by these three
properties, divergence is injective: the difference of two fields
with equal divergence is a harmonic matrix field of growth at most
$|x|^{1/2}$, hence constant by the interior gradient estimate, and
its zero $\varpi$ average makes it zero.
As in Corollary~\ref{driftcrit}, the Lusin--Souslin theorem gives a
measurable inverse of divergence on this set. Thus equality of the
characteristic functionals is equivalent to equality of the
projected laws. This proves the final criterion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{allphaselimits}]
Here $\mathcal H=\{\mathbf P_*\}$, so
Theorem~\ref{generalprofiles} gives part~(1) and the complete family
in part~(2). Lemma~\ref{profileprojection} gives continuity in
$\rho$. Its dilation identity and
$\mathsf S\mathbf P_*=\mathbf P_*$ yield
$\mathfrak m_{3\rho}=\mathfrak m_\rho$.
The full-scale criterion in Theorem~\ref{generalprofiles} is exactly
the equality of the characteristic functionals in part~(3).

Fix $0<a<\min(s,1/2)$ and first regard the laws $\mathfrak m_\rho$ as probability
measures on the closed subspace $\{W\in X_a:QW=0\}$.
The operators $L_{e^t}$ define a continuous group action on this
space, with inverse $L_{e^{-t}}$. Put
\[
 \mathcal T=\{t\in\R:\mathfrak m_{e^t}=\mathfrak m_1\}.
\]
Continuity makes $\mathcal T$ closed, and the group law makes it an
additive subgroup containing $(\log3)\mathbb Z$.
If its positive elements have infimum zero, their integer multiples
approximate every real number, and closedness gives
$\mathcal T=\R$. Otherwise the least positive element $h$ exists,
and Euclidean division gives $\mathcal T=h\mathbb Z$.
Since $\log3\in\mathcal T$, this second case has
$h=(\log3)/n_*$ for a unique positive integer $n_*$.

Applying $L_{e^{-u}}$ to two laws $\mathfrak m_{e^t}$ and $\mathfrak m_{e^u}$ shows that
$\mathfrak m_{e^t}=\mathfrak m_{e^u}$ exactly when
$t-u\in\mathcal T$.
In the second case the orbit map from $\R/(h\mathbb Z)$ to the
family of laws is a continuous bijection from a compact space to
a Hausdorff space, and is therefore a homeomorphism.
The continuous injective inclusion $X_a\subset X_s$ preserves
equality of probability laws by the Lusin--Souslin theorem
\cite[Theorem~15.1]{Kechris}, so the same conclusion holds in $X_s$.
Part~(1) identifies the limiting law whenever the classes of
$\log r_k$ converge in $\R/(h\mathbb Z)$. Conversely, convergence
of the fluctuation laws makes all subsequential limits of these
classes equal, by injectivity of the orbit map. Compactness of the
circle proves the criterion for arbitrary sequences in part~(3).

For part~(4), fix $m$ and take a bilateral shell sequence with
the common rescaled shell law. As in the proof of
Theorem~\ref{generalprofiles}, couple a field with the law of
$Z_{3^m\rho}$ and a copy of $L_\rho Z_*$ by using the same shells
for $h\ge-m$. Their difference consists exactly of the indices
$h<-m$, with this construction simultaneous for $1\le\rho\le3$.
The one-sided tail estimate in \eqref{profiletails} and the uniform
dilation bound in Lemma~\ref{profileprojection} make this difference
tend to zero in probability uniformly for $1\le\rho\le3$.
Hence, for every bounded Lipschitz function $G$ on $X_s$,
\[
 \sup_{1\le\rho\le3}
 \left|\E G(-Z_{3^m\rho})-
              \int G\,d\mathfrak m_\rho\right|\to0
 \quad\text{as }m\to\infty .
\]
On each complete interval
$m\log3\le t\le(m+1)\log3$, substitute
$\rho=e^{t-m\log3}$.
Ces\`aro convergence gives the deterministic limiting mixture
$(\log3)^{-1}\int_1^3\mathfrak m_\rho\,d\rho/\rho$.
The uniform local Sobolev bounds give tightness, and
Corollary~\ref{empirical} gives the asserted almost-sure empirical
limit.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{phasespectral}]
Independence adds the spectral densities of the bilateral shells.
The covariance formula follows from their mean-square convergence
against the projected tests in \eqref{cov}.
As proved in Theorem~\ref{critical}, the joint law of all coordinate
columns determines the scalar spectral density away from zero.
Hence $\mathfrak m_\rho=\mathfrak m_1$ is equivalent to
$S_{*,\rho}=S_*$ almost everywhere. The identity
$S_*(3\xi)=3^{-d}S_*(\xi)$ follows by reindexing its defining sum.
Thus invariance for $1\le\rho\le3$ is equivalent to the displayed
homogeneity for every $\lambda>0$.

For radial $S_0$, set $T_0=\log3$ and
$a(t)=e^{dt}s_0(e^t)$ for $t\in\R$.
Then
\[
 |\xi|^dS_*(\xi)=p(\log|\xi|),\qquad
 p(t)=\sum_{h\in\mathbb Z}a(t+hT_0).
\]
The exponential decay of $a$ at $-\infty$ and its rapid decay at
$+\infty$ make this a continuous $T_0$-periodic function.
Its Fourier coefficient of index $k$ equals
\[
 \frac1{T_0}\int_\R a(t)e^{-2\pi\mathrm i kt/T_0}\,dt
 =\frac1{T_0}\int_0^\infty
 r^{d-1-2\pi\mathrm i k/T_0}s_0(r)\,dr
 \quad\text{for }k\in\mathbb Z .
\]
The homogeneity condition is equivalent to $p$ being constant.
Uniqueness of Fourier coefficients for continuous periodic functions
therefore proves the last assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{logextrema}]
Put $t=\log r$. Since $\int\nabla\chi=0$, the spectral test for $\langle Z_{e,r},\nabla\chi\rangle$ has entries
$K_{ij}(\zeta)=\overline{\mathrm i(\zeta\cdot J_{ij}e)\widehat\chi(\zeta)}$.
Using Gaussian spectral measures with control $(2\pi)^{-d}|\xi|^{-d}\,d\xi$ and real symmetry, this pairing is the sum of the integrals with kernels $\lambda K_{ij}(e^t\xi)\widehat\eta(\xi)$, in the same convention as \eqref{cov}. On the same Gaussian spectral measures define $X_t$ by summing the integrals with kernels $\lambda K_{ij}(e^t\xi)$ over $i<j$. The all-radius almost sure coupling in \eqref{r7red-criticaleq} gives $F_{e^t}=-\langle Z_{e,e^t},\nabla\chi\rangle+o(1)$ almost surely.

Dilation preserves the control measure, so $X$ is stationary and has variance $\sigma^2$. For $D=\zeta\cdot\nabla_\zeta$, each $D^hK_{ij}$ is $O(|\zeta|)$ at zero and rapidly decreasing at infinity, for $h\ge0$. Differentiating the kernels gives derivatives in mean square and, by the one-dimensional Sobolev embedding on bounded time intervals, a smooth version of $X$. Write $Y_t=\langle Z_{e,e^t},\nabla\chi\rangle-X_t$ in the same realization. Since $|\widehat\eta(\xi)-1|\le C_{131}|\xi|$, changing variables $\zeta=e^t\xi$ in the isometry yields
$\E(|Y_t|^2+|Y'_t|^2)\le C_{131}e^{-2t}$ for $t\ge0$. Thus $\sum_{j\ge1}\E\sup_{j\le t\le j+1}|Y_t|^2<\infty$ by the same embedding. It follows that $F_{e^t}=-X_t+o(1)$ almost surely.

If $\sigma=0$, continuity gives $X\equiv0$ almost surely. Suppose $\sigma>0$. On any fixed grid $j+h/L$, $0\le h\le L$, the Gaussian tail bound and the first Borel--Cantelli lemma give
\[
 \limsup_{j\to\infty}\frac{\max_{0\le h\le L}|X_{j+h/L}|}{\sqrt{2\log j}}\le\sigma
 \quad\text{almost surely}.
\]
Put $M_j=\sup_{j\le t\le j+1}|X'_t|$. The one-dimensional Sobolev inequality gives $M_j^2\le C_{131}\int_j^{j+1}(|X'_t|^2+|X''_t|^2)\,dt$. By Jensen's inequality and the Gaussian exponential moments of the two derivatives, $\sup_j\E\exp(C_{132}M_j^2)<\infty$ for some $C_{132}>0$. Consequently $\sup_{[j,j+1]}|X'|=O(\sqrt{\log j})$ almost surely. Every $t\in[j,j+1]$ lies within $1/L$ of a grid point, so the interpolation error is at most $M_j/L$. Intersecting the probability-one events for integer $L\ge1$ and then letting $L\to\infty$ gives $\limsup_{t\to\infty}|X_t|/\sqrt{2\log t}\le\sigma$ almost surely.

For each integer $M\ge1$, truncate the kernels to $e^{-M}<|e^t\xi|<e^M$ and call the resulting variable $X_t^M$. At times $t_j=(2M+1)j$ the annuli are disjoint, so the variables $X_{t_j}^M$ are independent normals with common variance $s_M^2\uparrow\sigma^2$. The Gaussian tail estimates and the two Borel--Cantelli lemmas give $\limsup_j X_{t_j}^M/\sqrt{2\log t_j}=s_M$ and $\liminf_j X_{t_j}^M/\sqrt{2\log t_j}=-s_M$ almost surely. The discarded Gaussian integrals have variance $\sigma^2-s_M^2$. The first Borel--Cantelli lemma bounds the upper limit of their normalised absolute values by $\sqrt{\sigma^2-s_M^2}$, without any independence between times. Intersect these events over integer $M$ and let $M\to\infty$. The resulting lower bound on the limsup and upper bound on the liminf agree with the continuous-time bound above. The relation $F_{e^t}=-X_t+o(1)$ gives the two asserted limits.
\end{proof}

\subsection*{A Gaussian law with two different fluctuation limits}
Independent Gaussian shells of equal variance can give distinct limiting laws along two sequences of radii. We first verify the bound in \eqref{Sass} for planar shells. Let $\Gamma_n$ denote the covariance of the single scalar entry of the centred matrix field $\mathbf j_n(3^n\,\cdot)$. By (J1) of \cite[Assumption~1.1]{ABK}, $\Gamma_n$ vanishes outside a fixed ball. Condition (J3) bounds its supremum uniformly in $n$. It also bounds the rescaled second derivatives of the shell in local mean square. By stationarity, $\Delta^2 \Gamma_n$ is the covariance of the Laplacian of the rescaled shell at two points, interpreted in distributions. After mollification, Cauchy--Schwarz bounds these covariances by the uniform second-derivative moment bound. Passing to the distributional limit gives $\|\Delta^2 \Gamma_n\|_{L^\infty}\le C_{305}$, with support in the same fixed ball as $\Gamma_n$. Fourier transformation therefore gives
\[
 0\le\widehat \Gamma_n(\zeta)\le C_{306}\min(1,|\zeta|^{-4})
 \quad\text{for }\zeta\ne0,\ n\ge0 .
\]
Independence of the shells adds their spectral densities. For $\xi\ne0$, summing $3^{2n}\widehat \Gamma_n(3^n\xi)$ separately over $3^n|\xi|\le1$ and $3^n|\xi|>1$ gives $C_{307}|\xi|^{-2}$ as an upper bound, and $C_{307}|\xi|^{-4}$ when $|\xi|\ge1$. The same sum gives the covariance against tests of integral zero by monotone convergence of variances and polarization. Thus \eqref{Sass} applies whenever the total scalar stream in this planar shell model is Gaussian.

\begin{proof}[Proof of Proposition~\ref{alternating}]
Use the functions $\zeta,\zeta_0,\zeta_1$ and the shells defined after Proposition~\ref{alternating}. The denominator in $\zeta_1$ is positive because $\widehat\zeta$ is continuous and nonzero near the origin, while $\xi_1\xi_2$ is nonzero on a set of positive measure there.
Their ranges of dependence are at most $3^n/4$ and disjoint index sets are independent. The squared Fourier transforms $|\widehat\zeta_t|^2$ are invariant under coordinate permutations and sign changes for $t=0,1$. Together with the symmetry of each independent centred Gaussian field, this verifies the signed-permutation and negation requirements on the matrices. Both profiles $\zeta_t*W_n$ are smooth. Gaussian exponential square integrability bounds the sum of their derivative suprema through order two on $\square_0$, uniformly over the two types \cite{Bogachev}. Let $X$ be the sum of the three weighted suprema in (J3) for a shell of amplitude one on $\square_0$. There exist $C_{308}>0$ and $C_{309}\ge1$ with $\E e^{C_{308}X^2}\le C_{309}$ for both shell types. Taking $C_{308}/\sigma^2\ge1+\log C_{309}$ gives $\Prob(\sigma X>t)\le C_{309}e^{-C_{308}t^2/\sigma^2}\le e^{-t^2}$ for $t\ge1$.

For a unit slope $e$, symmetry under the signed permutations gives
\[
 \frac{\sigma^2}{(2\pi)^2}\int_{\R^2}
     \frac{|\xi\cdot J_{12}e|^2}{|\xi|^2}|\widehat\zeta_t(\xi)|^2\,d\xi
     =\frac{\sigma^2}{2}
 \quad\text{for }t=0,1 .
\]
Indeed, in the matrix $(2\pi)^{-2}\int_{\R^2}(\xi\otimes\xi)|\xi|^{-2}|\widehat\zeta_t(\xi)|^2\,d\xi$, sign symmetry makes the off-diagonal entries zero, and permutation symmetry makes the two diagonal entries equal. Their sum is $\|\zeta_t\|_2^2=1$ by Plancherel. Thus the projected variance for each unit slope is $\sigma^2|J_{12}e|^2/2=\sigma^2/2$ for either shell type. Distinct shells are centred and independent, so their cross terms vanish, and (J5) follows with $c_*=\sigma^2/(2\log 3)$.

Take $m$ to be the integer part of the midpoint of each block of a fixed parity $t$, and take $r=3^m$. Then the rescaled density $S_r$ converges locally uniformly away from zero to
\[
 S^{(t)}(\xi)=\sigma^2\sum_{j\in\mathbb Z}
       3^{2j}|\widehat\zeta_t(3^j\xi)|^2
 \quad\text{for }\xi\ne0 .
\]
To verify the limit, write the exact sum for $S_r$ with $j=n-m\ge-m$. Its term of index $j$ uses type $t_{m+j}$, which eventually equals $t$ because the distance from $m$ to either end of its block tends to infinity. The terms at $j\to-\infty$ have a geometric bound, and rapid Fourier decay bounds the tail at $j\to+\infty$ uniformly on each compact annulus. Thus $M_r(\xi)=|\xi|^2S_r(\xi)\to |\xi|^2 S^{(t)}(\xi)$ for every $\xi\ne0$. The uniform $L^\infty$ bound permits dominated convergence against every $L^1$ test, which gives weak-* convergence. On either coordinate axis away from zero $S^{(1)}$ vanishes, while $S^{(0)}>0$ there because $\widehat\zeta_0(0)\ne0$. Continuity on annuli shows that the densities differ on a set of positive measure. Theorem~\ref{critical} gives two distinct limiting laws.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{allalternating}]
The boundary of the block of index $j$ is $2^j-1$.
The lengths of adjacent blocks tend to infinity. Hence any limit
of the shifted type sequences is either constantly zero, constantly
one, or has one transition at an integer index. More precisely,
the nonconstant limits have the form
\[
 t_h^{i,k}=i\ \text{for }h<k,\qquad
 t_h^{i,k}=1-i\ \text{for }h\ge k,
 \quad\text{for }i\in\{0,1\},\ k\in\mathbb Z .
\]
To verify exhaustiveness, pass to a subsequence on which the type
at index zero is fixed. If the distance to both adjacent block
boundaries tends to infinity, every fixed finite index interval
has that one type eventually. Otherwise one boundary remains at
a bounded integer distance; another subsequence makes its relative
index fixed. The other boundary then tends to infinity, giving
one of the displayed sequences.
Both constant sequences arise at block midpoints. Every displayed
transition arises by observing at an integer distance $k$ before
a boundary of the appropriate parity.

Thus the set $\mathcal H$ consists precisely of the two constant
sequences of shell laws and the two orientations of these single
transitions. For a constant sequence of shell laws, the spectral sum is
$S^{(i)}_{\rho}$. A transition at index $k$ with dilation parameter $\rho$ has
density $\widetilde S^{(i)}_{\rho3^{-k}}$, by the change of index $h\mapsto h-k$.
As $k\in\mathbb Z$ and $1\le\rho\le3$ vary,
$\rho3^{-k}$ ranges over $(0,\infty)$.
Theorem~\ref{generalprofiles} proves the asserted complete list.

We next compare the laws $\mathfrak t_{i,\lambda}$.
On the first coordinate axis, $S_1(te_1)=0$ for every real $t$,
whereas $S_0(0)>0$. Dominated convergence in the sum over $h<0$
gives
\[\eqnumber{forwardtransition}
 \lim_{t\downarrow0}\widetilde S^{(0)}_{\lambda}(te_1)
   =\frac{\sigma^2S_0(0)}{8\lambda^2}
 \quad\text{for }\lambda>0 .
\]
Therefore the function $\widetilde S^{(0)}_{\lambda}$ determines $\lambda$.
For the opposite orientation,
$\widetilde S^{(1)}_{\lambda}(te_1)=\lambda^{-2}\widetilde S^{(1)}_{1}(te_1/\lambda)$.
The spectral bound gives $\widetilde S^{(1)}_{1}(te_1)\le C_{310}t^{-2}$ near
zero. Rapid decrease of $S_0$ makes $\widetilde S^{(1)}_{1}(te_1)$ decrease faster
than any negative power of $t$ as $t\to\infty$. It is positive
on a set of positive measure. Consequently
\[\eqnumber{reversetransition}
 0<\int_0^\infty t^2\widetilde S^{(1)}_{\lambda}(te_1)\,dt
     =\lambda\int_0^\infty t^2\widetilde S^{(1)}_{1}(te_1)\,dt<\infty
 \quad\text{for }\lambda>0 .
\]
This integral determines $\lambda$ in the second family.
The spectra are continuous away from zero, so equality almost
everywhere implies equality on the axis. Spectral injectivity in
Theorem~\ref{critical} therefore proves injectivity of both maps.

Finally, $S^{(1)}_{\rho}$ vanishes on the axis, while every transition
density is positive there at some point. The function $S^{(0)}_{\rho}$
is bounded above and below by positive multiples of $t^{-2}$ on
the entire positive axis: choose one term with $3^ht/\rho$ in
a fixed small interval where $S_0$ is positive, and use the
uniform spectral bound for the upper estimate.
The density $\widetilde S^{(0)}_{\lambda}$ has the finite positive limit
\eqref{forwardtransition}. For $\widetilde S^{(1)}_{\lambda}$, the same single-term lower bound uses an index $h\ge0$ when $t$ is sufficiently small, so this density has order $t^{-2}$ as $t\downarrow0$; it decreases rapidly at infinity.
These properties separate the two transition families from one
another and from both families $\{\mathfrak c_{i,\rho}:1\le\rho\le3\}$.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{nong}]
The compact supports give finite range, and the derivatives of $H_{n,ij}$ through order two are deterministically bounded by the $L^1$ norms of the corresponding derivatives of $\psi$. The symmetry assumptions follow from radiality, oddness of $\tanh$ and independence. Consequently the covariance of $H_{n,ij}$ is radial and compactly supported. Convolution with $\psi$ makes it smooth. Denote its Fourier transform by $S_0$. Then $S_0\ge0$ and $S_0$ is rapidly decreasing. By one-dimensional Gaussian integration by parts, the projection of $H_{n,ij}$ onto the first Wiener chaos is $C_{311}\psi*\eta*W_{n,ij}$, where
\[
 C_{311}=\E[1-\tanh^2((\eta*W_{n,ij})(0))]>0
 \quad\text{for }n\ge0,\ 1\le i<j\le d.
\]
Consequently $S_0\ge C_{311}^2|\widehat\psi\widehat\eta|^2$, with a strictly positive lower bound near zero.

Independence of the scalar entries above the diagonal and radiality give
\[
 \E|\mathcal P(\mathbf j_ne)(0)|^2
 =\frac{\sigma^2(d-1)}d\operatorname{Var}(H_{0,12}(0))
 \quad\text{for }n\ge0,\ |e|=1.
\]
Here we used $\sum_{i<j}|\theta\cdot J_{ij}e|^2=1-|\theta\cdot e|^2$ for unit vectors $\theta,e$. Define $c_*$ by setting $c_*\log3$ equal to this common variance. The projected shells are centred and independent, so their variances add over every block of scales, as required in (J5).

The rescaled shells are independent with one common law. By construction, $Z_\infty$ has the law of $Z_*$ in Theorem~\ref{allphaselimits}.

For each $\rho>0$, Theorem~\ref{allphaselimits} identifies the limit along $r=3^m\rho$ as the law of $-L_\rho Z_\infty$, and identifies these laws as the complete set of subsequential limits. To prove that each is non-Gaussian, fix $e=e_k$ with $1\le k\le d$ and choose a real $\chi\in C_c^\infty(\R^d)$ with nonzero integral. For $g=\nabla\chi$, one has $\int g=0$ and $\mathcal P g=g$. Choose $i<j$ with $J_{ij}e\ne0$. The contribution of the shell with index zero to the pairing with $g$ is the bounded random variable
\[
 \sigma\int_{\R^d} H_{0,ij}(\rho y)J_{ij}e\cdot\nabla\chi(y)\,dy
 \quad\text{for }\rho>0.
\]
Since $|\tanh|\le1$, $\psi\ge0$ and $\int\psi=1$, one has $|H_{0,ij}|\le1$. The displayed variable is therefore bounded in absolute value by $\sigma\int_{\R^d}|J_{ij}e\cdot\nabla\chi|$. By the spectral isometry, its variance is
\[
 \frac{\sigma^2}{(2\pi)^d}\int_{\R^d}
 \rho^{-d}S_0(\xi/\rho)|J_{ij}e\cdot\xi|^2
             |\widehat\chi(\xi)|^2\,d\xi>0
 \quad\text{for }\rho>0.
\]
Positivity follows because $S_0$ and $|\widehat\chi|$ are positive near zero and $J_{ij}e\ne0$. This summand is independent of the mean-square limit of all remaining contributions. If the complete pairing were Gaussian, Cram\'er's decomposition theorem \cite{Cramer} would make this independent summand Gaussian. A bounded Gaussian variable is constant, which contradicts its positive variance. Thus the law of $-L_\rho Z_\infty$ is non-Gaussian.
The radial, independent entries satisfy the covariance condition in Theorem~\ref{slopebrown}, which gives \eqref{browncov}.
\end{proof}

\subsection*{Gaussian examples with one limit and with a circle of limits}
\begin{proof}[Proof of Proposition~\ref{continuumexample}]
Choose a real radial $\zeta_*\in C_c^\infty(B_{1/8})$ with
$\|\zeta_*\|_2=1$ and $\int\zeta_*\ne0$. For an integer $N\ge1$, let
$W_{i,1},W_{i,2}$, $i=1,2$, be independent real spatial white noises.
Define a stationary scalar Gaussian field by
\[
 H_N=\frac1{\sqrt2}\sum_{i=1}^2
 \big((\zeta_*\cos(Nx_i))*W_{i,1}
       +(\zeta_*\sin(Nx_i))*W_{i,2}\big).
\]
Its covariance and spectral density are respectively
\[
 \Gamma_N(x)=\Gamma_{\zeta_*}(x)
       \frac{\cos(Nx_1)+\cos(Nx_2)}2,\qquad
 S_N(\xi)=\frac14\sum_{i=1}^2
 \big(|\widehat{\zeta_*}(\xi-Ne_i)|^2
        +|\widehat{\zeta_*}(\xi+Ne_i)|^2\big),
\]
where $\Gamma_{\zeta_*}(x)=\int_{\R^2}\zeta_*(y+x)\zeta_*(y)\,dy$.
Take independent copies $H_{N,n}$ of $H_N$ and set
\[
 \mathbf j_n(x)=\sigma H_{N,n}(3^{-n}x)J_{12}
 \quad\text{for }x\in\R^2,\ n\ge0 .
\]
Every reference field depends only on white noise within distance
$1/8$, so (J1) holds, and independence gives (J2). Smooth Gaussian
convolutions have exponential square integrability for the sum of
their derivative suprema through order two on a fixed cube. Taking
$\sigma>0$ sufficiently small, depending on $N$ and $\zeta_*$, gives
the precise bound in (J3), by the same exponential-moment estimate
used in Proposition~\ref{alternating}. The covariance $\Gamma_N$
is invariant under signed coordinate permutations. Gaussian
symmetry therefore proves (J4).

Since $\Gamma_N(0)=1$, Plancherel's identity and signed-permutation
symmetry give
\[
 \E|\mathcal P(\mathbf j_ne)(0)|^2=\frac{\sigma^2}{2}
 \quad\text{for }n\ge0,\ |e|=1 .
\]
The projected shells are centred and independent. Hence (J5) holds
with $c_*\log3=\sigma^2/2$.

The bilateral scalar density is
\[
 S_*^{(N)}(\xi)=\sigma^2\sum_{h\in\mathbb Z}3^{2h}S_N(3^h\xi)
 \quad\text{for }\xi\ne0 .
\]
Set $T_0=\log3$, $\omega=2\pi/T_0$, and define the continuous
$T_0$-periodic function
\[
 \mathcal S_N(t)=e^{2t}\int_{\mathbb S^1}
            S_*^{(N)}(e^t\vartheta)\,d\vartheta
 \quad\text{for }t\in\R .
\]
Absolute summability on bounded $t$-intervals follows from the rapid
decrease of $S_N$. Its first Fourier coefficient is
\[
 \widehat{\mathcal S_N}(1)=\frac{\sigma^2}{T_0}
       \int_{\R^2}|\xi|^{-\mathrm i \omega}S_N(\xi)\,d\xi .
\]
In each of the four summands defining $S_N$, substitute
$\xi=\zeta+\varepsilon Ne_i$. For almost every fixed $\zeta$,
\[
 N^{\mathrm i \omega}|\zeta+\varepsilon Ne_i|^{-\mathrm i \omega}\to1
 \quad\text{as }N\to\infty,
 \quad\text{for }i\in\{1,2\},\ \varepsilon\in\{-1,1\} .
\]
These factors have modulus one. Dominated convergence and Plancherel's
identity therefore give
\[
 N^{\mathrm i \omega}\int_{\R^2}|\xi|^{-\mathrm i \omega}S_N(\xi)\,d\xi
   \to\int_{\R^2}|\widehat{\zeta_*}(\zeta)|^2\,d\zeta=(2\pi)^2
 \quad\text{as }N\to\infty .
\]
Choose $N$ sufficiently large that $\widehat{\mathcal S_N}(1)\ne0$.
If $\mathfrak m_\rho=\mathfrak m_{\rho'}$, spectral injectivity in
Corollary~\ref{phasespectral} gives
$S_{*,\rho}^{(N)}=S_{*,\rho'}^{(N)}$. After multiplication by $e^{2t}$, their angular integrals are
$\mathcal S_N(t-\log\rho)$ and $\mathcal S_N(t-\log\rho')$.
Equality of their first Fourier coefficients consequently gives
\[
 e^{-\mathrm i \omega\log\rho}\widehat{\mathcal S_N}(1)
   =e^{-\mathrm i \omega\log\rho'}\widehat{\mathcal S_N}(1).
\]
Since the common coefficient is nonzero,
$\log\rho-\log\rho'\in T_0\mathbb Z$.
The converse follows from Lemma~\ref{profileprojection}.
Thus the continuous map from $\R/(T_0\mathbb Z)$ to the complete set
of limiting laws is injective. A continuous bijection from a compact
space to a Hausdorff space is a homeomorphism, which proves the
assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{homogeneousexample}]
Choose a nonzero real radial $\varphi\in C_c^\infty(B_{1/48})$.
Let $W$ be real white noise on $\R^d\times[1,3]$ with control measure
$dy\,dt$, and define
\[
 H(x)=\int_1^3\int_{\R^d}
 t^{-(d+1)/2}\varphi((x-y)/t)\,W(dy,dt)
 \quad\text{for }x\in\R^d .
\]
The kernels and all their spatial derivatives are square integrable,
uniformly for $1\le t\le3$. Differentiation under the stochastic
integral gives local Sobolev regularity of every order; Sobolev
embedding therefore gives a smooth version of $H$. Translation
invariance of white noise makes this Gaussian field stationary. Its values in two sets at distance greater than $1/8$ depend
on disjoint restrictions of $W$. Its spectral density is
\[
 S_H(\xi)=\int_1^3t^{d-1}|\widehat\varphi(t\xi)|^2\,dt
 \quad\text{for }\xi\in\R^d .
\]
Take independent copies $H_{n,ij}$ for $n\ge0$ and $1\le i<j\le d$,
and set
\[
 \mathbf j_n(x)=\sigma\sum_{i<j}H_{n,ij}(3^{-n}x)J_{ij}
 \quad\text{for }x\in\R^d,\ n\ge0 .
\]
The reference scalar entries have spectral density $S_0=\sigma^2 S_H$.
Finite range, independence, Gaussian symmetry and radial covariance
give (J1), (J2) and (J4). Gaussian exponential square integrability
of the local derivative suprema gives (J3) after choosing $\sigma>0$
sufficiently small. The radial covariance identity used in
Proposition~\ref{nong} gives (J5), with
$c_*\log3=\sigma^2(d-1)\E[H(0)^2]/d$.

Substituting $u=3^ht$ and summing the disjoint intervals
$[3^h,3^{h+1}]$ gives
\[
 \begin{aligned}
 S_*(\xi)
 &=\sigma^2\sum_{h\in\mathbb Z}3^{dh}
              \int_1^3t^{d-1}|\widehat\varphi(3^ht\xi)|^2\,dt\\
 &=\sigma^2\int_0^\infty u^{d-1}|\widehat\varphi(u\xi)|^2\,du
   =\sigma^2 C_{312}|\xi|^{-d}
 \quad\text{for }\xi\ne0 ,
 \end{aligned}
\]
where $C_{312}=\int_0^\infty
r^{d-1}|\widehat\varphi(re_1)|^2\,dr>0$.
Corollary~\ref{phasespectral} therefore gives the unique limit with
$M\equiv\sigma^2C_{312}$.
\end{proof}

\subsection*{Changes of slope across a growing range of radii}
Let $r_j=3^j$ and $P_{m,m+k}e=e_{r_{m+k}}[\phi_{e,r_m}]$, using $P_{m,m+k}=\mathrm I_d$ if the coordinates at $r_m$ do not exist. Choose deterministic positive integers $n=n(m)$ such that
$n(m)\to\infty$ and $n(m)=O(m^a)$ for some fixed $0<a<1$,
as the integer $m$ tends to infinity. Put $T_h=(\mathcal P\mathbf j_h)(0)$ for integers $h\ge0$. At $t=k/n$, for integers $0\le k\le n$, set
\[
 X_m(t)=\sqrt{m/n}(P_{m,m+k}-\mathrm I_d),\qquad
 A_m(t)=\frac{1}{2c_*n\log3}\sum_{h=m}^{m+k-1}\operatorname{Cov}(T_h)
 \quad\text{for }t=k/n,\ 0\le k\le n .
\]
Extend $X_m$ and $A_m$ to $[0,1]$ by linear interpolation. In $T_h$ the projection acts on each column of $\mathbf j_h$. Since $T_h$ is centred, its covariance tensor is defined by $[\operatorname{Cov}(T_h)]_{ij,kl}=\E[(T_h)_{ij}(T_h)_{kl}]$ for $1\le i,j,k,l\le d$.

For each unit vector $e$, linearly interpolate the values $\sqrt{m/n}\log|P_{m,m+k}e|$ at $t=k/n$. If $P_{m,m+k}e=0$ for any $0\le k\le n$, take this path to be identically zero. In the covariance formula below, $\delta_{ij}$ is the Kronecker delta.
\begin{theorem}\label{slopebrown}
Under the standing shell assumptions, the laws of $X_m$ are tight in $C([0,1];\R^{d\times d})$. Along a given subsequence of $m\to\infty$, these laws converge if and only if $A_m$ converges uniformly on $[0,1]$ along that subsequence. If $A$ is the uniform limit, the limiting process $B$ is continuous, centred Gaussian, with independent increments and covariance
\[
 \E[B_{ij}(s)B_{kl}(t)]=A_{ij,kl}(\min\{s,t\})
 \quad\text{for }0\le s,t\le1,\quad 1\le i,j,k,l\le d .
\]
In particular, $\E|B(t)e|^2=t|e|^2/2$ for every $0\le t\le1$ and $e\in\R^d$.

Suppose in addition that the fields $x\mapsto \mathbf j_h(3^hx)$, $h\ge0$, have the same law, their upper triangular entries have a common radial spectral density, and distinct upper triangular entries have zero cross-covariance at every spatial separation. Then the limit is a matrix Brownian motion satisfying
\[\eqnumber{browncov}
 \E[B_{ij}(s)B_{kl}(t)]
 =\min(s,t)\frac{(d+1)\delta_{ik}\delta_{jl}-\delta_{ij}\delta_{kl}-\delta_{il}\delta_{jk}}
 {2(d-1)(d+2)}\quad\text{for }0\le s,t\le1 .
\]
The same covariance holds for the mollified log-correlated Gaussian model. In each case of convergence and for a unit $e$, the polygonal interpolation of $\sqrt{m/n}\log|P_{m,m+k}e|$ converges to $e\cdot B(t)e$. In the two radial models this scalar Brownian motion has variance $t/[2(d+2)]$.
\end{theorem}

\smallskip\noindent\textit{Time normalization.}
The covariance in \eqref{browncov} satisfies
$\E[B(t)^{\mathsf T}B(t)]=(t/2)\mathrm I_d$.
In \cite[(B1)--(B3)]{KOW}, the corresponding expectation at time
$\tau$ is $\tau\mathrm I_d$. Thus the Brownian motion in
\eqref{browncov} has the law of that process evaluated at
$\tau=t/2$. The quadratic covariance determines this identification.

\begin{proposition}\label{all-radius-energy-windows}
On one event of probability one, for every $0<\delta<1$ and
$0<\kappa<(1-\delta)/2$ there are almost surely finite constants
$C_{7}(\omega)>0$ and $R_0(\omega)>1$ such that
\[\eqnumber{all-radius-energy-window-estimate}
 \sup_{\substack{u\in\A\setminus\R\\
                 S>1,\ |\log(S/R)|\le(\log R)^\delta}}
 \left|\frac{H_S(u)}{H_R(u)}-1\right|
 \le C_{7}(\omega)(\log R)^{-\kappa}
 \quad\text{for }R\ge R_0(\omega).
\]
\end{proposition}
For a sequence of radii $(R_j)$ with $R_j\ge3$ and $0<\delta<1$, set
\[
 I_j^\delta=
 \big[R_j\exp(-(\log R_j)^\delta),\,
      R_j\exp((\log R_j)^\delta)\big]
 \quad\text{for }j\ge1.
\]

\begin{corollary}\label{energy-growing-intervals}
There are deterministic triadic radii $R_j\to\infty$ such that, on one event of probability one,
\[
 \sup_{\substack{R\in I_j^\delta\\u\in\A\setminus\R}}
 \frac{H_L(u)}{H_R(u)}\to0
 \quad\text{as }j\to\infty\text{ for each }L\ge1,\ 0<\delta<1.
\]
Consequently, for every $0<\delta<1$ and every $u\in\A\setminus\R$,
\[
 \inf_{R\in I_j^\delta}H_R(u)\to\infty,
 \qquad
 \inf_{R\in I_j^\delta}b_R|e_R[u]|^2\to\infty
 \quad\text{as }j\to\infty.
\]
For the same radii, almost surely,
\[
 \sup_{\substack{R\in I_j^\delta\\ u\in\A\setminus\R}}
 \left|\frac{H_R(u)}{H_{R_j}(u)}-1\right|\to0
 \quad\text{as }j\to\infty\text{ for each }0<\delta<1.
\]
\end{corollary}


\begin{proof}[Proof of Theorem~\ref{slopebrown}]
Put $\beta_j=b_{r_j}$ and use the matrices $D_j$ and $E_s$ from Lemma~\ref{r7red-first-order}. By that lemma, \eqref{r7red-brownstep} and \eqref{r7red-browntelescope} hold, and $\sup_s\|E_s\|_p<\infty$ for every finite $p\ge2$.
For $p>2$ and $\varepsilon>0$, the probability that $\max_{m\le s\le m+n}|E_s|>\varepsilon\sqrt n$ is at most $(n+1)C_{133}(p)^p\varepsilon^{-p}n^{-p/2}$ by Markov's inequality and the union bound. This tends to zero as $n\to\infty$.

For deterministic $a_m>0$, the notation $Z_m=O_{\Prob}(a_m)$ means that $Z_m/a_m$ is bounded in probability, and $Z_m=o_{\Prob}(a_m)$ means that $Z_m/a_m\to0$ in probability. Write $c_j=\beta_j^{-1}$ and $L_j=P_{j,j+1}$. Uniqueness of the normalised coordinates gives
\[
 P_{m,m+k}=L_{m+k-1}\cdots L_m
 \quad\text{for }1\le k\le n
\]
once the moment maps in the window are bijective. By \eqref{r7red-brownstep} and \eqref{r7red-browntelescope} at $k=1$,
\[
 L_j=\mathrm I_d+c_j(T_j+E_j-E_{j+1}+u_j),\qquad
 |u_j|=O(j^{-\tau})
\]
almost surely for all sufficiently large $j$. Choose $a/2<\tau<1/2$. The endpoint matrices $G_j=\mathrm I_d+c_jE_j$ satisfy $\max_{m\le j\le m+n}|G_j-\mathrm I_d|=o_{\Prob}(\sqrt{n/m})$ by the maximal endpoint bound. Hence $\max_{m\le j\le m+n}\|G_j-\mathrm I_d\|_{\rm op}<1/2$ with probability tending to one. On this event $\|G_j^{-1}\|_{\rm op}\le2$ throughout the window. Put $M_j=\mathrm I_d+c_jT_j$. Define $R_j$ on this event by $G_{j+1}L_jG_j^{-1}=M_j+R_j$. Multiplication on the right by $G_j$ gives
\[
 R_jG_j=c_ju_j+(c_{j+1}-c_j)E_{j+1}
 +c_{j+1}c_jE_{j+1}(T_j+E_j-E_{j+1}+u_j)
 -c_j^2 T_j E_j .
\]
The $u_j$ terms sum to $O_{\Prob}(n m^{-1/2-\tau})$ since $\max_j|c_{j+1}E_{j+1}|=o_{\Prob}(1)$. The remaining products have uniformly bounded first moments before multiplication by $c_j^2$ or $c_jc_{j+1}$, by Cauchy--Schwarz. Also $|c_{j+1}-c_j|\le C_{134} m^{-3/2}$ throughout the window. Consequently
\[\eqnumber{brownremainder}
 \sum_{j=m}^{m+n-1}|R_j|
 =O_{\Prob}(n/m+n m^{-1/2-\tau})
 =o_{\Prob}(\sqrt{n/m})
 \quad\text{as }m\to\infty .
\]

Set $S_0=\mathrm I_d$ and $S_{k+1}=M_{m+k}S_k$ for $0\le k<n$. With $\mathcal F_k=\sigma(T_m,\ldots,T_{m+k-1})$ for $k\ge1$, independence and $\E T_{m+k}=0$ give $\E[S_{k+1}\mid\mathcal F_k]=S_k$ for $0\le k<n$, where $\mathcal F_0$ is trivial. With the Frobenius norm, conditional expectation gives
$\E|S_{k+1}|^2\le(1+C_{134}/m)\E|S_k|^2$. Iteration from $S_0=\mathrm I_d$ gives $\max_{0\le k\le n}\E|S_k|^2\le d\exp(C_{134}n/m)$, which is bounded as $m\to\infty$ since $n=o(m)$. Orthogonality of the martingale increments and Doob's inequality then give
$\E\max_{l\le k}|S_l-\mathrm I_d|^2\le C_{134}k/m$. Taking $k=n$ and using $n/m\to0$, we obtain $\max_{0\le l\le n}\|S_l-\mathrm I_d\|_{\rm op}<1/2$ with probability tending to one. On this event $\|S_l\|_{\rm op}\le3/2$ and $\|S_l^{-1}\|_{\rm op}\le2$ for every $0\le l\le n$. 

On the event where both inverse bounds hold, set $V_0=\mathrm I_d$ and $V_{k+1}=(M_{m+k}+R_{m+k})V_k$ for $0\le k<n$. Since $S_{k+1}=M_{m+k}S_k$, we have $S_{k+1}^{-1}V_{k+1}=(\mathrm I_d+S_{k+1}^{-1}R_{m+k}S_k)S_k^{-1}V_k$. The bounds $\|S_{k+1}^{-1}\|_{\rm op}\le2$ and $\|S_k\|_{\rm op}\le3/2$ show that the perturbation in parentheses has distance at most $3\|R_{m+k}\|_{\rm op}$ from $\mathrm I_d$. Expanding the product gives $\max_{0\le k\le n}\|S_k^{-1}V_k-\mathrm I_d\|_{\rm op}\le\exp(3\sum_{j=m}^{m+n-1}\|R_j\|_{\rm op})-1$. Reversing the endpoint change of basis, $P_{m,m+k}=G_{m+k}^{-1}V_kG_m$ once all slope bases exist. Together with \eqref{brownremainder} and the maximal bound for $G_j-\mathrm I_d$, this gives
$\max_{0\le k\le n}|P_{m,m+k}-S_k|=o_{\Prob}(\sqrt{n/m})$.

To linearize $S_k$, observe that $S_k-\mathrm I_d-\sum_{j=m}^{m+k-1}c_jT_j$ is a martingale whose increments are $c_{m+l}T_{m+l}(S_l-\mathrm I_d)$. By the preceding second moments and independence, its expected squared maximum is at most $C_{134}\sum_{l<n}m^{-1}(l/m)\le C_{134}(n/m)^2$. Replacing $c_j$ by $c_m$ gives a further martingale with expected squared maximum at most $C_{134} n^3/m^3$, since $|c_j-c_m|\le C_{134} n m^{-3/2}$. Both errors are $o_{\Prob}(\sqrt{n/m})$. Since $\beta_m^2=2c_*m\log3$, we obtain
\[\eqnumber{brownlinear}
 \max_{k\le n}\left|X_m(k/n)-
  \frac{\sum_{h=m}^{m+k-1}T_h}{\sqrt{2c_*n\log3}}\right|
 \to0\quad\text{in probability}.
\]

The covariance paths are uniformly bounded and uniformly Lipschitz by the second-moment estimates for the shells. Pass to a subsequence on which the covariance paths converge uniformly to $A$. The uniform fourth moments of $T_h$ give
\[
 \frac1n\sum_{h=m}^{m+n-1}
 \E\big[|T_h|^2\mathbf1_{\{|T_h|>\varepsilon\sqrt n\}}\big]
 \le \frac{C_{134}}{\varepsilon^2n}\to0
 \quad\text{for every }\varepsilon>0 .
\]
This is Lindeberg's condition for the independent triangular array in \eqref{brownlinear}, up to its fixed normalisation factor. Apply the scalar Lindeberg central limit theorem to linear combinations of the increments over a finite time partition. After rounding the partition endpoints to the shell mesh, disjoint increments use disjoint shell indices. The finitely many endpoint errors tend to zero in probability by the uniform second moments, and the uniform covariance convergence identifies the limiting variances. This gives the centred Gaussian finite-dimensional limit with independent increments and the asserted covariance. Let $Y_m$ be the polygonal interpolation of the independent sum in \eqref{brownlinear}. For $0\le s<t\le1$, define
\[
 a_h=n\big|[s,t]\cap[(h-m)/n,(h-m+1)/n]\big|
 \quad\text{for }m\le h<m+n .
\]
Then $0\le a_h\le1$, $\sum_h a_h=n(t-s)$ and
$Y_m(t)-Y_m(s)=(2c_*n\log3)^{-1/2}\sum_h a_hT_h$.
By centring, independence and the uniform fourth moments,
\[
 \E|Y_m(t)-Y_m(s)|^4
 \le C_{135}n^{-2}\left(\sum_h a_h^2\right)^2
 \le C_{135}|t-s|^2
 \quad\text{for }0\le s<t\le1 .
\]
Since $Y_m(0)=0$, the continuous-path tightness criterion gives tightness of these laws. The interpolation of the error in \eqref{brownlinear} has supremum bounded by its maximum on the mesh, so the laws of $X_m$ are tight as well. At arbitrary times, the covariance differs from $A_m(\min\{s,t\})$ by $O(n^{-1})$, since at most two shell terms are partly included. Thus uniform convergence of $A_m$ identifies the stated limiting covariance. Conversely, if the laws converge, every uniformly convergent subsequence of the covariance paths gives that same Gaussian law. Its covariance is unique, so all covariance subsequences have the same limit. Compactness then gives uniform convergence of $A_m$.

For $k=\lfloor nt\rfloor$ and $|e|=1$, (J5) and independence give $\sum_{h=m}^{m+k-1}\E|T_h e|^2=c_*k\log3+O(1)$ uniformly in $m$ and $k$. Dividing by $2c_*n\log3$ and passing to the covariance limit gives $\E|B(t)e|^2=t/2$. Homogeneity gives the formula for all $e$.

For the covariance formula \eqref{browncov}, impose the additional hypotheses of Theorem~\ref{slopebrown} on the rescaled shells. The upper-triangular entries then have a common radial spectral density, and distinct entries have zero cross-covariance at every separation. Summation over those entries and spherical integration show that the one-shell covariance tensor is proportional to
\[
 \int_{\mathbb S^{d-1}}\theta_i\theta_k(\delta_{jl}-\theta_j\theta_l)\,d\theta .
\]
Indeed the sum over skew matrices of $(\theta\cdot J_{uv}e_j)(\theta\cdot J_{uv}e_l)$ equals $\delta_{jl}-\theta_j\theta_l$. Identical distributions after dilation and the block variance bound give $\E|T_he|^2=c_*\log3$ for unit $e$. The spherical second and fourth moments now give \eqref{browncov} after division by $2c_*\log3$.

For the continuous log-correlated Gaussian example we construct the matrices $\widehat T_h$ and $\widehat E_s$ in \eqref{r7red-browntelescope} on the underlying Gaussian spectral measures, with control $(2\pi)^{-d}|\xi|^{-d}\,d\xi$. Put $I_h=\{\xi:r_{h+1}^{-1}<|\xi|\le r_h^{-1}\}$. The matrix $\widehat T_h$ is the integral with scalar multiplier $\lambda\mathbf1_{I_h}(\xi)$ besides the angular matrix projection, and $\widehat E_s$ is the integral with multiplier
\[
 \lambda\big(\widehat\eta(\xi)\widehat{\varpi}(r_s\xi)-\mathbf1_{|\xi|\le r_s^{-1}}\big).
\]
This yields \eqref{r7red-browntelescope} exactly. To bound the endpoint variances, use $\widehat{\varpi}(0)=1$, the bounded first derivative of $\widehat{\varpi}$ and $\varpi\in W^{1,1}$ to obtain
\[
 \int_{\R^d}\big|\widehat{\varpi}(\zeta)-\mathbf1_{\{|\zeta|\le1\}}\big|^2|\zeta|^{-d}\,d\zeta<\infty .
\]
After dilation, this integral bounds the contribution of $\widehat\eta(\xi)(\widehat{\varpi}(r_s\xi)-\mathbf1_{\{|\xi|\le r_s^{-1}\}})$ since $|\widehat\eta|\le1$. Lipschitz continuity at zero bounds the contribution of $(\widehat\eta-1)\mathbf1_{\{|\xi|\le r_s^{-1}\}}$ by $O(r_s^{-2})$. Gaussianity gives all the required endpoint moments. The matrices $\widehat T_h$ are independent identically distributed Gaussian matrices from disjoint annuli. Their angular covariance integral has prefactor $\lambda^2\log3/(2\pi)^d$, which gives \eqref{browncov} with the displayed log-model value of $c_*$. Using $\mathrm I_d+c_j\widehat E_j$ in the change of basis and $\mathrm I_d+c_j\widehat T_j$ in the martingale product gives \eqref{brownlinear} with $\widehat T_h$ in the sum. The same independent-array argument gives the path limit whenever $n\to\infty$ and $n=O(m^a)$ with $0<a<1$.

For the radial fluctuations, tightness of $\|X_m\|_\infty$ controls the Taylor expansion $\log|e+v|=e\cdot v+O(|v|^2)$ for unit $e$. At the mesh points its normalised remainder is $O_{\Prob}(\sqrt{n/m})$. Linear interpolation preserves the uniform bound. Contracting \eqref{browncov} with four copies of $e$ proves the radial variance formula.
\end{proof}

\begin{lemma}\label{matrix-window-moments}
Let $(T_j)_{j\ge1}$ be independent centred real $d\times d$ matrices
such that $\sup_j\E|T_j|^p<\infty$ for every $p\ge2$, and put
$c_j=(2c_*j\log3)^{-1/2}$. For integers $m,n\ge1$, define
\[
 S_0=\mathrm I_d,\qquad S_{k+1}=(\mathrm I_d+c_{m+k}T_{m+k})S_k
 \quad\text{for }0\le k<n.
\]
For each $p\ge2$ and $A\ge1$ there is a deterministic constant
$C_{136}>0$, depending only on $p,A,d,c_*$ and
$\sup_j\E|T_j|^p$, such that
\[\eqnumber{matrix-window-moment-estimate}
 \E\max_{0\le k\le n}|S_k-\mathrm I_d|^p
 \le C_{136}(n/m)^{p/2}
 \quad\text{for integers }m\ge1,\quad1\le n\le Am.
\]
\end{lemma}
\begin{proof}
Let $\mathcal F_k=\sigma(T_m,\ldots,T_{m+k-1})$, with
$\mathcal F_0$ trivial. The Euclidean inequality
\[
 |X+Y|^p\le |X|^p+p|X|^{p-2}X:Y
       +C_{137}(p)\big(|X|^{p-2}|Y|^2+|Y|^p\big)
 \quad\text{for }X,Y\in\R^{d\times d}
\]
follows by Taylor's formula, with the linear term interpreted as zero
at $X=0$. Apply it with $X=S_k$ and
$Y=c_{m+k}T_{m+k}S_k$. Independence and centring cancel the conditional
expectation of the linear term. The moment assumptions and
$c_{m+k}\le C_{138}m^{-1/2}$ then give
\[
 \E[|S_{k+1}|^p\mid\mathcal F_k]
 \le(1+C_{139}(p)/m)|S_k|^p
 \quad\text{for }0\le k<n.
\]
Iterating this estimate yields
$\max_{k\le n}\E|S_k|^p\le d^{p/2}\exp(C_{139}(p)A)$.

Since $S_k$ is $\mathcal F_k$-measurable and $T_{m+k}$ is independent of $\mathcal F_k$ with mean zero, $S_k-\mathrm I_d$ is a matrix-valued martingale with increments $c_{m+k}T_{m+k}S_k$. Apply the discrete martingale
square-function inequality \cite[Theorem~1.1]{BDG} to each matrix
entry. Summing the resulting bounds and using equivalence of norms
in this fixed finite dimension gives
\[
 \E\max_{k\le n}|S_k-\mathrm I_d|^p
 \le C_{140}(p,d)\E\left(
       \sum_{k=0}^{n-1}c_{m+k}^2|T_{m+k}S_k|^2\right)^{p/2}.
\]
Set $a_k=c_{m+k}^2$ and $a=\sum_{k<n}a_k\le C_{141}n/m$.
Weighted Jensen's inequality bounds the right-hand side by
\[
 C_{140}(p,d)a^{p/2-1}
       \sum_{k=0}^{n-1}a_k\E|T_{m+k}S_k|^p.
\]
Here $T_{m+k}$ is independent of $S_k$. By the preceding bound on
$\E|S_k|^p$ and the uniform $p$th moments of $T_{m+k}$, the last
expression is at most $C_{136}a^{p/2}$, after adjusting the constant.
This proves \eqref{matrix-window-moment-estimate}.
\end{proof}

\begin{lemma}\label{all-index-slope-windows}
Under the standing assumptions, on one event of probability one,
for every $0<\delta<1$, $0<\kappa<(1-\delta)/2$ and $A\ge1$ there
are almost surely finite constants $C_{142}(\omega)$ and
$m_0(\omega)$ such that
\[\eqnumber{all-index-slope-window-estimate}
 \max_{0\le k\le\lfloor A m^\delta\rfloor}
       \|P_{m,m+k}-\mathrm I_d\|_{\rm op}
 \le C_{142}(\omega)m^{-\kappa}
 \quad\text{for integers }m\ge m_0(\omega).
\]
\end{lemma}
\begin{proof}
Use the matrices $T_j,E_j$ and $u_j$ from the proof of Theorem~\ref{slopebrown}. Set
\[
 c_j=(2c_*j\log3)^{-1/2}\quad\text{for integers }j\ge1.
\]
The notation $O_\omega(a_j)$ denotes a bound by an almost surely finite random constant times $a_j$, for all sufficiently large $j$.
Equations~\eqref{r7red-brownstep} and
\eqref{r7red-browntelescope} give
\[
 L_j:=P_{j,j+1}
   =\mathrm I_d+c_j(T_j+E_j-E_{j+1}+u_j),\qquad
 |u_j|=O_\omega(j^{-\tau})
 \quad\text{for every }0<\tau<1/2
\]
almost surely for all sufficiently large integer $j$.
The matrices $T_j$ are independent and centred, and both $T_j$ and
$E_j$ have uniformly bounded moments of every finite order.
Consequently, for every $\varepsilon>0$, Markov's inequality with
$p\varepsilon>1$ and Borel--Cantelli give
\[\eqnumber{endpoint-polynomial-bound}
 |T_j|+|E_j|\le C_{143}(\omega)j^\varepsilon
 \quad\text{for all sufficiently large integers }j.
\]

Fix $\delta,\kappa,A$ in the stated ranges and set
$n=\lfloor Am^\delta\rfloor$. Choose
\[
 \max\{0,\delta-\tfrac12+\kappa\}<\tau<\tfrac12,
 \qquad
 0<\varepsilon<\min\{\tfrac12-\kappa,
                         (1-\delta-\kappa)/2\}.
\]
Put $G_j=\mathrm I_d+c_jE_j$ and $M_j=\mathrm I_d+c_jT_j$.
By \eqref{endpoint-polynomial-bound}, $G_j$ is invertible for every
sufficiently large $j$, with $\|G_j^{-1}\|_{\rm op}\le2$.
Define $R_j$ by $G_{j+1}L_jG_j^{-1}=M_j+R_j$.
Multiplication by $G_j$ gives the exact identity
\[
 \begin{aligned}
 R_jG_j={}&c_ju_j+(c_{j+1}-c_j)E_{j+1}\\
 &+c_{j+1}c_jE_{j+1}(T_j+E_j-E_{j+1}+u_j)
       -c_j^2T_jE_j .
 \end{aligned}
\]
Since $|c_{j+1}-c_j|\le C_{144}j^{-3/2}$, the bounds for
$u_j,T_j,E_j$ yield
\[\eqnumber{pathwise-window-remainder}
 \sum_{j=m}^{m+n-1}|R_j|
 \le C_{145}(\omega)
       \big(m^{\delta-1/2-\tau}
          +m^{\delta-3/2+\varepsilon}
          +m^{\delta-1+2\varepsilon}\big)
 =O_\omega(m^{-\kappa}).
\]
The parameter choices also give
$\max_{m\le j\le m+n}|G_j-\mathrm I_d|=O_\omega(m^{-\kappa})$.

Let $S_0=\mathrm I_d$ and $S_{k+1}=M_{m+k}S_k$.
Choose $p\ge2$ so large that
$p((1-\delta)/2-\kappa)>1$.
By Lemma~\ref{matrix-window-moments} and Markov's inequality,
\[
 \Prob\left(\max_{k\le n}|S_k-\mathrm I_d|>m^{-\kappa}\right)
 \le C_{146}(p,A)m^{-p((1-\delta)/2-\kappa)}
 \quad\text{for integers }m\ge1.
\]
The right-hand side is summable in $m$. Hence, by Borel--Cantelli,
$\max_{k\le n}|S_k-\mathrm I_d|\le m^{-\kappa}$ for all sufficiently large
$m$, almost surely. In particular,
$\max_{k\le n}\|S_k\|_{\rm op}\le3/2$ and
$\max_{k\le n}\|S_k^{-1}\|_{\rm op}\le2$ eventually.

Define $V_0=\mathrm I_d$ and
$V_{k+1}=(M_{m+k}+R_{m+k})V_k$. The product identity gives
\[
 S_{k+1}^{-1}V_{k+1}
 =\big(\mathrm I_d+S_{k+1}^{-1}R_{m+k}S_k\big)S_k^{-1}V_k
 \quad\text{for }0\le k<n.
\]
Using the preceding inverse bounds and
\eqref{pathwise-window-remainder}, we obtain
\[
 \max_{k\le n}\|S_k^{-1}V_k-\mathrm I_d\|_{\rm op}
 \le\exp\left(3\sum_{j=m}^{m+n-1}|R_j|\right)-1
 =O_\omega(m^{-\kappa}).
\]
Finally, the change of basis telescopes to
$P_{m,m+k}=G_{m+k}^{-1}V_kG_m$.
Combining this identity with the bounds for $G_j,S_k,V_k$ proves
\eqref{all-index-slope-window-estimate}.

Intersect the events just constructed over rational
$\delta,\kappa$ in their stated open ranges and over positive integer
$A$. Given any admissible real parameters, choose rational
$\delta'>\delta$ and $\kappa'>\kappa$ with
$\kappa'<(1-\delta')/2$, and an integer $A'\ge A$.
The estimate for these parameters implies the desired estimate,
with an increased lower index if necessary. This gives one event
for all the parameters.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{all-radius-energy-windows}]
First let $R=3^m$ and consider integers $k$ with
$|k-m|\le A m^\delta$, where $A$ is fixed.
For $k\ge m$, Lemma~\ref{all-index-slope-windows} gives
$P_{m,k}=\mathrm I_d+O_\omega(m^{-\kappa})$ uniformly in $k$.
For $k<m$, put $l=m-\lceil A m^\delta\rceil$ and apply that lemma
from $l$ through the next $2\lceil A m^\delta\rceil$ indices,
increasing its fixed window constant because $l/m\to1$.
Then $P_{l,k}$ and $P_{l,m}$ both equal
$\mathrm I_d+O_\omega(m^{-\kappa})$. By uniqueness of the slope-normalised
coordinates,
\[
 e_{3^k}[\phi_{e,3^m}]=P_{l,k}P_{l,m}^{-1}e
 \quad\text{for }l\le k\le m,\quad e\in\R^d.
\]
Thus the slope change relative to $3^m$ equals
$\mathrm I_d+O_\omega(m^{-\kappa})$ throughout the whole window.
Since $b_{3^k}/b_{3^m}=(k/m)^{1/2}=1+O(m^{\delta-1})$, and
$\kappa<(1-\delta)/2$, \eqref{r7red-ratio}, with any fixed exponent
$\beta\in(\kappa,1/2)$, yields
\[
 \max_{|k-m|\le A m^\delta}\ 
 \sup_{u\in\A\setminus\R}
 \left|\frac{H_{3^k}(u)}{H_{3^m}(u)}-1\right|
 =O_\omega(m^{-\kappa})
 \quad\text{as }m\to\infty.
\]
For arbitrary $R$ and $S$ in \eqref{all-radius-energy-window-estimate},
choose integers $m,k$ with $3^m\le R<3^{m+1}$ and
$3^k\le S<3^{k+1}$. The condition on the logarithms gives
$|k-m|\le A m^\delta$ for a deterministic $A$ and all sufficiently
large $m$. Lemma~\ref{r7red-energy-scale-comparison}, with an exponent
$\alpha\in(\kappa,1/2)$, gives
$H_R(u)/H_{3^m}(u)=1+O(m^{-\alpha})$ and
$H_S(u)/H_{3^k}(u)=1+O(m^{-\alpha})$ uniformly in $u$ and the
selected radii. Multiplying these ratios proves
\eqref{all-radius-energy-window-estimate}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{energy-growing-intervals}]
Take $R_j=3^j$ for integers $j\ge1$ and work on the common event of Theorem~\ref{ev-history-sharp-energy}, Proposition~\ref{all-radius-energy-windows}, and \eqref{r7red-ratio}. Fix $L\ge1$ and $0<\delta<1$, and choose $0<\varepsilon<1/(d+2)$. The lower endpoint of $I_j^\delta$ tends to infinity, and
\[
 \inf_{R\in I_j^\delta}\log R
 =\log R_j-(\log R_j)^\delta
 \quad\text{for }j\ge1.
\]
Applying \eqref{ev-universal-local-energy} uniformly over $R\in I_j^\delta$ therefore gives
\[
 \sup_{\substack{R\in I_j^\delta\\u\in\A\setminus\R}}
       \frac{H_L(u)}{H_R(u)}
 \le C_2(\omega,L,\varepsilon)
       \big(\log R_j-(\log R_j)^\delta\big)^{-1/(d+2)+\varepsilon}
 \to0
 \quad\text{as }j\to\infty.
\]
For each nonconstant $u$, choose an integer $L\ge1$ with $H_L(u)>0$. The preceding estimate then gives the divergence of $\inf_{R\in I_j^\delta}H_R(u)$. By \eqref{r7red-ratio}, the same divergence holds for $\inf_{R\in I_j^\delta}b_R|e_R[u]|^2$. Finally, for any $0<\kappa<(1-\delta)/2$, Proposition~\ref{all-radius-energy-windows} gives
\[
 \sup_{\substack{R\in I_j^\delta\\u\in\A\setminus\R}}
 \left|\frac{H_R(u)}{H_{R_j}(u)}-1\right|
 \le C_7(\omega)(\log R_j)^{-\kappa}\to0
 \quad\text{as }j\to\infty.
\]
All these conclusions hold on the fixed event, for every $L\ge1$ and $0<\delta<1$, as required.
\end{proof}

\subsection{Stationarity and local decay}
\label{merge-stationarity}

For a measurable solution, stationarity of the energy means translation
invariance of the law of $x\mapsto\nu|\nabla u(x)|^2$. Its mean is then
$\E[\nu|\nabla u(0)|^2]$. The common event in
Theorem~\ref{ev-history-sharp-energy} gives the following consequences.

\begin{theorem}\label{nostationary}
Under the standing assumptions the following conclusions hold.
\begin{enumerate}
\item On any probability space carrying the given drift law, if a random
$u\in\mathcal A^1(\R^d;\mathbf f)$ has stationary energy density
$\nu|\nabla u|^2$ of finite mean, then $u$ is almost surely constant.
\item As $R\to\infty$ through all real radii, $V_R\to0$ in probability in
the strong topology of $H^1_{\rm loc}(\R^d;\R^d)$. For every measurable
almost surely nonconstant $u\in\mathcal A^1(\R^d;\mathbf f)$, both
$b_R|e_R[u]|^2$ and $H_R(u)$ tend to infinity in probability as
$R\to\infty$ through all real radii.
\item There are deterministic triadic radii $R_j\to\infty$ such that,
almost surely, simultaneously for all
$u\in\mathcal A^1(\R^d;\mathbf f)\setminus\R$,
\[
 b_{R_j}|e_{R_j}[u]|^2\to\infty,\qquad
 H_{R_j}(u)\to\infty
 \quad\text{as }j\to\infty.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Put $g(x)=\nu|\nabla u(x)|^2$ for $x\in\R^d$ in the first assertion.
By stationarity and Tonelli's theorem,
\[
 \E H_n(u)=\E g(0)<\infty
 \quad\text{for integers }n\ge1.
\]
Fatou's lemma therefore gives
$\E[\liminf_{n\to\infty}H_n(u)]\le\E g(0)<\infty$.
Theorem~\ref{ev-history-sharp-energy} holds on an event determined by
the drift and common to every element of
$\mathcal A^1(\R^d;\mathbf f)$. On this event, the lower limit is
infinite whenever $u$ is nonconstant. Hence $u$ is almost surely
constant, including when the probability space carries additional
randomness.

By \eqref{ev-universal-coordinate-decay}, $V_R\to0$ almost surely in
$H^1(B_L)$ for every positive integer $L$. Intersecting these countably
many events proves local strong $H^1$ convergence and hence convergence
in probability. By \eqref{ev-universal-energy-bounds}, $H_R(u)\to\infty$
on the common event for every nonconstant $u$. The uniform comparison
in Theorem~\ref{r7red-main} then gives $b_R|e_R[u]|^2\to\infty$.
These conclusions prove the second assertion. Restricting the same
event to $R_j=3^j$, for integers $j\ge1$, proves the third.
\end{proof}

\subsection{Spatial concentration of the energy}

The divergence of $b_R|e_R[u]|^2$ also determines the growth of the normalized mean-square oscillation on $B_R$. Indeed, orthogonality of the best affine approximation and \eqref{r7red-approx} give
\[
 \frac{\|u-\av{u}{B_R}\|_{\underline L^2(B_R)}}{R|e_R[u]|}
  =\frac{1+O((\log R)^{-2\alpha})}{\sqrt{d+2}}
 \quad\text{for }u\in\A\setminus\R,\ 0<\alpha<1/2,\ R\text{ sufficiently large}.
\]
The error is uniform in $u$. By Theorem~\ref{nostationary}(2),
the displayed identity gives divergence of
$\sqrt{b_R}\,R^{-1}\nrm{u-\av{u}{B_R}}{B_R}$ in probability
for each measurable, almost surely nonconstant solution.
Combining the same identity with Theorems~\ref{r7red-main} and
\ref{ev-history-sharp-energy} gives almost-sure divergence through
all real radii, on an event common to all nonconstant solutions.

Put $G_R(x)=\nu|\nabla V_R(x)|^2$ and $S_R(M)=\{x\in B_R:G_R(x)>M\}$ for $R>1$ and $M>0$.

\begin{corollary}\label{concentration}
Almost surely, for every $M>0$,
\[
 \frac{|S_R(M)|}{|B_R|}+
 \sup_{u\in\A\setminus\R}
 \frac{\int_{B_R\setminus S_R(M)}|\nabla u|^2}
      {\int_{B_R}|\nabla u|^2}\to0
 \quad\text{as }R\to\infty .
\]
For every $\varepsilon>0$ there is a stationary random measurable set $D\subset\R^d$, determined by the drift, such that, almost surely,
\[
 \lim_{R\to\infty}\frac{|D\cap B_R|}{|B_R|}<\varepsilon,
 \qquad
 \limsup_{R\to\infty}\sup_{u\in\A\setminus\R}
 \frac{\int_{B_R\setminus D}|\nabla u|^2}
      {\int_{B_R}|\nabla u|^2}<\varepsilon .
\]
At the origin $G_R(0)\to0$ in probability, $\liminf_{R\to\infty}\E G_R(0)\ge d$, and $\E[G_R(0)^p]\to\infty$ for each $p>1$.
\end{corollary}

There is also a stationary scalar field defined by normalising each solution with its energy on a ball centred at the observation point. Set
\[
 \Lambda_R(x)=\sum_{i=1}^d\sup\big\{|\partial_i u(x)|^2:
       u\in\A,\ \av{|\nabla u|^2}{B_R(x)}\le1\big\}
 \quad\text{for }R>1,\ x\in\R^d .
\]
For each $i$, the supremum runs over gradients of entire solutions whose mean squared norm on $B_R(x)$ is at most one. The maximising solution may depend on $i$.

\begin{corollary}\label{intrinsic}
For each $R>1$ the field $\Lambda_R$ is stationary and integrable. As $R\to\infty$,
\[
 \Lambda_R(0)\to0\quad\text{in probability},\qquad
 \E \Lambda_R(0)\to d .
\]
\end{corollary}


\begin{lemma}\label{localcluster}
Along every deterministic sequence $R\to\infty$, the joint laws of $(\mathbf f,V_R)$ are tight for local uniform convergence of drifts and local strong $H^1$ convergence of potentials. Every limiting law is invariant under $(F,V)\mapsto(T_zF,T_zV)$ for each $z\in\R^d$, where $T_zV$ includes subtraction of the mean on $B_1$ as defined above. Its drift marginal is the given law of $\mathbf f$, and it is supported on pairs $(F,V)$ with $V_i\in\mathcal A^1(\R^d;F)$ for $1\le i\le d$. Under every such law, $\E[\nu|\nabla V(0)|^2]\le d$.
\end{lemma}
\begin{proof}
For $L\ge1$, write $s_R^0(x)=\nu\av{|\nabla V_R|^2}{B_L(x)}$ and put $s_R^x(x)=(\nu/b_R)\sum_{i=1}^d\av{|\nabla\phi^x_{e_i,R}|^2}{B_L(x)}$ when the moment map on $B_R(x)$ is invertible. Set $s_R^x(x)=0$ otherwise. Let $P_{x,R}$ have columns $e_{x,R}[\phi_{e_i,R}]$. When both moment maps are invertible, the coefficient vector of $\phi^x_{e_j,R}$ in the basis $(\phi_{e_i,R})_{i=1}^d$ modulo constants is $P_{x,R}^{-1}e_j$. By \eqref{r7red-approx} and \eqref{r7red-p} in translated coordinates, $P_{x,R}$ tends to $\mathrm I_d$ uniformly for $|x|\le R$ almost surely. Writing $\eta_R=\sup_{|x|\le R}\|P_{x,R}-\mathrm I_d\|_{\rm op}$, we have $(1+\eta_R)^{-2}s_R^0(x)\le s_R^x(x)\le(1-\eta_R)^{-2}s_R^0(x)$ for $|x|\le R$ once $\eta_R<1$. For fixed $M>0$, the same comparison applies to $h_M(t)=\min(M,t)$. Fubini's theorem gives
\[
 \frac1{|B_R|}\int_{B_R}s_R^0(x)\,dx\le \frac{|B_{R+L}|}{|B_R|}
       \nu\av{|\nabla V_R|^2}{B_{R+L}}=d+o(1)
 \quad\text{as }R\to\infty .
\]
Indeed, apply \eqref{r7red-approx} with $K=2$, rescale from $B_2$ to $B_{2R}$, and project the error on $B_{R+L}$. Since $L$ is fixed and $R$ is large, this gives $|e_{R+L}[\phi_{e_i,R}]-e_i|=o(1)$. Now apply \eqref{r7red-ratio} and $b_{R+L}/b_R\to1$. Stationarity gives $\E h_M(s_R^x(x))=\E h_M(s_R^0(0))$ for each $x$. On averaging over $B_R$, the comparison with $s_R^0(x)$ and the preceding display give an almost sure upper limit of $d$ for the spatial averages of $h_M(s_R^x(x))$. These averages are bounded by $M$, so the reverse Fatou inequality yields
\[\eqnumber{unitbd}
 \limsup_{R\to\infty}\E h_M(s_R^0(0))\le d
 \quad\text{for }L\ge1,\ M>0.
\]

The law of $\mathbf f$ is fixed, so every joint subsequential limit has this same drift marginal. The inequality $\Prob[s_R^0(0)\ge M]\le M^{-1}\E h_M(s_R^0(0))$ and \eqref{unitbd} allow a summable allocation of exceptional probabilities among integer $L$. Along any fixed sequence $R\to\infty$, this places the local gradient norms below deterministic bounds with arbitrarily high probability, uniformly along the sequence. For each $L$ the finitely many initial indices may be absorbed by increasing its bound. The zero mean on $B_1$ then bounds the local $L^2$ norms by Poincar\'e's inequality. Restrict the drifts to a compact set of arbitrarily high probability. On the event where the drift and gradient bounds both hold, $\|\mathbf f\cdot\nabla V_{R,i}\|_{L^2(B_{L+1})}\le\|\mathbf f\|_{L^\infty(B_{L+1})}\|\nabla V_{R,i}\|_{L^2(B_{L+1})}$. Since $\nu\Delta V_{R,i}=-\mathbf f\cdot\nabla V_{R,i}$, the interior estimate on $B_L\subset B_{L+1}$ and the local $L^2$ bound for $V_{R,i}$ give a deterministic $H^2(B_L)$ bound for every integer $L\ge1$. Rellich compactness and diagonal extraction give joint tightness. If $\mathbf f_n\to F$ locally uniformly and $v_n\to v$ in $H^1_{\rm loc}$, then $\mathbf f_n\cdot\nabla v_n\to F\cdot\nabla v$ in $L^2_{\rm loc}$ and $\Delta v_n\to\Delta v$ in distributions. Thus $\nu\Delta v_n+\mathbf f_n\cdot\nabla v_n=0$ passes to the limit.

Fix a translation $z$. Translating the coordinates normalised on $B_R(z)$ and subtracting their new means gives the law of $(\mathbf f,V_R)$ by stationarity. Using instead the coordinates normalised on $B_R$ changes their gradients by multiplication by a matrix converging to $\mathrm I_d$ almost surely. Translated local gradients are tight by the preceding compactness and $B_L(z)\subset B_{L+|z|}$. Thus the difference of these two translated potentials tends to zero in probability in $H^1_{\rm loc}$, by the normalisation of their means and Poincar\'e's inequality. Since $T_z$ is continuous, each limiting law is invariant under $T_z$ for every fixed $z$. For $L=1$, the map $v\mapsto h_M(\nu\av{|\nabla v|^2}{B_1})$ is bounded and continuous in $H^1_{\rm loc}$. Passing to the limiting law in \eqref{unitbd} and then letting $M\to\infty$ by monotone convergence gives $\E\nu\av{|\nabla V|^2}{B_1}\le d$. The gradients have continuous versions by local elliptic regularity. By Fubini and stationarity the last expectation is $\E\nu|\nabla V(0)|^2$. For each $i$, the spatial ergodic theorem \cite{Wiener} applied to the stationary integrable field $|\nabla V_i|^2$ gives almost sure convergence of its ball averages to the conditional mean given the translation-invariant events. These averages are therefore bounded at all sufficiently large radii. Poincar\'e's inequality gives $\nrm{V_i-\av{V_i}{B_r}}{B_r}=O(r)$, and hence $|\av{V_i}{B_{2r}}-\av{V_i}{B_r}|=O(r)$. Summation on dyadic radii and ball inclusion give $\nrm{V_i}{B_r}=O(r)$. Thus each component belongs to $\mathcal A^1(\R^d;F)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{concentration}]
For $R>1$ and $x,y\in\R^d$ put $G_R^x(y)=(\nu/b_R)\sum_{i=1}^d|\nabla\phi^x_{e_i,R}(y)|^2$, using the zero convention for a singular moment map. The uniform change of basis in Lemma~\ref{localcluster} places $G_R^x(y)$ between $(1-o(1))G_R(y)$ and $(1+o(1))G_R(y)$ almost surely, for all $|x|\le R$ and all $y$. Put $h_M(t)=\min(M,t)$ for $t\ge0$. By Theorem~\ref{nostationary}, $\av{h_M(G_R)}{B_1}\to0$ in probability and in mean, since it is bounded by $M$ and by $\nu\av{|\nabla V_R|^2}{B_1}$. A multiplicative error $1\pm\varepsilon$ in the argument of $h_M$ changes its value by at most $M\varepsilon$. The change of basis therefore gives $\sup_{x\in B_1}|h_M(G_R^x(x))-h_M(G_R(x))|\to0$ almost surely. The supremum is bounded by $M$, so its expectation tends to zero. The moment coordinates commute with translation of the drift.
Stationarity therefore gives
$\E h_M(G_R^x(x))=\E h_M(G_R(0))$ for each $x$. Integrating over $B_1$ and using the bound on the supremum gives $\E h_M(G_R(0))\to0$. For $0<\varepsilon\le M$, we have $\Prob(G_R(0)\ge\varepsilon)\le\varepsilon^{-1}\E h_M(G_R(0))$.

For integers $L\ge2$ and $\delta>0$ let $D_{L,\delta}$ consist of the points $x$ where the moment map on $B_L(x)$ is singular, where $G_L^x(x)>\delta$, or where the following inequality fails for some $u\in\A$:
\[
 b_L|e_{x,L}[u]|^2\le2\nu\av{|\nabla u|^2}{B_L(x)} .
\]
Translation of the drift translates $D_{L,\delta}$. When the moment map on $B_L(x)$ is invertible, both sides of the displayed inequality are continuous quadratic forms in $e_{x,L}[u]$. It therefore suffices to test $e_{x,L}[u]\in\mathbb Q^d$. This countable test and measurability of the normalised coordinates give measurability of $D_{L,\delta}$. To see that the drift is ergodic, first restrict finitely many shells to two bounded regions. The restrictions are independent once the separation exceeds all the dependence ranges. Approximating square-integrable functions of the shells by functions of bounded restrictions of finitely many shells gives mixing under translations. Ergodicity passes to the drift as a factor. The spatial ergodic theorem now gives the almost-sure density $\Prob(0\in D_{L,\delta})$. For fixed $\delta$ this probability tends to zero as $L\to\infty$ by \eqref{r7red-ratio} and the pointwise convergence in probability just proved. At every $x\notin D_{L,\delta}$ the coordinate expansion and Cauchy--Schwarz give
\[
 \nu|\nabla u(x)|^2\le b_L|e_{x,L}[u]|^2G_L^x(x)
 \le2\delta\nu\av{|\nabla u|^2}{B_L(x)}
 \quad\text{for }u\in\A .
\]
The gradients are taken in their continuous versions. Applying this estimate to the components of $V_R$ and integrating gives
\[
 \av{h_M(G_R)}{B_R}
 \le M\frac{|D_{L,\delta}\cap B_R|}{|B_R|}
  +2\delta\frac{|B_{R+L}|}{|B_R|}\av{G_R}{B_{R+L}}
 \quad\text{for }R>1 .
\]
For fixed $L$ the volume ratio tends to one, and $\av{G_R}{B_{R+L}}\to d$ almost surely by the same-ball energy estimate and the slope comparison at $R+L$ in Lemma~\ref{localcluster}. Take the upper limit as $R\to\infty$, let integer $L\to\infty$, and then let positive rational $\delta\downarrow0$. The density limits involve only the countably many pairs $(L,\delta)$, and the limit $\av{G_R}{B_{R+L}}\to d$ for fixed $L$ is independent of $M$. On their common event, the preceding inequality gives $\av{h_M(G_R)}{B_R}\to0$ for every $M>0$. The volume fraction of $S_R(M)$ is bounded by $M^{-1}\av{h_M(G_R)}{B_R}$. Also $\nu\av{\nabla V_R^{\mathsf T}\nabla V_R}{B_R}\to \mathrm I_d$ by \eqref{r7red-ratio}, uniformly as quadratic forms on the unit sphere. For each $u\in\A$ and all sufficiently large $R$, the moment map gives $\nabla u=\nabla V_R c$ with $c=\sqrt{b_R}\,e_R[u]$. Hence the energy fraction on $B_R\setminus S_R(M)$ is bounded by $\av{h_M(G_R)}{B_R}$ divided by the smallest eigenvalue of this matrix. This proves the first assertion.

To obtain a single stationary set, observe that for fixed $L$, \eqref{r7red-approx} and \eqref{r7red-p} give $e_{R+L}[\phi_{e,R}]=e+o(1)$ uniformly for $|e|=1$. Thus \eqref{r7red-ratio} at both radii gives
\[
 \sup_{u\in\A\setminus\R}
 \frac{\int_{B_{R+L}}|\nabla u|^2}{\int_{B_R}|\nabla u|^2}\to1
 \quad\text{as }R\to\infty .
\]
Choose rational $0<2\delta<\varepsilon$ and then an integer $L$ with $\Prob(0\in D_{L,\delta})<\varepsilon$. Integrating the pointwise estimate over $B_R\setminus D_{L,\delta}$ and using Fubini gives $\int_{B_R\setminus D_{L,\delta}}|\nabla u|^2\le2\delta\int_{B_{R+L}}|\nabla u|^2$. The preceding uniform ratio bound thus gives an upper limit at most $2\delta<\varepsilon$ for the energy fraction, uniformly over $u\in\A\setminus\R$. The spatial density of $D_{L,\delta}$ equals $\Prob(0\in D_{L,\delta})<\varepsilon$.

By the uniform change of basis in Lemma~\ref{localcluster} and
the trace of the matrix limit from \eqref{r7red-ratio},
$|B_R|^{-1}\int_{B_R}G_R^x(x)\,dx\to d$ almost surely. By stationarity and Fatou's lemma, $\liminf_R\E G_R(0)\ge d$. Fix $p>1$. If $R_j\to\infty$ and $\sup_j\E[G_{R_j}(0)^p]<\infty$, then $\{G_{R_j}(0)\}_j$ is uniformly integrable. Since $G_{R_j}(0)\to0$ in probability, $\E G_{R_j}(0)\to0$, contradicting the lower bound $\liminf_{R\to\infty}\E G_R(0)\ge d$. Thus $\E[G_R(0)^p]\to\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{intrinsic}]
Translation of the drift and the solution preserves the defining supremum for $\Lambda_R$. Use the measurable basis $w_i=\phi_{e_i,N(\mathbf f)}$, $1\le i\le d$, constructed after Lemma~\ref{r7red-coords}, where $N(\mathbf f)$ is the first positive integer radius with bijective moment map. By continuity and scaling, rational coefficients with energy strictly below one suffice in each supremum. Point evaluations of the continuous gradients are measurable as limits of local averages. Thus $\Lambda_R$ is measurable, and translation covariance gives stationarity.

On the event of \eqref{r7red-ratio} the quantity $\nu\av{|\nabla\phi^x_{e,R}|^2}{B_R(x)}$ equals $b_R|e|^2(1+o(1))$, uniformly for $|x|\le R$ and $e\ne0$. Consequently the ellipsoid of slope vectors in the definition of $\Lambda_R(x)$ lies between the Euclidean balls of radii $(\nu/b_R)^{1/2}(1\pm o(1))$. Maximizing each squared partial derivative over these balls gives $\Lambda_R(x)=(1+o(1))G_R^x(x)$ uniformly for $|x|\le R$, with $G_R^x$ as in the proof of Corollary~\ref{concentration}. The change-of-basis estimate in that proof gives
$G_R^x(x)=(1+o(1))G_R(x)$ uniformly for $|x|\le R$.
The convergence at the origin in Corollary~\ref{concentration}
and the trace limit obtained from \eqref{r7red-ratio} in its proof
therefore give $\Lambda_R(0)\to0$ in probability and
$\av{\Lambda_R}{B_R}\to d$ almost surely.

For a deterministic bound on the spatial average, intersect $B_R$ with a cubic grid of mesh $R/(2\sqrt d)$. This partitions the ball up to a null set into at most $N_d$ cells of positive volume and diameter less than $R$, where $N_d$ depends only on $d$. For each such cell $D_0$ take an orthonormal basis $w_1,\ldots,w_k$ of $\{\nabla u|_{D_0}:u\in\A\}$ in the unnormalised space $L^2(D_0;\R^d)$. The dimension $k$ is at most $d$. If $x\in D_0$, the inclusion $D_0\subset B_R(x)$ shows that every gradient allowed in $\Lambda_R(x)$ has squared $L^2(D_0)$ norm at most $|B_R|$. Maximizing over this larger ball in the span of the $w_j$ gives
\[
 \Lambda_R(x)\le |B_R|\sum_{j=1}^k |w_j(x)|^2
 \quad\text{for almost every }x\in D_0 .
\]
Indeed, expand the gradient of each element of a basis of $\A/\R$ in the $w_j$. Outside the union of the finitely many exceptional null sets, the expansions hold simultaneously for all linear combinations. Integrating over the cells gives $\av{\Lambda_R}{B_R}\le dN_d$. Tonelli's theorem and stationarity give $\E\Lambda_R(0)=\E\av{\Lambda_R}{B_R}\le dN_d<\infty$ for every $R>1$. Since $\av{\Lambda_R}{B_R}\to d$ almost surely and $0\le\av{\Lambda_R}{B_R}\le dN_d$ for every $R>1$, dominated convergence gives $\E\av{\Lambda_R}{B_R}\to d$. The stationarity identity just proved then yields $\E\Lambda_R(0)\to d$ as $R\to\infty$.
\end{proof}

In Proposition~\ref{planarobstructions}, let $d=2$ and
$\mathbf k_{12}=h=-\mathbf k_{21}$, where $h$ is a positive constant times the
whole-plane Gaussian free field convolved with a radial,
nonnegative $\eta\in C_c^\infty(B_1)$ of integral one.
Then $\mathbf f=(-\partial_2h,\partial_1h)$.
For each measurable choice $w\in\mathcal A^1(\R^d;\mathbf f)$, set
$m(w)=\E[\nu|\nabla w(0)|^2]$.

\begin{proposition}\label{planarobstructions}
In this planar model the following statements hold.
\begin{enumerate}
\item[(i)] There exist an almost surely nonconstant measurable choice $\psi\in\mathcal A^1(\R^d;\mathbf f)$ and deterministic points $p,q\in\R^2$ such that both expected energies are finite and
\[
 \E[\nu|\nabla\psi(p)|^2]>\E[\nu|\nabla\psi(q)|^2].
\]
\item[(ii)] There exists an almost surely nonconstant measurable $w\in\mathcal A^1(\R^d;\mathbf f)$ with $0<m(w)<\infty$ for which the slope identity in Conjecture~E fails with positive probability.
\item[(iii)] Every full joint distributional limit of $b_r(U_r-\mathrm I_2)$ has columnwise divergence with a law different from that of $\mathbf f=\divg\mathbf k$.
\end{enumerate}
\end{proposition}

\subsection*{Proofs of the planar counterexamples}
\begin{lemma}\label{planareik}
If $u\in C^2(\R^2)$ and $|\nabla u|$ is constant, then $u$ is affine.
\end{lemma}
\begin{proof}
Differentiating $|\nabla u|^2$ gives $D^2u\,\nabla u=0$. The vector field $\nabla u$ is bounded and locally Lipschitz, hence its flow exists for all real times. Along each trajectory $x(t)$ of $\nabla u$, the chain rule gives $\frac{d}{dt}\nabla u(x(t))=D^2u(x(t))\nabla u(x(t))=0$. Integrating $x'(t)=\nabla u(x(0))$ gives the time-$t$ map $x\mapsto x+t\nabla u(x)$, with inverse given by the time-$(-t)$ map. Both maps are $C^1$, so $\mathrm I_2+tD^2u(x)$ is invertible for every real $t$. A nonzero eigenvalue $\lambda$ of the real symmetric matrix $D^2u(x)$ would give a singular matrix at $t=-1/\lambda$. Thus $D^2u=0$.
\end{proof}

Put $W_r=b_r(U_r-\mathrm I_2)$ for $r>1$ in dimension two.
\begin{lemma}\label{planardilation}
Suppose the normalised solutions exist uniquely above an almost surely finite radius and $W_r$ converges jointly in law to a matrix $W$ of distributions as $r\to\infty$. Put $Y=\divg W$, regarded as a row of distributions. Then, for every fixed $a>1$,
\[\eqnumber{law}
 Y\ \stackrel{\rm law}{=}\ aY(a\,\cdot)
 \quad\text{for }a>1 .
\]
\end{lemma}
\begin{proof}
Fix $a>1$. For all sufficiently large $r$, the classes of $\phi_{e_1,r},\phi_{e_2,r}$ form a basis of $\mathcal A^1(\R^d;\mathbf f)/\R$. Indeed, applying $e_r$ to a linear relation between these classes gives zero coefficients by \eqref{r7red-p}, and the quotient has dimension two. Let $M_r$ express the basis at $ar$ in the basis at $r$. Applying $e_r$ identifies its $j$th column as $e_r[\phi_{e_j,ar}]$, which also proves its measurability. Differentiating this basis identity in the physical variable removes the additive constants. Rescaling the resulting gradients gives
\[\eqnumber{basis}
 U_{ar}(x)=U_r(ax)M_r\quad\text{for }x\in\R^2 .
\]
Set $M_r=\mathrm I_2$ when the moment map on $B_r$ or $B_{ar}$ is singular. For fixed $a>1$, Lemma~\ref{r7red-coords} implies that the probability of this exceptional event tends to zero as $r\to\infty$.

Fix $\rho\in C_c^\infty(\R^2)$ of integral one and pair matrix entries with $\rho$. Convergence in law gives tightness of the real variables obtained by testing $W_r$ against $\rho$ or $a^{-2}\rho(\cdot/a)$. Since $b_r\to\infty$, both $\langle U_{ar},\rho\rangle$ and $\langle U_r(a\,\cdot),\rho\rangle$ tend to $\mathrm I_2$ in probability. With probability tending to one, both moment maps and $\langle U_r(a\,\cdot),\rho\rangle$ are invertible. On this event \eqref{basis} gives $M_r=\langle U_r(a\,\cdot),\rho\rangle^{-1}\langle U_{ar},\rho\rangle$, so $M_r\to \mathrm I_2$ in probability.

Let $Y_r=\divg W_r$, where differentiation is in the rescaled variable $x$. Taking columnwise divergences in \eqref{basis} gives, outside an event of probability tending to zero,
\[\eqnumber{deriv}
 Y_{ar}=a\frac{b_{ar}}{b_r}Y_r(a\,\cdot)M_r
 \quad\text{for }r\text{ sufficiently large}.
\]
Test the identity against any finite family of smooth compactly supported functions. The left side converges in law to the corresponding evaluations of $Y$. On the right, continuity of distributional differentiation and dilation, together with $b_{ar}/b_r\to1$ and $M_r\to \mathrm I_2$ in probability, allows us to apply Slutsky's theorem. The joint limit is the corresponding family of evaluations of $aY(a\,\cdot)$. Since the exceptional event has probability tending to zero, the two families have the same law in the limit, which proves \eqref{law}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{planarobstructions}]
The Fourier covariance of the whole-plane Gaussian free field gives, for some $C_{12}>0$,
\[
  \E[\mathbf f_1(0)^2]=C_{12}\int_{\R^2}\frac{\xi_2^2}{|\xi|^2}|\widehat\eta(\xi)|^2\,d\xi\in(0,\infty).
\]
Finiteness follows from rapid decay at infinity and positivity from $\widehat\eta(0)=1$. Hence $\mathbf f_1(0)$ is a nondegenerate centred Gaussian.
In particular $\mathbf f(0)\ne0$ almost surely. An affine function $x\mapsto v\cdot x+s$ in $\mathcal A^1(\R^d;\mathbf f)$ satisfies $v\cdot \mathbf f(0)=0$. Thus the affine elements span a space of dimension at most two. By \cite[Theorem~D]{ABK}, $\dim\mathcal A^1(\R^d;\mathbf f)=3$ almost surely. Local elliptic regularity for this smooth drift gives a $C^2$ representative of every weak solution, so almost every environment admits a non-affine classical solution in $\mathcal A^1(\R^d;\mathbf f)$.

To select the solution measurably, give the drift space $C_{\rm loc}(\R^2;\R^2)$ and the function space $C^2_{\rm loc}(\R^2)$ their usual Polish topologies. The pairs $(\mathbf f,u)$ with $u$ non-affine and $u\in\mathcal A^1(\R^d;\mathbf f)$ form a Borel set. In fact, $\nu\Delta u+\mathbf f\cdot\nabla u=0$ can be tested at rational points, and non-affinity is equivalent to a nonzero entry of $D^2u$ at some rational point. The growth condition can be tested at $r=2^n$ for integers $n\ge0$, since consecutive balls have volume ratio four and their radii have ratio two. Each such ball integral is continuous in $u$. By the Jankov--von Neumann selection theorem \cite[Theorem~18.1]{Kechris}, the relation admits a universally measurable choice $u(\mathbf f)$ on its projection. This projection has full probability by the dimension argument. Set $u=0$ on its complement.

By Lemma~\ref{planareik}, $|\nabla u|^2$ is almost surely spatially nonconstant. Write $g(x)=\nu|\nabla u(x)|^2$. By continuity and countability of $\mathbb Q^2$, there are deterministic $p,q\in\mathbb Q^2$ for which $\Prob(g(p)>g(q))>0$. Define
\[
 D=\frac{g(p)-g(q)}{1+g(p)+g(q)},\qquad
 m_0=\E[\max(D,0)],\qquad \delta=\sqrt{m_0/2}.
\]
Then $0<m_0\le1$ and $|D|\le1$. Put
\[
 \psi(x)=
 \frac{\mathbf1_{\{D>0\}}+\delta\mathbf1_{\{D\le0\}}}
 {\sqrt{1+g(p)+g(q)}}\,u(x)
 \quad\text{for }x\in\R^2 .
\]
The multiplier is strictly positive and independent of the spatial variable. Linearity of the equation and the growth condition therefore give $\psi\in\mathcal A^1(\R^d;\mathbf f)$, and positivity preserves the almost-sure failure of affinity. The denominator bounds both energies, at $p$ and at $q$, by one, so their expectations are finite. By the definition of $D$ and the choice of the multiplier,
\[
 \E[\nu|\nabla\psi(p)|^2-\nu|\nabla\psi(q)|^2]=m_0-\delta^2\E[\max(-D,0)]\ \ge\ m_0-\delta^2=m_0/2>0 .
\]
The two expected energies are therefore distinct.

To obtain positive expected energy at the origin, translate the solution and its environment together. For $z\in\R^2$ write $(T_z \mathbf f)(x)=\mathbf f(x+z)$ and define
\[
 w(\mathbf f)(x)=\psi(T_{-p}\mathbf f)(x+p)\quad\text{for }x\in\R^2 .
\]
Translations preserve the growth condition, since $B_r+p\subset B_{r+|p|}$. The equation for $\psi(T_{-p}\mathbf f)$ gives $\nu\Delta w+\mathbf f\cdot\nabla w=0$ by translation. Since $T_{-p}\mathbf f$ has the law of $\mathbf f$, $m(w)=\E[\nu|\nabla\psi(p)|^2]$. This expectation is at most one and exceeds $\E[\nu|\nabla\psi(q)|^2]\ge0$, and $w$ is almost surely nonconstant. Let $A$ equal one on $\{\mathbf f_1(0)>0\}$ and two elsewhere. Each value occurs with probability $1/2$ by Gaussian symmetry, and $0<m(Aw)\le4$. If the slope identity in Conjecture~E held almost surely for both $w$ and $Aw$, linearity of \eqref{r7red-p} would give $A\sqrt{m(w)}=\sqrt{m(Aw)}$ almost surely. Since $m(w)>0$, the left side takes two distinct values of positive probability, whereas the right side is deterministic. At least one of the two choices therefore has the asserted failure. The event in this assertion is measurable because $r\mapsto e_r[w]$ is continuous and the limit can be tested at rational radii.

For (iii), suppose that a full joint limit exists and that its columnwise divergence has the law of $\mathbf f$. This includes the candidate in Conjecture~F, since $\divg(\mathbf ke_j)=\mathbf f_j$. By Lemma~\ref{planardilation} with $a=2$, $\mathbf f$ and $2\mathbf f(2\,\cdot)$ have the same law as distributions. To evaluate this identity at the origin, choose a nonnegative $\rho\in C_c^\infty(\R^2)$ of integral one and test against $\varepsilon^{-2}\rho(\cdot/\varepsilon)$. Continuity of $\mathbf f$ gives convergence almost surely to the point values on both sides as $\varepsilon\downarrow0$. In particular $\mathbf f_1(0)$ and $2\mathbf f_1(0)$ have the same law, so $\E[\mathbf f_1(0)^2]=4\E[\mathbf f_1(0)^2]$. The Fourier integral above gives $0<\E[\mathbf f_1(0)^2]<\infty$, a contradiction.
\end{proof}

\section{Arbitrary deterministic covariance histories}
\label{r7hist-section}

The purpose of this section is to replace convergence towards one covariance
shape by a deterministic evolution on the full flag manifold.  The main
additional estimate is an accumulated gap between every two adjacent growth
coordinates.  Its proof uses conditional entropy on a one-dimensional fiber
of the flag manifold.  The accumulated coordinates remain defined for every prescribed history.

\subsection{Covariance, angular evolution, and accumulated growth}

For a real matrix $B$, let $B_{\mathrm D}$, $B_{\mathrm S}$, and
$B_{\mathrm K}$ denote, respectively, its traceless diagonal, symmetric
off-diagonal, and skew-symmetric components.  Fix $d\geq2$, and put
\[
\eqnumber{r7hist-Q}
Q_\vartheta(B,C)=\frac{d\vartheta\langle B_{\mathrm D},C_{\mathrm D}\rangle
 +(1-2\vartheta)\langle B_{\mathrm S},C_{\mathrm S}\rangle
 +\langle B_{\mathrm K},C_{\mathrm K}\rangle}{2(d-1)},
 \qquad 0\leq\vartheta\leq\tfrac12.
\]
Choose orthonormal bases of these three matrix spaces, and multiply them by
the square roots of $d\vartheta/(2(d-1))$,
$(1-2\vartheta)/(2(d-1))$, and $1/(2(d-1))$, respectively.
The resulting matrices are denoted by $A_r(\vartheta)$; zero matrices at an
endpoint are retained.  Thus
$Q_\vartheta(B,C)=\sum_r\langle B,A_r(\vartheta)\rangle
\langle C,A_r(\vartheta)\rangle$.  Direct multiplication gives
\[
\eqnumber{r7hist-contractions}
\sum_r A_r^2=0,
 \qquad \sum_r A_r^{\mathsf T}A_r
 =\sum_r A_rA_r^{\mathsf T}=\tfrac12 I_d,
 \qquad \sum_r S_r^2=\tfrac14 I_d,
 \quad S_r=\tfrac12(A_r+A_r^{\mathsf T}).
\]
Every identity in this section is independent of this factorization.

Let $\mathfrak F$ be the real full flag manifold, represented by nested
orthogonal projections $(\Pi_1,\ldots,\Pi_{d-1})$, and let $m_{\mathrm{fl}}$ be its
orthogonally invariant probability measure.  Set $\Pi_0=0$, $\Pi_d=I_d$,
and $P_i=\Pi_i-\Pi_{i-1}$.  For a traceless matrix $A$, write
\[
 X_AF(\Phi)=\left.\frac{d}{ds}F(e^{sA}\Phi)\right|_{s=0},
 \qquad L_\vartheta=\tfrac12\sum_rX_{A_r(\vartheta)}^2.
\]
The action sends every subspace of a flag to its image.  Define
\[
\eqnumber{r7hist-g}
g_k^\vartheta(\Phi)=\frac{k}{4}
       -\sum_r\operatorname{tr}\big((\Pi_kS_r(\vartheta)\Pi_k)^2\big),
 \qquad g_0^\vartheta=g_d^\vartheta=0.
\]
For $k=d$, the displayed expression is indeed zero by
\eqref{r7hist-contractions}.

Let $\vartheta:[0,\infty)\to[0,1/2]$ be deterministic and piecewise constant,
with finitely many changes on every compact interval.  The number of changes may grow arbitrarily along successive compact intervals.  Denote the evolution generated by
$L_{\vartheta(t)}$ by $P_{s,t}$, and set
\[
\eqnumber{r7hist-density-growth}
\pi_t=m_{\mathrm{fl}}P_{0,t}=p_t m_{\mathrm{fl}},
 \qquad D_k(t)=\int_0^t\pi_s(g_k^{\vartheta(s)})\,ds,
 \qquad d_i(t)=D_i(t)-D_{i-1}(t).
\]
In particular $D_0=D_d=0$ and $\sum_i d_i=0$.  The parameter history, the
evolution, and all the functions in \eqref{r7hist-density-growth} are
deterministic.

\begin{theorem}\label{r7hist-gap-theorem}
There are constants $C_2(d)>0$, ${C_1(d)}<\infty$, and $\eta_d>0$, independent of
the parameter history, such that
\[
\eqnumber{r7hist-integrated-gap}
\big(d_i(t)-d_{i+1}(t)\big)-\big(d_i(s)-d_{i+1}(s)\big)
 \geq C_2(d)(t-s)-{C_1(d)},
 \qquad 0\leq s\leq t,\quad 1\leq i<d.
\]
Moreover, at almost every time,
\[
\eqnumber{r7hist-extremal-drift}
\eta_d\leq d_1'(t)\leq\tfrac14-\eta_d,
 \qquad \eta_d\leq-d_d'(t)\leq\tfrac14-\eta_d.
\]
Consequently, for $a_i=d_i(t)-d_i(s)$,
\[
\eqnumber{r7hist-interval-width}
\max_i a_i-\min_i a_i
 \leq(\tfrac12-2\eta_d)(t-s)+2d{C_1(d)}.
\]
These conclusions extend to bounded measurable histories by approximation
in time.  Only the piecewise constant case is needed for the shell products.
\end{theorem}

We prove this theorem after recording the analytic and geometric facts
which enter its proof.

\subsection{Uniform estimates on compact flag manifolds}

The full flag manifold and every manifold obtained by forgetting some of
its subspaces are compact connected homogeneous spaces of the orthogonal
group.  We use their invariant probability measures.  A forgetful map
disintegrates the measure on the larger space into the invariant
probability measures of its fibers.

\begin{lemma}\label{r7hist-angular-estimates}
Let $\mathcal M$ be any of these flag manifolds.  Its induced generators
$L_\vartheta^{\mathcal M}$, $0\leq\vartheta\leq1/2$, are uniformly elliptic
with uniformly bounded coefficients and spatial derivatives of every
order in a fixed finite atlas.  For the corresponding evolution,
\[
\eqnumber{r7hist-osc}
\begin{aligned}
 \operatorname{osc}(P_{s,t}f)&\leq {C_1} e^{-C_2(t-s)}
                              \operatorname{osc}(f),\\
 \|P_{s,s+1}f\|_{C^r}&\leq {C_1(r)}\|f\|_\infty,\\
 \|P_{s,t}f\|_{C^r}&\leq {C_1(r)}\|f\|_{C^r}
                  \quad(0\leq t-s\leq1).
\end{aligned}
\]
For the density evolved from invariant volume,
\[
\eqnumber{r7hist-density-bounds}
0<a_d\leq p_t\leq A_d,
 \qquad \|p_t\|_{C^r}\leq A_{d,r}
 \quad(t\geq0).
\]
All constants are independent of the history and its switching times.
\end{lemma}
\begin{proof}
The skew-symmetric matrices induce the infinitesimal rotations.  They span
each tangent space, and their covariance coefficient in
\eqref{r7hist-Q} is fixed and positive.  Compactness gives a uniform lower
bound for the principal symbol.  The coefficient and derivative bounds
follow because the covariance tensor is affine in $\vartheta$ and the
action is smooth on a compact manifold.

Here are details of the analytic estimates, including their independence
of temporal regularity.  In a coordinate chart, both the forward equation
for densities and the time-reversed backward equation can be written in
divergence form with bounded lower-order terms.  Their ellipticity and all
the structural bounds are uniform.  The local parabolic Harnack inequality
for measurable coefficients therefore applies; one may use
\cite[Theorem H, p.~618]{Aronson1968}.  A fixed finite chain of overlapping
coordinate balls transfers that inequality between any two points of the
compact connected manifold over a fixed positive time.  The constants
depend on the atlas and structural bounds, not on the number of switches.
Integrating the resulting inequality, and using preservation of total
mass for the forward density, bounds $p_t$ above and below for $t\geq1$.
For $0\leq t\leq1$, the constant functions $e^{\pm {C_1}t}$ are subsolutions
and supersolutions of the forward equation, since $L_\vartheta^*1$ is
uniformly bounded.  This proves the first two bounds in
\eqref{r7hist-density-bounds}.

For completeness, spatial smoothing does not require differentiating
the coefficients in time.  Spatial differentiation, integration by parts,
and ellipticity give, for either equation,
\[
 \frac{d}{dt}\|u(t)\|_{H^r}^2
  +C_2(r)\|u(t)\|_{H^{r+1}}^2
 \leq {C_1(r)}\|u(t)\|_{H^r}^2
\]
at almost every time.  The estimate is first obtained for smooth
coefficients and then passes to bounded measurable time dependence by
approximation.  Commutators in a finite partition of unity have lower
order and are absorbed by ellipticity and the right-hand side.  Multiplying
the estimates of orders $0,\ldots,r$ by sufficiently small multiples of
$1,t-s,\ldots,(t-s)^r$ and adding them gives
\[
 \|u(s+h)\|_{H^r}\leq {C_1(r)} h^{-r/2}\|u(s)\|_{L^2},
 \qquad 0<h\leq1.
\]
Sobolev embedding, applied with an order exceeding $r+\dim(\mathcal M)/2$,
proves the $L^\infty$-to-$C^r$ estimate over a unit time interval in
\eqref{r7hist-osc}.  Applied to the uniformly bounded
density at time $t-1$, it proves all the remaining bounds in
\eqref{r7hist-density-bounds}; on $[0,1]$ the smooth initial value $1$
and the unweighted energy estimate suffice.

The same Harnack chain gives a uniform minorization
\[
 P_{s,s+1}f(x)\geq a\int_{\mathcal M}f\,dm_{\mathcal M}
 \qquad(f\geq0).
\]
One way to see the integration step is to apply the Harnack inequality to
$u(r)=P_{s+1-r,s+1}f$ between $r=1/2$ and $r=1$.
The integral of $u(1/2)$ is at least $e^{-{C_1}/2}\int f$, by the
forward comparison starting from density $1$.  This proves the displayed
minorization for smooth nonnegative $f$, and then for bounded measurable
$f$ by approximation.  Removing this fixed common part of the transition
probabilities contracts oscillations by $1-a$.  Iteration proves
the oscillation estimate in the first line of \eqref{r7hist-osc}.

Finally, the induced stochastic differential equation has spatially
smooth bounded vector fields, measurable in time, and uniformly bounded
spatial derivatives.  Differentiating its integral equation in its initial
point gives linear stochastic equations for the first derivative and,
successively, equations with polynomial lower-order forcing for higher
derivatives.  The martingale maximal inequality and induction bound all
fixed moments of these derivatives on intervals of length at most one.
Differentiating the expectation of $f$ proves the $C^r$ bound for
$0\leq t-s\leq1$ in the last line of \eqref{r7hist-osc}.
This argument uses no derivative of $\vartheta$.
\end{proof}

\begin{lemma}\label{r7hist-corrector}
Suppose that $f(t,\Phi)$ has uniformly bounded spatial derivatives of
every fixed order.  Suppose also that, inside each interval of constant
covariance, its time derivative has those bounds.  Put
$\bar f(t)=\pi_t(f(t,\cdot))$.  Then
\[
\eqnumber{r7hist-future-corrector}
H_f(t,\Phi)=-\int_t^\infty
        P_{t,s}\big(f(s,\cdot)-\bar f(s)\big)(\Phi)\,ds
\]
is well defined, has uniformly bounded spatial derivatives, and is
Lipschitz in time with values in every fixed $C^r$ space.  On each open
interval of constant covariance,
\[
\eqnumber{r7hist-corrector-equation}
(\partial_t+L_{\vartheta(t)})H_f=f-\bar f,
 \qquad \pi_t(H_f(t,\cdot))=0.
\]
Its first two time derivatives on those intervals are uniformly bounded
with every fixed spatial derivative.  Its one-sided first derivatives
at a switch have the same bounds.
\end{lemma}
\begin{proof}
The identity $\pi_tP_{t,s}=\pi_s$ gives zero $\pi_t$-mean to the
integrand.  Equation \eqref{r7hist-osc} therefore bounds its supremum by
${C_1}e^{-C_2(s-t)}$.  For $s-t\leq1$, the last line of \eqref{r7hist-osc} propagates the
uniform $C^r$ bound on $f(s,\cdot)-\bar f(s)$. For $s-t\geq1$, write
$P_{t,s}=P_{t,t+1}P_{t+1,s}$, apply the $L^\infty$-to-$C^r$
bound to $P_{t,t+1}$, and use oscillation contraction for
$P_{t+1,s}$.  The resulting integrable bounds justify all spatial
derivatives of \eqref{r7hist-future-corrector}.

The Markov property gives
\[
 H_f(t)=P_{t,u}H_f(u)-\int_t^uP_{t,s}(f(s)-\bar f(s))\,ds.
\]
Dynkin's formula and the spatial derivative bounds show that the
right-hand side differs from $H_f(u)$ by at most ${C_1(r)}(u-t)$ in $C^r$.
This proves time Lipschitz continuity, including across switches.
A difference quotient inside one interval proves
\eqref{r7hist-corrector-equation}.  There
\[
 \bar f'(t)=\pi_t(\partial_tf+L_{\vartheta(t)}f),
 \qquad
 \partial_t^2H_f=\partial_tf-\bar f'-L_{\vartheta(t)}\partial_tH_f.
\]
These identities and the already established spatial bounds prove the
remaining assertions.  Integration of the defining formula gives the
normalization.
\end{proof}

\subsection{A conditional entropy identity}

We use the missing-subspace flag construction and fiber entropy principle
of Bednarski, DeWitt and Quas \cite[Sections 2--4]{BDQ2026} in differential
form. The calculation below identifies the instantaneous dissipation and
the exact accumulated adjacent gap for the present diffusion.

Fix $1\leq k<d$.  Let $\pi_k:\mathfrak F\to\mathcal B_k$ forget just the
$k$-dimensional subspace.  Its fiber over a partial flag is the projective
line of $V_{k+1}/V_{k-1}$, with its quotient Euclidean metric.  Denote the
invariant probability measure on $\mathcal B_k$ by $m_k^-$ and write
$q=\pi_{k*}(p\,m_{\mathrm{fl}})/m_k^-$.  Thus, if $m_y$ is invariant probability on the
fiber, $q(y)=\int p\,dm_y$ and
$h(\Phi)=p(\Phi)/q(\pi_k\Phi)$ is its conditional density.
Define
\[
\eqnumber{r7hist-conditional-entropy}
\mathcal C_k(p)=\int_{\mathfrak F}p\log p\,dm_{\mathrm{fl}}
       -\int_{\mathcal B_k}q\log q\,dm_k^-
       =\int_{\mathcal B_k}q(y)\int h\log h\,dm_y\,dm_k^-(y).
\]
In particular $\mathcal C_k(p)\geq0$.

For a matrix $A$, let $Y_A$ be the induced vector field on
$\mathcal B_k$, and let $a_A=\operatorname{div}_{m_{\mathrm{fl}}}X_A$ and
$b_A=\operatorname{div}_{m_k^-}Y_A$.  For a positive $C^1$ density $p$,
put
\[
\eqnumber{r7hist-scores}
\begin{aligned}
 \alpha_A(p)&=X_A\log p+a_A,\qquad
 \beta_A(q)=Y_A\log q+b_A,\\
 I_k(p,\vartheta)&=\frac12\sum_r\int_{\mathfrak F}p
   \big(\alpha_{A_r(\vartheta)}(p)
        -\beta_{A_r(\vartheta)}(q)\circ\pi_k\big)^2\,dm_{\mathrm{fl}}.
\end{aligned}
\]
The sum is a contraction against $Q_\vartheta$, so it is continuous in
$\vartheta$, including its endpoints.

\begin{lemma}\label{r7hist-fiber-jacobian}
For an invertible matrix $G$ and a flag $\Phi$, let
$W_j(G,\Phi)$ be the logarithm of its $j$-dimensional volume expansion
on $V_j$, with $W_0=0$.  The Jacobian $J_k^v(G,\Phi)$ of the induced map
between the fibers of $\pi_k$ satisfies
\[
\eqnumber{r7hist-vertical-J}
\log J_k^v(G,\Phi)=W_{k+1}(G,\Phi)+W_{k-1}(G,\Phi)
                                      -2W_k(G,\Phi).
\]
Consequently,
\[
\eqnumber{r7hist-divergence-difference}
a_A-b_A\circ\pi_k
 =\operatorname{tr}(\Pi_{k+1}A)+\operatorname{tr}(\Pi_{k-1}A)
                            -2\operatorname{tr}(\Pi_kA).
\]
\end{lemma}
\begin{proof}
Choose an orthonormal basis adapted to $V_{k-1}\subset V_k\subset
V_{k+1}$.  The map induced by $G$ on the two-dimensional quotient has
absolute determinant
$\exp(W_{k+1}-W_{k-1})$.  On the line represented by $V_k$, its norm
expansion is $\exp(W_k-W_{k-1})$.  The derivative of the projectivization
of a two-dimensional linear map at a unit vector $v$ has absolute value
$|\det B|/|Bv|^2$.  This proves \eqref{r7hist-vertical-J}.
For example, the latter formula follows by differentiating
$Bv/|Bv|$ along the unit circle and taking the oriented area of $Bv$
and its derivative.

Equip the homogeneous spaces with invariant metrics for which the
forgetful map is a Riemannian submersion.  Its invariant measures have
the stated disintegration.  The differential of the action is block
triangular relative to vertical and quotient tangent spaces.  Therefore
its full Jacobian divided by its base Jacobian is its fiber Jacobian.
Differentiate this identity at $G=e^{sA}$, and differentiate
\eqref{r7hist-vertical-J}, to obtain
\eqref{r7hist-divergence-difference}.
\end{proof}

\begin{lemma}\label{r7hist-entropy-gap}
At every nonswitching time,
\[
\eqnumber{r7hist-gap-identity}
2D_k'(t)-D_{k-1}'(t)-D_{k+1}'(t)
       =\frac{d}{dt}\mathcal C_k(p_t)+I_k(p_t,\vartheta(t)).
\]
Both sides are integrable, and the integrated identity holds across any
number of switches.
\end{lemma}
\begin{proof}
We first verify the entropy calculation for one smooth vector field $X$
on a compact manifold with probability volume, writing $a=\operatorname{div}X$.
For the equation $\partial_tp=\tfrac12(X^*)^2p$, integration by parts gives
\[
 \frac{d}{dt}\int p\log p
 =-\frac12\int p\big((X\log p)^2+aX\log p\big).
\]
A second integration by parts gives
\[
 -\frac12\int pXa
 =\frac{d}{dt}\int p\log p
       +\frac12\int p(X\log p+a)^2.
\]
Sum this identity over the fields $X_{A_r}$ and subtract its analogue
on $\mathcal B_k$.  The conditional expectation of $\alpha_A(p)$ given
the base is $\beta_A(q)$.  Indeed, for every smooth function $\varphi$
on the base,
\[
 \int (\varphi\circ\pi_k)p\alpha_A(p)\,dm_{\mathrm{fl}}
 =-\int (Y_A\varphi)q\,dm_k^-
 =\int\varphi q\beta_A(q)\,dm_k^-.
\]
The difference of the two squared-score integrals is therefore exactly
the conditional square in \eqref{r7hist-scores}.

It remains to identify the difference of the divergence drifts.  Let
$X_t$ solve $dX_t=\sum_r A_rX_t\,dB_t^r$ over an interval of fixed
covariance.  By \eqref{r7hist-contractions}, this is also its
Stratonovich equation.  The Gram determinant formula gives
\[
 dW_j(X_t,\Phi_0)=g_j(\Phi_t)\,dt
                 +\sum_r\operatorname{tr}(\Pi_j(t)A_r)\,dB_t^r.
\]
Alternatively, converting the Stratonovich volume equation to It\^o form gives
\[
 g_j=\tfrac12\sum_rX_{A_r}\operatorname{tr}(\Pi_jA_r).
\]
Thus \eqref{r7hist-divergence-difference} implies
\[
 -\frac12\sum_rX_{A_r}(a_{A_r}-b_{A_r}\circ\pi_k)
                 =2g_k-g_{k-1}-g_{k+1}.
\]
Integrating against $p_t$ proves \eqref{r7hist-gap-identity}.
The density is continuous in time in every fixed $C^r$ norm, while its
time derivative is bounded between switches.  Hence $\mathcal C_k(p_t)$ is
continuous and locally absolutely continuous, with no interface jump.
This proves the final assertion.
\end{proof}

\begin{lemma}\label{r7hist-strict-fisher}
Fix $0<a<A<\infty$ and $M<\infty$.  There is a constant $C_2>0$ such that
\[
\eqnumber{r7hist-positive-fisher}
I_k(p,\vartheta)\geq C_2
\]
for every $\vartheta\in[0,1/2]$, every $1\leq k<d$, and every probability
density satisfying $a\leq p\leq A$ and $\|p\|_{C^2}\leq M$.
\end{lemma}
\begin{proof}
First suppose that $I_k(p,\vartheta)=0$.  Positivity and continuity of
$p$ make every summand in \eqref{r7hist-scores} vanish
pointwise.  In terms of the conditional density $h=p/(q\circ\pi_k)$,
this means
\[
\eqnumber{r7hist-equivariant-density-equation}
X_A\log h+a_A-b_A\circ\pi_k=0
\]
for every $A$ in the linear span of the covariance directions.  Integrating
this first-order equation along $e^{sA}$, and using the fiber Jacobian,
shows that the conditional probabilities $\mu_y=h|_{\pi_k^{-1}(y)}m_y$
satisfy
\[
\eqnumber{r7hist-equivariance}
(e^{sA})_*\mu_y=\mu_{e^{sA}y}.
\]

The covariance directions generate $\mathfrak{sl}_d$ as a Lie algebra
for every parameter, including both endpoints.  At $\vartheta=0$,
the symmetric and skew off-diagonal directions give the traceless
diagonal directions by their commutators.  At $\vartheta=1/2$,
the diagonal and skew directions give the symmetric off-diagonal
directions.  In the interior all three spaces occur directly.
Consequently the connected subgroup generated by these one-parameter
groups is $\operatorname{SL}(d,\mathbb R)$.
Composition and continuity extend \eqref{r7hist-equivariance} to this
whole group.  This reasoning uses the flow identity itself and remains
valid for a $C^1$ density.

Fix a base flag $y$ and an orthonormal frame adapted to it.  Its stabilizer
contains every matrix which is the identity except for an arbitrary
$\operatorname{SL}(2,\mathbb R)$ block on the two missing adjacent
coordinates.  Thus $\mu_y$ would be invariant under the projective
action of $\operatorname{SL}(2,\mathbb R)$ on its fiber.  Invariance
under rotations would force it to be uniform on the projective line.
The map induced by $\operatorname{diag}(e^s,e^{-s})$, $s\ne0$, does not
preserve that measure, by the explicit Jacobian in the preceding lemma.
This is a contradiction.

The family of densities in the statement has compact closure in $C^1$.
Every density in that closure is positive, normalized, and has the same
lower and upper bounds.  Taking the fiber marginal is continuous in
$C^1$, and \eqref{r7hist-scores} is continuous in $(p,\vartheta)$.
Its minimum on this compact closure and $[0,1/2]$ is positive by the
preceding argument.  A minimum over the finitely many values of $k$
proves \eqref{r7hist-positive-fisher}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r7hist-gap-theorem}]
The density bounds in Lemma~\ref{r7hist-angular-estimates} and
Lemma~\ref{r7hist-strict-fisher} give
$I_k(p_t,\vartheta(t))\geq C_2(d)$.  The conditional density in
\eqref{r7hist-conditional-entropy} lies between $a_d/A_d$ and
$A_d/a_d$.  Hence $0\leq \mathcal C_k(p_t)\leq\log(A_d/a_d)$.
Integrate \eqref{r7hist-gap-identity} from $s$ to $t$ to obtain
\eqref{r7hist-integrated-gap}.

For a unit vector $u$, put
$v_\vartheta(u)=\sum_r(u^{\mathsf T}S_r(\vartheta)u)^2$.
Equation \eqref{r7hist-contractions} gives $0\leq v_\vartheta\leq1/4$
and $g_1=1/4-v_\vartheta$.  Uniform spherical integration gives
\[
 \int v_\vartheta\,dm_1=\frac{1}{2(d+2)},
 \qquad \int g_1^\vartheta\,dm_1=\frac{d}{4(d+2)}.
\]
Indeed, for traceless symmetric $S$,
$\int(u^{\mathsf T}Su)^2\,dm_1=2\operatorname{tr}(S^2)/(d(d+2))$,
and $\sum_r\operatorname{tr}(S_r^2)=d/4$.
Since $p_t\geq a_d$, both $\pi_t(v_\vartheta)$ and
$\pi_t(g_1^\vartheta)$ are bounded below by
$a_d/(2(d+2))$.  Also
\[
 g_{d-1}^\vartheta(I_d-u\otimes u)=g_1^\vartheta(u\otimes u),
\]
as follows by expanding the square in \eqref{r7hist-g} and using
$\sum_rS_r^2=I_d/4$.  This proves \eqref{r7hist-extremal-drift}, with
$\eta_d=a_d/(2(d+2))$ decreased if necessary.

Write $a_i=d_i(t)-d_i(s)$.  Equation
\eqref{r7hist-integrated-gap} implies $a_i\leq a_1+d{C_1(d)}$ and
$a_i\geq a_d-d{C_1(d)}$.  Integrating the two extremal derivative bounds
gives \eqref{r7hist-interval-width}.
Finally, approximate a bounded measurable history in $L^1([0,T])$,
for every $T<\infty$, by step histories $\vartheta_n$, and denote their
densities by $p_t^{(n)}$. Affine dependence of the generators and the
uniform spatial bounds give, by the energy estimate for the difference
of two forward equations,
\[
 \sup_{0\leq t\leq T}\|p_t^{(n)}-p_t^{(m)}\|_{H^r}
 \leq C_1(r,T)\|\vartheta_n-\vartheta_m\|_{L^1([0,T])}.
\]
Indeed, the forcing is $(L_{\vartheta_n(t)}^*-L_{\vartheta_m(t)}^*)
p_t^{(m)}$, whose $H^r$ norm is bounded by
$C_2(r)|\vartheta_n(t)-\vartheta_m(t)|$ using the uniform $H^{r+2}$ bound.
Thus the densities converge in $C([0,T];C^r)$ for every fixed $r$,
and \eqref{r7hist-density-growth} gives uniform convergence of $D_k$
on $[0,T]$. Passing to the integrated inequalities proves the extension;
the almost-everywhere derivative bounds follow by differentiation.
\end{proof}

\subsection{The deterministic covariance of the corrected martingale}

Apply Lemma~\ref{r7hist-corrector} to
$f(t,\Phi)=g_k^{\vartheta(t)}(\Phi)$, and denote the result by $h_k$.
Set $h_0=h_d=0$ and $f_i=h_i-h_{i-1}$.  Define
\[
\eqnumber{r7hist-B}
\begin{aligned}
 B_i(t,\Phi;A)&=\operatorname{tr}(P_iA)-X_Af_i(t,\Phi),
                                                        \\
 V_{il}(t,\Phi)&=\sum_rB_i(t,\Phi;A_r(\vartheta(t)))
                         B_l(t,\Phi;A_r(\vartheta(t))),\\
 W(t)&=\int_0^t\pi_s(V(s,\cdot))\,ds.                 
\end{aligned}
\]
Let $\mathsf H=\{b\in\mathbb R^d:\sum_i b_i=0\}$ and let
$\operatorname{pr}_{\mathsf H}$ be its Euclidean orthogonal projection.

\begin{lemma}\label{r7hist-covariance-positive}
There are constants $0<C_2<{C_1}<\infty$, independent of the history, such that
\[
\eqnumber{r7hist-W-elliptic}
W'(t)\mathbf1=0,
 \qquad C_2|b|^2\leq b^{\mathsf T}W'(t)b\leq {C_1}|b|^2
 \quad(b\in\mathsf H)
\]
at almost every time.  Thus $W$ is Lipschitz, increasing in the order of
nonnegative quadratic forms, and has kernel $\mathbb R\mathbf1$ for $t>0$.
The constants apply throughout the closed covariance interval.
\end{lemma}
\begin{proof}
The identity $\sum_i f_i=0$ gives $\sum_iB_i(t,\Phi;A)=\operatorname{tr}A$.
Hence $V\mathbf1=0$.  Its upper bound follows from the bounded first
spatial derivatives of the correctors.

Fix an orthonormal frame $O$ of a flag and $b\in\mathsf H$.  The differential
of a smooth function on the full flag is a linear form in the strict lower
triangular entries of $O^{\mathsf T}AO$: these entries are the infinitesimal
QR coordinates of the flag.  Consequently there is a strictly lower
triangular matrix $N$, depending on the function $\sum_i b_if_i$, such that
\[
 \sum_i b_iB_i(t,\Phi;A)=\langle C,A\rangle,
 \qquad C=O\big(\operatorname{diag}(b)+N\big)O^{\mathsf T}.
\]
In particular $|C_{\mathrm K}|^2=|N|^2/2$.  We shall give lower bounds
uniformly over every such $N$, and therefore independently of the
derivatives of the corrector.

Choose an orthogonal matrix $O_0$ with all entries nonzero.  For $d\geq3$
the Householder reflection $I_d-2\mathbf1\mathbf1^{\mathsf T}/d$ has this
property; for $d=2$ use a rotation through $\pi/4$.
The matrix $M_{ab}=(O_0)_{ab}^2$ is strictly positive and doubly stochastic.
Jensen's inequality is strict on $\mathsf H\setminus\{0\}$, so
$|Mb|<|b|$ there.  Compactness of its unit sphere gives $\alpha>0$ such
that
\[
 \big|\operatorname{offdiag}(O\operatorname{diag}(b)O^{\mathsf T})\big|
       \geq\alpha|b|
\]
on a fixed open neighborhood $U_0$ of the flag of $O_0$.
For $\vartheta\leq1/4$, \eqref{r7hist-Q} controls
$|C_{\mathrm K}|^2+|C_{\mathrm S}|^2$ from below. Since the symmetric
part of $N$ has norm $|N|/\sqrt2=|C_{\mathrm K}|$, the triangle
inequality gives
\[
 \alpha|b|\leq |C_{\mathrm S}|+|C_{\mathrm K}|.
\]
Squaring this nonnegative inequality proves
$Q_\vartheta(C,C)\geq C_5|b|^2$ on $U_0$.

Near the coordinate flag, on a fixed neighborhood $U_1$, one has instead
\[
 \big|\operatorname{diag}(O\operatorname{diag}(b)O^{\mathsf T})\big|
       \geq\tfrac12|b|.
\]
For $\vartheta\geq1/4$, the diagonal and skew terms of
\eqref{r7hist-Q} give instead
$|b|/2\leq |C_{\mathrm D}|+|C_{\mathrm K}|$.
The same two-square bound yields
$Q_\vartheta(C,C)\geq C_6|b|^2$ on $U_1$.
Both neighborhoods have positive invariant measure.  Since $p_t\geq a_d$,
integration proves the lower bound in \eqref{r7hist-W-elliptic}.
\end{proof}

\subsection{Matrix assumptions and the common expansion}

Here we spell out the matrix hypotheses used in the transfer.  Fix an integer $J\geq2$, and let
$(\mathcal S_j)_{j\geq0}$ be independent sigma-fields and
$\mathcal F_j=\sigma(\mathcal S_0,\ldots,\mathcal S_j)$.
For $j\geq J$, let $T_j$ be centered $\mathcal S_j$-measurable matrices such that, for
deterministic $a_j\geq0$ and $\theta_j\in[0,1/2]$,
\[
\eqnumber{r7hist-shell-covariance}
\mathbb E\langle B,T_j\rangle\langle C,T_j\rangle
       =2a_jQ_{\theta_j}(B,C),
 \qquad \sup_j\mathbb E\exp(|T_j|^2/C_0)\leq2.
\]
Taking $B=C=I_d$ in \eqref{r7hist-shell-covariance} gives
$\operatorname{tr}T_j=0$ almost surely. Contracting the same covariance
and using \eqref{r7hist-contractions} gives $\mathbb E T_j^2=0$.
Assume that for some $\mu>0$,
\[
\eqnumber{r7hist-discrepancy}
\sup_{m\geq J}\left|\sum_{j=J}^{m}(a_j-\mu)\right|<\infty.
\]
Let $K_j$ be centered, measurable with respect to
$\sigma(\mathcal S_i: \max(0,j-h_j)\leq i\leq j+h_j)$, where
$h_j\leq {C_1}\log^a(j+2)$, and suppose that
\[
\eqnumber{r7hist-local-moments}
\|K_j\|_{L^p}\leq {C_1(p,\varepsilon)}j^\varepsilon
 \quad\text{for every }p\geq2\text{ and }\varepsilon>0.
\]
Finally, let $R_j$ be arbitrary measurable matrices, possibly dependent
on all the sigma-fields, satisfying
\[
\eqnumber{r7hist-remainder}
|R_j|=O_\omega(j^{-3/2+\varepsilon})
 \quad\text{for every }\varepsilon>0.
\]
Set
\[
\eqnumber{r7hist-products-clock}
F_j=I_d+(2\mu j)^{-1/2}T_j+j^{-1}K_j+R_j,
 \qquad P_{n,m}=F_{m-1}\cdots F_n,
 \qquad \tau_m=\sum_{J\leq j<m}\frac{a_j}{\mu j}.
\]
The history used in \eqref{r7hist-density-growth} is
$\vartheta(t)=\theta_j$ on $[\tau_j,\tau_{j+1})$.
Intervals of length zero are omitted.  Abel summation gives
\[
\eqnumber{r7hist-clock-asymptotic}
\tau_m=\log m+\kappa+O(m^{-1})
\]
for a deterministic constant $\kappa$.

\begin{theorem}\label{r7hist-product-theorem}
Under \eqref{r7hist-shell-covariance}--\eqref{r7hist-remainder}, there is
an $\mathsf H$-valued martingale $M(m)$, with filtration
$(\mathcal F_{m-1})$, such that
\[
\eqnumber{r7hist-product-bracket}
\langle M\rangle_m=W(\tau_m)
   +O_\omega\!\left(\sqrt{(1+\tau_m)
                    \log\log(e^e+\tau_m)}\right).
\]
On one event of probability one, all sufficiently late factors are
invertible, and for every sufficiently large fixed $n$ there is a
measurable flag
$0=E_0(n)\subset E_1(n)\subset\cdots\subset E_d(n)=\mathbb R^d$,
$\dim E_k(n)=k$, satisfying $E_k(n+1)=F_nE_k(n)$, with
\[
\eqnumber{r7hist-singular-expansion}
\begin{aligned}
 \log\sigma_i(P_{n,m})
   &=d_i(\tau_m)+M_i(m)+O_{\omega,n}(\log(2+\tau_m)),
                       \\
 \log|P_{n,m}c|
   &=d_{d-k+1}(\tau_m)+M_{d-k+1}(m)
       +O_{\omega,n,c}(\log(2+\tau_m)),
\end{aligned}
\]
Here $1\leq i\leq d$ in \eqref{r7hist-singular-expansion}, and
$1\leq k\leq d$ and $c\in E_k(n)\setminus E_{k-1}(n)$ in
\eqref{r7hist-singular-expansion}.
The event and the martingale are common to every starting index, stratum,
and nonzero fixed vector.  In particular the vector may be selected using
the entire coefficient realization, provided it is fixed as $m$ varies.
The statements remain on the original probability space.
\end{theorem}

\subsection{Discrete correctors and preliminary singular gaps}

We record the estimates needed to prove the theorem.  Choose a small
$\varepsilon_0<1/12$.  Truncating $T_j$ and $K_j$ at
$j^{\varepsilon_0}$ and centering the truncations changes only finitely
many realized terms, together with deterministic corrections smaller
than every inverse power of $j$.  The corrections can be included in
\eqref{r7hist-remainder}.  Alternatively, use the everywhere invertible truncated factors
\[
 F_j^0=I_d+c_jT_j+j^{-1}K_j
 \quad\hbox{if }|c_jT_j+j^{-1}K_j|\leq\tfrac14,
 \qquad F_j^0=I_d\quad\hbox{otherwise},
 \qquad c_j=(2\mu j)^{-1/2}.
\]
Their second alternative occurs only finitely often almost surely.
Let $Q_J=I_d$ and $Q_{m+1}=F_m^0Q_m$.

Fix a deterministic initial flag and write $\Phi_j$ for its image under
$Q_j$.  With $H_j=\lceil4{C_1}\log^a(j+2)+8\rceil$ and
$q_j=\max(J,j-H_j)$, the flag $\Phi_{q_j}$ is measurable strictly before
the shell window of $K_j$.  Evolve this flag from $q_j$ to $j$ using $I_d+c_rT_r$ when
$|c_rT_r|\leq1/4$, and $I_d$ otherwise. Denote the resulting
$\mathcal F_{j-1}$-measurable flag by $\widehat\Phi_j$.  Product telescoping on the compact flag manifold
gives, eventually,
\[
\eqnumber{r7hist-delayed-comparison}
|\Phi_j-\Phi_{q_j}|\leq {C_1(\omega)} H_jj^{-1/2+\varepsilon_0},
 \qquad
 |\Phi_j-\widehat\Phi_j|\leq {C_1(\omega)} H_jj^{-1+\varepsilon_0}.
\]

\begin{lemma}\label{r7hist-discrete}
For each deterministic initial flag, define
\[
\eqnumber{r7hist-martingale}
M_i(m)=\sum_{J\leq j<m}c_j
 B_i(\tau_j,\widehat\Phi_j;T_j).
\]
If $r_i(m)$ are the positive QR diagonal entries for the corresponding
initial orthonormal frame, then
\[
\eqnumber{r7hist-QR}
\log r_i(m)=d_i(\tau_m)+M_i(m)+f_i(\tau_m,\Phi_m)+Z_i(m),
 \qquad Z_i(m)\to Z_i(\infty)\in\mathbb R.
\]
There are uniformly smooth bounded functions $K_{il}(t,\Phi)$ and
martingales $N_{il}$ such that
\[
\eqnumber{r7hist-discrete-bracket}
\langle M_i,M_l\rangle_m
 =W_{il}(\tau_m)+K_{il}(\tau_m,\Phi_m)-N_{il}(m)+Z_{il}(m),
 \qquad Z_{il}(m)\to Z_{il}(\infty).
\]
For every $z\in\mathbb R^d$ and $p\geq2$,
\[
\eqnumber{r7hist-martingale-bounds}
\mathbb E[e^{z\cdot\Delta M(j)}\mid\mathcal F_{j-1}]
        \leq e^{{C_1}|z|^2/j},
 \qquad
 \mathbb E[|\Delta M(j)|^p\mid\mathcal F_{j-1}]
        \leq {C_1(p)}j^{-p/2}.
\]
The scalar martingales $N_{il}$ have the corresponding estimates.
The same volume expansion with drift $D_k(\tau_m)$ holds for every
fixed deterministic decomposable $k$-vector.
\end{lemma}
\begin{proof}
Write $\Delta\tau_j=\tau_{j+1}-\tau_j=a_j/(\mu j)$.
For a uniformly smooth test function $H(t,\Phi)$, Taylor expansion of
the action of $I+sA$ has quadratic coefficient
$(X_A^2-X_{A^2})H/2$.  The mean of the second term is zero by
\eqref{r7hist-contractions}.  Hence its conditional quadratic mean is
$\Delta\tau_j L_{\theta_j}H(\tau_j,\widehat\Phi_j)$.
The time increment contributes
$\Delta\tau_j\partial_tH(\tau_j+,\widehat\Phi_j)$.
Its error is bounded by
\[
 {C_1}(\Delta\tau_j)^2+
 {C_1}\Delta\tau_j|\Phi_{j+1}-\Phi_j|,
\]
which is summable.  Each interval $[\tau_j,\tau_{j+1})$ has constant
covariance, so the bounded one-sided and second time derivatives in
Lemma~\ref{r7hist-corrector} apply without any term involving
$|\theta_{j+1}-\theta_j|$.

Evaluate the linear $T_j$ terms at $\widehat\Phi_j$, and the linear
$K_j$ terms at $\Phi_{q_j}$.  Equation
\eqref{r7hist-delayed-comparison} bounds their replacement errors by
summable multiples of $H_jj^{-3/2+2\varepsilon_0}$.
The quadratic replacements and cubic Taylor errors are bounded by
summable multiples of $H_jj^{-2+3\varepsilon_0}$ and
$j^{-3/2+3\varepsilon_0}$.  The centered quadratic terms form a
martingale series with variances $O(j^{-2})$.

We include the convergence argument for the local terms.  Let $X_j$ denote the coefficient linear in $K_j$, evaluated at
$\Phi_{q_j}$ and deterministic time $\tau_j$. It has conditional mean
zero given $\mathcal F_{j-h_j-1}$, is
$\mathcal F_{j+h_j}$-measurable, and has second moment at most
${C_1}j^b$ for any fixed $0<b<1$.  For an interval
$I\subset[N,2N)$, only $O(\log^aN)$ neighboring covariances can be
nonzero; therefore
\[
 \mathbb E\left|\sum_{j\in I}\frac{X_j}{j}\right|^2
       \leq {C_1}|I|N^{-2+b}\log^aN.
\]
Decomposing each prefix into dyadic intervals gives maximal second
moment ${C_1}N^{-1+b}\log^{a+2}N$.  The square roots are summable for
$N=2^\ell$.  Tonelli's theorem proves almost sure convergence of the
weighted local series.  Deterministic time dependence of its coefficients
does not change this centering or covariance argument.

Apply these expansions to the logarithmic exterior volume and to $h_k$.
The space-time equation cancels the angular part of the drift, leaving
$\pi_{\tau_j}(g_k^{\theta_j})\Delta\tau_j$.
Within a covariance interval the derivative of this deterministic mean
is uniformly bounded.  Its Riemann sum differs from $D_k(\tau_m)$ by
a convergent series, since $\sum_j(\Delta\tau_j)^2<\infty$.
Taking consecutive exterior-volume differences proves
\eqref{r7hist-QR}.

Conditional on $\mathcal F_{j-1}$ the corrected coefficient is a bounded
linear form of the independent centered $T_j$.  Thus
\[
 \mathbb E[\Delta M_i(j)\Delta M_l(j)\mid\mathcal F_{j-1}]
       =\Delta\tau_j V_{il}(\tau_j,\widehat\Phi_j).
\]
The sub-Gaussian assumption proves \eqref{r7hist-martingale-bounds}.
Inside a covariance interval, the time derivative of $V$ is bounded
with all its spatial derivatives, because it only differentiates $f_i$.
Apply Lemma~\ref{r7hist-corrector} to $V_{il}$ and then apply the same
discrete expansion.  This proves \eqref{r7hist-discrete-bracket}, with
$K_{il}=H_{V_{il}}$ and increments
$c_jX_{T_j}K_{il}(\tau_j,\widehat\Phi_j)$ for $N_{il}$.
The fixed wedge version follows from the identical Gram determinant
calculation.  Restoring the original, untruncated $T_j$ in the
martingales changes only a convergent series and retains the exact
conditional covariance just displayed.
\end{proof}

\begin{lemma}
\label{r7hist-transverse-frame}
On one event of probability one,
\[
\eqnumber{r7hist-preliminary-singular}
\log\sigma_i(Q_m)=d_i(\tau_m)+o(\log m),
 \qquad 1\leq i\leq d,
\]
and $\log\det Q_m$ converges to a finite real number.  The right singular
frames of $Q_{2^\ell}$ can be chosen to converge to an orthogonal frame
$V_\infty=(v_1,\ldots,v_d)$.  There is one deterministic initial
orthonormal frame $O_*$ for which, almost surely, every leading wedge
has nonzero component on $v_1\wedge\cdots\wedge v_k$.
For the QR decomposition of $Q_mO_*$,
\[
\eqnumber{r7hist-QR-singular-constant}
\log\sigma_i(Q_{2^\ell})-\log r_i(2^\ell)
 \to\log|a_{i-1}|-\log|a_i|,
 \quad
 a_k=\langle v_1\wedge\cdots\wedge v_k,
                    o_1\wedge\cdots\wedge o_k\rangle,
 \quad a_0=1.
\]
\end{lemma}
\begin{proof}
For each of the finitely many coordinate wedges, the corrected martingale
is $o(\log m)$ almost surely.  For example, its increment variances
divided by $\log^2(j+1)$ are summable, so martingale convergence and
Kronecker's lemma apply.  The corresponding exterior-volume expansion
is therefore $D_k(\tau_m)+o(\log m)$.  The norm of an exterior operator
is bounded above by the Euclidean sum of its finitely many column norms
and below by each such norm.  Its logarithm has the same expansion.
Consecutive differences prove \eqref{r7hist-preliminary-singular}.
For the determinant, the linear local term has a convergent centered
series, and the quadratic term has zero mean because
$\mathbb E T_j^2=0$.  Its variance is summable.  The cubic remainder
is summable as well, proving determinant convergence.

We shall also use the bound
\[
\eqnumber{r7hist-small-blocks}
\max_{2^\ell\leq m\leq2^{\ell+1}}
 \log\max\{\|Q_mQ_{2^\ell}^{-1}\|,
                    \|Q_{2^\ell}Q_m^{-1}\|\}
                      =o(\log(\ell+2)).
\]
Here is its proof.  Reset each coordinate vector at $b=2^\ell$ and
expand its logarithmic norm under $Q_mQ_b^{-1}$, and do the same for
the inverse transpose.  The quadratic drift is bounded by
${C_1}\sum_{b\leq j<2b}j^{-1}\leq {C_1}$.  The maximal second moments of the
local and centered quadratic sums are bounded by
${C_1}b^{-3/4}\log^{a+2}(b+2)$ and ${C_1}b^{-1}$, respectively, and tend to
zero almost surely along dyadic $b$.  The Taylor and delayed comparison
errors tend to zero.  The remaining linear martingale has conditional
exponential compensation bounded by ${C_1}z^2$ on the whole block.
Its maximal tail at $x$ is at most $2e^{-x^2/{C_1}}$.
Taking $x=\varepsilon\log(\ell+2)$, summing over $\ell$, and intersecting
over positive rational $\varepsilon$ proves \eqref{r7hist-small-blocks}.
The finite-column bound gives both operator estimates.  Inverse
transpose expansion has the same bounded quadratic drift and fourth
moment estimates, so this argument applies in every dimension.

By \eqref{r7hist-integrated-gap} and
\eqref{r7hist-preliminary-singular}, adjacent singular-value ratios at
$m=2^\ell$ decay exponentially in $\ell$.  Write
$Q_{2^\ell}=U_\ell S_\ell V_\ell^{\mathsf T}$ and
$\mathsf C_\ell=V_\ell^{\mathsf T}V_{\ell+1}$.  The two exact SVD transition
identities imply
\[
 |(\mathsf C_\ell)_{ij}|\leq b_\ell^2
   \min\{s_i(\ell)/s_j(\ell),s_j(\ell)/s_i(\ell)\}
 \quad(i\ne j),
\]
where $b_\ell$ bounds the two adjacent transition norms.
Equation \eqref{r7hist-small-blocks} makes $b_\ell$ subexponential.
Choosing signs so that the diagonal entries of $\mathsf C_\ell$ are positive,
orthogonality bounds their differences from $1$ by sums of squares of
the off-diagonal entries.  Thus $\sum_\ell\|\mathsf C_\ell-I_d\|<\infty$,
and $V_\ell\to V_\infty$.

The choice of $O_*$ avoids a circular appeal to a complete vector growth
flag.  For each fixed orthogonal $V$, the leading minors of $V^{\mathsf T}O$
are nonzero for Haar-almost every orthogonal $O$: each vanishing condition
is a nontrivial polynomial equation.  Conditional on the random
$V_\infty$, this remains true.  Fubini's theorem therefore supplies a
deterministic $O_*$ for which all these conditions hold with probability
one.  The products $Q_m$ and their limiting singular frame were defined
before this choice and do not depend on it.

The ratio of the first two singular values of $\bigwedge^kQ_{2^\ell}$
decays exponentially.  Expanding the leading wedge of $O_*$ in its
right singular wedge basis gives
\[
 \frac{|\bigwedge^kQ_{2^\ell}(o_1\wedge\cdots\wedge o_k)|}
            {s_1(\ell)\cdots s_k(\ell)}\to|a_k|>0.
\]
Taking consecutive logarithmic differences proves
\eqref{r7hist-QR-singular-constant}.
\end{proof}

\subsection{Future singular gaps and every fixed vector}

\begin{lemma}\label{r7hist-future-gaps}
There are deterministic $p<\infty$ and $\kappa>0$ such that, almost
surely, for all sufficiently large $\ell$ and all $r\geq\ell$,
\[
\eqnumber{r7hist-future-ratio}
\frac{s_j(r)/s_i(r)}{s_j(\ell)/s_i(\ell)}
     \leq {C_1(\omega)}(\ell+2)^p e^{-\kappa(r-\ell)},
 \qquad 1\leq i<j\leq d,\quad s_i(r)=\sigma_i(Q_{2^r}).
\]
\end{lemma}
\begin{proof}
Use the deterministic frame $O_*$ from
Lemma~\ref{r7hist-transverse-frame} in \eqref{r7hist-martingale}.
Equations \eqref{r7hist-QR} and \eqref{r7hist-QR-singular-constant}
give
\[
 \log\frac{s_i(r)}{s_j(r)}
       =d_i(\tau_{2^r})-d_j(\tau_{2^r})
          +M_i(2^r)-M_j(2^r)+A_{ij}(r),
 \qquad \sup_r|A_{ij}(r)|<\infty\quad\hbox{almost surely}.
\]
Theorem~\ref{r7hist-gap-theorem} and
\eqref{r7hist-clock-asymptotic} give a positive linear lower bound,
up to a fixed constant, for the increment of its deterministic part
between $\ell$ and $r$.  The exponential compensation for the
martingale difference on this interval is at most ${C_1}z^2(r-\ell+1)$.
Choose $z>0$ sufficiently small to absorb this compensation into half
the deterministic gap.  The exponential maximal inequality then gives
\[
 \mathbb P\left[
  \sup_{r\geq\ell}\{-X(2^r)+X(2^\ell)-C_2(r-\ell)\}>x
      \,\middle|\,\mathcal F_{2^\ell-1}\right]\leq {C_1}e^{-zx},
 \qquad X=M_i-M_j,
\]
with deterministic positive $C_2,z$.  Set $x=p\log(\ell+2)$ with
$zp>2$.  Borel--Cantelli and the bounded $A_{ij}$ terms prove the claim.
A finite intersection treats all pairs simultaneously.
\end{proof}

\begin{lemma}
\label{r7hist-weighted-frame}
Let $A_r=U_rD_rV_r^{\mathsf T}$ be invertible real matrices with ordered
singular values $s_i(r)$.  Suppose that their right frames can be chosen
to converge to $V_\infty$, that all adjacent singular ratios decay
exponentially in $r$, that the two adjacent transition norms are bounded
by a fixed polynomial in $r+2$, and that \eqref{r7hist-future-ratio}
holds.  Then there are $q,{C_1}<\infty$ such that
\[
\eqnumber{r7hist-weighted-estimate}
\|D_rV_r^{\mathsf T}V_\infty D_r^{-1}\|
 +\|(D_rV_r^{\mathsf T}V_\infty D_r^{-1})^{-1}\|
                    \leq {C_1}(r+2)^q.
\]
For every nonzero $c=V_\infty a$, with
$i=\min\{j:a_j\ne0\}$, it follows that
\[
\eqnumber{r7hist-deterministic-vector}
\log|A_rc|=\log s_i(r)+O_c(\log(r+2)).
\]
No limit of $r^{-1}\log s_i(r)$ is assumed.
\end{lemma}
\begin{proof}
Put $\mathsf C_v=V_v^{\mathsf T}V_{v+1}$ and let $b_v$ bound the two transition
norms.  The exact SVD identities give
\[
 |(\mathsf C_v)_{ij}|\leq b_v^2s_j(v)/s_i(v)\quad(i<j),
 \qquad
 |(\mathsf C_v)_{ij}|\leq b_v^2s_i(v)/s_j(v)\quad(i>j).
\]
Fix $r$ and conjugate these matrices by $D_r$.  Write
$D_r\mathsf C_vD_r^{-1}=I_d+N_v+E_v$, where $N_v$ is strictly upper triangular
and $E_v$ contains the diagonal and lower triangular errors.
The future ratio bound gives
\[
 \sum_{v\geq r}\|N_v\|\leq {C_1}(r+2)^{q_1}.
\]
For $i>j$, the lower triangular entry is bounded by
\[
 b_v^2\left(\frac{s_i(r)}{s_j(r)}\right)^2
 \frac{s_i(v)/s_j(v)}{s_i(r)/s_j(r)}.
\]
Apply \eqref{r7hist-future-ratio} with the ordered pair $(j,i)$.
The squared ratio at time $r$ is exponentially small in $r$.
The signs of the convergent frames may be chosen so that
$(\mathsf C_v)_{ii}>0$ eventually; then
\[
 1-(\mathsf C_v)_{ii}
    =\frac{\sum_{j\ne i}|(\mathsf C_v)_{ji}|^2}{1+(\mathsf C_v)_{ii}}.
\]
Thus the diagonal errors have exponentially small tails as well, and
\[
 \sum_{v\geq r}\|E_v\|\leq {C_1}(r+2)^{q_2}e^{-C_2 r}.
\]

Let $S=\sum_{v\geq r}\|N_v\|$ and
$T_R=(I_d+N_r)\cdots(I_d+N_{R-1})$.
A product of $d$ strictly upper triangular matrices is zero, so
expanding the product bounds $\|T_R\|$ by ${C_1(d)}(1+S)^{d-1}$.
Since $T_R-I_d$ is strictly upper triangular, its inverse is a finite
sum of powers and is bounded by another polynomial in $1+S$.
These estimates are uniform in $R\geq r$.
If $Y_R=\prod_{v=r}^{R-1}(I_d+N_v+E_v)$ and $Z_R=Y_RT_R^{-1}$,
then
\[
 Z_{R+1}=Z_R\left[I_d+
       T_RE_R(I_d+N_R)^{-1}T_R^{-1}\right].
\]
The sum of the transformed error norms tends to zero exponentially in
$r$, since every other factor is polynomially bounded in $r+2$.
Hence $Z_R$ and $Z_R^{-1}$ are bounded by two for sufficiently large $r$,
uniformly in $R$.  Letting $R\to\infty$ gives
\eqref{r7hist-weighted-estimate}.

Finally,
$A_rc=U_r(D_rV_r^{\mathsf T}V_\infty D_r^{-1})D_ra$.
The two bounds in \eqref{r7hist-weighted-estimate} compare its logarithmic
norm to $\log|D_ra|$ at cost $O(\log(r+2))$.
Exponential singular separation gives $|D_ra|/s_i(r)\to|a_i|>0$.
This proves \eqref{r7hist-deterministic-vector} for every fixed
$c\ne0$ for the given matrix sequence.
\end{proof}

\subsection{Restoring remainders which depend on future shells}

The following deterministic version of the coordinate correction is
useful when individual limiting exponents do not exist.

\begin{lemma}
\label{r7hist-conjugacy}
Suppose that $Q_m$ is an invertible matrix sequence and that there are
Lipschitz functions $d_i:[0,\infty)\to\mathbb R$, with $\sum_i d_i=0$,
and a fixed basis $v_i$ such that
\[
 \log|Q_mv_i|=d_i(\log m)+o(\log m),
 \qquad \log|\det Q_m|=o(\log m).
\]
Suppose also that, for some $w<\rho$ and ${C_1}<\infty$,
\[
\eqnumber{r7hist-conjugacy-width}
\max_i\{d_i(t)-d_i(s)\}-\min_i\{d_i(t)-d_i(s)\}
                    \leq w(t-s)+{C_1}\quad(0\leq s\leq t).
\]
Write $F_m^0=Q_{m+1}Q_m^{-1}$.  If
$|R_m|=O(m^{-1-\rho+\varepsilon})$ for every $\varepsilon>0$, there
are eventually invertible matrices $H_m$ with
\[
\eqnumber{r7hist-conjugacy-equation}
H_{m+1}F_m^0=(F_m^0+R_m)H_m,
 \qquad H_m=I_d+O(m^{-\rho+\varepsilon})
 \quad\text{for every }\varepsilon>0.
\]
In particular every sufficiently late perturbed product has the exact form
\[
\eqnumber{r7hist-factorization}
P_{n,m}=H_mQ_m\mathsf C_n,
 \qquad \mathsf C_n=Q_n^{-1}H_n^{-1}.
\]
\end{lemma}
\begin{proof}
Set $V=(v_1,\ldots,v_d)$,
$D(m)=\operatorname{diag}(e^{d_1(\log m)},\ldots,e^{d_d(\log m)})$,
and $B_m=Q_mVD(m)^{-1}$.  The column bounds give
$\|B_m\|=m^{o(1)}$.  The determinant assumptions and $\sum_i d_i=0$
give $|\det B_m|=m^{o(1)}$, so the cofactor formula also gives
$\|B_m^{-1}\|=m^{o(1)}$.
For $j\geq m$, the identity
$Q_jQ_m^{-1}=B_jD(j)D(m)^{-1}B_m^{-1}$ and
\eqref{r7hist-conjugacy-width} imply, for every small $\delta>0$,
\[
 \|Q_mQ_{j+1}^{-1}\|\,\|Q_jQ_m^{-1}\|
         \leq {C_1(\delta)} m^{4\delta}(j/m)^{w+2\delta}.
\]
The change from $j$ to $j+1$ contributes a bounded factor, since
$|d_i(\log(j+1))-d_i(\log j)|\leq C\log(1+1/j)$.
Choose $\delta>0$ so that $w+3\delta<\rho$ and $5\delta<\rho$. Then
\[
 \sum_{j=m}^\infty
 \|Q_mQ_{j+1}^{-1}\|\,\|R_j\|\,\|Q_jQ_m^{-1}\|
          \leq {C_1(\delta)} m^{-\rho+5\delta}.
\]
On bounded matrix sequences indexed by sufficiently large $m$, the
operator
\[
 (\mathcal KH)_m=\sum_{j=m}^\infty
       Q_mQ_{j+1}^{-1}R_jH_jQ_jQ_m^{-1}
\]
therefore has norm at most $1/2$.  The equation $H=I_d-\mathcal KH$
has a unique bounded solution by its convergent Neumann series.
The row bound proves $H_m-I_d=O(m^{-\rho+5\delta})$, and applying the
same bound with arbitrarily small $\delta$ to this one solution proves
the stated rates.  Separating the $j=m$ term and multiplying the
remaining product identities gives \eqref{r7hist-conjugacy-equation}.
The right-hand side of \eqref{r7hist-factorization} is the identity at
$m=n$ and obeys the perturbed recursion, proving the factorization.
Every construction is pathwise; if the data are random, the Neumann
series after a measurable threshold gives a measurable choice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r7hist-product-theorem}]
Choose $O_*$ by Lemma~\ref{r7hist-transverse-frame} and use its one
martingale \eqref{r7hist-martingale}.  Equation
\eqref{r7hist-discrete-bracket}, the bounded corrector, and the
exponential maximal inequality give \eqref{r7hist-product-bracket}.
More explicitly, apply the inequality on $\tau_m\leq2^{r+1}$ at
threshold ${C_1}\sqrt{2^r\log(r+2)}$ and choose ${C_1}$ so that the exceptional
probabilities are summable.  The bounded discrepancy between $\tau_m$
and $\log m$ then gives the displayed rate simultaneously for all
matrix entries.  Also $M(m)=o(\log m)$ almost surely.

The small block estimate \eqref{r7hist-small-blocks} and future ratios
\eqref{r7hist-future-ratio} verify every hypothesis of
Lemma~\ref{r7hist-weighted-frame} for $A_\ell=Q_{2^\ell}$.
Together with \eqref{r7hist-QR} and
\eqref{r7hist-QR-singular-constant}, it proves the singular and all-vector
expansions for $Q_m$ at these endpoints.  On each intervening block,
the exponential maximal inequality applied to \eqref{r7hist-martingale}
gives
\[
 \max_{2^\ell\leq m\leq2^{\ell+1}}
             |M(m)-M(2^\ell)|=o(\log(\ell+2))
             \quad\hbox{almost surely}.
\]
Each $d_i$ is uniformly Lipschitz, and the covariance time changes by
a bounded amount on this block.  Equation \eqref{r7hist-small-blocks}
therefore extends the expansions to every integer $m$.

The resulting vector basis $v_i$ has growth
$d_i(\log m)+o(\log m)$, by \eqref{r7hist-clock-asymptotic}.
The determinant converges, and \eqref{r7hist-interval-width} has
$w=1/2-2\eta_d<1/2$.  Lemma~\ref{r7hist-conjugacy}, with $\rho=1/2$,
therefore restores all the original remainders, including the finitely
many indices at which the cutoff defining $F_m^0$ replaced a factor
by $I_d$.  Its left factor $H_m\to I_d$ changes
logarithmic vector norms by $o(1)$ uniformly over nonzero vectors.
A fixed invertible right factor changes each logarithmic singular value
by a bounded amount.

Let
\[
 E_k(n)=\mathsf C_n^{-1}\operatorname{span}
                 \{v_{d-k+1},\ldots,v_d\},\qquad E_0(n)=0.
\]
Applying the pathwise all-vector assertion for $Q_m$ to $\mathsf C_nc$ proves
\eqref{r7hist-singular-expansion}.  Since
$\mathsf C_{n+1}F_n=\mathsf C_n$, the stated covariance of the flags follows.
All arguments hold after fixing the realization and then quantify over
every vector; $\mathsf C_n$ and $c$ need not be independent of future shells.
The countably many starting indices are covered by one intersection
of probability-one events.  No additional randomness is introduced.
\end{proof}

\subsection{Fluctuations and a complete deterministic path criterion}

The following consequences refer to the same common martingale and
therefore apply simultaneously to fixed measurable choices from its
different strata.  The deterministic covariance need not have a limiting
average.

\begin{proposition}
\label{r7hist-martingale-limit}
Write $W_{\mathsf H}(t)$ for the restriction of $W(t)$ to $\mathsf H$.
Then
\[
\eqnumber{r7hist-whitened-CLT}
W_{\mathsf H}(\tau_m)^{-1/2}M(m)
       \ \Longrightarrow\ \mathcal N_{\mathsf H}(0,I_{\mathsf H}).
\]
Convergence is mixing relative to $\mathcal F_\infty$.
For every $b\notin\mathbb R\mathbf1$, put
$w_b(t)=b^{\mathsf T}W(t)b$.  On one probability-one event,
simultaneously for every such $b$,
\[
\eqnumber{r7hist-martingale-LIL}
\limsup_{m\to\infty}
 \frac{b\cdot M(m)}{\sqrt{2w_b(\tau_m)\log\log w_b(\tau_m)}}=1,
 \qquad
 \liminf_{m\to\infty}
 \frac{b\cdot M(m)}{\sqrt{2w_b(\tau_m)\log\log w_b(\tau_m)}}=-1.
\]
The component in $\mathbb R\mathbf1$ is identically zero.
\end{proposition}
\begin{proof}
The conditional covariance error in
\eqref{r7hist-product-bracket} is $o(\tau_m)$, and
\eqref{r7hist-W-elliptic} gives uniform lower and upper bounds of order
$\tau_m$ on $\mathsf H$.  The normalized predictable covariance is
therefore $I_{\mathsf H}+o(1)$ in probability.  The moment bound with
any $p>2$ verifies the conditional Lindeberg condition.  The scalar
conditional characteristic-function expansion, followed by
Cram\'er--Wold, proves \eqref{r7hist-whitened-CLT}; it applies as well
to the bounded deterministic directions obtained after whitening.
For a fixed $N$, the first $N$ increments vanish after this normalization.
The same expansion with any bounded $\mathcal F_N$-measurable multiplier
gives independence from that sigma-field in the limit.  Conditional
expectations approximate any bounded $\mathcal F_\infty$-measurable
multiplier in $L^1$, proving mixing convergence.

For the iterated logarithm, truncate the original $T_j$ at
$j^{\varepsilon_0}$ and center the truncation.  The difference of the
martingales converges almost surely.  The truncated increments are
bounded by ${C_1}j^{-1/2+\varepsilon_0}$, while their predictable variance
equals $w_b(\tau_m)+o(\tau_m)$ and is comparable to $\log m$.
If $s_m^2$ denotes this predictable variance, then $s_m^2\asymp\log m$,
and the increment bound gives
$j^{-1/2+\varepsilon_0}\sqrt{\log\log s_{j+1}^2}/s_{j+1}\to0$.
This verifies the predictable bounded-increment condition of
\cite[Theorems 1 and 2, pp.~286--289]{Stout1970}. Applying those theorems
to the truncated martingale and its negative gives both limits for every
fixed $b$.
Apply it first to a countable dense subset of the unit sphere of
$\mathsf H$ and to a basis of that space.  The latter gives an almost
sure bound for $|M(m)|/\sqrt{\tau_m\log\log\tau_m}$.
The upper and lower covariance bounds make the normalization in
\eqref{r7hist-martingale-LIL} uniformly continuous in $b$ on this sphere.
Approximation then gives the asserted simultaneous version.
\end{proof}

\begin{theorem}\label{r7hist-path-theorem}
Define $W_T(s)=T^{-1}W(Ts)$ for $0\leq s\leq1$, and let
$\mathcal M_T$ be the continuous interpolation of
$T^{-1/2}M(m)$ at times $T^{-1}\log m$, $m\geq J$.
We take $M(J)=0$, extend the interpolation by zero on
$[0,T^{-1}\log J]$, and restrict the resulting path to $[0,1]$.
Along a deterministic sequence $T\to\infty$, its laws converge in
$C([0,1];\mathbb R^d)$ if and only if $W_T$ converges uniformly.
If its limit is $W_*$, then the limiting process $G_{W_*}$ is the
centered continuous Gaussian process with independent increments and
\[
\eqnumber{r7hist-path-covariance}
\mathbb E[G_{W_*}(s)G_{W_*}(t)^{\mathsf T}]
                         =W_*(\min(s,t)).
\]
Convergence is mixing relative to $\mathcal F_\infty$.
All subsequential limits arise this way.  Full convergence as
$T\to\infty$ is equivalent to the existence of
$\lim_{t\to\infty}W(t)/t=\Gamma$, and the limiting process is then
Brownian motion with covariance $\Gamma$.
\end{theorem}
\begin{proof}
The curves $W_T$ have a common Lipschitz constant and common positive
lower slope on $\mathsf H$.  They have compact closure in the uniform
topology by Arzel\`a--Ascoli.  Along a subsequence with $W_T\to W_*$, the bracket estimate
implies convergence of the normalized martingale brackets uniformly
on every $[\delta,1]$.  Their contribution on $[0,\delta]$ has
expectation at most ${C_1}\delta+o(1)$, so the convergence holds on
$[0,1]$ in probability.  Lindeberg follows from
\eqref{r7hist-martingale-bounds}.  The conditional characteristic-function
argument on each of finitely many disjoint time intervals identifies
the finite-dimensional limits as centered Gaussian independent
increments with covariance \eqref{r7hist-path-covariance}.

For tightness, write $t_j=T^{-1}\log j$ and
$\Delta t_j=T^{-1}\log(1+1/j)$.  The bounds
\eqref{r7hist-martingale-bounds}, uniformly for $j\geq J$ and $T\geq1$,
give
\[
 \mathbb E\big|T^{-1/2}(M(j+1)-M(j))\big|^4
       \leq {C_1}(\Delta t_j)^2,\qquad
 \mathbb E\big[|T^{-1/2}(M(j+1)-M(j))|^2
                 \mid\mathcal F_{j-1}\big]\leq {C_1}\Delta t_j.
\]
The fourth-moment martingale inequality therefore bounds the fourth
moment over any block of complete mesh intervals by ${C_1}$ times the
square of their total length.  On a portion of length $\ell\leq\Delta
t_j$ of one mesh interval, the linear interpolation multiplies the
increment by $\ell/\Delta t_j$.  Its fourth moment is at most
${C_1}(\ell/\Delta t_j)^4(\Delta t_j)^2\leq {C_1}\ell^2$.
Split $[s,t]$ into its two partial end intervals and its complete middle
block, omitting empty pieces.  The inequality
$|x_1+x_2+x_3|^4\leq27\sum_{i=1}^3|x_i|^4$ gives
\[
 \mathbb E|\mathcal M_T(t)-\mathcal M_T(s)|^4
       \leq {C_1}|t-s|^2,\qquad 0\leq s\leq t\leq1.
\]
The zero initial extension obeys the same estimate.  This proves
tightness in the continuous topology.  The fixed-sigma-field argument
in the preceding proof gives mixing.

Conversely, if the path laws converge, take any subsequential uniform
limit of $W_T$.  The established implication identifies the path limit
as its Gaussian process.  Two distinct matrix covariance curves give
distinct finite-dimensional Gaussian laws.  Hence compactness forces
one uniform covariance limit, proving necessity.
If $W(t)/t\to\Gamma$, then $W_T(s)\to s\Gamma$ uniformly, using the
common Lipschitz bound near $s=0$.  Conversely, full path convergence
forces $W_T(1)\to\Gamma$; for $s>0$,
$W_T(s)=sW_{Ts}(1)\to s\Gamma$.  This proves the final assertion.
\end{proof}

\subsection{Transfer to the elliptic equation through all real radii}

We make explicit the already established PDE inputs.  Under the shell
assumptions (J1)--(J5) in Section~\ref{r7red-model}, the quotient
$\A/\mathbb R$ has dimension $d$.  On one event, for every
sufficiently large $m$, the maps
\[
 I_m:u\bmod\mathbb R\longmapsto G_me_{3^m}[u]
\]
are isomorphisms, $G_m,G_m^{-1}\to I_d$, and
$I_{m+1}=F_m I_m$, with exactly the matrix hypotheses
\eqref{r7hist-shell-covariance}--\eqref{r7hist-remainder}.
The covariance classification gives $\theta_j\in(0,1/2)$ at active
indices; the matrix argument above allows their closure.
The remaining inputs are, uniformly over nonconstant solutions,
\[
\eqnumber{r7hist-PDE-input}
\begin{gathered}
 H_R(u)=b_R|e_R[u]|^2(1+o(1)),
 \qquad b_R=(2c_*\log R)^{1/2},\\
 \sup_{3^m\leq R<3^{m+1}}
       \big|\log|e_R[u]|-\log|e_{3^m}[u]|\big|=o(1).
 \end{gathered}
\]
Lemmas~\ref{r7red-r2-coordinate-product} and
\ref{r7red-energy-scale-comparison}, together with
Theorem~\ref{r7red-main}, prove these inputs on one common event.

\begin{theorem}
\label{r7hist-PDE-theorem}
Assume (J1)--(J5), and let the deterministic shapes $\theta_j$ be arbitrary.
There is a measurable flag
\[
 \mathbb R=\mathcal V_0\subset\mathcal V_1\subset\cdots
       \subset\mathcal V_d=\A,
 \qquad \dim(\mathcal V_k/\mathbb R)=k,
\]
and one common martingale $M$, such that, on one probability-one event,
for every $1\leq k\leq d$, every
$u\in\mathcal V_k\setminus\mathcal V_{k-1}$, and every
sufficiently large real radius $R$,
\[
\eqnumber{r7hist-all-energy}
\log(1+H_R(u))
 =\tfrac12t_R+2d_{d-k+1}(\log m_R)+2M_{d-k+1}(m_R)
       +O_{\omega,u}(\log(2+t_R)),
\]
where $t_R=\log\log R$ and $m_R=\lfloor\log_3R\rfloor$.
In particular all subsequential energy exponents in this stratum are
exactly the accumulation values of the deterministic function
\[
\eqnumber{r7hist-energy-rate-curve}
\gamma_k(t)=\tfrac12+\frac{2d_{d-k+1}(t)}{t},\qquad t>0.
\]
For some deterministic $\eta>0$ all these values lie in
$[2\eta,1-2\eta]$, and adjacent rate curves are separated by a
fixed positive amount for all sufficiently large $t$.

Choose one measurable nonconstant solution $u_i$ from the stratum
indexed by $i=d-k+1$, and set
\[
 \mathcal E_i(R)=\log(1+H_R(u_i))-\tfrac12t_R
                 -2d_i(\log(\log_3 R)),\qquad R\geq3.
\]
This continuous centering differs from the one in
\eqref{r7hist-all-energy} by a bounded amount.  Then the whitened central limit theorem and the directional iterated
logarithm in Proposition~\ref{r7hist-martingale-limit} hold for
$\mathcal E(R)/2$ in place of $M(m_R)$, through all real radii.
The pseudo-inverse square root of $W$ acts as zero on
$\mathbb R\mathbf1$ in the whitened formulation.

For $R_T(s)=3^{\exp(Ts)}$, the laws of the centered paths
$T^{-1/2}(\mathcal E_i(R_T(s)))_{i=1}^d$ converge along a deterministic
sequence if and only if $W_T$ converges uniformly.  Their limit is
$2G_{W_*}$.  All these convergence statements are mixing relative to
the original coefficient sigma-field.
\end{theorem}
\begin{proof}
For any sufficiently late $n$, define $\mathcal V_k/\mathbb R$ as
$I_n^{-1}E_k(n)$.  The identities $I_{n+1}=F_nI_n$ and
$E_k(n+1)=F_nE_k(n)$ make the definition independent of $n$.
For $u$ in the indicated stratum, the coordinate
$c=I_nu$ is a fixed vector once the realization is fixed.  It may depend
on every shell.  Applying \eqref{r7hist-singular-expansion} to that vector,
and then using $G_m\to I_d$, gives the slope expansion at $3^m$.
Equation \eqref{r7hist-PDE-input} fills every intervening real radius
and adds $\log b_R=\tfrac12t_R+O(1)$ to twice the slope logarithm.
The covariance time can be replaced by $\log m$ at bounded cost by
\eqref{r7hist-clock-asymptotic} and the Lipschitz bound for $d_i$.

Theorem~\ref{r7hist-gap-theorem}, with $s=0$, bounds every
$d_i(t)$ between $-(1/4-\eta_d)t-{C_1}$ and
$(1/4-\eta_d)t+{C_1}$.  Since $M_i(m)=o(\log m)$, the resulting energy
grows to infinity for every nonconstant solution.  Replacing $\log H_R$
by $\log(1+H_R)$ changes the expression by $o(1)$, proving
\eqref{r7hist-all-energy}.  The error divided by $t_R$ tends to zero,
and $\log m_R=t_R+O(1)$, proving the exact subsequential description.
The accumulated adjacent gaps imply the claimed separation.

Take the intersection of the common matrix event, the common PDE
comparison event, and the simultaneous directional iterated-logarithm
event.  This is one event of probability one, independent of the selected
solutions; all pathwise assertions of this theorem hold on it.

For the limit theorems the energy vector is $2M(m_R)$ plus a pathwise
error $O_\omega(\log(2+t_R))$ for the finite selected family.
The covariance is comparable to $t_R$ on $\mathsf H$, so this error is
negligible for both normalizations.  The scalar martingale jumps tend
to zero, and the real-radius comparisons just established treat all
real $R$.

For the path statement, the same error is $O_\omega(\log(2+T))$
uniformly on any interval where the expansion applies.  The initial
bounded range of radii has an almost surely finite maximum for each
fixed solution, and after division by $\sqrt T$ contributes zero.
Replacing $d_i(\log\lfloor e^{Ts}\rfloor)$ by $d_i(Ts)$ has bounded
cost.  Interpolation has vanishing normalized maximal jump.  Thus the
energy paths and $2\mathcal M_T$ are uniformly asymptotic in probability,
and Theorem~\ref{r7hist-path-theorem} proves every assertion.
\end{proof}

\begin{corollary}
\label{r7hist-terminal-gradient}
For a finite measurable choice of solutions from prescribed deterministic
strata, let $A$ be the matrix which selects the corresponding martingale
coordinates.  Its centered energy path has exactly the subsequential
Gaussian limits with covariance
$4AW_*(\min(s,t))A^{\mathsf T}$.  For this family the necessary and
sufficient path criterion is uniform convergence of
$AW_TA^{\mathsf T}$; a complete family with one member in every stratum
recovers the full criterion above.

Suppose $Z_T$ takes values in a metric space and has approximations
$Z_T^{\mathrm{loc}}$, measurable with respect to shells
$|j-m_T|\leq L_T$, where $m_T=\lfloor e^T\rfloor$,
$L_T=o(m_T)$, and
$\mathbb E\min(1,d(Z_T,Z_T^{\mathrm{loc}}))\to0$.
Along any sequence with $W_T\to W_*$ and
$\mathcal L(Z_T)\Rightarrow\zeta$, the joint limit of the complete
centered energy path and $Z_T$ is
\[
 \mathcal L(2G_{W_*})\otimes\zeta,
\]
with mixing convergence relative to the original coefficient sigma-field.
In particular this applies to the terminal critical-gradient field in
Lemma~\ref{r7red-gradient-localization}, whose shell window has
$L_T=O(\log m_T)$.  Thus its joint limit set is indexed by the covariance
curve limits and gradient laws attained along the same sequences.
\end{corollary}
\begin{proof}
The finite-family assertion follows by applying $A$ to the common
martingale.  The proof of necessity uses compactness of the projected
covariance curves, so it does not require observing unselected coordinates.

For the independence assertion, stop the martingale path at
$b_T=\lfloor m_T/2\rfloor$.  Doob's inequality gives
\[
 \mathbb E\sup_{0\leq s\leq1}
  |\mathcal M_T(s)-\mathcal M_T(s)^{\mathrm{stopped}}|^2
 \leq\frac{{C_1}}{T}\sum_{b_T\leq j\leq m_T+1}\frac1j
 \leq\frac {C_1}T.
\]
The stopped path is $\mathcal F_{b_T-1}$-measurable and is independent
of the terminal shell window for all sufficiently large $T$.
For a bounded $\mathcal F_N$-measurable multiplier, bounded Lipschitz
path test, and bounded Lipschitz test of $Z_T$, this gives exact
factorization after localization and stopping.  Their errors tend to
zero by the displayed bound and the localization hypothesis.
Mixing convergence evaluates the path factor.  Finally approximate an
arbitrary bounded $\mathcal F_\infty$-measurable multiplier by its
conditional expectation on $\mathcal F_N$.  This proves the asserted
product limit and its mixing form.
\end{proof}

\section{Covariance families and explicit energy laws}
\label{merge-energy-examples-section}

The isotropic covariance realizes the sharp dimensional energy bounds.

Fix any basis $(\psi_1,\ldots,\psi_d)$ of $\A/\R$, and define
the real matrices
\[
 \mathsf S_R=(e_R[\psi_1],\ldots,e_R[\psi_d]),\qquad
 (\mathsf H_R)_{il}=\nu\av{\nabla\psi_i\cdot\nabla\psi_l}{B_R}
 \quad\text{for }R>0,\ 1\le i,l\le d.
\]
Let $\sigma_1(\mathsf S_R)\ge\cdots\ge\sigma_d(\mathsf S_R)$
and $\lambda_1(\mathsf H_R)\ge\cdots\ge\lambda_d(\mathsf H_R)$
be their singular values and eigenvalues, respectively. They are
positive for all sufficiently large $R$ by Theorem~\ref{r7red-main}.
For an invertible matrix $A$, write $\sigma_1(A)\ge\cdots\ge\sigma_d(A)>0$
for its singular values. On matrix fields, $\mathcal P$ acts on each column. Set $T_j=(\mathcal P\mathbf j_j)(0)$ and
$a_j=d^{-1}\E|T_j|^2$ for integers $j\ge1$. The additional covariance condition for
Theorem~\ref{full-scale-isotropic} is the following identity,
where $\delta_{ab}$ is the Kronecker delta:
\[\eqnumber{r2-isotropic-covariance}
 \E[(T_j)_{ab}(T_j)_{cl}]
 =\frac{a_j}{(d-1)(d+2)}
 \big((d+1)\delta_{ac}\delta_{bl}
      -\delta_{ab}\delta_{cl}-\delta_{al}\delta_{bc}\big)
 \quad\text{for }1\le a,b,c,l\le d,\ j\ge1.
\]

\begin{theorem}\label{full-scale-isotropic}
Assume (J1)--(J5) and the covariance identity
\eqref{r2-isotropic-covariance}. On one probability-one event,
for every basis $(\psi_1,\ldots,\psi_d)$ of $\A/\R$,
\[\eqnumber{full-scale-spectrum}
 \begin{aligned}
 \lim_{R\to\infty}
 \frac{\log\sigma_k(\mathsf S_R)}{\log\log R}
 &=\frac{d(d+1-2k)}{4(d-1)(d+2)},\\
 \lim_{R\to\infty}
 \frac{\log\lambda_k(\mathsf H_R)}{\log\log R}
 &=\frac12+\frac{d(d+1-2k)}{2(d-1)(d+2)}
 \quad\text{for }1\le k\le d.
 \end{aligned}
\]
In particular, the smallest and largest energy eigenvalues have
exponents $1/(d+2)$ and $(d+1)/(d+2)$.
The covariance identity holds when, in each shell, the entries above
the diagonal have a common radial spectral density and their pairwise
cross-covariances vanish at every spatial separation.
\end{theorem}

For $1\le k\le d$, put
\[
 \beta_k=\frac{d(2k-d-1)}{4(d-1)(d+2)}.
\]
With the convention $\log0=-\infty$, define
\[
 \mathcal V_0=\R,
 \qquad
 \mathcal V_k
 =\left\{u\in\A:
    \limsup_{R\to\infty}\frac{\log|e_R[u]|}{\log\log R}
       \le\beta_k\right\}
 \quad\text{for }1\le k\le d.
\]

\begin{theorem}\label{full-scale-individual-exponents}
Under the hypotheses of Theorem~\ref{full-scale-isotropic}, on one
probability-one event the sets $\mathcal V_k$ are real linear spaces
forming a flag
\[
 \R=\mathcal V_0\subset\mathcal V_1\subset\cdots
       \subset\mathcal V_d=\A,
 \qquad \dim(\mathcal V_k/\R)=k
 \quad\text{for }0\le k\le d,
\]
such that, for every $1\le k\le d$ and every
$u\in\mathcal V_k\setminus\mathcal V_{k-1}$,
\[\eqnumber{full-scale-individual-growth}
 \begin{aligned}
 \lim_{R\to\infty}\frac{\log|e_R[u]|}{\log\log R}
 &=\beta_k,\\
 \lim_{R\to\infty}\frac{\log H_R(u)}{\log\log R}
 &=\frac12+2\beta_k=\frac{dk-1}{(d-1)(d+2)}.
 \end{aligned}
\]
The limits use all sufficiently large real radii. In dimension two,
the one-dimensional subspace $\mathcal V_1/\R$ has energy exponent $1/4$,
and every solution in $\A\setminus\mathcal V_1$ has energy exponent $3/4$.
\end{theorem}

\subsection*{Evaluation at the isotropic covariance}

The logarithmic volume growth and Lyapunov spectrum of the isotropic
reference diffusion are classical; see Le Jan
\cite[Section 1, Proposition 1 and the following remark]{LeJan1985}.
We record their normalization here and then use the shell-product and
elliptic comparisons to obtain the assertions for every entire solution.

\begin{proof}[Proof of Theorems~\ref{full-scale-isotropic} and \ref{full-scale-individual-exponents}]
Set $D=(d-1)(d+2)$ and $\theta_0=1/(d+2)$.
By \eqref{r2-isotropic-covariance}, the quadratic form is
$Q_{\theta_0}$. It is invariant under orthogonal conjugation.
Contracting its tensor against a rank-$k$ projection in
\eqref{r7hist-g} gives
\[
 g_k^{\theta_0}=\Lambda_k^{\theta_0}
       =\frac{dk(d-k)}{4D},\qquad
 \chi_i^{\theta_0}=\frac{d(d+1-2i)}{4D}
 \quad\text{for }0\le k\le d,\ 1\le i\le d.
\]
In particular the centered correctors vanish. The history
construction therefore gives $d_i(t)=\chi_i^{\theta_0}t$.
Theorem~\ref{r7hist-product-theorem} and
Lemma~\ref{r7red-r2-coordinate-product} now give the singular
exponents of $\mathsf S_R$. Multiplication on the right by a
fixed invertible change of basis changes logarithmic singular
values by a bounded amount, so the conclusion holds for every
basis on the same event. The uniform energy comparison in
Lemma~\ref{r7red-energy} gives, as quadratic forms,
\[
 (1-\varepsilon_R)b_R\mathsf S_R^{\mathsf T}\mathsf S_R
 \le\mathsf H_R\le
 (1+\varepsilon_R)b_R\mathsf S_R^{\mathsf T}\mathsf S_R,
 \qquad\varepsilon_R\to0
 \quad\text{as real }R\to\infty.
\]
The min--max principle and $\log b_R=\frac12\log\log R+O(1)$
prove the energy eigenvalue formula. The vector assertion of
Theorem~\ref{r7hist-PDE-theorem} gives the complete solution
flag. Since $\chi_{d-k+1}^{\theta_0}=\beta_k$, its intrinsic
growth characterization is exactly the displayed definition of
$\mathcal V_k$. This proves both limits in
\eqref{full-scale-individual-growth} and all the simultaneous
quantifiers.

For the radial sufficient condition, Fourier projection of one
skew component has multiplier $n n^{\mathsf T}J_{ab}$, where
$n=\xi/|\xi|$. Equal radial spectral densities and zero
cross-covariances make the resulting angular measure uniform.
The identities
\[
 \int n_an_b\,d\omega=\frac{\delta_{ab}}d,\qquad
 \int n_an_bn_cn_l\,d\omega
 =\frac{\delta_{ab}\delta_{cl}+\delta_{ac}\delta_{bl}
                +\delta_{al}\delta_{bc}}{d(d+2)}
 \quad\text{for }1\le a,b,c,l\le d
\]
then give \eqref{r2-isotropic-covariance}, after using
$\mathbb E(T_j^{\mathsf T}T_j)=a_jI_d$ to fix its scale.
\end{proof}

\section{Comparison and expansion of the exterior growth rates}
\label{sec:covariance-evaluation}

Fix an integer $d\ge2$. For a real $d\times d$ matrix $B$, let
$B_{\rm D}$, $B_{\rm S}$ and $B_{\rm K}$ denote its traceless diagonal,
symmetric off-diagonal and skew-symmetric parts, respectively. Thus
\[
 \begin{aligned}
 B_{\rm D}&=\operatorname{diag}(B_{11},\ldots,B_{dd})
       -d^{-1}\operatorname{tr}(B)\mathrm I_d,\\
 B_{\rm S}&=\tfrac12(B+B^{\mathsf T})
       -\operatorname{diag}(B_{11},\ldots,B_{dd}),\\
 B_{\rm K}&=\tfrac12(B-B^{\mathsf T})
 \end{aligned}
 \quad\text{for }B\in\mathbb R^{d\times d}.
\]
We use the Frobenius inner product $\langle B,C\rangle
=\operatorname{tr}(B^{\mathsf T}C)$. For $0\le\theta\le1/2$, define
\[\eqnumber{ev-covariance}
 Q_\theta(B,C)=\frac{d\theta\langle B_{\rm D},C_{\rm D}\rangle
 +(1-2\theta)\langle B_{\rm S},C_{\rm S}\rangle
 +\langle B_{\rm K},C_{\rm K}\rangle}{2(d-1)}
 \quad\text{for }B,C\in\mathbb R^{d\times d}.
\]
Choose orthonormal bases $\mathfrak D$, $\mathfrak S$ and $\mathfrak K$
of these three matrix spaces. Throughout this section the matrices
$A_\ell^\theta$ are the members of these bases multiplied, respectively,
by the square roots of
\[\eqnumber{ev-three-weights}
 q_{\rm D}(\theta)=\frac{d\theta}{2(d-1)},\qquad
 q_{\rm S}(\theta)=\frac{1-2\theta}{2(d-1)},\qquad
 q_{\rm K}(\theta)=\frac1{2(d-1)}
 \quad\text{for }0\le\theta\le\frac12.
\]
Terms with zero weight contribute zero. This choice gives
$Q_\theta(B,C)=\sum_\ell\langle B,A_\ell^\theta\rangle
\langle C,A_\ell^\theta\rangle$.

For $1\le k<d$, let
\[
 \mathcal P_k=\{\Pi\in\mathbb R^{d\times d}:
   \Pi^{\mathsf T}=\Pi,\ \Pi^2=\Pi,\ \operatorname{tr}\Pi=k\},
 \quad\text{for }1\le k<d,
\]
and let $m_k$ be its orthogonally invariant probability measure.
For an invertible matrix $G$, $G\cdot\Pi$ denotes the orthogonal
projection onto $G\operatorname{Ran}\Pi$. We set
\[\eqnumber{ev-generator}
 \begin{gathered}
 \mathcal X_AF(\Pi)
   =\left.\frac{d}{ds}F(e^{sA}\cdot\Pi)\right|_{s=0},\qquad
 \mathcal L_k^\theta F
   =\frac12\sum_\ell\mathcal X_{A_\ell^\theta}^2F,\\
 \text{for }F\in C^\infty(\mathcal P_k),\ \Pi\in\mathcal P_k.
 \end{gathered}
\]
The following functions and constants will be used repeatedly:
\[\eqnumber{ev-f-definitions}
 \begin{gathered}
 F_k(\Pi)=\sum_{a=1}^d\Pi_{aa}^2,\qquad
 f_k(\Pi)=F_k(\Pi)-\frac{k(k+2)}{d+2},\qquad
 \theta_0=\frac1{d+2},\\
 \lambda_{d,k}=\frac{dk(d-k)}{4(d-1)(d+2)},\qquad
 a_d=\frac{d+1}{d-1},\qquad
 b_d=\frac{d+2}{2(d-1)},\qquad
 c_d=\frac{d(d+2)^2}{4(d-1)},\\
 \text{for }\Pi\in\mathcal P_k,\ 1\le k<d.
 \end{gathered}
\]
The logarithmic volume drift is
\[\eqnumber{ev-g-definition}
 g_k^\theta(\Pi)=\frac12\sum_\ell
     \operatorname{tr}(\Pi(A_\ell^\theta)^{\mathsf T}A_\ell^\theta)
 -\frac14\sum_\ell
     \operatorname{tr}\bigl((\Pi(A_\ell^\theta+
                          (A_\ell^\theta)^{\mathsf T})\Pi)^2\bigr)
 \quad\text{for }\Pi\in\mathcal P_k.
\]

\begin{lemma}\label{ev-contractions-lemma}
The matrices in \eqref{ev-three-weights} satisfy
\[\eqnumber{ev-contractions}
 \sum_\ell(A_\ell^\theta)^2=0,\qquad
 \sum_\ell(A_\ell^\theta)^{\mathsf T}A_\ell^\theta
 =\sum_\ell A_\ell^\theta(A_\ell^\theta)^{\mathsf T}
 =\tfrac12\mathrm I_d
 \quad\text{for }0\le\theta\le\tfrac12.
\]
Moreover,
\[\eqnumber{ev-g-affine}
 g_k^\theta=\lambda_{d,k}
        -b_d(\theta-\theta_0)f_k
 \quad\text{on }\mathcal P_k,\ 1\le k<d,\ 0\le\theta\le\tfrac12.
\]
\end{lemma}
\begin{proof}
Take $S_{ab}=(e_ae_b^{\mathsf T}+e_be_a^{\mathsf T})/\sqrt2$
and $K_{ab}=(e_ae_b^{\mathsf T}-e_be_a^{\mathsf T})/\sqrt2$
for $a<b$. The orthogonal projection of the diagonal matrices
onto their traceless subspace gives
\[
 \sum_{D\in\mathfrak D}D^2=\frac{d-1}{d}\mathrm I_d,\qquad
 \sum_{S\in\mathfrak S}S^2=\frac{d-1}{2}\mathrm I_d,\qquad
 \sum_{K\in\mathfrak K}K^2=-\frac{d-1}{2}\mathrm I_d
 \quad\text{for }d\ge2.
\]
Substituting the three weights in \eqref{ev-three-weights} proves
the first identity in \eqref{ev-contractions}. Replacing $K^2$
by $K^{\mathsf T}K=-K^2$ gives the second and third identities.

For the volume drift, the same basis calculation yields
\[\eqnumber{ev-volume-contractions}
 \begin{aligned}
 \sum_{D\in\mathfrak D}\operatorname{tr}(\Pi D\Pi D)
     &=F_k(\Pi)-\frac{k}{d},\\
 \sum_{S\in\mathfrak S}\operatorname{tr}(\Pi S\Pi S)
     &=\frac{k(k+1)}2-F_k(\Pi)
 \end{aligned}
 \quad\text{for }\Pi\in\mathcal P_k.
\]
Indeed, the first sum is
$\sum_a\operatorname{tr}(\Pi e_ae_a^{\mathsf T}
\Pi e_ae_a^{\mathsf T})-d^{-1}\operatorname{tr}(\Pi^2)$.
For the second sum, expand $S_{ab}$ and use
$\operatorname{tr}(\Pi^2)=\operatorname{tr}\Pi=k$.
The skew-symmetric matrices contribute zero to the second sum
in \eqref{ev-g-definition}. Hence, by \eqref{ev-contractions},
\[
 g_k^\theta=\frac{k}{4}
 -q_{\rm D}(\theta)\left(F_k-\frac{k}{d}\right)
 -q_{\rm S}(\theta)\left(\frac{k(k+1)}2-F_k\right)
 \quad\text{on }\mathcal P_k.
\]
In view of \eqref{ev-three-weights}, the coefficient of $F_k$ is
$-b_d(\theta-\theta_0)$. Substituting the definition of $f_k$
in \eqref{ev-f-definitions} gives \eqref{ev-g-affine}.
\end{proof}

\begin{lemma}\label{ev-haar-moments}
For $1\le k<d$, one has
\[\eqnumber{ev-haar-moments-formula}
 \int_{\mathcal P_k} f_k\,dm_k=0,\qquad
 \int_{\mathcal P_k} f_k^2\,dm_k
 =\frac{8k(d-k)(k+2)(d-k+2)}
 {(d+1)(d+2)^2(d+4)(d+6)}.
\]
\end{lemma}
\begin{proof}
Let $U$ have Haar probability law on the orthogonal group and set
$\Pi=U\operatorname{diag}(\mathrm I_k,0)U^{\mathsf T}$. Its law
is $m_k$. The first row of $U$ is uniformly distributed on the
unit sphere, so $x=\Pi_{11}$ has the beta distribution with
parameters $k/2$ and $(d-k)/2$. The beta integral gives
\[\eqnumber{ev-beta-moments}
 \mathbb E x^r
 =\prod_{j=0}^{r-1}\frac{k+2j}{d+2j}
 \quad\text{for integers }r\ge1.
\]
For completeness, the spherical representation follows by normalizing
a vector of independent standard Gaussian variables. The squared
norms of its first $k$ and last $d-k$ coordinates are independent
gamma variables with common scale. Changing variables from these
two squared norms to their sum and ratio gives the beta density;
integration by parts gives \eqref{ev-beta-moments}.
Taking $r=2$ and summing over the diagonal entries proves the
first identity in \eqref{ev-haar-moments-formula}.

We compute the mixed fourth moment as well. Suppose first that
$d\ge3$. Conditional on $x$, rotational invariance in
$e_1^\perp$ represents $\Pi$ in the form
\[\eqnumber{ev-projection-conditioning}
 \Pi=\begin{pmatrix}
  x&\sqrt{x(1-x)}v^{\mathsf T}\\
  \sqrt{x(1-x)}v&(1-x)vv^{\mathsf T}+Q
 \end{pmatrix},
 \quad\text{for }0<x<1,
\]
where $v$ is uniform on the unit sphere in $\mathbb R^{d-1}$
and, conditional on $v$, $Q$ is a uniformly distributed projection
of rank $k-1$ in $v^\perp$. At ranks zero and $d-2$, this last
projection is deterministic. To verify the representation, the
identity $\Pi^2=\Pi$ first gives the length of the off-diagonal
column. Its lower block has eigenvalue $1-x$ in the direction
$v$ and is an orthogonal projection of rank $k-1$ on $v^\perp$.
Invariance under the stabilizer of $e_1$ then gives the stated
conditional laws.

Write $y=v_1^2$ and $z=Q_{11}$. By the spherical moments and
\eqref{ev-beta-moments} in $v^\perp$,
\[
 \begin{gathered}
 \mathbb Ey^2=\frac3{(d-1)(d+1)},\qquad
 \mathbb E[y(1-y)]=\frac{d-2}{(d-1)(d+1)},\\
 \mathbb E(1-y)^2=\frac{d(d-2)}{(d-1)(d+1)},\qquad
 \mathbb E[z\mid v]=\frac{k-1}{d-2}(1-y),\\
 \mathbb E[z^2\mid v]=\frac{(k-1)(k+1)}{d(d-2)}(1-y)^2
 \quad\text{for }d\ge3.
 \end{gathered}
\]
Since $\Pi_{22}=(1-x)y+z$, these identities imply
\[\eqnumber{ev-conditional-diagonal}
 \mathbb E[\Pi_{22}^2\mid x]
 =\frac{3x^2-2(k+2)x+k(k+2)}{(d-1)(d+1)}
 \quad\text{for }0<x<1.
\]
When $d=2$ and $k=1$, the equality $\Pi_{22}=1-x$ gives
\eqref{ev-conditional-diagonal} directly. Consequently, in every
allowed dimension,
\[
 \mathbb E F_k^2
 =d\mathbb E x^4+
 \frac{d}{d+1}\left(3\mathbb E x^4
       -2(k+2)\mathbb E x^3+k(k+2)\mathbb E x^2\right)
 \quad\text{for }1\le k<d.
\]
Substitute the three moments from \eqref{ev-beta-moments} and
subtract $k^2(k+2)^2/(d+2)^2$. Reducing to the common
denominator $(d+1)(d+2)^2(d+4)(d+6)$ gives the second
identity in \eqref{ev-haar-moments-formula}.
\end{proof}

\begin{lemma}\label{ev-divergence-lemma}
The adjoint of $\mathcal L_k^\theta$ with respect to $m_k$ satisfies
\[\eqnumber{ev-adjoint-one}
 (\mathcal L_k^\theta)^*1
     =c_d(\theta-\theta_0)f_k
 \quad\text{on }\mathcal P_k,\ 0\le\theta\le\tfrac12.
\]
At the isotropic parameter,
\[\eqnumber{ev-isotropic-eigenfunction}
 \mathcal L_k^{\theta_0}f_k=-a_df_k
 \quad\text{on }\mathcal P_k,\ 1\le k<d.
\]
\end{lemma}
\begin{proof}
We first calculate the divergence of the induced matrix action.
At $\Pi_0=\operatorname{diag}(\mathrm I_k,0)$, represent nearby
subspaces as graphs of $(d-k)\times k$ matrices. If
$A=\operatorname{diag}(A_{11},A_{22})$ preserves this subspace,
its infinitesimal action on a graph is
$Z\mapsto A_{22}Z-ZA_{11}$. The trace of this linear map is
$k\operatorname{tr}A_{22}-(d-k)\operatorname{tr}A_{11}$.
For a general symmetric $A$, its off-diagonal block generates a
vector field whose divergence at $\Pi_0$ vanishes: conjugation
by $\operatorname{diag}(\mathrm I_k,-\mathrm I_{d-k})$ fixes
$\Pi_0$ and reverses this block. Linearity and orthogonal
invariance therefore give
\[\eqnumber{ev-divergence}
 \operatorname{div}_{m_k}\mathcal X_A
 =k\operatorname{tr}A-d\operatorname{tr}(\Pi A)
 \quad\text{for symmetric }A,\ \Pi\in\mathcal P_k.
\]
For skew-symmetric $A$, the action preserves $m_k$ and its
divergence is zero. Every matrix in $\mathfrak D\cup\mathfrak S$
is traceless. Hence the formal adjoint of $\mathcal X_A$ is
$-\mathcal X_A+d\operatorname{tr}(\Pi A)$ for these matrices.
It follows from \eqref{ev-divergence} that
\[\eqnumber{ev-single-adjoint}
 \frac12(\mathcal X_A^*)^2 1
 =-d\operatorname{tr}(\Pi A^2)
   +d\operatorname{tr}(\Pi A\Pi A)
   +\frac{d^2}{2}\bigl(\operatorname{tr}(\Pi A)\bigr)^2
 \quad\text{for }A\in\mathfrak D\cup\mathfrak S.
\]
Here we used the tangent formula
$\mathcal X_A\Pi=(\mathrm I_d-\Pi)A\Pi
 +\Pi A(\mathrm I_d-\Pi)$.

Besides \eqref{ev-volume-contractions}, the needed sums are
\[
 \begin{aligned}
 \sum_{D\in\mathfrak D}\bigl(\operatorname{tr}(\Pi D)\bigr)^2
   &=F_k-\frac{k^2}{d},&
 \sum_{S\in\mathfrak S}\bigl(\operatorname{tr}(\Pi S)\bigr)^2
   &=k-F_k,\\
 \sum_{D\in\mathfrak D}\operatorname{tr}(\Pi D^2)
   &=\frac{d-1}{d}k,&
 \sum_{S\in\mathfrak S}\operatorname{tr}(\Pi S^2)
   &=\frac{d-1}{2}k
 \end{aligned}
 \quad\text{for }\Pi\in\mathcal P_k.
\]
By \eqref{ev-single-adjoint}, the coefficient of $F_k$ in
$(\mathcal L_k^\theta)^*1$ is
$\frac12d(d+2)(q_{\rm D}-q_{\rm S})
=c_d(\theta-\theta_0)$. The remaining term is constant.
Its integral is fixed by
$\int(\mathcal L_k^\theta)^*1\,dm_k
=\int\mathcal L_k^\theta1\,dm_k=0$. Thus
Lemma~\ref{ev-haar-moments} proves \eqref{ev-adjoint-one}.

At $\theta_0$, the two symmetric weights agree. The operators
$\sum_{A\in\mathfrak D\cup\mathfrak S}\mathcal X_A^2$ and
$\sum_{K\in\mathfrak K}\mathcal X_K^2$ are orthogonally invariant
and have the same principal symbol: at $\Pi_0$, each
off-diagonal symmetric matrix and the corresponding
skew-symmetric matrix induce the same tangent direction up to
sign. Their difference is an invariant first-order operator
annihilating constants. Its vector field is zero, because the
stabilizer element $\operatorname{diag}(\mathrm I_k,-\mathrm I_{d-k})$
reverses every tangent vector at $\Pi_0$. Consequently
\[\eqnumber{ev-isotropic-casimir}
 \mathcal L_k^{\theta_0}
 =\frac{d+1}{2(d-1)(d+2)}
     \sum_{K\in\mathfrak K}\mathcal X_K^2
 \quad\text{on }C^\infty(\mathcal P_k).
\]
For $J_{ab}=e_ae_b^{\mathsf T}-e_be_a^{\mathsf T}$,
differentiation of $e^{sJ_{ab}}\Pi e^{-sJ_{ab}}$ gives
\[
 \mathcal X_{J_{ab}}^2F_k
 =-4(\Pi_{aa}-\Pi_{bb})^2+16\Pi_{ab}^2
 \quad\text{for }1\le a<b\le d.
\]
Since $\sum_{a<b}(\Pi_{aa}-\Pi_{bb})^2=dF_k-k^2$
and $\sum_{a<b}\Pi_{ab}^2=(k-F_k)/2$, summing this
identity gives $\sum_{a<b}\mathcal X_{J_{ab}}^2f_k
=-4(d+2)f_k$. As $K_{ab}=J_{ab}/\sqrt2$,
\eqref{ev-isotropic-casimir} proves
\eqref{ev-isotropic-eigenfunction}.
\end{proof}

\begin{lemma}\label{ev-density-lemma}
For each $1\le k<d$ and $0\le\theta\le1/2$, there is a unique
strictly positive smooth density $p_k^\theta$ satisfying
\[\eqnumber{ev-density}
 (\mathcal L_k^\theta)^*p_k^\theta=0,\qquad
 \int_{\mathcal P_k}p_k^\theta\,dm_k=1.
\]
As a map into $C^r(\mathcal P_k)$, $\theta\mapsto p_k^\theta$
is real analytic on a neighborhood of $[0,1/2]$, for every
finite integer $r\ge0$. For each such $r$, there is a constant
$C_1(d,k,r)$ such that
\[\eqnumber{ev-density-bounds}
 C_1^{-1}\le p_k^\theta(\Pi)\le C_1,\qquad
 \|p_k^\theta\|_{C^r(\mathcal P_k)}\le C_1
 \quad\text{for }\Pi\in\mathcal P_k,\ 0\le\theta\le\tfrac12.
\]
The normalization satisfies $p_k^{\theta_0}=1$, and
\[\eqnumber{ev-density-derivative}
 \left.\frac{d}{d\theta}p_k^\theta\right|_{\theta=\theta_0}
 =\frac{d(d+2)^2}{4(d+1)}f_k
 \quad\text{on }\mathcal P_k.
\]
\end{lemma}
\begin{proof}
The skew-symmetric matrices induce all infinitesimal orthogonal
rotations. Their vector fields span every tangent space of
$\mathcal P_k$. The weight $q_{\rm K}=1/(2(d-1))$ therefore
gives a positive lower bound for the principal symbol, uniform
over $0\le\theta\le1/2$. The coefficients of
$\mathcal L_k^\theta$ are smooth in space and affine in $\theta$.

We recall the elliptic construction to specify the functional
spaces used here. For a sufficiently large $C_2$, the operator
$C_2-\mathcal L_k^\theta$ has an inverse from $L^2$ to $H^2$.
This follows from the coercive weak formulation, followed by
local elliptic regularity on a finite coordinate cover. The
inverse is compact on $L^2$, so $\mathcal L_k^\theta$ has
Fredholm index zero. The strong maximum principle gives
$\ker\mathcal L_k^\theta=\mathbb R$. A probability measure fixed by the positive
resolvent $C_2(C_2-\mathcal L_k^\theta)^{-1}$ is obtained by
weak limits of its Cesaro averages. Elliptic regularity makes
that measure a smooth density. Harnack's inequality and
connectedness make it strictly positive. Since the adjoint
kernel is one-dimensional, normalization gives uniqueness.
These are the local elliptic estimates and maximum principles
in \cite[Chapter 6]{Evans}, applied on finitely many charts.

Fix a parameter $\theta_*$ and an integer $s\ge0$.
On the subspace of $H^{s+2}(\mathcal P_k)$ with zero $m_k$ integral,
the map $v\mapsto(\mathcal L_k^{\theta_*})^*v$ is an isomorphism
onto the zero-integral subspace of $H^s(\mathcal P_k)$.
Indeed, the adjoint kernel consists of multiples of
$p_k^{\theta_*}$, whose integral is one, and the Fredholm range
is the annihilator of the constant functions. Subtracting a
multiple of $p_k^{\theta_*}$ gives the unique preimage with
zero integral. The elliptic estimate gives a bounded inverse. The identity
\[
 (\mathcal L_k^{\theta_*})^*(p_k^\theta-p_k^{\theta_*})
 =-(\theta-\theta_*)\left(\partial_\theta\mathcal L_k^\theta\right)^*
                       p_k^\theta
 \quad\text{for }\theta\text{ near }\theta_*
\]
then yields a convergent operator Neumann series in
$H^{s+2}(\mathcal P_k)$. Choosing $s$ so that
$s+2>r+\dim(\mathcal P_k)/2$ and applying Sobolev embedding
proves analytic dependence in $C^r(\mathcal P_k)$. Uniform ellipticity persists on
a small neighborhood of each endpoint. Positivity persists
there by continuity. Compactness of $[0,1/2]$ now gives
\eqref{ev-density-bounds}.

By \eqref{ev-adjoint-one}, the constant density is invariant at
$\theta_0$, so $p_k^{\theta_0}=1$. Differentiating
\eqref{ev-density} at $\theta_0$ gives
$\mathcal L_k^{\theta_0}(\partial_\theta p_k^{\theta_0})
=-c_df_k$; here we used self-adjointness from
\eqref{ev-isotropic-casimir}. The derivative has zero integral.
By \eqref{ev-isotropic-eigenfunction}, its unique solution is
$(c_d/a_d)f_k$, which is \eqref{ev-density-derivative}.
\end{proof}

Define the exterior growth rate and the nonnegative integral
\[\eqnumber{ev-rate-information}
 \Lambda_k(\theta)=\int_{\mathcal P_k}g_k^\theta p_k^\theta\,dm_k,
 \qquad
 \mathcal I_k(\theta)=\sum_\ell\int_{\mathcal P_k}
       |\mathcal X_{A_\ell^\theta}\log p_k^\theta|^2
                     p_k^\theta\,dm_k
 \quad\text{for }1\le k<d,\ 0\le\theta\le\tfrac12.
\]
These quantities depend on $Q_\theta$, rather than on the bases
chosen to factor it. We also put $\Lambda_0(\theta)
=\Lambda_d(\theta)=0$.

The entropy method has antecedents in Baxendale
\cite[Theorem 5.3]{Baxendale1989} and in the Fisher information identity
of Bedrossian, Blumenthal and Punshon-Smith
\cite[Proposition 3.2 and Section 3.2]{BBPS2022}.
For the covariance family $Q_\theta$, the particular identities
\eqref{ev-g-affine} and \eqref{ev-adjoint-one} yield the exact comparison
below.

\begin{theorem}\label{ev-main-theorem}
For every $d\ge2$, $1\le k<d$ and $0\le\theta\le1/2$,
\[\eqnumber{ev-exact-comparison}
 \Lambda_k(\theta)
 =\frac{dk(d-k)}{4(d-1)(d+2)}-\frac{\mathcal I_k(\theta)}{d(d+2)}.
\]
Equality with the first term occurs precisely at
$\theta=1/(d+2)$. There are constants $C_3,C_4>0$, depending
only on $d$ and $k$, such that
\[\eqnumber{ev-global-quadratic-bounds}
 C_3(\theta-\theta_0)^2
 \le \lambda_{d,k}-\Lambda_k(\theta)
 \le C_4(\theta-\theta_0)^2
 \quad\text{for }0\le\theta\le\tfrac12.
\]
More precisely, define
\[\eqnumber{ev-beta-definition}
 \beta_{d,k}=
 \frac{dk(d+2)(d-k)(k+2)(d-k+2)}
 {(d-1)(d+1)^2(d+4)(d+6)}
 \quad\text{for }1\le k<d.
\]
There are constants $\varepsilon_1,C_5>0$, depending only on
$d$ and $k$, for which
\[\eqnumber{ev-second-order-expansion}
 \left|\Lambda_k(\theta_0+\delta)
       -\lambda_{d,k}+\beta_{d,k}\delta^2\right|
 \le C_5|\delta|^3
 \quad\text{for }|\delta|\le\varepsilon_1.
\]
\end{theorem}
\begin{proof}
Since $p=p_k^\theta$ is smooth and strictly positive,
$\log p$ is an admissible test function in the invariant-density
equation. The chain rule for \eqref{ev-generator} gives
\[\eqnumber{ev-log-chain-rule}
 \mathcal L_k^\theta\log p
 =\frac{\mathcal L_k^\theta p}{p}
  -\frac12\sum_\ell
       |\mathcal X_{A_\ell^\theta}\log p|^2
 \quad\text{on }\mathcal P_k.
\]
Integrating against $p\,dm_k$ and using
$\int p\mathcal L_k^\theta\log p\,dm_k=0$, we obtain
\[\eqnumber{ev-information-identity}
 \frac12\mathcal I_k(\theta)
  =\int\mathcal L_k^\theta p\,dm_k
  =c_d(\theta-\theta_0)\int f_kp\,dm_k
 \quad\text{for }0\le\theta\le\tfrac12.
\]
By \eqref{ev-g-affine}, the last expression is
$(c_d/b_d)(\lambda_{d,k}-\Lambda_k(\theta))$.
Since $2c_d/b_d=d(d+2)$, this proves
\eqref{ev-exact-comparison}.

If $\mathcal I_k(\theta)=0$, every rotational derivative of
$\log p_k^\theta$ vanishes, because the skew weight is strictly
positive. The orthogonal action is transitive on $\mathcal P_k$,
so $p_k^\theta$ is constant and hence equals one. Equation
\eqref{ev-adjoint-one} then gives
$(\theta-\theta_0)f_k=0$. By the positive second moment in
\eqref{ev-haar-moments-formula}, $f_k$ is nonzero. Therefore
$\theta=\theta_0$. Conversely, $p_k^{\theta_0}=1$ gives
$\mathcal I_k(\theta_0)=0$.

To compute the quadratic term, use
\eqref{ev-g-affine}, \eqref{ev-density-derivative} and
$\int f_k\,dm_k=0$. Analyticity gives
\[
 \Lambda_k(\theta_0+\delta)
 =\lambda_{d,k}
 -\frac{b_dc_d}{a_d}\delta^2\int f_k^2\,dm_k
 +O(|\delta|^3)
 \quad\text{as }\delta\to0.
\]
The coefficient is $\beta_{d,k}$ by
\eqref{ev-haar-moments-formula}. The Taylor remainder is bounded
on a sufficiently small closed parameter interval, proving
\eqref{ev-second-order-expansion}. Finally, the quotient
$(\lambda_{d,k}-\Lambda_k(\theta))/(\theta-\theta_0)^2$
extends continuously to $\theta_0$ with value
$\beta_{d,k}>0$. Its strict positivity away from $\theta_0$
was proved above. Its minimum and maximum on $[0,1/2]$
give \eqref{ev-global-quadratic-bounds}.
\end{proof}

\begin{corollary}\label{ev-local-derivative-sign}
For each $d\ge2$ and $1\le k<d$, there is
$\varepsilon_2>0$ such that
\[
 \Lambda_k'(\theta)>0
 \quad\text{for }\theta_0-\varepsilon_2<\theta<\theta_0,
 \qquad
 \Lambda_k'(\theta)<0
 \quad\text{for }\theta_0<\theta<\theta_0+\varepsilon_2.
\]
\end{corollary}
\begin{proof}
By analyticity and \eqref{ev-second-order-expansion},
$\Lambda_k'(\theta_0+\delta)=-2\beta_{d,k}\delta+O(\delta^2)$.
Choose $\varepsilon_2$ so that the absolute value of the remainder
is at most $\beta_{d,k}|\delta|$. Since $\beta_{d,k}>0$,
the two signs follow.
\end{proof}

\begin{lemma}\label{ev-duality}
The exterior rates satisfy
\[\eqnumber{ev-rate-duality}
 \Lambda_k(\theta)=\Lambda_{d-k}(\theta)
 \quad\text{for }0\le k\le d,\ 0\le\theta\le\tfrac12.
\]
\end{lemma}
\begin{proof}
The map $\Pi\mapsto\mathrm I_d-\Pi$ sends $m_k$ to $m_{d-k}$.
For the linear action, taking an orthogonal complement replaces
$A$ by $-A^{\mathsf T}$. The quadratic form
\eqref{ev-covariance} is invariant under this replacement.
Consequently the map intertwines $\mathcal L_k^\theta$ and
$\mathcal L_{d-k}^\theta$. Uniqueness in
Lemma~\ref{ev-density-lemma} identifies their invariant
probability measures under this map. Also,
$F_{d-k}(\mathrm I_d-\Pi)=d-2k+F_k(\Pi)$, which gives
$f_{d-k}(\mathrm I_d-\Pi)=f_k(\Pi)$. Equation
\eqref{ev-g-affine} therefore identifies the two volume drifts.
Integrating proves \eqref{ev-rate-duality}.
\end{proof}

For the individual rates, define
\[\eqnumber{ev-individual-definitions}
 \chi_i(\theta)=\Lambda_i(\theta)-\Lambda_{i-1}(\theta),\qquad
 \gamma_j(\theta)=\tfrac12+2\chi_{d-j+1}(\theta)
 \quad\text{for }1\le i,j\le d.
\]
Also set $\beta_{d,0}=\beta_{d,d}=0$.

\begin{corollary}\label{ev-energy-comparison}
The individual rates in \eqref{ev-individual-definitions} obey
\[\eqnumber{ev-energy-partial-sums}
 \sum_{j=1}^k\gamma_j(\theta)
 \ge\sum_{j=1}^k\frac{dj-1}{(d-1)(d+2)}
 \quad\text{for }1\le k<d,\ 0\le\theta\le\tfrac12.
\]
Each inequality is strict for $\theta\ne\theta_0$. Moreover,
\[\eqnumber{ev-energy-symmetry}
 \gamma_j(\theta)+\gamma_{d-j+1}(\theta)=1,
 \qquad
 \sum_{j=1}^d\gamma_j(\theta)=\frac d2
 \quad\text{for }1\le j\le d,\ 0\le\theta\le\tfrac12.
\]
In particular,
\[\eqnumber{ev-extreme-energy-bounds}
 \gamma_1(\theta)\ge\frac1{d+2},\qquad
 \gamma_d(\theta)\le\frac{d+1}{d+2}
 \quad\text{for }0\le\theta\le\tfrac12.
\]
Near $\theta_0$, the expansion is
\[\eqnumber{ev-individual-expansion}
 \gamma_j(\theta_0+\delta)
 =\frac{dj-1}{(d-1)(d+2)}
   +2(\beta_{d,j}-\beta_{d,j-1})\delta^2+O(|\delta|^3)
 \quad\text{for }1\le j\le d.
\]
\end{corollary}
\begin{proof}
By telescoping and \eqref{ev-rate-duality},
$\sum_{j=1}^k\gamma_j=k/2-2\Lambda_k$.
Theorem~\ref{ev-main-theorem} gives
\eqref{ev-energy-partial-sums}, including its equality case.
The same duality gives $\chi_i=-\chi_{d-i+1}$, which proves
\eqref{ev-energy-symmetry}. Taking $k=1$ and then using this
symmetry proves \eqref{ev-extreme-energy-bounds}. Finally,
\eqref{ev-second-order-expansion} and
$\beta_{d,k}=\beta_{d,d-k}$ yield
\eqref{ev-individual-expansion} by consecutive differences.
\end{proof}

\begin{proposition}\label{ev-residual-certification}
Let $v\in C^2(\mathcal P_k)$ and $\ell\in\mathbb R$. If
\[\eqnumber{ev-residual-hypothesis}
 \sup_{\Pi\in\mathcal P_k}
 |g_k^\theta(\Pi)-\mathcal L_k^\theta v(\Pi)-\ell|
 \le\varepsilon
 \quad\text{for some }\varepsilon\ge0,
\]
then $|\Lambda_k(\theta)-\ell|\le\varepsilon$.
Equivalently,
\[\eqnumber{ev-residual-bounds}
 \min_{\mathcal P_k}(g_k^\theta-\mathcal L_k^\theta v)
 \le\Lambda_k(\theta)\le
 \max_{\mathcal P_k}(g_k^\theta-\mathcal L_k^\theta v)
 \quad\text{for }v\in C^2(\mathcal P_k).
\]
\end{proposition}
\begin{proof}
Integrating against $p_k^\theta\,dm_k$ annihilates
$\mathcal L_k^\theta v$ by \eqref{ev-density}. The integral of
the remaining residual is $\Lambda_k(\theta)-\ell$.
Since this is a probability measure, \eqref{ev-residual-hypothesis}
gives the asserted bound. Applying the same argument to the
minimum and maximum proves \eqref{ev-residual-bounds}.
\end{proof}

\begin{remark}
Proposition~\ref{ev-residual-certification} permits certified
finite-dimensional approximations. A polynomial $v$ in the entries
of $\Pi$ gives a polynomial residual because
$\mathcal X_A\Pi=(\mathrm I_d-\Pi)A\Pi
+\Pi A^{\mathsf T}(\mathrm I_d-\Pi)$. Bounds for that residual
on the compact set defined by $\Pi^2=\Pi$,
$\Pi^{\mathsf T}=\Pi$ and $\operatorname{tr}\Pi=k$ therefore
give rigorous intervals for $\Lambda_k(\theta)$.
\end{remark}

\begin{proposition}\label{ev-time-dependent-entropy}
Let $\theta:[0,\infty)\to[0,1/2]$ be piecewise constant with
finitely many discontinuities on each bounded interval. Let
$p_t$ solve $\partial_tp_t=(\mathcal L_k^{\theta(t)})^*p_t$
with $p_0=1$, and define
\[\eqnumber{ev-time-entropy-definitions}
 \begin{gathered}
 D_k(t)=\int_0^t\int_{\mathcal P_k}
           g_k^{\theta(s)}p_s\,dm_k\,ds,\qquad
 \mathcal H_k(t)=\int_{\mathcal P_k}p_t\log p_t\,dm_k,\\
 \mathcal J_k(t)=\sum_\ell\int_{\mathcal P_k}
       |\mathcal X_{A_\ell^{\theta(t)}}\log p_t|^2p_t\,dm_k
 \quad\text{for }t\ge0.
 \end{gathered}
\]
Then
\[\eqnumber{ev-time-entropy-identity}
 D_k(t)=\lambda_{d,k}t
       -\frac{2\mathcal H_k(t)+\int_0^t \mathcal J_k(s)\,ds}{d(d+2)}
 \le\lambda_{d,k}t
 \quad\text{for }t\ge0.
\]
\end{proposition}
\begin{proof}
Uniform ellipticity gives a positive smooth spatial density at
every positive time. On an interval where $\theta$ is constant,
differentiate the entropy and use conservation of mass to obtain
\[
 \mathcal H_k'(t)=\int p_t\mathcal L_k^{\theta(t)}\log p_t\,dm_k
 \quad\text{for almost every }t>0.
\]
The chain rule \eqref{ev-log-chain-rule}, followed by
\eqref{ev-adjoint-one} and \eqref{ev-g-affine}, gives
\[
 \mathcal H_k'(t)=\frac{d(d+2)}2
  \left(\lambda_{d,k}-\int g_k^{\theta(t)}p_t\,dm_k\right)
  -\frac12\mathcal J_k(t)
 \quad\text{for almost every }t>0.
\]
The density and its entropy are continuous at each switching
time. Integrating across the finitely many switches on $[0,t]$
therefore proves \eqref{ev-time-entropy-identity}, since
$\mathcal H_k(0)=0$. Jensen's inequality gives $\mathcal H_k(t)\ge0$, and
$\mathcal J_k(t)\ge0$ by definition. These signs give its final inequality.
\end{proof}

\subsection{Sharp bounds for every covariance history}

The functions $D_k$ in Proposition~\ref{ev-time-dependent-entropy}
are the marginal volume integrals in \eqref{r7hist-density-growth}.
For use in the next theorem set $D_0=D_d=0$ and
$d_i=D_i-D_{i-1}$ for $1\le i\le d$.

\begin{lemma}\label{ev-history-duality}
For every deterministic covariance history with values in $[0,1/2]$,
\[
 D_{d-k}(t)=D_k(t),\qquad d_{d-i+1}(t)=-d_i(t)
 \quad\text{for }t\ge0,\ 0\le k\le d,\ 1\le i\le d.
\]
There is a dimensional constant $C_1$ such that
\[\eqnumber{ev-history-sharp-drift}
 -\frac{d}{4(d+2)}t-C_1
 \le d_i(t)\le\frac{d}{4(d+2)}t+C_1
 \quad\text{for }t\ge0,\ 1\le i\le d.
\]
\end{lemma}
\begin{proof}
Let $\mathcal C\Pi=\mathrm I_d-\Pi$. Differentiation of the
orthogonal complement gives
\[
 D\mathcal C(\mathcal X_A\Pi)
       =\mathcal X_{-A^{\mathsf T}}(\mathcal C\Pi)
 \quad\text{for }\Pi\in\mathcal P_k,\ A\in\mathbb R^{d\times d}.
\]
The covariance in \eqref{ev-covariance} is invariant under
$A\mapsto-A^{\mathsf T}$. Hence $\mathcal C$ intertwines the
forward equations in degrees $k$ and $d-k$. Their initial measures
are the corresponding invariant orthogonal measures, which are
also carried to one another by $\mathcal C$. Uniqueness of the
forward equation therefore identifies their densities under this
map. By \eqref{ev-g-affine}, the drift functions agree under the
same map. Integration proves $D_{d-k}=D_k$, and taking consecutive
differences proves the stated identity for $d_i$.

By Theorem~\ref{r7hist-gap-theorem} with starting time zero,
$d_d(t)-C_1\le d_i(t)\le d_1(t)+C_1$ after increasing $C_1$.
The first part gives $d_d=-D_1$ and $d_1=D_1$.
Proposition~\ref{ev-time-dependent-entropy} bounds
$D_1(t)$ by $dt/[4(d+2)]$. These three inequalities prove
\eqref{ev-history-sharp-drift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ev-history-sharp-energy}]
Fix the intersection of the probability-one events in
Theorems~\ref{r7hist-PDE-theorem} and \ref{r7hist-product-theorem}. The martingale strong law,
\eqref{r7hist-all-energy}, and \eqref{ev-history-sharp-drift}
give \eqref{ev-universal-energy-bounds}, since
$\log\lfloor\log_3R\rfloor=\log\log R+O(1)$.
All these comparisons hold for every fixed vector on this same
event, so they apply to every solution in the stated class.

To prove the uniform comparison, choose an integer $n$ large
enough that the moment map is bijective and the slope representation
in Theorem~\ref{r7hist-PDE-theorem} holds at every index $m\ge n$.
Choose a basis of $\mathcal A^1(\mathbb R^d)/\mathbb R$ whose
slopes at $3^n$ are the coordinate vectors.
The smallest-singular-value assertion in
\eqref{r7hist-singular-expansion}, followed by
\eqref{ev-history-sharp-drift}, gives
\[
 \sigma_d(P_{n,m})\ge C_4(\omega,\varepsilon)
       m^{-d/[4(d+2)]-\varepsilon}
 \quad\text{for all sufficiently large integers }m.
\]
The coordinate changes in the slope reduction have bounded
norms and inverses at every sufficiently large index. Thus the
energy--slope relation gives
\[
 H_{3^m}(u)\ge C_5(\omega,\varepsilon)
       m^{1/(d+2)-3\varepsilon}|e_{3^n}[u]|^2
 \quad\text{for }u\in\mathcal A^1(\mathbb R^d),\ m\text{ large}.
\]
The quadratic form $H_L$ is bounded on this finite-dimensional
coordinate space. Dividing its bound by the preceding inequality,
then reducing $\varepsilon$, proves
\eqref{ev-universal-local-energy} on triadic radii. Since the integral of $|\nabla u|^2$ over
concentric balls is nondecreasing,
\[
 H_R(u)\ge \left(\frac{3^m}{R}\right)^dH_{3^m}(u)
          \ge3^{-d}H_{3^m}(u)
 \quad\text{for }3^m\le R\le3^{m+1},\ u\in\mathcal A^1(\mathbb R^d).
\]
This inequality extends \eqref{ev-universal-local-energy} to
every sufficiently large real radius.

For a normalized coordinate $\phi_{e_i,R}$, the energy--slope
relation gives $H_R(\phi_{e_i,R})\le C_6b_R$. Substitution in
\eqref{ev-universal-local-energy}, followed by multiplication by
$b_R^{-1}$, bounds the squared $L^2(B_L)$ norm of its normalized
gradient by $C_7(\omega,L,\varepsilon)
(\log R)^{-1/(d+2)+\varepsilon}$. Each component of $V_R$ has
mean zero on $B_1$. Poincare's inequality on $B_L$, with the
mean on $B_1$ fixed, therefore proves
\eqref{ev-universal-coordinate-decay} after changing
$\varepsilon$. By Theorem~\ref{full-scale-individual-exponents},
the isotropic energy exponents are
$(dj-1)/[(d-1)(d+2)]$ for $1\le j\le d$.
Taking $j=1$ and $j=d$ proves attainment of both endpoints in
\eqref{ev-universal-energy-bounds}.
\end{proof}

\end{document}